%% file: paper.tex
\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{f32b480923a46fb497ff10d998e828cf17498f60fe37465cb47e889c34b295c7}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Ftwo}{\mathbb F_2}
\newcommand{\nset}[1]{[#1]}
\newcommand{\tm}{\mathbin{\dot{-}}}
\newcommand{\fl}[1]{\lfloor #1\rfloor}

\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\cmpl}[1]{#1^{\mathsf c}}
\newcommand{\swap}[2]{(#1\;#2)}
\newcommand{\pw}[3]{\operatorname{pw}_{#1}(#2,#3)}
\newcommand{\rst}[2]{#1_{#2}}
\newcommand{\res}[2]{#1|_{#2}}
\newcommand{\upd}[3]{#1[#2\mapsto #3]}
\newcommand{\enum}[1]{e_{#1}}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Fix}{Fix}
\DeclareMathOperator{\chr}{char}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\prk}{prk}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Dec}{Dec}
\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\cof}{cof}
\DeclareMathOperator{\slc}{sl}
\DeclareMathOperator{\TB}{TB}
\DeclareMathOperator{\MB}{M}
\DeclareMathOperator{\orb}{orb}
\newcommand{\pB}[2]{\mathrm{pB}(#1,#2)}
\newcommand{\lpos}[1]{\ell_{#1}}
\newcommand{\ppos}[1]{p_{#1}}
\newcommand{\blk}[2]{#1[#2]}
\newcommand{\blkS}[4]{#3[#4]^{#1}_{#2}}
\newcommand{\trl}[2]{\mathrm{tr}_{#1,#2}}
\newcommand{\trlS}[4]{\mathrm{tr}^{#1}_{#2,#3,#4}}
\newcommand{\trf}[2]{\mathrm{tr}_{#1}(#2)}
\newcommand{\lab}[2]{\mathrm{ev}_{#1}(#2)}
\newcommand{\labS}[4]{\mathrm{ev}^{#1}_{#2,#3}(#4)}
\newcommand{\act}[2]{#1\cdot #2}
\newcommand{\repl}[3]{#1[#2\leftarrow #3]}
\newcommand{\tperm}[2]{#1^{#2}}
\newcommand{\tlin}[2]{#1^{#2}}
\newcommand{\fos}[2]{#2^{(#1)}}
\newcommand{\extA}[2]{\mathrm{ext}_{#1}(#2)}
\newcommand{\Forms}{\mathcal F}
\newcommand{\TS}{\mathrm{TS}}
\newcommand{\PCT}{\mathrm{TS}^{2}_{\mathrm{prop}}}
\newcommand{\PMT}{\mathrm{TS}^{0}_{\mathrm{prop}}}
\newcommand{\sB}[2]{E_{#1}(#2)}
\newcommand{\iseg}[2]{#1_{<#2}}
\newcommand{\tab}{\mathrm{tab}}

\title{Approximate symmetry of multilinear forms\\ over arbitrary fields}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Approximate symmetry of multilinear forms}

\hypersetup{
  hypertexnames=false,
  pdftitle={Approximate symmetry of multilinear forms over arbitrary fields},
  pdfauthor={Yifeng Li},
  pdfsubject={For every d, a polynomial symmetrisation theorem for d-linear forms over arbitrary fields and on vector spaces of arbitrary dimension: if permuting a set A of variables changes a form by partition rank at most r, the form is within partition rank C(1 + r)\textasciicircum C, with C depending on d alone, of a form invariant under the permutations of A, whenever A is proper, and for all variables whenever d is odd, d = 2 or the characteristic is not 2; in the remaining even orders d = 2e >= 4 in characteristic 2 the obstruction is described by two-block sums of symmetric e-linear forms, a single one over perfect fields, whose partition rank characterises the cost of symmetrisation up to polynomial bounds; over F\_2\textasciicircum n, counterexamples in every even order 2e >= 4 with permutation defects of partition rank at most binom(2e - 2, e - 1) and distance from symmetric forms at least (n/C')\textasciicircum(1/C') - 1 for a constant C' >= 1 depending on e},
  pdfkeywords={multilinear forms, partition rank, approximate symmetry, symmetric tensors, characteristic 2, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
For every $d$ we prove a polynomial symmetrisation theorem for $d$-linear forms over arbitrary fields and on
vector spaces of arbitrary dimension. Suppose that permuting a set $A$ of variables changes a form by partition
rank at most $r$. Then the form is within partition rank $C(1+r)^C$, with $C$ depending on $d$ alone, of a form
invariant under the permutations of $A$, whenever $A$ is a proper subset of the variables, and for the set of all
variables whenever $d$ is odd, $d=2$ or the characteristic is not $2$. In the remaining even orders $d=2e\ge4$ in
characteristic $2$ we describe the obstruction by two-block sums of symmetric $e$-linear forms. Over perfect fields
a single such form suffices, and its partition rank characterises the cost of symmetrisation up to polynomial
bounds. Over $\Ftwo^n$ we obtain counterexamples in every even order $2e\ge4$, with permutation defects of
partition rank at most $\binom{2e-2}{e-1}$ and distance from every symmetric form at least $(n/C)^{1/C}-1$ for a
constant $C\ge1$ depending on $e$. The results are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

\input{sections/intro}

\section{Notation and the objects of the proof}\label{sec:defs}

\input{sections/defs}

\section{Elementary tools}\label{sec:tools}

\input{sections/tools}

\section{Cocycle forms}\label{sec:cocycles}

\input{sections/cocycles}

\section{Symmetric blocks from slice properties}\label{sec:slices}

\input{sections/slices}

\section{Slice coordinates and orbit correction}\label{sec:orbit}

\input{sections/orbit}

\section{Block removal}\label{sec:removal}

\input{sections/removal}

\section{Inner symmetrisation}\label{sec:inner}

\input{sections/inner}

\section{Top-weight coefficients}\label{sec:topweight}

\input{sections/topweight}

\section{Label cocycles}\label{sec:labels}

\input{sections/labels}

\section{The top step}\label{sec:topstep}

\input{sections/topstep}

\section{The two-block remainder}\label{sec:remainder}

\input{sections/remainder}

\section{Cocycle reductions}\label{sec:reduction}

\input{sections/reduction}

\section{The transposition step}\label{sec:transposition}

\input{sections/transposition}

\section{The induction over initial segments}\label{sec:induction}

\input{sections/induction}

\section{Two-block cocycles and the converse bound}\label{sec:converse}

\input{sections/converse}

\section{The two-block obstruction}\label{sec:obstruction}

\input{sections/obstruction}

\section{Counterexamples of even order}\label{sec:evenorder}

\input{sections/evenorder}

\section{Open question}\label{sec:open}

What is the least possible growth in $d$ of the constant $C$ in \cref{thm:approx}?

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. For \cref{thm:approx,thm:even,thm:twoblock} they are declarations of batch
\texttt{B0117} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}} and of the Lake project
\texttt{papers/P0038/lean} of \cite{li2026math}; for the corollaries of \cref{thm:even,thm:twoblock,thm:cocycle-reduction} they are
declarations of that Lake project; for \cref{lem:twoblock-cocycle} they are declarations of batch \texttt{B0117} and of that Lake project; for all other numbered statements they are declarations of
batch \texttt{B0117}.

A path such as \texttt{B0117/Statements/Main.lean} denotes the file
\path{batches/B0117/B0117/Statements/Main.lean} of \cite{clarelab2026math} at commit \texttt{\rev}, the
commit of the tag \texttt{B0117}. Batch \texttt{B0117} contains, in its directory
\path{batches/B0117/B0055}, unchanged copies of those files of batch \texttt{B0055} that its files import
directly or indirectly; a path such as \texttt{B0055/Terms.lean} denotes the file
\path{batches/B0117/B0055/Terms.lean} of \cite{clarelab2026math} at the same commit. The names in a file
\texttt{B0117/\dots} are relative to the namespace \texttt{B0117} and those in a file
\texttt{B0055/\dots} to the namespace \texttt{B0055}, except that a declaration that a file
\texttt{B0117/\dots} adds to the namespace \texttt{B0055}, such as \path{B0055.Term.cofactor} in
\texttt{B0117/SliceBasis.lean}, is written relative to the namespace \texttt{B0055}, as
\path{Term.cofactor}. A path such as \texttt{P0038/Theorems.lean} denotes the file
\path{papers/P0038/lean/P0038/Theorems.lean} of \cite{li2026math}, and the names in it are relative to
the namespace \texttt{P0038}. A declaration marked private is written with the file that contains it.

\input{leanmap}

\end{document}

%% file: sections/intro.tex
A $d$-linear form $\alpha$ on a vector space $V$ is approximately symmetric if each of the differences
$\alpha-\alpha\circ\pi$, for $\pi$ a permutation of the variables, has small partition rank, that is, is a
sum of few products of two multilinear forms in complementary nonempty sets of variables
(\cref{def:prk}). The question is whether such a form is close in partition rank to a form that is
exactly symmetric. Tidor's quantitative inverse theorem for the Gowers $U^4$-norm over $\mathbb F_p^n$ for
$p=2,3$ has two main steps, symmetrisation and integration of trilinear forms
\cite[Abstract, p.~1]{Tidor2022}. For a trilinear form $T$ on a finite-dimensional space over $\mathbb F_p$
whose differences $T-T\circ\pi$ all have partition rank at most $r$, Tidor finds a subspace of
codimension at most $5r$ on which $T$ is symmetric \cite[Proposition~4.3, p.~9]{Tidor2022}, and
deduces a symmetric trilinear form $S$ with partition rank of $T-S$ at most $15r$
\cite[Remark after Proposition~4.3, p.~10]{Tidor2022}. He conjectures that in every order $k$ a
$k$-linear form over $\mathbb F_p$ whose differences $T-T\circ\pi$ have partition rank at most $r$ is within
partition rank polynomial in $r$ of a symmetric $k$-linear form \cite[Conjecture~6.1, p.~15]{Tidor2022},
notes that for $p>k$ the average of the forms $T\circ\pi$ is such a form \cite[p.~16]{Tidor2022}, and
states that this conjecture, combined with work of Gowers and Mili\'cevi\'c, would give quantitative
bounds for the $U^{p+1}$-inverse theorem \cite[p.~16]{Tidor2022}. His second conjecture assumes instead that
$\omega^{T}$ has correlation at least $\varepsilon$ with a product of $1$-bounded functions of the subset sums
$\sum_{i\in I}x_i$, $I\subseteq[k]$, and asks for a non-classical symmetric form $S$ with $\prk(S-T)$ polynomial in
$\log(1/\varepsilon)$
\cite[Conjecture~6.2, p.~16]{Tidor2022}. After recording
Mili\'cevi\'c's counterexample to Conjecture~6.1 for $k=4$ and $p=2$, Tidor asks for which pairs
$(k,p)$ Conjecture~6.1 holds and whether Conjecture~6.2 holds
\cite[Remark after Conjecture~6.2, p.~16]{Tidor2022}.

This paper proves three theorems on approximately symmetric multilinear forms over an arbitrary
field. The first gives polynomial symmetrisation with respect to an arbitrary set of variables in all
cases but one: even order at least $4$, symmetry in all variables and characteristic $2$. The second
shows that this exception is genuine in every even order at least $4$. The third describes the
obstruction in the exceptional case. The first two together determine the pairs $(k,p)$ for which Tidor's Conjecture~6.1 holds.
Arisan's results over prime fields are reported in
\cref{sec:intro-earlier}.
% Lean: thm_approximate_symmetrisation (P0038/Theorems.lean), cor_full_symmetry, cor_no_uniform_constant, cor_distance_lower_bound (P0038/Symmetry.lean)

\subsection{Results}\label{sec:intro-results}

The notation is that of \cref{sec:defs}: $\nset d=\{0,\dots,d-1\}$ indexes the variables, $h\circ\pi$
is the point $(h_{\pi(0)},\dots,h_{\pi(d-1)})$, $\alpha\circ\pi$ is the function $h\mapsto\alpha(h\circ\pi)$,
and for $A\subseteq\nset d$, $\Fix(A)$ is the set of permutations $\pi$ of $\nset d$ with $\pi(i)=i$ for
every $i\notin A$. All constants are natural numbers.

\begin{theorem}\label{thm:approx}
For every $d\in\N$ there is $C\in\N$ such that the following holds for every field $K$, every vector space
$V$ over $K$, every set $A\subseteq\nset d$, every $d$-linear form $\alpha$ on $V$ and every $r\in\N$.
Suppose that $\card A<d$, or $\card A$ is odd, or $\card A=2$, or the characteristic of $K$ is not $2$, and
that $\prk(\alpha-\alpha\circ\pi)\le r$ for every $\pi\in\Fix(A)$. Then there is a $d$-linear form $\alpha'$
on $V$ with $\alpha'\circ\pi=\alpha'$ for every $\pi\in\Fix(A)$ and $\prk(\alpha-\alpha')\le C(1+r)^C$.
\end{theorem}
% Lean: R0278 (B0117/Verify.lean), Statements.ApproximateSymmetrisation (B0117/Statements/Main.lean), Statements.PartitionRankLE (B0055/Statements/Main.lean), approximateSymmetrisation (B0117/PairStep.lean), thm_approximate_symmetrisation (P0038/Theorems.lean)

The space $V$ may have any dimension, and $C$ depends on $d$ alone. For
$\card A\le1$ the identity is the only element of $\Fix(A)$, so that the theorem then imposes no
invariance on $\alpha'$.
% Lean: perm_eq_one_of_card_le_one (B0117/PartialInnerSymmetrisation.lean)

Transpositions through one point suffice: for every $d\in\N$ there is $C\in\N$ such that for every field $K$, every
vector space $V$ over $K$, every $A\subseteq\nset d$, every $a\in\nset d$, every $d$-linear form $\alpha$ on $V$
and every $r\in\N$, if $\card A<d$, or $\card A$ is odd, or $\card A=2$, or the characteristic of $K$ is not $2$,
and $\prk(\alpha-\alpha\circ\swap ab)\le r$ for every $b\in A$ with $b\ne a$, then there is a $d$-linear form
$\alpha'$ on $V$ with $\alpha'\circ\pi=\alpha'$ for every $\pi\in\Fix(A)$ and $\prk(\alpha-\alpha')\le C(1+r)^C$.
Indeed $\swap xy=\swap ax\swap ay\swap ax$ for distinct $x,y\in A\setminus\{a\}$, and every $\pi\in\Fix(A)$ is a
product of at most $d$ transpositions of elements of $A$, so $\prk(\alpha-\alpha\circ\pi)\le3dr$ for every
$\pi\in\Fix(A)$, and \cref{thm:approx} applies with $3dr$ in place of $r$ (\cref{sec:defs-bounds}).
% Lean: exists_invariant_of_swaps, decompOn_sub_mul, decompOn_sub_swap_of_star, decompOn_sub_of_star (P0038/Symmetry.lean), thm_approximate_symmetrisation (P0038/Theorems.lean)

Where $\card A!$ is nonzero in $K$, averaging gives a linear bound: for every field $K$, every vector space $V$
over $K$, every $d\in\N$, every $A\subseteq\nset d$, every $d$-linear form $\alpha$ on $V$ and every $r\in\N$ such
that $\card A!$ is nonzero in $K$ and $\prk(\alpha-\alpha\circ\pi)\le r$ for every $\pi\in\Fix(A)$, there is a
$d$-linear form $\alpha'$ on $V$ with $\alpha'\circ\pi=\alpha'$ for every $\pi\in\Fix(A)$ and
$\prk(\alpha-\alpha')\le(\card A!-1)r$. One takes for $\alpha'$ the average of the $\alpha\circ\pi$ over the
$\card A!$ elements of $\Fix(A)$; the summand $\pi=1$ of $\alpha-\alpha'$ is $0$.
% Lean: exists_invariant_of_factorial_ne_zero, partitionRankLE_zero_of_decompOn (P0038/Symmetry.lean), decompOn_of_partitionRankLE (B0055/Terms.lean), partitionRankLE_of_decompOn (B0117/PartitionRank.lean)

The case $A=\nset d$ is the setting of Tidor's conjecture. Since $\card{\nset d}=d$ and
$\Fix(\nset d)=\Sym(\nset d)$, it gives: for every $d\in\N$ there is $C\in\N$ such that for every field $K$, every
vector space $V$ over $K$, every $d$-linear form $\alpha$ on $V$ and every $r\in\N$, if $d$ is odd, or $d=2$, or the
characteristic of $K$ is not $2$, and $\prk(\alpha-\alpha\circ\pi)\le r$ for every $\pi\in\Sym(\nset d)$, then there
is a symmetric $d$-linear form $\alpha'$ on $V$ with $\prk(\alpha-\alpha')\le C(1+r)^C$.
% Lean: cor_full_symmetry (P0038/Symmetry.lean), thm_approximate_symmetrisation (P0038/Theorems.lean)

The second theorem shows that over $\Ftwo$, for the even orders $d\ge4$ that this case leaves out in
characteristic $2$, there is no polynomial bound.

\begin{theorem}\label{thm:even}
Let $k\ge4$ be even. There is $C\in\N$ such that for every $n\in\N$ there is a $k$-linear form $T$ on
$\Ftwo^n$ with the following two properties.
\begin{enumerate}[label=(\alph*)]
\item $\prk(T-T\circ\pi)\le\binom{k-2}{k/2-1}$ for every $\pi\in\Sym(\nset k)$.
\item For every symmetric $k$-linear form $S$ on $\Ftwo^n$ and every $D\in\N$ with $\prk(T-S)\le D$,
$n\le C(1+D)^C$.
\end{enumerate}
\end{theorem}
% Lean: R0279 (B0117/Verify.lean), Statements.EvenOrderCounterexamples (B0117/Statements/Main.lean), Statements.PartitionRankLE (B0055/Statements/Main.lean), evenOrderCounterexamples (B0117/EvenOrder.lean), thm_even_order_counterexamples (P0038/Theorems.lean)

For $k=4$ the bound in (a) is $\binom21=2$. \Cref{cor:sharp}, after the proof of \cref{thm:even}, draws the two
consequences: no constant bounds the distance to symmetric forms of all $k$-linear forms over $\Ftwo$
whose differences have partition rank at most $\binom{k-2}{k/2-1}$, and for a constant $C\ge1$ and every $n$ there is a form with property (a) at distance at least
$(n/C)^{1/C}-1$ from every symmetric form. By the case
$A=\nset d$ of \cref{thm:approx} and \cref{cor:sharp}, Conjecture~6.1 of \cite{Tidor2022}, read over $\mathbb F_p$ with $p$ prime,
holds with a polynomial bound for every pair $(k,p)$ with $k\ge1$ except the pairs $(k,2)$ with $k\ge4$ even, and
for these pairs it fails.
% Lean: cor_full_symmetry, cor_no_uniform_constant, cor_distance_lower_bound (P0038/Symmetry.lean)

The third theorem concerns the exceptional case. Let $m\ge1$ and $d=2m+2$. By \cref{thm:approx} with
$A=\nset{2m+1}$ an approximately symmetric $d$-linear form is close to one that is symmetric in its
first $2m+1$ variables (\cref{sec:conventions}), and what remains is the transposition
$\tau=\swap{\ppos m}{\lpos m}$ of the last two variables $\ppos m=2m$ and $\lpos m=2m+1$. For an
$(m+1)$-linear form $\sigma$ on $V$ the two-block form of \cref{def:twoblock} is
\[
\TB_\sigma(h)=\sum_{\substack{J\subseteq\nset{2m+2},\ \card J=m+1\\ \ppos m\in J,\ \lpos m\notin J}}
\sigma(\rst hJ)\,\sigma(\rst h{\cmpl J}),
\]
where $\rst hJ$ lists the entries of $h$ at the positions of $J$ in increasing order. A symmetric
$(m+1)$-linear form is one invariant under all of $\Sym(\nset{m+1})$.

\begin{theorem}\label{thm:twoblock}
For every $m\ge1$ there is $C\in\N$ such that the following holds for every field $K$ of characteristic
$2$, every vector space $V$ over $K$, every $(2m+2)$-linear form $\alpha$ on $V$ symmetric in its first
$2m+1$ variables and every $r\in\N$ with $\prk(\alpha+\alpha\circ\tau)\le r$.
\begin{enumerate}[label=(\alph*)]
\item There are $n\in\N$ with $n\le C(1+r)^C$, scalars $c_0,\dots,c_{n-1}\in K$, symmetric
$(m+1)$-linear forms $w_0,\dots,w_{n-1}$ on $V$ and a $(2m+2)$-linear form $\beta$ on $V$ symmetric in its
first $2m+1$ variables with $\prk\beta\le C(1+r)^C$ and
\[
\alpha+\alpha\circ\tau=\sum_{i<n}c_i\TB_{w_i}+\beta+\beta\circ\tau.
\]
\item If $K$ is perfect, that is, $x\mapsto x^2$ is a bijection of $K$, there are a symmetric
$(m+1)$-linear form $\sigma$ on $V$ and a $(2m+2)$-linear form $\beta$ on $V$ symmetric in its first
$2m+1$ variables with $\prk\beta\le C(1+r)^C$ and $\alpha+\alpha\circ\tau=\TB_\sigma+\beta+\beta\circ\tau$.
\item Let $\sigma$ be a symmetric $(m+1)$-linear form on $V$, $\beta$ a $(2m+2)$-linear form on $V$
symmetric in its first $2m+1$ variables and $b\in\N$, with $\prk\beta\le b$ and
$\alpha+\alpha\circ\tau=\TB_\sigma+\beta+\beta\circ\tau$. Then the following hold.
\begin{enumerate}[label=(c\arabic*)]
\item For every $s\in\N$ with $\prk\sigma\le s$ there is a symmetric $(2m+2)$-linear form $S$ on $V$ with
$\prk(\alpha-S)\le C(1+b+s)^C$.
\item For every symmetric $(2m+2)$-linear form $S$ on $V$ and every $D\in\N$ with $\prk(\alpha-S)\le D$,
$\prk\sigma\le C(1+b+D)^C$.
\end{enumerate}
\end{enumerate}
\end{theorem}
% Lean: R0280 (B0117/Verify.lean), Statements.TwoBlockObstruction, Statements.twoBlock, Statements.lastPos, Statements.penultPos (B0117/Statements/Main.lean), Statements.PartitionRankLE, Statements.blockVal (B0055/Statements/Main.lean), twoBlockObstruction (B0117/Obstruction.lean), thm_two_block_obstruction (P0038/Theorems.lean)

Part~(a) holds over every field of characteristic $2$ and gives a combination of several two-block
forms; part~(b) gives a single one over perfect fields. Part~(c) applies to every decomposition with
a single $\sigma$, and its bounds do not involve $r$. By (c1) and (c2), for a decomposition with
$\prk\beta\le b$, $\alpha$ is within partition rank $C(1+b+s)^C$ of a symmetric form whenever $\prk\sigma\le s$,
and $\prk\sigma\le C(1+b+D)^C$ whenever $\alpha$ is within partition rank $D$ of a symmetric form; over a perfect
field (b) provides such a decomposition with $b=C(1+r)^C$ (\cref{cor:criterion-perfect}).
% Lean: thm_two_block_obstruction (P0038/Theorems.lean), cor_perfect_criterion (P0038/TwoBlock.lean)

The corollaries after the proof of \cref{thm:twoblock} state, besides this criterion, that two forms
$\sigma$ of such decompositions differ by a form of partition rank polynomial in the bounds for the two forms
$\beta$ (\cref{cor:sigma-unique}), and combine \cref{thm:approx,thm:twoblock} for a form that is
approximately symmetric in all $2m+2$ variables over a field of characteristic $2$ (\cref{cor:char-two}).
The reduction of cocycle forms behind (a) is stated as \cref{cor:cocycle-reduction-prk}.

\subsection{Earlier work}\label{sec:intro-earlier}

\paragraph{Symmetrisation.}
Over $\Ftwo^n$, Mili\'cevi\'c proves for every order $k\ge2$ that a $k$-linear form $\alpha$ with
$\prk(\alpha+\alpha\circ\swap12)\le r$ is within partition rank $\exp^{(O(1))}(O(r))$ of a form symmetric in
its first two variables \cite[Theorem~7, p.~5]{Milicevic2024U5U6}, and that a $5$-linear form all of
whose differences $\alpha+\alpha\circ\pi$ have partition rank at most $r$ is within partition rank
$\exp^{(O(1))}(O(r^{O(1)}))$ of a symmetric form \cite[Corollary~10, p.~6]{Milicevic2024U5U6}; here
$\exp^{(O(1))}$ is an iterated exponential and the variables are numbered from $1$. For $d=5$ he passes
from forms symmetric in their first three variables with $\prk(\alpha+\alpha\circ\swap34)\le r$ to forms
symmetric in their first four variables, within partition rank $\exp(\exp(O(r^{O(1)})))$
\cite[Theorem~9, p.~6]{Milicevic2024U5U6}. Arisan states that over $\Ftwo$ a $5$-linear form all of whose
differences $\alpha+\alpha\circ\pi$ have partition rank at most $r$ is within partition rank $O(r)$ of a symmetric
form \cite[Proposition~13, p.~21]{Arisan2026U5U6}. In \cite{Arisan2026Gowers} he works with
finite-dimensional spaces over $\mathbb F_p$ and constants depending on $p$ and the orders
\cite[Section~2, p.~4]{Arisan2026Gowers}. His Corollary~13.2 states that a $d$-linear form $M$, $d\ge2$,
with $\prk(M\circ\pi-M)\le r$ for every $\pi\in\Sym(\nset d)$ is within partition rank $\ll_{p,d}r$ of a
symmetric form unless $p=2$ and $d=2k\ge4$ \cite[Corollary~13.2, p.~66]{Arisan2026Gowers}. His Theorem~8.1
treats families of forms whose slots, the elements of a finite set $S$, carry colours, under the product of the symmetric groups of the colours
with sign twists: if all differences $gT-T$ lie in one proper ideal of $r$ labels, then for every colour $A$ with
at least two slots and $i_0\in A$ there is a family $T^*$ fixed by the stabiliser of $i_0$, with $T-T^*$ in a
common proper ideal of length $O_{p,\card S}(r)$, whose translates differ by $O_{p,\card S}(r)$ exceptional terms
that occur only for $p=2$ and $p=3$; with full labels allowed $T^*$ can be taken invariant under the whole group
\cite[Theorem~8.1, pp.~30--31]{Arisan2026Gowers}. \Cref{thm:approx} holds over every field, for vector spaces
of every dimension and for every set $A$ of variables that its hypothesis allows, including proper subsets,
with a constant that depends on $d$ only.

\paragraph{Counterexamples.} Mili\'cevi\'c constructs, for every sufficiently large $n$, a $4$-linear
form on $\Ftwo^n$ all of whose differences under permutations have partition rank at most $3$ and whose
difference from every symmetric form has partition rank $\Omega(n^{1/3})$
\cite[Theorem~5, p.~4]{Milicevic2023ApproxSym}; explicitly, for $r\ge1$ and $n\ge(1000r)^3$ his form
$\varphi$ satisfies $\prk(\varphi-\sigma)>r$ for every symmetric $\sigma$
\cite[Theorem~14, p.~10]{Milicevic2023ApproxSym}. His form is invariant under the transpositions of the first variable with the second and with the third, and its
difference under the transposition of the first and the last variable is the sum of the two products
$\rho(x,y)\rho(z,w)+\rho(x,z)\rho(y,w)$ with $\rho(x,y)=\sum_ix_iy_i$
\cite[Lemma~12, p.~9]{Milicevic2023ApproxSym}. \Cref{thm:even} gives, in every even order $k\ge4$, examples whose
permutation defects have partition rank at most $\binom{k-2}{k/2-1}$.

\paragraph{The two-block obstruction.} For a $2k$-linear form $\alpha$ on $\Ftwo^n$ symmetric in its
first $2k-1$ variables with $\prk(\alpha+\alpha\circ\swap{2k-1}{2k})\le r$, Mili\'cevi\'c writes that the
arguments of the proof of his Theorem~9 could be used to modify $\alpha$ until $\alpha+\alpha\circ\swap{2k-1}{2k}$ has a
low partition rank decomposition with only products $\sigma(x_I,x_{2k-1})\,\sigma(x_{[2k-2]\setminus I},x_{2k})$
of one symmetric form $\sigma$ \cite[Section~7, p.~48]{Milicevic2024U5U6}; with $k=m+1$ these products
make up the form $\TB_\sigma$. His Conjecture~41 assumes that $\alpha+\alpha\circ\swap{2k-1}{2k}$ equals the sum of these products,
which is the identity $\alpha+\alpha\circ\tau=\TB_\sigma$ after the shift of the numbering of the
variables by one, together with a lower bound $c$ for an average of $(-1)^{\alpha}$ against iterated
multiplicative derivatives of a function $f$ on $\Ftwo^n$ with complex values of modulus $1$, and concludes that $\prk\sigma$ is bounded in terms
of $k$ and $c$ \cite[Conjecture~41, p.~49]{Milicevic2024U5U6}. Arisan's Theorem~15.3 states, under three
inputs in characteristic two displayed there (polynomial inversion for $U^{d-1}$, a structure statement for
$(d-1)$-linear forms of large correlation, and affine fitting), that for $d=2k\ge4$, a symmetric $k$-linear form
$\sigma$ over $\Ftwo$ and a $d$-linear form $T$ symmetric in its last $d-1$ variables with
$T(x,y,z)+T(y,x,z)=\sum_{\card I=k-1}\sigma(x,z_I)\sigma(y,z_{\cmpl I})$ and correlation $C_d(f,T)\ge\eta$ with a
$1$-bounded function $f$, one has $\prk\sigma\ll_d1+\log_2(1/\eta)$ \cite[Theorem~15.3, p.~75]{Arisan2026Gowers}.
Mili\'cevi\'c's Question~42 asks under what algebraic condition on $\alpha$ such a form is within partition rank
$O_r(1)$ of a symmetric form \cite[Question~42, p.~49]{Milicevic2024U5U6}. \Cref{thm:twoblock}(c) answers it in
the form of the criterion stated after \cref{thm:twoblock}, for every decomposition
$\alpha+\alpha\circ\tau=\TB_\sigma+\beta+\beta\circ\tau$ with $\prk\beta$ bounded, which (b) provides over perfect
fields. Clause (c2) has the conclusion of
Conjecture~41, a bound on $\prk\sigma$, under the hypothesis that $\alpha$ is close to a symmetric form instead
of the correlation.

In the exceptional case of his Corollary~13.2, Arisan states that there are a symmetric $k$-linear form $\sigma$ and
an exchange representative $T_\sigma$, a $2k$-linear form symmetric in its last $2k-1$ slots with
$T_\sigma(x,y,z)+T_\sigma(y,x,z)=\sum_{I}\sigma(x,z_I)\sigma(y,z_{I^c})$ over the sets $I\subseteq[2k-2]$ with $\card I=k-1$, such
that $\prk(M-S-T_\sigma)\ll_d r$ for a symmetric $S$, and that every exchange representative of a
symmetric $\sigma$ is within partition rank $\ll_d\prk\sigma$ of a symmetric form
\cite[(13.4) and Corollary~13.2 with (13.5), pp.~66--67]{Arisan2026Gowers}. His Lemma~15.1 states that if
$F(v)^{\mathsf T}HF(w)=0$, for a list $F$ of $t$ forms of order $\ell$ on each of two $\ell$-tuples $v,w$ and a
symmetric binary matrix $H$ with diagonal $\delta$, whenever $q$ given forms vanish on both tuples and $u$
further equations on proper parts of the halves hold, then $\delta\cdot F$ is, up to the span of the $q$ forms,
of analytic rank at most $2^\ell(3(q+u)+t+2)$ \cite[Lemma~15.1, p.~73]{Arisan2026Gowers}. \Cref{thm:twoblock}
holds over every field of characteristic $2$, with the combination (a) of several two-block forms in general and
a single one over perfect fields.

\paragraph{Tools.} The proofs use the algebraic machinery of batch \texttt{B0055} for symmetric forms of
bounded partition rank, the subject of \cite{Li2026Symmetric}: span representatives, cancellation
generators, transport of forms, labellings and the conversion of partition rank into expansions
(\cref{sec:tools}). Here it is applied to differences $\alpha-\alpha\circ\swap ab$, which need not be symmetric.

\subsection{Outline of the proof}\label{sec:intro-proof}

\Cref{thm:approx} is proved by an induction over the initial segments of $A$
(\cref{sec:induction}) from a transposition step: a form that is symmetric on $A\setminus\{a\}$ and whose
difference with $\alpha\circ\swap ab$ has small partition rank is close to a form symmetric on $A$
(\cref{sec:transposition}). The step divides according to the arithmetic of $\card A$ in $K$. If
$\card A$ is nonzero in $K$, the step averages over the $\card A$ coset representatives $\swap ai$, $i\in A$, using
the existing invariance under the permutations of $A\setminus\{a\}$; this covers odd $\card A$ in
characteristic $2$. If $A=\nset d$ and $\card A$ is zero in $K$, the step uses the full cocycle reduction
when $2\ne0$ in $K$, or the case of bilinear forms. If $A$ is a proper subset of $\nset d$ with
$\card A\ge3$ and $\card A$ zero in $K$, it uses block removal (\cref{sec:removal}) and the partial
cocycle reduction. If $\card A=2$, it uses the pair reduction together with a projection.

All reductions act on cocycle forms, the differences $\alpha-\alpha\circ\swap ab$ and their partial
versions (\cref{sec:cocycles}), by an induction on the weight of an expansion (\cref{sec:reduction}).
The blocks of an expansion are symmetrised slice by slice (\cref{sec:slices,sec:orbit,sec:inner}); the
coefficients of the terms of top weight are then extracted as a function on labellings of partitions
(\cref{sec:topweight}), recognised as a cocycle on pairs of positions and integrated
(\cref{sec:labels,sec:topstep}). For the partition-supported coefficient functions occurring in the
three-position reductions, stabiliser vanishing can fail only on balanced two-block labellings in
characteristic $2$; the pair case has a separate singleton remainder. For a proper set $S$ of variables a two-block labelling balanced on
$S$ splits along $S$ and $\cmpl S$ and is a coboundary over every field (\cref{sec:remainder}); in the
full case the obstruction becomes a combination of two-block sums $\TB_w$, which gives
\cref{thm:twoblock}(a). Part (b) takes square roots of the coefficients, which is possible since $\TB$ is
quadratic in $\sigma$ and the polarisation is a coboundary (\cref{sec:obstruction}). The converse bound
(c2) comes from a weight reduction for two-block cocycles, after which a block swap pairs off all
contributions to the balanced partition except a single square, and the cancellation lemma bounds the
partition rank of $\sigma$ (\cref{sec:converse}). \Cref{thm:even} follows from \cref{thm:rank-transfer}, the bound behind (c2), and an
explicit form
$P$ with $P+P\circ\pi=\TB_\Delta(\pi(\lpos m),\lpos m)$ for the diagonal form $\Delta$, whose bias over
$\Ftwo$ is computed exactly (\cref{sec:evenorder}).

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0117}{\texttt{B0117}} of the repository
\cite{clarelab2026math}, published by the author, at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, where
\cref{thm:approx,thm:even,thm:twoblock} are the results \texttt{R0278}, \texttt{R0279} and
\texttt{R0280}, with statements \texttt{Statements.ApproximateSymmetrisation},
\texttt{Statements.EvenOrderCounterexamples} and \texttt{Statements.TwoBlockObstruction}; the batch
contains unchanged copies of the files of batch \texttt{B0055} that it imports. The statements after \cref{thm:approx} on transpositions through one point, on averaging where $\card A!$ is nonzero in $K$ and on the case $A=\nset d$, the bounds of the averaging and bilinear cases in the proof of \cref{thm:transposition} and the optimality of the bilinear bound, the symmetry of $\TB_\sigma$ in \cref{lem:twoblock-cocycle}, the logarithmic bound after the proof of \cref{thm:even} and the corollaries of
\cref{thm:even,thm:twoblock,thm:cocycle-reduction} are proved in the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0038/lean}{\texttt{papers/P0038/lean}} of the
repository of this paper \cite{li2026math}, which imports batch \texttt{B0117}. \Cref{app:lean} lists the
declarations and files of every numbered statement.

%% file: sections/defs.tex
This section fixes the conventions of the paper and defines the objects in which the main theorems
are stated and those on which their proofs are built. The other definitions are made where they are first
used.

\subsection{Conventions}\label{sec:conventions}

The natural numbers $\N$ contain $0$. For $d\in\N$ we write $\nset d=\{0,1,\dots,d-1\}$; variables and
coordinates are indexed from $0$. We use truncated subtraction $a\tm b=\max(a-b,0)$ for $a,b\in\N$, and
write $a-b$ where $b\le a$ is evident. For $b>0$ the natural-number quotient is $\fl{a/b}$, and the
natural-number quotient by zero is defined to be zero. The
cardinality of a finite set $A$ is $\card A$; for $J\subseteq\nset d$ the complement $\nset d\setminus J$ is
$\cmpl J$.

Throughout, $K$ is a field and $V$ is a vector space over $K$ of arbitrary dimension. A point of $V^d$ is a
function $h\colon\nset d\to V$, written $h=(h_0,\dots,h_{d-1})$. For $W\subseteq V$, $W^d$ is the set of points $h\in V^d$ with $h_i\in W$ for every $i$. For $h\in V^d$, $i\in\nset d$ and $x\in V$,
$\upd hix$ is the point that equals $x$ at $i$ and $h_j$ at every $j\ne i$. For $I\subseteq\nset d$ and
$x,y\in V^d$, $\pw Ixy$ is the point that equals $x_i$ at $i\in I$ and $y_i$ at $i\notin I$. For a finite set
$A\subseteq\nset d$, $\res hA$ is the function $A\to V$, $i\mapsto h_i$.

For a finite set $X$, $\Sym(X)$ is the group of permutations of $X$, with product $(gu)(i)=g(u(i))$; so in a
product the rightmost factor acts first. For $x,y\in X$, $\swap xy$ is the transposition exchanging $x$ and
$y$, with $\swap xx$ the identity. For $h\in V^d$ and $\pi\in\Sym(\nset d)$, $h\circ\pi$ is the point with
$(h\circ\pi)_i=h_{\pi(i)}$; for a function $T\colon V^d\to K$,
$T\circ\pi$ is the function $h\mapsto T(h\circ\pi)$. For $B\subseteq\nset d$ and $\pi\in\Sym(\nset d)$,
$\pi(B)=\{\pi(i):i\in B\}$. For $S\subseteq\nset d$, $\Fix(S)$ is the set of $\pi\in\Sym(\nset d)$ with
$\pi(x)=x$ for every $x\notin S$; for $a,b\in\nset d$, $\Fix(S,a)$ is the set of $\pi\in\Fix(S)$ with
$\pi(a)=a$, and $\Fix(S,a,b)$ the set of $\pi\in\Fix(S,a)$ with $\pi(b)=b$. A set $S\subseteq\nset d$ is an
\emph{upper set} if $i\in S$ and $i\le j$ imply $j\in S$.

For a set $B\subseteq\nset d$ with $\card B=s$, $\enum B\colon\nset s\to\nset d$ is the increasing
enumeration of $B$, and for $h\in V^d$ we write $\rst hB=h\circ\enum B\in V^s$, the entries of $h$ at the
positions of $B$ in increasing order.

A \emph{$d$-linear form} on $V$ is a multilinear map $\alpha\colon V^d\to K$, that is, a map that is
additive and $K$-homogeneous in each of its $d$ arguments; we identify it with the function
$V^d\to K$ it defines, so that $\alpha\circ\pi$ and $\alpha-\alpha'$ are functions $V^d\to K$. A function
$T\colon V^d\to K$ is \emph{symmetric} if $T\circ\pi=T$ for every $\pi\in\Sym(\nset d)$. For $m\in\N$ and
$d=2m+2$, a function $T\colon V^d\to K$ is \emph{symmetric in its first $2m+1$ variables} if $T\circ\pi=T$
for every $\pi\in\Sym(\nset d)$ with $\pi(2m+1)=2m+1$.

\subsection{Multilinear functions and partition rank}\label{sec:defs-prk}

\begin{definition}\label{def:multilinear-on}
Let $B\subseteq\nset d$ and $f\colon V^d\to K$.
\begin{enumerate}[label=(\alph*)]
\item $f$ is \emph{multilinear on $B$} if (i) $f(h)=f(h')$ for all $h,h'\in V^d$ with $h_i=h'_i$ for every
$i\in B$; (ii) $f(\upd hi{x+x'})=f(\upd hix)+f(\upd hi{x'})$ for all $h\in V^d$, $i\in B$ and $x,x'\in V$;
(iii) $f(\upd hi{cx})=c\,f(\upd hix)$ for all $h\in V^d$, $i\in B$, $c\in K$ and $x\in V$.
\item $f$ is \emph{symmetric on $B$} if $f\circ\pi=f$ for every $\pi\in\Fix(B)$.
\end{enumerate}
\end{definition}
% Lean: IsMultilinearOn, IsSymmetricOn (B0055/Forms.lean)

Since $\Fix(\nset d)=\Sym(\nset d)$, a function is symmetric on $\nset d$ exactly if it is symmetric.

\begin{definition}\label{def:prk}
Let $T\colon V^d\to K$ and $r\in\N$. We write $\prk T\le r$, and say that $T$ has \emph{partition rank at
most $r$}, if there are sets $A_0,\dots,A_{r-1}\subseteq\nset d$ with $A_j\ne\emptyset$ and
$\cmpl{A_j}\ne\emptyset$ for every $j$, multilinear maps $a_j\colon V^{A_j}\to K$ and
$b_j\colon V^{\cmpl{A_j}}\to K$ such that
\[
T(h)=\sum_{j<r}a_j\bigl(\res h{A_j}\bigr)\,b_j\bigl(\res h{\cmpl{A_j}}\bigr)\qquad\text{for every }h\in V^d.
\]
We write $\prk(T)\le r$ in the same sense, and $\prk(T-T')\le r$ for the function $h\mapsto T(h)-T'(h)$.
\end{definition}
% Lean: Statements.PartitionRankLE (B0055/Statements/Main.lean)

The relation $\prk T\le r$ is a statement about the pair $(T,r)$; in \cref{sec:intro}, $\prk T$ also stands for the least such $r$. For
$d\le1$ there is no set $A$ with $A\ne\emptyset\ne\cmpl A$, so $\prk T\le r$ holds only for $r=0$ and
$T=0$.

\subsection{Block values and two-block sums}\label{sec:defs-twoblock}

\begin{definition}\label{def:twoblock}
For $s\in\N$, a function $F\colon V^s\to K$ and $B\subseteq\nset d$, the \emph{block value} of $F$ at $B$ is
the function $\blk FB\colon V^d\to K$ with $\blk FB(h)=F(\rst hB)$ if $\card B=s$ and $\blk FB(h)=0$ if
$\card B\ne s$; for an $s$-linear form $\sigma$ we also write $\sigma(\rst hB)$ for $\blk\sigma B(h)$, with the
value $0$ when $\card B\ne s$. Now let $m\in\N$ and $d=2m+2$.
\begin{enumerate}[label=(\alph*)]
\item The \emph{last} and the \emph{penultimate position} are $\lpos m=2m+1$ and $\ppos m=2m$ in $\nset d$,
and $\tau_m=\swap{\ppos m}{\lpos m}$. Where $m$ is fixed we write $\ell=\lpos m$, $p=\ppos m$ and
$\tau=\tau_m$.
\item For an $(m+1)$-linear form $\sigma$ on $V$ and $i,j\in\nset d$, the \emph{two-block sums} are the
functions $V^d\to K$
\[
\TB_\sigma(i,j)(h)=\sum_{\substack{J\subseteq\nset d,\ \card J=m+1\\ i\in J,\ j\notin J}}
\blk\sigma J(h)\,\blk\sigma{\cmpl J}(h),\qquad \TB_\sigma=\TB_\sigma(\ppos m,\lpos m).
\]
\item For $(m+1)$-linear forms $w,w'$ on $V$ and $i\in\nset d$, the \emph{mixed two-block sum} is
\[
\MB(w,w',i)(h)=\sum_{\substack{J\subseteq\nset d,\ \card J=m+1\\ i\in J}}\blk wJ(h)\,\blk{w'}{\cmpl J}(h).
\]
\item For an $(m+1)$-linear form $\sigma$, a function $F\colon V^d\to K$ is a \emph{two-block cocycle for
$\sigma$} if $F(h)-F(h\circ\pi)=\TB_\sigma(\pi(\lpos m),\lpos m)(h)$ for every $\pi\in\Sym(\nset d)$ and every
$h\in V^d$.
\end{enumerate}
\end{definition}
% Lean: Statements.blockVal (B0055/Statements/Main.lean), blockEval (B0055/Forms.lean), Statements.lastPos, Statements.penultPos, Statements.twoBlock (B0117/Statements/Main.lean), twoBlockSum, IsTwoBlockCocycle (B0117/TwoBlockSum.lean), mixedTwoBlockSum (B0117/Obstruction.lean)

\subsection{Polynomial bounds}\label{sec:defs-bounds}

For $C,r\in\N$ we put $\pB Cr=C(1+r)^C$, and a function $f\colon\N\to\N$ is \emph{polynomially bounded} if
there is $C\in\N$ with $f(n)\le\pB Cn$ for every $n\in\N$. All constants in this paper are natural numbers. We
use the notation $\pB Cr$ for the polynomial bounds in the main theorems, with $C$ depending only on the order of
the forms; the uniform defect bound in \cref{thm:even}(a) is given separately. Fixed sums, products and
compositions preserve polynomial bounds: if $a\le\pB{C_1}r$ and $b\le\pB{C_2}r$, then $a+b$, $ab$ and $\pB{C_2}a$
are at most $\pB Cr$ for a constant $C$ depending only on $C_1$ and $C_2$; moreover $c\le\pB cr$, $r\le\pB1r$,
$(1+r)^k\le\pB{k+1}r$, $\pB Cr$ is nondecreasing in $C$ and in $r$, and constants, the identity and sums,
products and powers of polynomially bounded functions are polynomially bounded.
% Lean: polyBound, polyBound_add, polyBound_mul, polyBound_comp, le_polyBound_const, polyBound_mono, pow_le_polyBound (B0055/Bounds.lean), PolyBounded, le_polyBound_one, PolyBounded.const, PolyBounded.id, PolyBounded.add, PolyBounded.mul, PolyBounded.pow (B0117/Basic.lean)

\subsection{Partitions, terms and expansions}\label{sec:defs-terms}

\begin{definition}\label{def:partition}
Let $J\subseteq\nset d$ and let $P$ be a finite set of subsets of $\nset d$. $P$ is a \emph{partition of $J$}
if every $B\in P$ is nonempty, any two distinct members of $P$ are disjoint, and $i\in J$ holds exactly if
$i\in B$ for some $B\in P$. The \emph{weight} of $P$ is $\wt P=\sum_{B\in P}(d+1)^{\card B}$.
\end{definition}
% Lean: IsPartition, weight (B0055/Partition.lean)

\begin{definition}\label{def:term}
A \emph{term} on $V^d$ is a triple $t=(P,f,c)$ of a finite set $P$ of subsets of $\nset d$, its
\emph{blocks}, a function $f$ assigning to every $B\subseteq\nset d$ a function $f_B\colon V^d\to K$, and a
\emph{coefficient} $c\in K$. Its value is $t(h)=c\prod_{B\in P}f_B(h)$; we write $P(t)$, $f^t_B$ and $c_t$ for
its components. For $J\subseteq\nset d$, $t$ is \emph{valid on $J$} if $P$ is a partition of $J$ and $f_B$
is multilinear on $B$ for every $B\in P$.
\end{definition}
% Lean: Term, Term.eval, Term.IsValid (B0055/Terms.lean)

\begin{definition}\label{def:decomp}
Let $W\subseteq V$, $B\subseteq\nset d$, $u\colon V^d\to K$ and $N\in\N$.
\begin{enumerate}[label=(\alph*)]
\item $\Dec_W(B,u,N)$ holds if there are a finite set $\iota$ with $\card\iota\le N$ and terms $t_a$, $a\in\iota$,
each valid on $B$ and with at least two blocks, such that $u(h)=\sum_{a\in\iota}t_a(h)$ for every $h\in W^d$. We
write $\rk_B(u)\le N$ for $\Dec_V(B,u,N)$ and $\rk(u)\le N$ for $\rk_{\nset d}(u)\le N$.
\item Let $T\colon V^d\to K$ and $w\in\N$. A family $(t_a)_{a\in\iota}$ of terms indexed by a finite set $\iota$ is
an \emph{expansion of $T$ on $W$ of weight at most $w$} if every $t_a$ is valid on $\nset d$, has at least two
blocks and satisfies $\wt P(t_a)\le w$, and $T(h)=\sum_{a\in\iota}t_a(h)$ for every $h\in W^d$. An
\emph{expansion of $T$} is an expansion on $V$.
\end{enumerate}
\end{definition}
% Lean: DecompOn (B0055/Terms.lean), IsExpansion (B0055/Symmetrise.lean)

%% file: sections/tools.tex
This section collects the elementary facts on which the later sections rest. Most of them are short
verifications and form one series of facts tagged (F1), (F2), \dots; the lemmas are those on span
representatives and cancellation (\cref{sec:tools-bundled}), on ranks and transports (\cref{lem:rank-transport}),
on projections (\cref{lem:projection}) and on upper sets (\cref{lem:upper-sets}).

\subsection{Permutations}\label{sec:tools-perm}

Let $S,B,I\subseteq\nset d$ and $g,g',u\in\Sym(\nset d)$. We use the following facts on permutations.
\begin{enumerate}[label=(F\arabic*),ref=(F\arabic*),series=facts]
\item\label{F:perm-facts-a} If $g,g'\in\Fix(S)$, then $gg'\in\Fix(S)$ and $g^{-1}\in\Fix(S)$; for $a,b\in S$,
$\swap ab\in\Fix(S)$.
\item\label{F:perm-facts-b} If $g\in\Fix(S)$ and $i\in S$, then $g(i)\in S$.
\item\label{F:perm-facts-c} If $g\in\Fix(S)$, then $g(S)=S$, $g(I\cap S)=g(I)\cap S$ and $g(B)\setminus S=B\setminus S$.
\item\label{F:perm-facts-d} If $\card B\le1$ and $g\in\Fix(B)$, then $g=1$; so every function $f\colon V^d\to K$ is
symmetric on $\{x\}$ for every $x\in\nset d$.
\item\label{F:perm-facts-e} Let $a,b\in\nset d$ be such that every element of $S$ is $a$ or $b$. If $u\in\Fix(S)$
and $u(a)=a$, then $u=1$.
\item\label{F:perm-facts-f} $g(\nset d)=\nset d$.
\item\label{F:perm-facts-g} For every $h\in V^d$, $h\circ(gu)=(h\circ g)\circ u$ and $h\circ g'=(h\circ g)\circ(g^{-1}g')$.
\item\label{F:perm-extend} Injections extend to permutations: if $X$ is a finite set and $e,e'\colon\nset s\to X$
are injective, there is $\sigma\in\Sym(X)$ with $\sigma(e(j))=e'(j)$ for every $j\in\nset s$, and if $X=\nset d$
and $S$ contains all values of $e$ and $e'$, $\sigma$ can be chosen in $\Fix(S)$. In particular: for distinct
$a,b,c$ and distinct $i,j,l$ in $\nset d$ there is $g$ with $g(a)=i$, $g(b)=j$, $g(c)=l$, and for $a\ne b$ and
$i\ne j$ there is $g$ with $g(a)=i$, $g(b)=j$, in both cases in $\Fix(S)$ if all these points lie in $S$; if
$\card I=\card{I'}$, there is $g$ with $g(I)=I'$, which can be chosen with $g(a)=a$ for a given $a\in I\cap I'$,
and moreover with $g(b)=b$ for a given $b\notin I\cup I'$; if $I'\in\orb_S(I)$, that is, $I'=g_0(I)$ for some
$g_0\in\Fix(S)$ (\cref{def:orbit}), and $a\in S\cap I\cap I'$, there is $g\in\Fix(S)$ with $g(a)=a$ and
$g(I)=I'$; if $u$ satisfies $i\in I\Leftrightarrow u(i)\in I$ for every $i$, there is $u_1\in\Sym(\nset d)$
equal to $u$ on $I$ and to the identity outside $I$; and for $a\ne b$ and $1\le s<d$ there is $I\subseteq\nset d$
with $\card I=s$, $a\in I$ and $b\notin I$.
\end{enumerate}
% Lean: fix_mul, fix_inv, fix_swap, perm_mem_of_fix (B0117/PartialCocycle.lean), perm_apply_mem_of_fix (B0117/Averaging.lean), map_eq_self_of_fix, inter_map_of_fix (B0117/PartialSliceBasis.lean), map_sdiff_of_fix (B0117/OrderEmbOfFin.lean), perm_eq_one_of_card_le_one (B0117/PartialInnerSymmetrisation.lean), isSymmetricOn_singleton (B0117/SymmetrisationInduction.lean), perm_eq_one_of_pair (B0117/PairStep.lean), map_univ_perm (B0117/Basic.lean), comp_perm_mul, comp_perm_inv_mul, exists_perm_triple, exists_perm_pair (B0117/Cocycle.lean), exists_perm_comp_eq_of_finite, exists_perm_fix_comp_eq, exists_perm_fix_triple (B0117/PartialCocycle.lean), exists_perm_fix_pair (B0117/PartialSliceBasis.lean), exists_perm_map, exists_perm_fix_map, exists_perm_restrict, exists_set_mem_notMem (B0117/OrbitCorrection.lean), exists_perm_fix_two_map (B0117/TwoBlockLabelling.lean), exists_perm_fix_map_of_mem, mem_orbitFixing (B0117/PartialOrbitCorrection.lean)

For \ref{F:perm-facts-b}: if $g(i)\notin S$, then $g(g(i))=g(i)$ and $g(i)=i\in S$ by injectivity. Then
\ref{F:perm-facts-c} follows, since $g$ maps $S$ injectively into itself and $g^{-1}(x)=x$ for $x\notin S$. In
\ref{F:perm-facts-d}, $g$ fixes the points outside $B$ and maps the at most one point of $B$ into $B$ by
\ref{F:perm-facts-b}; in \ref{F:perm-facts-e}, $u$ fixes $a$ and the points outside $S$, and maps a point of
$S\setminus\{a\}\subseteq\{b\}$ into $S\setminus\{a\}$ by \ref{F:perm-facts-b} and injectivity. For
\ref{F:perm-extend}, the bijection $e(j)\mapsto e'(j)$ between the images extends to $X$ because the complements
of the images have the same number of elements; for $\Fix(S)$ apply this inside $S$ and extend by the
identity. Applied to $(a,b,c)$, $(a,b)$ and the increasing enumerations of $I$ and $I'$ it gives the next two
statements, where $a$ and then $b$ are fixed by composing with the transpositions $\swap{g(a)}a$, which exchanges
two points of $I'$, and $\swap{g(b)}b$, which exchanges two points outside $I'$ and fixes $a$; the same
composition with $\swap{g_0(a)}a$, which lies in $\Fix(S)$ by \ref{F:perm-facts-a} and \ref{F:perm-facts-b},
gives the statement on orbits. The map $u_1$ has the inverse equal to $u^{-1}$ on $I$ and to the identity outside
$I$, and the last statement adds $a$ to $s-1$ of the $d-2$ points of $\nset d\setminus\{a,b\}$.

\subsection{Multilinear functions and relative rank}\label{sec:tools-forms}

\begin{definition}\label{def:term-surgery}
Let $t=(P,f,c)$ be a term on $V^d$.
\begin{enumerate}[label=(\alph*)]
\item For $I\subseteq\nset d$ and $y\in V^d$, the \emph{slice} $\slc_{I,y}(t)$ is the term with blocks
$\{B\cap I : B\in P,\ B\cap I\ne\emptyset\}$, factors
\[
h\mapsto\prod_{\substack{B\in P,\ B\cap I\ne\emptyset\\ B\cap I=B'}}f_B(\pw Ihy)\qquad(B'\subseteq\nset d)
\]
and coefficient $c\prod_{B\in P,\,B\cap I=\emptyset}f_B(y)$.
\item For $I\subseteq\nset d$ and a term $r$, the \emph{replacement} $\repl tIr$ is the term with blocks
$(P\setminus\{I\})\cup P(r)$, factors $f_B$ for $B\in P\setminus\{I\}$ and $f^r_B$ for every other $B$, and
coefficient $c\,c_r$.
\item For $\sigma\in\Sym(\nset d)$, the \emph{relabelled term} $\tperm t\sigma$ has blocks
$\{\sigma(B):B\in P\}$, factors $h\mapsto f_{\sigma^{-1}(B)}(h\circ\sigma)$ and coefficient $c$.
\item For $I\subseteq\nset d$, the \emph{cofactor} of $I$ in $t$ is the function
$\cof_I t\colon V^d\to K$, $\cof_I t(y)=c\prod_{B\in P\setminus\{I\}}f_B(y)$.
\end{enumerate}
\end{definition}
% Lean: Term.slice, Term.replace, Term.perm (B0055/Terms.lean), Term.cofactor (B0117/SliceBasis.lean)

The following facts concern multilinear and symmetric functions, the relations $\Dec_W$, weights and the
surgery on terms. In them $W\subseteq V$, $A,B,I,J\subseteq\nset d$, $u,v\colon V^d\to K$, $N,M\in\N$,
$x,y,h\in V^d$, and $t=(P,f,c)$ is a term on $V^d$.
\begin{enumerate}[resume*=facts]
\item\label{F:forms-facts-a} Every $s$-linear form on $V$ is multilinear on $\nset s$.
\item\label{F:forms-facts-b} If $f\colon V^d\to K$ is multilinear on $A$, there is a multilinear map
$\varphi\colon V^A\to K$ with $\varphi(\res hA)=f(h)$ for every $h\in V^d$.
\item\label{F:forms-facts-c} If $f\colon V^s\to K$ is multilinear on $\nset s$, there is an $s$-linear form $\varphi$
on $V$ with $\varphi(z)=f(z)$ for every $z\in V^s$.
\item\label{F:forms-facts-d} If $\sigma\in\Sym(\nset d)$ and $f\colon V^d\to K$ is symmetric on $I$, then $f\circ\sigma$
is symmetric on $\sigma(I)$.
\item\label{F:forms-facts-e} If $f,g\colon V^d\to K$ are symmetric on $B$, then $f+g$ is symmetric on $B$.
\item\label{F:decomp-closure-a} If $\Dec_W(B,u,N)$ and $N\le M$, then $\Dec_W(B,u,M)$.
\item\label{F:decomp-closure-b} If $\Dec_W(B,u,N)$ and $u(h)=v(h)$ for every $h\in W^d$, then $\Dec_W(B,v,N)$.
\item\label{F:decomp-closure-c} $\Dec_W(B,0,0)$.
\item\label{F:decomp-closure-d} If $\Dec_W(B,u,N)$ and $\Dec_W(B,v,M)$, then $\Dec_W(B,u+v,N+M)$.
\item\label{F:decomp-closure-e} If $\Dec_W(B,u,N)$ and $c'\in K$, then $\Dec_W(B,c'u,N)$.
\item\label{F:decomp-closure-f} If $s$ is a finite set and $F_a\colon V^d\to K$ satisfy $\Dec_W(B,F_a,N)$ for
$a\in s$, then $\Dec_W\bigl(B,\sum_{a\in s}F_a,\card s\,N\bigr)$.
\item\label{F:decomp-closure-g} If $\Dec_W(B,u,N)$ and $\sigma\in\Sym(\nset d)$, then $\Dec_W(\sigma(B),u\circ\sigma,N)$.
\item\label{F:weight} A partition $P'$ of $J$ has $\wt P'\le d(d+1)^d$, and a partition $\rho$ of $I$ has
$\wt\rho\le(d+1)^{\card I}$. If $P'$ is a partition of $J$, $I\in P'$ and $\rho$ is a partition of $I$ with
$\card\rho\ge2$, then $\wt\bigl((P'\setminus\{I\})\cup\rho\bigr)<\wt P'$. If $t$ is valid on $J$, $I\in P$ and $r$ is
a term valid on $I$, then $\wt P(\repl tIr)\le\wt P$, with strict inequality if $\card{P(r)}\ge2$. A term valid on a
nonempty set has at least one block.
\item\label{F:surgery-a} If $t$ is valid on $J$, then $\slc_{I,y}(t)(h)=t(\pw Ihy)$. If moreover $I\subseteq J$, then
$\slc_{I,y}(t)$ is valid on $I$; if moreover $I\ne\emptyset$ and no block of $t$ contains $I$, then
$\slc_{I,y}(t)$ has at least two blocks.
\item\label{F:surgery-b} Let $t$ be valid on $J$, $I\in P$ and $r$ a term valid on $I$. Then $\repl tIr$ is valid on
$J$ and $\repl tIr(h)=c\bigl(\prod_{B\in P\setminus\{I\}}f_B(h)\bigr)\,r(h)$. If $\card{P(r)}\ge2$, or if
$\card P\ge2$ and $\card{P(r)}\ge1$, then $\repl tIr$ has at least two blocks.
\item\label{F:surgery-c} For $\sigma\in\Sym(\nset d)$, $\tperm t\sigma(h)=t(h\circ\sigma)$ and $\wt P(\tperm t\sigma)=\wt P$.
If $t$ is valid on $J$, then $\tperm t\sigma$ is valid on $\sigma(J)$, and $\card{P(\tperm t\sigma)}=\card P$.
\item\label{F:surgery-d} If $t$ is valid on $\nset d$ and $I\in P$, then $\cof_It$ is multilinear on $\cmpl I$ and
$t(\pw Ixy)=\cof_It(y)\,f_I(x)$.
\item\label{F:surgery-e} Let $t$ be valid on a set $J_0\subseteq\nset d$, $J\in P$ and $I\subseteq J$. Then
$t(\pw Ixy)=\bigl(c\prod_{B\in P\setminus\{J\}}f_B(y)\bigr)\,f_J(\pw Ixy)$.
\item\label{F:surgery-f} $\pw I{\pw Ixy}{y'}=\pw Ix{y'}$ for $y'\in V^d$. If $e\in\Sym(\nset d)$ and $e(I)=I'$, then
$\pw{I'}xy\circ e=\pw I{x\circ e}{y\circ e}$. If $g\in\Sym(\nset d)$ and $g(i)=i$ for every $i\in I$, then
$\pw Ix{y\circ g}=\pw Ixy\circ g$. If $X$ is a set, $x,y\colon\nset d\to X$ and $\sigma\in\Fix(I)$, then
$\pw I{x\circ\sigma}y=\pw Ixy\circ\sigma$.
\end{enumerate}
% Lean: isMultilinearOn_univ, IsMultilinearOn.toMultilinearMap, IsMultilinearOn.toMultilinearMap_apply, extendSubset, extendSubset_update (B0117/PartitionRank.lean), IsMultilinearOn.toMultilinearMapUniv, IsMultilinearOn.toMultilinearMapUniv_apply (B0117/TwoBlockLabelling.lean), IsSymmetricOn.comp_perm (B0117/SymmetricUpToRank.lean), isSymmetricOn_comp_perm (B0117/ProperStep.lean), IsSymmetricOn.add (B0117/Basic.lean), DecompOn.add, DecompOn.const_mul, DecompOn.sum, DecompOn.mono, DecompOn.congr, DecompOn.perm, DecompOn.zero, Term.weight_replace_lt, Term.eval_slice, Term.IsValid.slice, Term.two_le_card_slice, Term.eval_replace_eq, Term.IsValid.replace, Term.card_replace_ge, Term.eval_perm, Term.weight_perm, Term.IsValid.perm, Term.card_perm (B0055/Terms.lean), weight_le, weight_replace_lt (B0055/Partition.lean), weight_le_of_isPartition, Term.weight_replace_le, Term.one_le_card_of_isValid, Term.card_replace_ge_of_one, Term.cofactor_isMultilinearOn, Term.eval_piecewise_eq_cofactor (B0117/SliceBasis.lean), Term.eval_piecewise_of_subset (B0055/Symmetrise.lean), piecewise_piecewise_left (B0117/OrbitCorrection.lean), piecewise_comp_of_map, piecewise_comp_of_fix (B0117/SymmetricUpToRank.lean), piecewise_comp_perm (B0055/Forms.lean)

In \ref{F:forms-facts-a} and \ref{F:forms-facts-c}, conditions (ii) and (iii) of \cref{def:multilinear-on} are
additivity and homogeneity in each argument, and (i) is trivial on $\nset s$. For \ref{F:forms-facts-b} let
$\extA Az\in V^d$ be the point equal to $z_i$ at $i\in A$ and to $0$ outside $A$, for $z\in V^A$, and put
$\varphi(z)=f(\extA Az)$: a change of $z$ at $i\in A$ is the same change of $\extA Az$ at $i$, and $\extA A{\res hA}$
agrees with $h$ on $A$. For \ref{F:forms-facts-d}, if $\pi\in\Fix(\sigma(I))$, then $\sigma^{-1}\pi\sigma\in\Fix(I)$
and $(h\circ\pi)\circ\sigma=(h\circ\sigma)\circ(\sigma^{-1}\pi\sigma)$; \ref{F:forms-facts-e} is immediate. In
\ref{F:decomp-closure-a} to \ref{F:decomp-closure-f} one takes the same family, the empty family, the disjoint
union of two families, the family with every coefficient multiplied by $c'$, and induction on $\card s$; in
\ref{F:decomp-closure-g} every term $t'$ of the family is replaced by $\tperm{t'}\sigma$, which by
\ref{F:surgery-c} is valid on $\sigma(B)$, has as many blocks and has the value $h\mapsto t'(h\circ\sigma)$, and
$h\circ\sigma\in W^d$ for $h\in W^d$.

For \ref{F:weight}, a partition of a subset of $\nset d$ has at most $d$ members, each contributing at most
$(d+1)^d$. Let $\rho$ be a partition of $I$ with $\card\rho\ge2$. Then $I\ne\emptyset$, every member of $\rho$ is a
proper subset of $I$, and
$\wt\rho\le\card\rho\,(d+1)^{\card I-1}\le\card I\,(d+1)^{\card I-1}<(d+1)^{\card I}$, as $\card I\le d$; if
$\card\rho\le1$, then $\rho=\emptyset$ or $\rho=\{I\}$. This gives the bound for $\wt\rho$. As the members of $\rho$
are disjoint from those of $P'\setminus\{I\}$,
$\wt((P'\setminus\{I\})\cup\rho)=\wt P'-(d+1)^{\card I}+\wt\rho<\wt P'$. The blocks of $\repl tIr$ are the disjoint
union $(P\setminus\{I\})\cup P(r)$, so its weight is $\wt P-(d+1)^{\card I}+\wt P(r)$, and the same two estimates
apply. A point of a nonempty set lies in a block of every term valid on it.

For \ref{F:surgery-a}, group the blocks $B\in P$ that meet $I$ by $B\cap I$: the slice has the value
$c\prod_{B\cap I=\emptyset}f_B(y)\prod_{B\cap I\ne\emptyset}f_B(\pw Ihy)$, and $f_B(y)=f_B(\pw Ihy)$ for
$B\cap I=\emptyset$ by (i) of \cref{def:multilinear-on}. If $I\subseteq J$, the traces $B\cap I$ of the blocks meeting
$I$ are nonempty, pairwise disjoint and cover $I$, distinct blocks have distinct traces, and the factor at $B\cap I$
is $h\mapsto f_B(\pw Ihy)$, multilinear on $B\cap I$ by \cref{lem:rank-transport}\ref{lem:rank-transport:mult-products-b};
a single block $B\cap I$ would give $I\subseteq B$. For \ref{F:surgery-b}, $P(r)$ is a partition of $I$ and the
members of $P\setminus\{I\}$ are disjoint from $I$, so the blocks form a partition of $J$ with $\card P-1+\card{P(r)}$
members, and the factors are those of $t$ and of $r$. For \ref{F:surgery-c}, the blocks of $\tperm t\sigma$ are the
sets $\sigma(B)$, $B\in P$, distinct for distinct $B$, of the same sizes, with factor $h\mapsto f_B(h\circ\sigma)$ at
$\sigma(B)$; if $P$ is a partition of $J$, these sets form a partition of $\sigma(J)$, and the relabelled factor
$h\mapsto f_B(h\circ\sigma)$ is multilinear on $\sigma(B)$, because a change of $h$ at $\sigma(j)$, $j\in B$, is the
same change of $h\circ\sigma$ at $j$. For the cofactor formula \ref{F:surgery-e}, write
$t(\pw Ixy)=c\,f_J(\pw Ixy)\prod_{B\in P\setminus\{J\}}f_B(\pw Ixy)$; for $B\in P\setminus\{J\}$ we have
$B\cap J=\emptyset$, so $B\cap I=\emptyset$ and $f_B(\pw Ixy)=f_B(y)$ by (i). For \ref{F:surgery-d}, the members of
$P\setminus\{I\}$ form a partition of $\cmpl I$, so $\cof_It$ is multilinear on $\cmpl I$ by
\cref{lem:rank-transport}\ref{lem:rank-transport:mult-products-a}; \ref{F:surgery-e} with $J=I$ gives
$t(\pw Ixy)=\cof_It(y)\,f_I(\pw Ixy)$, and $f_I(\pw Ixy)=f_I(x)$ by (i). The identities of \ref{F:surgery-f} follow
by comparing coordinates, with \ref{F:perm-facts-b} for the last one.

\subsection{Symmetry at blocks}\label{sec:tools-vacuous}

\begin{definition}\label{def:uptorank}
Let $S,I\subseteq\nset d$, $u\colon V^d\to K$ and $N\in\N$. The function $u$ is \emph{$S$-symmetric up to rank
$N$ on $I$} if there is $s\colon V^d\to K$, multilinear on $I$ and symmetric on $I\cap S$, with
$\rk_I(u-s)\le N$. For $S=\nset d$ we say that $u$ is \emph{symmetric up to rank $N$ on $I$}; then $s$ is
symmetric on $I$.
\end{definition}
% Lean: IsPartiallySymmetricUpToRank (B0117/PartialSliceBasis.lean), IsSymmetricUpToRank (B0117/SymmetricUpToRank.lean)

\begin{definition}\label{def:slice-property}
Let $S,I\subseteq\nset d$, $W\subseteq V$, $T\colon V^d\to K$ and $N\in\N$.
\begin{enumerate}[label=(\alph*)]
\item $T$ has the \emph{$S$-slice property on $I$ over $W$ with constant $N$} if for every $y\in W^d$ there is
$s\colon V^d\to K$, multilinear on $I$ and symmetric on $I\cap S$, with
$\Dec_W\bigl(I,\ x\mapsto T(\pw Ixy)-s(x),\ N\bigr)$. For $S=\nset d$ we speak of the \emph{slice property};
then $s$ is symmetric on $I$. Without mention of $W$, $W=V$.
\item A family $(t_a)_{a\in\iota}$ of terms is \emph{$S$-symmetric at $J\subseteq\nset d$} if for every
$a\in\iota$ with $J\in P(t_a)$ the factor $f^{t_a}_J$ is symmetric on $J\cap S$; for $S=\nset d$ we say
\emph{symmetric at $J$}, and the factor is then symmetric on $J$.
\end{enumerate}
\end{definition}
% Lean: HasPartialSliceProperty, HasPartiallySymmetricFactor (B0117/PartialSliceSymmetrisation.lean), HasSliceProperty, HasSymmetricBlock (B0117/SliceSymmetrisation.lean)

Let $S,J,I\subseteq\nset d$ and let $(t_a)_{a\in\iota}$ be a family of terms on $V^d$.
\begin{enumerate}[resume*=facts]
\item\label{F:vacuous-symmetry} If every $t_a$ is valid on $\nset d$, the family is symmetric and $S$-symmetric
at $\emptyset$, since no block of a partition is empty; if moreover every $t_a$ has at least two blocks, it is
symmetric and $S$-symmetric at $\nset d$, since then no block equals $\nset d$. If $\card{J\cap S}\le1$, the
family is $S$-symmetric at $J$, by \ref{F:perm-facts-d}. If $T\colon V^d\to K$, $N\in\N$ and for every $y\in V^d$
the function $x\mapsto T(\pw Ixy)$ is symmetric up to rank $N$ on $I$, then $T$ has the slice property on $I$ with
constant $N$, by \cref{def:slice-property}(a) and \cref{def:uptorank}.
\end{enumerate}
% Lean: hasSymmetricBlock_empty, hasSymmetricBlock_univ (B0117/SliceSymmetrisation.lean), hasPartiallySymmetricFactor_empty, hasPartiallySymmetricFactor_univ (B0117/PartialSliceSymmetrisation.lean), hasPartiallySymmetricFactor_of_card_le_one (B0117/PartialInnerSymmetrisation.lean), hasSliceProperty_of_upToRank (B0117/SymmetricUpToRank.lean)

\subsection{Span representatives and cancellation}\label{sec:tools-bundled}

\begin{lemma}\label{lem:span-reps}
Let $E$ be a vector space over $K$, $Y$ a set, $\iota$ a finite set, $A\colon\iota\to E$ and $u\colon Y\to E$
with $u(y)\in\spn\{A_i:i\in\iota\}$ for every $y\in Y$. There are $q\le\card\iota$, points
$y_0,\dots,y_{q-1}\in Y$ and linear forms $\varphi_0,\dots,\varphi_{q-1}$ on $E$ with
$u(y')=\sum_{l<q}\varphi_l(u(y'))\,u(y_l)$ for every $y'\in Y$.
\end{lemma}
% Lean: exists_span_reps (B0055/SpanReps.lean)

\begin{proof}
This is \cite[Lemma~3.6]{Li2026Symmetric}.
\end{proof}

\begin{lemma}\label{lem:generators}
Let $W\subseteq V$ with $0\in W$, $n\in\N$, $J\subseteq\nset d$ with $\card J\le n$, $(t_a)_{a\in\iota}$ a family of
terms $t_a=(P_a,f_a,c_a)$ indexed by a finite set $\iota$ and $\pi$ a finite set of subsets of $\nset d$, such that
every $t_a$ is valid on $J$, $\pi$ is a partition of $J$, $\wt P_a\le\wt\pi$ for every $a$, and
$\sum_{a\in\iota}t_a(h)=0$ for every $h\in W^d$. Then there are a finite set $\kappa$ and pairs $(B_j,\gamma_j)$,
$j\in\kappa$, of a set $B_j\subseteq\nset d$ and a function $\gamma_j\colon V^d\to K$, such that
$\card\kappa+1\le(\card\iota+1)^n$, every $\gamma_j$ is multilinear on $B_j$ with $\Dec_W(B_j,\gamma_j,\card\iota)$,
and for every family $(\psi_B)_{B\subseteq\nset d}$ of linear forms on the space of functions $V^d\to K$ with
$\psi_{B_j}(\gamma_j)=0$ for every $j\in\kappa$,
\[
\sum_{a\in\iota,\ P_a=\pi}c_a\prod_{B\in\pi}\psi_B(f_{a,B})=0.
\]
\end{lemma}
% Lean: exists_generators (B0055/Cancellation.lean)

\begin{proof}
This is \cite[Proposition~4.9]{Li2026Symmetric}.
\end{proof}

\subsection{Transports, labellings and rank conversions}\label{sec:tools-rank}

\begin{definition}\label{def:transport}
Let $s\in\N$, $B,S\subseteq\nset d$ and $p\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For a map $e\colon\nset s\to\nset d$ and $f\colon V^d\to K$, the \emph{transport} $\trf ef\colon V^s\to K$
is defined as follows. For each $i\in e(\nset s)$ choose once and for all $j(i)\in\nset s$ with $e(j(i))=i$. For
$z\in V^s$ let $\bar z\in V^d$ be the point with $\bar z_i=z_{j(i)}$ on the image of $e$ and $\bar z_i=0$
elsewhere, and put $\trf ef(z)=f(\bar z)$. All applications below use injective $e$, for which
$\bar z_{e(j)}=z_j$ for every $j\in\nset s$.
\item $\trl sB$ is the $K$-linear map from the functions $V^d\to K$ to the functions $V^s\to K$ given by
$f\mapsto\trf{\enum B}f$ if $\card B=s$, and the zero map if $\card B\ne s$.
\item $\trlS Ssp B$ is $\trl sB$ if $\card{B\setminus S}=p$, and the zero map otherwise.
\item For a function $F\colon V^s\to K$, $\blkS SpFB$ is the function $V^d\to K$ equal to $\blk FB$ if
$\card{B\setminus S}=p$ and to $0$ otherwise.
\end{enumerate}
\end{definition}
% Lean: transport (B0055/Forms.lean), transportLinear (B0055/TopWeight.lean), transportLinearSdiff (B0117/PartialTransport.lean), blockEvalSdiff (B0117/PartialLabelling.lean)

\begin{definition}\label{def:labelling}
A \emph{form} is a pair $(s,F)$ of $s\in\N$ and a function $F\colon V^s\to K$; $\Forms$ is the set of forms, and
for $g\in\Forms$ we write $g=(s_g,F_g)$. Let $\Lambda$ be a finite set and $\bot\notin\Lambda$.
\begin{enumerate}[label=(\alph*)]
\item A \emph{labelling} of $\nset d$ with labels in $\Lambda$ is a map $L$ from the set of subsets of $\nset d$
to $\Lambda\cup\{\bot\}$. Its \emph{support} is $\supp L=\{B\subseteq\nset d: L(B)\ne\bot\}$.
\item For $\sigma\in\Sym(\nset d)$, $\act\sigma L$ is the labelling $B\mapsto L(\sigma^{-1}(B))$.
\item For $g\colon\Lambda\to\Forms$, the \emph{labelled product} of $L$ is the function
$\lab gL\colon V^d\to K$,
\[
\lab gL(h)=\prod_{B\in\supp L}\blk{F_{g(L(B))}}B(h).
\]
\item For $g\colon\Lambda\to\Forms$, $\pi\colon\Lambda\to\N$ and $S\subseteq\nset d$, the \emph{graded labelled
product} of $L$ is the function $\labS Sg\pi L\colon V^d\to K$,
\[
\labS Sg\pi L(h)=\prod_{B\in\supp L}\blkS S{\pi(L(B))}{F_{g(L(B))}}B(h).
\]
\end{enumerate}
\end{definition}
% Lean: Form, Labelling, Labelling.supp, Labelling.permLabel, labelEval, labelEval_eq (B0055/SymProd.lean), labelEvalSdiff, labelEvalSdiff_eq (B0117/PartialLabelling.lean)

The action of permutations on labellings is a left action:
\begin{enumerate}[resume*=facts]
\item\label{F:label-action} for every labelling $L$ of $\nset d$ and all $\sigma,\tau\in\Sym(\nset d)$,
$\act 1L=L$ and $\act{(\sigma\tau)}L=\act\sigma{(\act\tau L)}$, since
$(\act{(\sigma\tau)}L)(B)=L(\tau^{-1}\sigma^{-1}(B))=(\act\tau L)(\sigma^{-1}(B))$.
\end{enumerate}
% Lean: Labelling.permLabel_one, Labelling.permLabel_mul (B0117/LabelCocycles.lean)

\begin{lemma}\label{lem:rank-transport}
Let $s\in\N$, $B,B',I,J\subseteq\nset d$, $W\subseteq V$, $f,u\colon V^d\to K$, $T,T'\colon V^d\to K$ and
$r,r',N,M\in\N$. For a finite set $\Lambda$, $g\colon\Lambda\to\Forms$ and a labelling $L$ of $\nset d$ with labels
in $\Lambda$ the following hold, with $\sigma\in\Sym(\nset d)$ throughout.
\begin{enumerate}[label=(\alph*),ref=(\alph*)]
\item\label{lem:rank-transport:transport-facts-a} Let $e\colon\nset s\to\nset d$ be injective with image $B$. If $f$
is multilinear on $B$, then $\trf ef$ is multilinear on $\nset s$; if $f$ is symmetric on $B$, then $\trf ef$ is
symmetric.
\item\label{lem:rank-transport:transport-facts-b} If $F\colon V^s\to K$ is symmetric, then
$\blk F{\sigma(B)}(h)=\blk FB(h\circ\sigma)$ for every $h\in V^d$.
\item\label{lem:rank-transport:transport-facts-c} If $f$ is symmetric on $B$, then $\trl s{\sigma(B)}(f\circ\sigma)=\trl sB(f)$.
\item\label{lem:rank-transport:transport-facts-d} If $u$ is multilinear on $B'$ with $\Dec_W(B',u,M)$ and $\card B=s$,
then $\Dec_W\bigl(B,\blk{\trl s{B'}(u)}B,M\bigr)$.
\item\label{lem:rank-transport:transport-facts-e} For a finite set $U$, $c\colon U\to K$, $F_0,F_l\colon V^s\to K$
($l\in U$) and $h\in V^d$, $\blk{(\sum_{l\in U}c_lF_l)}B(h)=\sum_{l\in U}c_l\blk{F_l}B(h)$ and
$\blk{(F_0-\sum_{l\in U}c_lF_l)}B(h)=\blk{F_0}B(h)-\sum_{l\in U}c_l\blk{F_l}B(h)$.
\item\label{lem:rank-transport:label-facts-a} If $F_{g(x)}$ is symmetric for every $x\in\Lambda$, then
$\lab g{\act\sigma L}(h)=\lab gL(h\circ\sigma)$ for every $h\in V^d$.
\item\label{lem:rank-transport:label-facts-b} For every finite set $P$ of subsets of $\nset d$ and every $a$
assigning to each $B\subseteq\nset d$ a map $a_B\colon\Lambda\to K$,
$\prod_{B\in P}\sum_{x\in\Lambda}a_B(x)=\sum_{L'}\prod_{B\in P}a_B(L'(B))$, the sum over the labellings $L'$ with
labels in $\Lambda$ and support $P$.
\item\label{lem:rank-transport:label-facts-c} If $F_{g(x)}$ is multilinear on $\nset{s_{g(x)}}$ for every $x$ and
$\supp L$ is a partition of $\nset d$, then $\lab gL$ is multilinear on $\nset d$.
\item\label{lem:rank-transport:label-facts-d} If $\supp L$ is a partition of $\nset d$, so is $\supp(\act\sigma L)$.
For every $L$, $\act{\sigma^{-1}}{(\act\sigma L)}=L$ and $\wt\supp(\act\sigma L)=\wt\supp L$.
\item\label{lem:rank-transport:prk-decomp} If $\prk T\le r$, then $\Dec_W(\nset d,T,r)$.
\item\label{lem:rank-transport:dual-singleton} If $i\in\nset d$ and $f$ is multilinear on $\{i\}$, there is a linear
form $\lambda$ on $V$ with $f(h)=\lambda(h_i)$ for every $h\in V^d$.
\item\label{lem:rank-transport:mult-products-a} If $P$ is a partition of $J$ and $F_C\colon V^d\to K$ is multilinear
on $C$ for every $C\in P$, then $h\mapsto\prod_{C\in P}F_C(h)$ is multilinear on $J$.
\item\label{lem:rank-transport:mult-products-b} If $f$ is multilinear on $J$ and $y\in V^d$, then
$x\mapsto f(\pw Ixy)$ is multilinear on $I\cap J$.
\item\label{lem:rank-transport:mult-products-c} If $f$ is multilinear on $B$, then $f\circ\sigma$ is multilinear on
$\sigma(B)$.
\item\label{lem:rank-transport:mult-products-d} If $f$ is symmetric on $J$ and $y\in V^d$, then $x\mapsto f(\pw Ixy)$
is symmetric on $I\cap J$.
\item\label{lem:rank-transport:rank-conv-b} If $A_j\subseteq\nset d$ with $A_j\ne\emptyset\ne\cmpl{A_j}$, $f_j$ is
multilinear on $A_j$ and $g_j$ on $\cmpl{A_j}$ for $j\in\nset r$, and $T(h)=\sum_{j<r}f_j(h)g_j(h)$ for every $h$,
then $\prk T\le r$.
\item\label{lem:rank-transport:rank-conv-d} If $d\ge2$ and $\rk(T)\le N$, then $\prk T\le N$.
\item\label{lem:rank-transport:rank-conv-e} If $\prk T\le r$ and $T(h)=T'(h)$ for every $h$, then $\prk T'\le r$. Let
$d\ge2$. If $\prk T\le r$ and $r\le r'$, then $\prk T\le r'$; if $\prk T\le r$, then $\prk(T\circ\sigma)\le r$; and
$\prk(\alpha-\alpha)\le n$ for every $d$-linear form $\alpha$ and every $n\in\N$.
\item\label{lem:rank-transport:rank-conv-f} For every $d$-linear form $\alpha$, $\alpha\circ\sigma$ is a $d$-linear
form.
\item\label{lem:rank-transport:rank-conv-h} If $\card B=s$ and $\rk_B(u)\le N$, then $\rk(\trf{\enum B}u)\le N$, as a
function on $V^s$.
\item\label{lem:rank-transport:products-a} If $A,A'$ are nonempty and disjoint with $A\cup A'=I$, then $\{A,A'\}$
is a partition of $I$; if moreover $f$ is multilinear on $A$ and $f'$ on $A'$, then $ff'$ is multilinear on $I$ and
$\rk_I(ff')\le1$.
\item\label{lem:rank-transport:products-b} If $t$ is a term valid on $I$ with at least two blocks, then
$\Dec_W(I,t,1)$.
\item\label{lem:rank-transport:products-c} If $S\subseteq\nset d$, $S\ne\emptyset\ne\cmpl S$, $f$ is multilinear on
$S$ and $f'$ on $\cmpl S$, then $ff'$ is multilinear on $\nset d$.
\end{enumerate}
\end{lemma}
% Lean: transport_isMultilinearOn, transport_isSymmetricOn, blockEval_map_perm, IsMultilinearOn.exists_dual_of_singleton, IsMultilinearOn.prod, IsMultilinearOn.slice, IsMultilinearOn.comp_perm, IsSymmetricOn.slice (B0055/Forms.lean), transportLinear_perm, decompOn_blockEval_transport, blockEval_linear, blockEval_sum_smul (B0055/TopWeight.lean), labelEval_permLabel, prod_sum_eq_sum_labelling, labelEval_isMultilinearOn, Labelling.isPartition_permLabel, Labelling.permLabel_symm (B0055/SymProd.lean), Labelling.weight_supp_permLabel (B0055/Labelled.lean), decompOn_of_partitionRankLE (B0055/Terms.lean), partitionRankLE_of_split, Term.exists_split, partitionRankLE_of_decompOn, isMultilinearOn_comp_extend, DecompOn.transport_univ (B0117/PartitionRank.lean), partitionRankLE_congr, partitionRankLE_mono (B0117/Obstruction.lean), partitionRankLE_comp_perm, compPerm, compPerm_apply (B0117/ProperStep.lean), partitionRankLE_zero_sub (B0117/SymmetrisationInduction.lean), isPartition_pair_of, decompOn_mul (B0117/SymmetricUpToRank.lean), IsMultilinearOn.mul_of_disjoint, decompOn_single (B0117/SliceBasis.lean), isMultilinearOn_mul_compl (B0117/MultilinearExtension.lean)

\begin{proof}
For an injective $e\colon\nset s\to\nset d$ and $z\in V^s$, the point $\bar z$ of \cref{def:transport} has
$\bar z_{e(j)}=z_j$ and is $0$ off the image of $e$, and a change of $z$ at $j$ is the same change of $\bar z$ at
$e(j)$. This gives the multilinearity in \ref{lem:rank-transport:transport-facts-a}; for $\tau\in\Sym(\nset s)$, the
permutation $\sigma'$ equal to $e\tau e^{-1}$ on $B$ and to the identity outside $B$ lies in $\Fix(B)$ and
$\overline{z\circ\tau}=\bar z\circ\sigma'$, which gives the symmetry. In \ref{lem:rank-transport:transport-facts-b}
and \ref{lem:rank-transport:transport-facts-c} both sides vanish if $\card B\ne s$. Otherwise two injections
$\nset s\to\nset d$ with the same image differ by a permutation of $\nset s$: $\enum{\sigma(B)}=\sigma\circ\enum B\circ\tau$
for some $\tau\in\Sym(\nset s)$, so $\rst h{\sigma(B)}=\rst{(h\circ\sigma)}B\circ\tau$ and $\trl s{\sigma(B)}(f\circ\sigma)(z)
=\trf{\enum B}f(z\circ\tau^{-1})$, and $\tau$ is absorbed by the symmetry of $F$, respectively of $\trf{\enum B}f$.
In \ref{lem:rank-transport:transport-facts-d} the function is $0$ if $\card{B'}\ne s$, and \ref{F:decomp-closure-c},
\ref{F:decomp-closure-a}, \ref{F:decomp-closure-b} apply. Otherwise \ref{F:perm-extend} gives $\sigma$ with
$\sigma\circ\enum{B'}=\enum B$, so $\sigma(B')=B$; the point at which $u$ is evaluated in $\blk{\trl s{B'}(u)}B(h)$ agrees
with $h\circ\sigma$ on $B'$, so the function equals $u\circ\sigma$ by (i) of \cref{def:multilinear-on}, and
\ref{F:decomp-closure-g}, \ref{F:decomp-closure-b} conclude. Statement \ref{lem:rank-transport:transport-facts-e} is the
linearity of evaluation at $\rst hB$.

For \ref{lem:rank-transport:label-facts-d}, $\supp(\act\sigma L)=\{\sigma(C):C\in\supp L\}$ is the image of a partition
under a bijection, with the same block sizes, and $\act{\sigma^{-1}}{(\act\sigma L)}=L$ by \ref{F:label-action}. Since
moreover $(\act\sigma L)(\sigma(C))=L(C)$, every factor of $\lab g{\act\sigma L}(h)$ is
$\blk{F_{g(L(C))}}{\sigma(C)}(h)=\blk{F_{g(L(C))}}C(h\circ\sigma)$ by \ref{lem:rank-transport:transport-facts-b}, which
gives \ref{lem:rank-transport:label-facts-a}. In \ref{lem:rank-transport:label-facts-b} a summand of the expanded product
is a choice of $x_B\in\Lambda$ for every $B\in P$, that is, a labelling with support $P$. In
\ref{lem:rank-transport:label-facts-c} each factor $\blk{F_{g(L(B))}}B$ is multilinear on $B$, and
\ref{lem:rank-transport:mult-products-a} applies.

In \ref{lem:rank-transport:prk-decomp} each summand of \cref{def:prk} is a term with the two blocks $A_j,\cmpl{A_j}$
and coefficient $1$. In \ref{lem:rank-transport:dual-singleton} put $\lambda(v)=f(\upd0iv)$; it is linear by (ii) and
(iii) of \cref{def:multilinear-on}, and $f(h)=\lambda(h_i)$ by (i). In \ref{lem:rank-transport:mult-products-a} each
factor depends only on the coordinates in its block, and for $i\in J$ only the factor of the block containing $i$
depends on $h_i$. In \ref{lem:rank-transport:mult-products-b} points $x,x'$ that agree on $I\cap J$ give points
$\pw Ixy$, $\pw I{x'}y$ that agree on $J$, and a change of $x$ at $i\in I$ is the same change of $\pw Ixy$. In
\ref{lem:rank-transport:mult-products-c} a change of $h$ at $\sigma(j)$, $j\in B$, is a change of $h\circ\sigma$ at
$j$. In \ref{lem:rank-transport:mult-products-d}, every $\pi\in\Fix(I\cap J)$ lies in $\Fix(I)$ and in $\Fix(J)$, and
$\pw I{x\circ\pi}y=\pw Ixy\circ\pi$ by \ref{F:surgery-f}.

For \ref{lem:rank-transport:rank-conv-b}, \ref{F:forms-facts-b} turns $f_j$ and $g_j$ into multilinear maps on
$V^{A_j}$ and $V^{\cmpl{A_j}}$ as in \cref{def:prk}. For \ref{lem:rank-transport:rank-conv-d}, let $(t_a)_{a\in\iota}$
realise $\rk(T)\le N$ and split each $t_a$ along one of its blocks $A$: $t_a=fg$ with $f=c_{t_a}f^{t_a}_A$ multilinear on
$A$ and $g$ the product of the other factors, multilinear on $\cmpl A$ by \ref{lem:rank-transport:mult-products-a};
$A\ne\emptyset\ne\cmpl A$ as $t_a$ has two blocks. Adding $N-\card\iota$ zero summands on the set $\{0\}$, whose
complement contains $1$ as $d\ge2$, \ref{lem:rank-transport:rank-conv-b} gives $\prk T\le N$. In
\ref{lem:rank-transport:rank-conv-e} the first statement is a substitution; for the others,
\ref{lem:rank-transport:prk-decomp} gives $\rk(T)\le r$, then \ref{F:decomp-closure-a}, respectively
\ref{F:decomp-closure-g} with \ref{F:perm-facts-f}, respectively \ref{F:decomp-closure-c} with \ref{F:decomp-closure-a},
\ref{F:decomp-closure-b}, and \ref{lem:rank-transport:rank-conv-d} converts back. For
\ref{lem:rank-transport:rank-conv-f}, $\alpha$ is multilinear on $\nset d$ by \ref{F:forms-facts-a}, so $\alpha\circ\sigma$
is multilinear on $\sigma(\nset d)=\nset d$ by \ref{lem:rank-transport:mult-products-c}, and \ref{F:forms-facts-c}
applies. For \ref{lem:rank-transport:rank-conv-h}, let $(t_a)_{a\in\iota}$ realise $\rk_B(u)\le N$ and $e=\enum B$;
for $C\subseteq B$ put $C^*=\{j\in\nset s:e(j)\in C\}$. The term on $V^s$ with blocks $C^*$, $C\in P(t_a)$, factor
$z\mapsto f^{t_a}_C(\bar z)$ at $C^*$ and coefficient $c_{t_a}$ is valid on $\nset s$, by the remark on $\bar z$ above,
and has as many blocks as $t_a$; these terms sum to $\trf eu(z)=u(\bar z)$.

For \ref{lem:rank-transport:products-a}, the term with blocks $\{A,A'\}$, factors $f$, $f'$ and coefficient $1$ is
valid on $I$ with two blocks and value $ff'$, and \ref{lem:rank-transport:mult-products-a} gives the multilinearity.
In \ref{lem:rank-transport:products-b} the family consists of $t$ alone, and \ref{lem:rank-transport:products-c} is
\ref{lem:rank-transport:products-a} with $I=\nset d$.
\end{proof}

\subsection{Projections}\label{sec:tools-projection}

For a linear map $P\colon V\to V$ and $h\in V^d$ we write $Ph=(Ph_0,\dots,Ph_{d-1})$.

\begin{definition}\label{def:projection-terms}
Let $P\colon V\to V$ be linear.
\begin{enumerate}[label=(\alph*)]
\item For a term $t$ on $V^d$ with factors $f_B$ and coefficient $c$, the term $\tlin tP$ has the blocks of $t$, the factors
$h\mapsto f_B(Ph)$ and the coefficient $c$; thus $\tlin tP(h)=t(Ph)$.
\item For $t\in\N$ and $h\in V^d$, $P_{<t}h\in V^d$ is the point with $(P_{<t}h)_i=Ph_i$ for $i<t$ and
$(P_{<t}h)_i=h_i$ for $i\ge t$.
\end{enumerate}
\end{definition}
% Lean: Term.compLinear (B0117/PairStep.lean), partialComp (B0117/Restriction.lean)

\begin{lemma}\label{lem:projection}
\begin{enumerate}[label=(\alph*)]
\item Let $\iota$ be a finite set and $\lambda_i$, $i\in\iota$, linear forms on $V$. There are $q\le\card\iota$, a linear
map $P\colon V\to V$, linear forms $c_0,\dots,c_{q-1}$ on $V$ and $y_0,\dots,y_{q-1}\in V$ with
$x=Px+\sum_{l<q}c_l(x)y_l$ for every $x\in V$ and $\lambda_i(Px)=0$ for every $i\in\iota$ and $x\in V$.
\item Let $d\ge2$, $\alpha$ a $d$-linear form, $P\colon V\to V$ linear, $q\in\N$, $c_0,\dots,c_{q-1}$ linear forms on
$V$ and $y_0,\dots,y_{q-1}\in V$ with $x=Px+\sum_{l<q}c_l(x)y_l$ for every $x\in V$. Then
$\rk\bigl(h\mapsto\alpha(h)-\alpha(Ph)\bigr)\le dq$.
\end{enumerate}
\end{lemma}
% Lean: exists_projection_of_duals (B0117/PairStep.lean), isMultilinearOn_dual_apply, isMultilinearOn_compLinearMap, sub_partialComp_succ, isMultilinearOn_update_partialComp, decompOn_sub_comp (B0117/Restriction.lean)

\begin{proof}
(a) Let $\Phi\colon V\to K^\iota$, $\Phi(v)=(\lambda_i(v))_{i\in\iota}$. \Cref{lem:span-reps}, applied to $u=\Phi$ and the
standard basis of $K^\iota$, gives $q\le\card\iota$, points $y_l\in V$ and linear forms $\psi_l$ on $K^\iota$ with
$\Phi(v)=\sum_l\psi_l(\Phi(v))\Phi(y_l)$ for every $v$. Put $c_l=\psi_l\circ\Phi$ and $P=\mathrm{id}-\sum_lc_l(\cdot)y_l$.
Then $x=Px+\sum_lc_l(x)y_l$, and $\Phi(Px)=\Phi(x)-\sum_l\psi_l(\Phi(x))\Phi(y_l)=0$, that is, $\lambda_i(Px)=0$.

(b) Let $h\in V^d$, $t\in\nset d$ and $g=P_{<t+1}h$. Then $g_t=Ph_t$, $P_{<t}h=\upd gt{h_t}$ and $h_t=Ph_t+\sum_lc_l(h_t)y_l$, so
the linearity of $\alpha$ in its argument $t$ gives
$\alpha(P_{<t}h)-\alpha(P_{<t+1}h)=\sum_lc_l(h_t)\alpha(\upd gt{y_l})$. Since $P_{<0}h=h$ and $P_{<d}h=Ph$, summing over
$t$ gives
\[
\alpha(h)-\alpha(Ph)=\sum_{t\in\nset d}\ \sum_{l<q}c_l(h_t)\,\alpha\bigl(\upd{(P_{<t+1}h)}t{y_l}\bigr).
\] In a summand, $h\mapsto c_l(h_t)$ is multilinear on $\{t\}$, and
$h\mapsto\alpha(\upd{(P_{<t+1}h)}t{y_l})$ is multilinear on $\cmpl{\{t\}}$: it is $\alpha$ composed with $P$ in the
arguments $i<t$ and with the identity in the arguments $i>t$, with the constant $y_l$ in the argument $t$, and a
change of $h$ at $i\ne t$ is a linear change of the argument $i$. As $\cmpl{\{t\}}\ne\emptyset$ because $d\ge2$, every
summand has $\rk\le1$ by \cref{lem:rank-transport}\ref{lem:rank-transport:products-a}, and the $dq$ summands give
$\rk\le dq$ by \ref{F:decomp-closure-f}, \ref{F:decomp-closure-b} and \ref{F:decomp-closure-a}.
\end{proof}

\subsection{Invariance and symmetry up to rank}\label{sec:tools-uptorank}

Let $a\ne b$ in $\nset d$ and $f\colon V^d\to K$ with $f\circ\swap ab=f$. Invariance under one transposition and
under the permutations fixing $a$ gives invariance under all permutations:
\begin{enumerate}[resume*=facts]
\item\label{F:one-swap-a} if $f\circ u=f$ for every $u\in\Sym(\nset d)$ with $u(a)=a$, then $f\circ\pi=f$ for every
$\pi\in\Sym(\nset d)$;
\item\label{F:one-swap-b} if $S\subseteq\nset d$ with $a,b\in S$ and $f\circ u=f$ for every $u\in\Fix(S,a)$, then
$f\circ\pi=f$ for every $\pi\in\Fix(S)$.
\end{enumerate}
% Lean: invariant_of_swap (B0117/Obstruction.lean), invariant_of_swap_on (B0117/PartialStep.lean)

For \ref{F:one-swap-b} (and \ref{F:one-swap-a} with $S=\nset d$), first $f\circ\swap ia=f$ for every $i\in S$: for
$i\in\{a,b\}$ this is the identity or the hypothesis, and otherwise $\swap ia=\swap bi\swap ab\swap bi$ with
$\swap bi\in\Fix(S,a)$ (\ref{F:perm-facts-a}), so three applications of \ref{F:perm-facts-g} and of the hypotheses
give it. For $\pi\in\Fix(S)$ we have $\pi(a)\in S$ (\ref{F:perm-facts-b}) and $\pi=\swap{\pi(a)}a\,(\swap{\pi(a)}a\pi)$, where
$\swap{\pi(a)}a\pi\in\Fix(S)$ fixes $a$; hence
$f(h\circ\pi)=f((h\circ\swap{\pi(a)}a)\circ(\swap{\pi(a)}a\pi))=f(h\circ\swap{\pi(a)}a)=f(h)$.

Let $S,I\subseteq\nset d$, $u,v\colon V^d\to K$ and $N,M\in\N$; in the next facts ``rank $N$'' means ``$S$-symmetric
up to rank $N$ on $I$'' (\cref{def:uptorank}); for $S=\nset d$ the facts concern symmetry up to rank, with
``symmetric on $I$'' in \ref{F:uptorank-calculus-a} and every $\sigma\in\Sym(\nset d)$ in \ref{F:uptorank-calculus-e}.
\begin{enumerate}[resume*=facts]
\item\label{F:uptorank-calculus-a} If $u$ is multilinear on $I$ and symmetric on $I\cap S$, it has rank $0$.
\item\label{F:uptorank-calculus-b} If $\rk_I(u)\le N$, then $u$ has rank $N$.
\item\label{F:uptorank-calculus-c} If $u$ has rank $N$ and $N\le M$, it has rank $M$; if $u$ has rank $N$ and
$u(x)=v(x)$ for every $x$, then $v$ has rank $N$.
\item\label{F:uptorank-calculus-d} If $u$ has rank $N$ and $v$ rank $M$, then $u+v$ and $u-v$ have rank $N+M$; for
$c\in K$, $cu$ and $-u$ have rank $N$; the zero function has rank $0$; if $s$ is a finite set and $F_x$ has rank $N$
for every $x\in s$, then $\sum_{x\in s}F_x$ has rank $\card s\,N$.
\item\label{F:uptorank-calculus-e} Let $\sigma\in\Fix(S)$. If $u$ is $S$-symmetric up to rank $N$ on $I$, then
$u\circ\sigma$ is $S$-symmetric up to rank $N$ on $\sigma(I)$, and on $I$ if $\sigma(I)=I$.
\end{enumerate}
% Lean: IsSymmetricUpToRank.of_symmetric, IsSymmetricUpToRank.of_decompOn, IsSymmetricUpToRank.mono, IsSymmetricUpToRank.congr, IsSymmetricUpToRank.add, IsSymmetricUpToRank.const_mul, IsSymmetricUpToRank.neg, IsSymmetricUpToRank.sub, IsSymmetricUpToRank.zero, IsSymmetricUpToRank.sum, IsSymmetricUpToRank.perm, IsSymmetricUpToRank.perm_of_map (B0117/SymmetricUpToRank.lean), IsPartiallySymmetricUpToRank.of_symmetric, IsPartiallySymmetricUpToRank.of_decompOn, IsPartiallySymmetricUpToRank.mono, IsPartiallySymmetricUpToRank.congr, IsPartiallySymmetricUpToRank.add, IsPartiallySymmetricUpToRank.const_mul, IsPartiallySymmetricUpToRank.neg, IsPartiallySymmetricUpToRank.sub, IsPartiallySymmetricUpToRank.zero, IsPartiallySymmetricUpToRank.sum, IsPartiallySymmetricUpToRank.perm, IsPartiallySymmetricUpToRank.perm_of_map (B0117/PartialSliceBasis.lean)

With $s_u$ a function as in \cref{def:uptorank} for $u$, one takes $s_u=u$ in \ref{F:uptorank-calculus-a}, $0$ in
\ref{F:uptorank-calculus-b}, $s_u$ in \ref{F:uptorank-calculus-c}, $s_u+s_v$, $cs_u$ and $0$ in
\ref{F:uptorank-calculus-d}, with \ref{F:forms-facts-e} and \ref{F:decomp-closure-a} to \ref{F:decomp-closure-f}, and $s_u\circ\sigma$ in
\ref{F:uptorank-calculus-e}: it is multilinear on $\sigma(I)$ by
\cref{lem:rank-transport}\ref{lem:rank-transport:mult-products-c}, symmetric on $\sigma(I\cap S)=\sigma(I)\cap S$ by
\ref{F:forms-facts-d} and \ref{F:perm-facts-c}, and $\rk_{\sigma(I)}((u-s_u)\circ\sigma)\le N$ by
\ref{F:decomp-closure-g}.

\subsection{Upper sets and transports}\label{sec:tools-upper}

For $s,p\in\N$, a function $F\colon V^s\to K$ is \emph{symmetric in its positions at least $p$} if it is symmetric on
$\{j\in\nset s:p\le j\}$.

\begin{lemma}\label{lem:upper-sets}
Let $S,B,B'\subseteq\nset d$ and $s,p\in\N$. In (a) to (f), $S$ is an upper set.
\begin{enumerate}[label=(\alph*)]
\item If $\card B=s$ and $j\in\nset s$, then $\enum B(j)\notin S$ if and only if $j<\card{B\setminus S}$; and
$\enum B(j)=\enum{B\setminus S}(j)$ for $j<\card{B\setminus S}$.
\item If $\card B=s$ and $\sigma\in\Fix(S)$, there is $\tau\in\Sym(\nset s)$ with $\tau(j)=j$ for $j<\card{B\setminus S}$ and
$\enum{\sigma(B)}(j)=\sigma(\enum B(\tau(j)))$ for every $j\in\nset s$.
\item Let $\sigma\in\Fix(S)$ and $h\in V^d$. If $F\colon V^s\to K$ is symmetric in its positions at least
$\card{B\setminus S}$, then $\blk F{\sigma(B)}(h)=\blk FB(h\circ\sigma)$. If $F$ is symmetric in its positions at least
$p$, then $\blkS SpF{\sigma(B)}(h)=\blkS SpFB(h\circ\sigma)$.
\item If $\card B=s$ and $f\colon V^d\to K$ is symmetric on $B\cap S$, then $\trf{\enum B}f$ is symmetric in its positions
at least $\card{B\setminus S}$.
\item If $f\colon V^d\to K$ is symmetric on $B\cap S$ and $\sigma\in\Fix(S)$, then $\trl s{\sigma(B)}(f\circ\sigma)=\trl sB(f)$
and $\trlS Ss p{\sigma(B)}(f\circ\sigma)=\trlS SspB(f)$.
\item If $A\subseteq\nset d$ and $\card A\ge1$, there is $e\in\Sym(\nset d)$ such that $e(A)$ is an upper set.
\end{enumerate}
For arbitrary $S\subseteq\nset d$ the following hold.
\begin{enumerate}[label=(\alph*),resume]
\item If $F\colon V^s\to K$ is multilinear on $\nset s$, then $\blkS SpFB$ is multilinear on $B$.
\item Let $e\colon\nset s\to\nset d$ be injective, $C\subseteq\nset d$, $f\colon V^d\to K$ symmetric on $C$, and
$\tau\in\Sym(\nset s)$ with $\tau(j)=j$ whenever $e(j)\notin C$. Then $\trf ef(z\circ\tau)=\trf ef(z)$ for every
$z\in V^s$. For every injective $e$, $\tau\in\Sym(\nset s)$, $f$ and $z$,
$\trf{e\circ\tau}f(z)=\trf ef(z\circ\tau^{-1})$.
\item For $f\colon V^d\to K$, $\trlS SspB(f)=\trl sB(f)$ if $\card{B\setminus S}=p$ and $\trlS SspB(f)=0$ otherwise.
\item Let $W\subseteq V$, $M\in\N$ and $u\colon V^d\to K$ multilinear on $B'$ with $\Dec_W(B',u,M)$. If $\card B=s$, then
$\Dec_W\bigl(B,\blk{\trlS Ssp{B'}(u)}B,M\bigr)$.
\end{enumerate}
\end{lemma}
% Lean: orderEmbOfFin_notMem_iff, orderEmbOfFin_eq_of_lt, exists_perm_orderEmbOfFin_map, blockEval_map_perm_of_fix (B0117/OrderEmbOfFin.lean), blockEvalSdiff_isMultilinearOn, blockEvalSdiff_map_perm (B0117/PartialLabelling.lean), transport_comp_perm_eq, transport_comp_perm_eq', transport_orderEmbOfFin_isSymmetricOn, transportLinear_perm_of_fix, transportLinearSdiff_of_eq, transportLinearSdiff_of_ne, transportLinearSdiff_perm, decompOn_blockEval_transportSdiff (B0117/PartialTransport.lean), exists_upper_set_perm (B0117/ProperStep.lean)

\begin{proof}
(a) Let $Q$ be the set of $j\in\nset s$ with $\enum B(j)\notin S$. As $\enum B$ is increasing and $S$ is an upper set,
$j\le j'\in Q$ implies $j\in Q$; and $\enum B$ maps $Q$ bijectively onto $B\setminus S$. So $Q$ is an initial segment of
$\nset s$ with $\card{B\setminus S}$ elements, which is the first claim. By it, $j\mapsto\enum B(j)$ for
$j<\card{B\setminus S}$ is an increasing map onto $B\setminus S$, so it is $\enum{B\setminus S}$.

(b) The injections $\enum{\sigma(B)}$ and $\sigma\circ\enum B$ have the same image $\sigma(B)$, so
$\enum{\sigma(B)}=\sigma\circ\enum B\circ\tau$ for some $\tau\in\Sym(\nset s)$. Let $j<\card{B\setminus S}$. Since
$\sigma(B)\setminus S=B\setminus S$ (\ref{F:perm-facts-c}), (a) gives
$\enum{\sigma(B)}(j)=\enum{B\setminus S}(j)=\enum B(j)$, and $\enum B(j)\notin S$, so $\sigma(\enum B(j))=\enum B(j)$. Hence
$\sigma(\enum B(\tau(j)))=\sigma(\enum B(j))$, and $\tau(j)=j$ by injectivity.

(c) If $\card B\ne s$, both sides of the first identity are $0$. Otherwise, by (b),
$\rst h{\sigma(B)}=\rst{(h\circ\sigma)}B\circ\tau$ with $\tau$ fixing every position below $\card{B\setminus S}$, and the symmetry
of $F$ gives the claim. For the second, $\card{\sigma(B)\setminus S}=\card{B\setminus S}$; if this is $p$, apply the first,
otherwise both sides are $0$.

(h) Let $\sigma\in\Sym(\nset d)$ be $e\tau e^{-1}$ on the image of $e$ and the identity outside it. If $i\notin C$, then
$\sigma(i)=i$: for $i=e(j)$ we have $\tau(j)=j$. With $\bar z$ as in \cref{def:transport},
$\overline{z\circ\tau}=\bar z\circ\sigma$, so $\trf ef(z\circ\tau)=f(\bar z\circ\sigma)=f(\bar z)$. For the second statement,
the point $\bar z$ formed along $e\circ\tau$ has the entry $z_j=(z\circ\tau^{-1})_{\tau(j)}$ at $e(\tau(j))$, so it is the
point formed from $z\circ\tau^{-1}$ along $e$.

(d) Let $\tau\in\Sym(\nset s)$ fix every $j\in\nset s$ outside $\{j:\card{B\setminus S}\le j\}$, that is, every $j<\card{B\setminus S}$. If
$\enum B(j)\notin B\cap S$, then $\enum B(j)\notin S$ and $j<\card{B\setminus S}$ by (a), so $\tau(j)=j$; apply (h) with
$C=B\cap S$.

(e) If $\card B\ne s$, both sides of the first identity are $0$. Otherwise write $\enum{\sigma(B)}=\sigma\circ\enum B\circ\tau$ by
(b). Then $\trl s{\sigma(B)}(f\circ\sigma)(z)=f(\bar z\circ\sigma)$ with $\bar z$ formed along $\enum{\sigma(B)}$, and
$\bar z\circ\sigma$ is the point formed from $z$ along $\enum B\circ\tau$. By (h), the value is
$\trf{\enum B}f(z\circ\tau^{-1})$, and $\tau^{-1}$ fixes every $j<\card{B\setminus S}$, so the first part of (h), with $C=B\cap S$
and the argument of (d), gives $\trf{\enum B}f(z)$. The second identity follows by (i), since
$\card{\sigma(B)\setminus S}=\card{B\setminus S}$.

(f) Put $i_0=d-\card A$. The set $\{i_0,\dots,d-1\}$ is an upper set with $\card A$ elements, and
\ref{F:perm-extend} gives $e$ with $e(A)=\{i_0,\dots,d-1\}$.

(g) If $\card{B\setminus S}=p$, $\blkS SpFB=\blk FB$, which is multilinear on $B$, since it is $F$ composed with the
coordinates at $B$; otherwise it is $0$.

(i) This is \cref{def:transport}(c).

(j) If $\card{B'\setminus S}=p$, (i) and \cref{lem:rank-transport}\ref{lem:rank-transport:transport-facts-d} apply; otherwise the function
is $0$, and \ref{F:decomp-closure-c}, \ref{F:decomp-closure-a}, \ref{F:decomp-closure-b} apply.
\end{proof}

Finally, let $(e_x)_{x\in X}$ be a basis of $V$, with coordinate forms $e^*_x$. We use the standard extension fact:
\begin{enumerate}[resume*=facts]
\item\label{F:multilinear-extension} for $B\subseteq\nset d$ and $c\colon X^B\to K$ there is a multilinear map
$\mu\colon V^B\to K$ with $\mu\bigl((e_{v(i)})_{i\in B}\bigr)=c(v)$ for every $v\colon B\to X$, and the function
$h\mapsto\mu(\res hB)$ on $V^d$ is multilinear on $B$; and if $f,g\colon V^d\to K$ are multilinear on $\nset d$ and
$f\bigl((e_{u(i)})_i\bigr)=g\bigl((e_{u(i)})_i\bigr)$ for every $u\colon\nset d\to X$, then $f=g$.
\end{enumerate}
% Lean: multilinearExtension, multilinearExtension_basis, multilinearExtension_isMultilinearOn, eq_of_basis (B0117/MultilinearExtension.lean)

Put $\mu(z)=\sum_{v\colon B\to X}c(v)\prod_{i\in B}e^*_{v(i)}(z_i)$; for each $z$ only finitely many summands are
nonzero, since every $z_i$ has finitely many nonzero coordinates. Then $\mu$ is multilinear, and at
$z=(e_{u(i)})_i$ the product is $1$ for $v=u$ and $0$ otherwise. The composite $h\mapsto\mu(\res hB)$ depends only
on the entries in $B$, and changing entry $i\in B$ changes the corresponding entry of the argument of $\mu$. This
proves multilinearity on $B$. For the last statement, $f$ and $g$ are $d$-linear forms by \ref{F:forms-facts-c},
and expanding each argument in the basis shows that a $d$-linear form is determined by its values at the tuples
$(e_{u(i)})_i$.

%% file: sections/cocycles.tex
The reductions of \cref{sec:reduction} work with the differences $\alpha-\alpha\circ\swap ab$ of a form
$\alpha$ that is invariant under the permutations fixing $a$ (resp.\ fixing $a$ and the variables outside a
set $S$). For distinct $a,b,c$, with all three in $S$ in the partial case, such a difference is a cocycle form in
the sense of \cref{def:cocycle-form}. This section collects
the calculus of cocycle forms and three sources of them: coboundaries (\cref{lem:coboundary-cocycle}),
two-block sums in characteristic $2$ (\cref{lem:twoblock-cocycle}), which become the obstruction of
\cref{thm:twoblock}, and labelled sums whose coefficients satisfy the cocycle identities
(\cref{lem:labelled-cocycle}). Throughout, $\rho=\swap ac\swap ab$ as in \cref{def:cocycle-form}.

\begin{definition}\label{def:cocycle-form}
Let $a,b,c\in\nset d$, $S\subseteq\nset d$ and $T\colon V^d\to K$, and put $\rho=\swap ac\swap ab$.
\begin{enumerate}[label=(\alph*)]
\item $T$ is a \emph{cocycle form for $(a,b,c)$} if
\begin{enumerate}[label=(C\arabic*)]
\item $T\circ u=T$ for every $u\in\Sym(\nset d)$ with $u(a)=a$ and $u(b)=b$;
\item $T+T\circ\swap ab=0$;
\item $T+T\circ\rho=T\circ\swap bc$.
\end{enumerate}
\item $T$ is a \emph{partial cocycle form for $(S,a,b,c)$} if (C1) holds for every $u\in\Fix(S,a,b)$ and (C2)
and (C3) hold.
\end{enumerate}
\end{definition}
% Lean: IsCocycleForm (B0117/Cocycle.lean), IsPartialCocycleForm (B0117/PartialCocycle.lean)

\subsection{The calculus of cocycle forms}\label{sec:cocycles-calculus}

\begin{lemma}\label{lem:cocycle-calculus}
Let $a,b,c\in\nset d$, $S\subseteq\nset d$ and $T,T'\colon V^d\to K$.
\begin{enumerate}[label=(\alph*)]
\item For $h\in V^d$, $v,g\in\Sym(\nset d)$ and $x\in\nset d$, $(h\circ v)\circ g=(h\circ g)\circ(g^{-1}vg)$ and
$g(g^{-1}(x))=x=g^{-1}(g(x))$.
\item Let $T$ be a cocycle form for $(a,b,c)$ and $g,g'\in\Sym(\nset d)$ with $g(a)=g'(a)$ and $g(b)=g'(b)$. Then
$T(h\circ g')=T(h\circ g)$ for every $h$. The same holds if $T$ is a partial cocycle form for $(S,a,b,c)$ and
$g,g'\in\Fix(S)$.
\item Let $a,b,c$ be distinct, $T$ a cocycle form for $(a,b,c)$ and $g_1,g_2,g_3\in\Sym(\nset d)$ with
$g_1(a)=g_3(a)$, $g_1(b)=g_2(a)$, $g_2(b)=g_3(b)$ and $g_2(b)\ne g_1(a)$. Then
$T(h\circ g_1)+T(h\circ g_2)=T(h\circ g_3)$ for every $h$. The same holds if $T$ is a partial cocycle form for
$(S,a,b,c)$, $a,b,c\in S$ and $g_1,g_2,g_3\in\Fix(S)$.
\item Let $T$ be a cocycle form for $(a,b,c)$ and $g_1,g_2\in\Sym(\nset d)$ with $g_1(a)=g_2(b)$ and
$g_1(b)=g_2(a)$. Then $T(h\circ g_1)+T(h\circ g_2)=0$ for every $h$. The same holds if $T$ is a partial cocycle
form for $(S,a,b,c)$, $a,b\in S$ and $g_1,g_2\in\Fix(S)$.
\item If $T$ and $T'$ are cocycle forms for $(a,b,c)$ and $r\in K$, then $T+T'$, $rT$ and $T-T'$ are cocycle forms
for $(a,b,c)$, and so is the zero function; if $s$ is a finite set and $F_x$ is a cocycle form for $(a,b,c)$ for
every $x\in s$, so is $\sum_{x\in s}F_x$. If $T$ and $T'$ are partial cocycle forms for $(S,a,b,c)$ and $r\in K$, then
$T+T'$, $rT$ and $T-T'$ are partial cocycle forms for $(S,a,b,c)$, and so is the zero function.
\end{enumerate}
\end{lemma}
% Lean: comp_conj, perm_apply_inv, perm_inv_apply, IsCocycleForm.comp_eq, IsCocycleForm.comp_add_comp, IsCocycleForm.comp_add_comp_swap, IsCocycleForm.add, IsCocycleForm.const_mul, IsCocycleForm.sub, IsCocycleForm.zero, IsCocycleForm.sum (B0117/Cocycle.lean), IsPartialCocycleForm.comp_eq, IsPartialCocycleForm.comp_add_comp, IsPartialCocycleForm.comp_add_comp_swap, IsPartialCocycleForm.add, IsPartialCocycleForm.const_mul, IsPartialCocycleForm.sub, IsPartialCocycleForm.zero (B0117/PartialCocycle.lean)

\begin{proof}
We write the proofs for the partial versions; the full versions are the same without the membership
conditions, which are only used to keep all permutations in $\Fix(S)$ (\ref{F:perm-facts-a}, \ref{F:perm-facts-b}).

(a) By \ref{F:perm-facts-g}, $(h\circ g)\circ(g^{-1}vg)=h\circ(gg^{-1}vg)=(h\circ v)\circ g$; the other two
identities are $gg^{-1}=1=g^{-1}g$.

(b) By \ref{F:perm-facts-g}, $h\circ g'=(h\circ g)\circ(g^{-1}g')$. The permutation $g^{-1}g'$ lies in $\Fix(S)$
and fixes $a$ and $b$, so (C1) at the point $h\circ g$ gives $T(h\circ g')=T(h\circ g)$.

(c) The points $g_1(a)$, $g_1(b)$, $g_2(b)$ are distinct: $g_1(a)\ne g_1(b)$ as $a\ne b$, $g_1(b)=g_2(a)\ne g_2(b)$, and
$g_2(b)\ne g_1(a)$ by hypothesis. They lie in $S$ by \ref{F:perm-facts-b}. By \ref{F:perm-extend} there is
$g\in\Fix(S)$ with $g(a)=g_1(a)$, $g(b)=g_1(b)$ and $g(c)=g_2(b)$. Condition (C3) at the point $h\circ g$ reads,
by \ref{F:perm-facts-g},
\[
T(h\circ g)+T(h\circ g\rho)=T(h\circ g\swap bc).
\]
Since $a,b,c$ are distinct, $\rho(a)=b$ and $\rho(b)=c$, so $g\rho(a)=g_1(b)=g_2(a)$ and $g\rho(b)=g_2(b)$; and
$\swap bc(a)=a$, so $g\swap bc(a)=g_1(a)=g_3(a)$ and $g\swap bc(b)=g(c)=g_2(b)=g_3(b)$. The permutations $g$, $g\rho$ and
$g\swap bc$ lie in $\Fix(S)$, as $a,b,c\in S$. By (b) the three terms are $T(h\circ g_1)$, $T(h\circ g_2)$ and
$T(h\circ g_3)$.

(d) Condition (C2) at $h\circ g_1$ gives $T(h\circ g_1)+T(h\circ g_1\swap ab)=0$. The permutation $g_1\swap ab$ lies in
$\Fix(S)$ and agrees with $g_2$ at $a$ and $b$, so $T(h\circ g_1\swap ab)=T(h\circ g_2)$ by (b).

(e) Conditions (C1) to (C3) are linear in $T$. Finite sums follow by induction on $\card s$ from the zero function
and sums.
\end{proof}

\subsection{Sources of cocycle forms}\label{sec:cocycles-sources}

\begin{lemma}\label{lem:coboundary-cocycle}
Let $a,b,c\in\nset d$ be distinct and $B\colon V^d\to K$, and put $T(h)=B(h)-B(h\circ\swap ab)$.
\begin{enumerate}[label=(\alph*)]
\item If $B\circ u=B$ for every $u\in\Sym(\nset d)$ with $u(a)=a$, then $T$ is a cocycle form for $(a,b,c)$.
\item Let $S\subseteq\nset d$ with $a,b,c\in S$. If $B\circ u=B$ for every $u\in\Fix(S,a)$, then $T$ is a partial
cocycle form for $(S,a,b,c)$.
\end{enumerate}
\end{lemma}
% Lean: isCocycleForm_of_invariant (B0117/Cocycle.lean), isPartialCocycleForm_of_invariant (B0117/PartialCocycle.lean)

\begin{proof}
We prove (b); (a) is the same without the membership conditions. If $g,g'\in\Fix(S)$ and $g(a)=g'(a)$, then
$B(h\circ g')=B(h\circ g)$ for every $h$, since $h\circ g'=(h\circ g)\circ(g^{-1}g')$ with $g^{-1}g'\in\Fix(S,a)$. All
permutations below are products of $\swap ab$, $\swap ac$, $\swap bc$ and an element of $\Fix(S)$, hence lie in
$\Fix(S)$.

(C1) Let $u\in\Fix(S,a,b)$. Then $B(h\circ u)=B(h)$, comparing $u$ with $1$ at $a$; and
$B((h\circ u)\circ\swap ab)=B(h\circ u\swap ab)=B(h\circ\swap ab)$, since $u\swap ab(a)=u(b)=b=\swap ab(a)$. Hence
$T(h\circ u)=T(h)$.

(C2) $T(h)+T(h\circ\swap ab)=B(h)-B(h\circ\swap ab)+B(h\circ\swap ab)-B(h\circ\swap ab\swap ab)=0$, as
$\swap ab\swap ab=1$.

(C3) We have $T(h)+T(h\circ\rho)=B(h)-B(h\circ\swap ab)+B(h\circ\rho)-B(h\circ\rho\swap ab)$ and
$T(h\circ\swap bc)=B(h\circ\swap bc)-B(h\circ\swap bc\swap ab)$. Since $\rho(a)=b=\swap ab(a)$, the second and third
terms cancel. Since $\rho\swap ab(a)=\rho(b)=c=\swap bc\swap ab(a)$, $B(h\circ\rho\swap ab)=B(h\circ\swap bc\swap ab)$. Since
$\swap bc(a)=a$, $B(h\circ\swap bc)=B(h)$. Hence both sides equal $B(h)-B(h\circ\swap bc\swap ab)$.
\end{proof}

\begin{lemma}\label{lem:twoblock-cocycle}
Let $m\in\N$, $\sigma$ an $(m+1)$-linear form on $V$, $i,j\in\nset{2m+2}$ and $h\in V^{2m+2}$.
\begin{enumerate}[label=(\alph*)]
\item If $J\subseteq\nset{2m+2}$ and $\card J=m+1$, then $\card{\cmpl J}=m+1$. For every $d$, $J\subseteq\nset d$ and
$\pi\in\Sym(\nset d)$, $\pi(\cmpl J)=\cmpl{\pi(J)}$.
\item $\TB_\sigma(i,i)(h)=0$ and $\TB_\sigma(i,j)(h)=\TB_\sigma(j,i)(h)$.
\item If $\sigma$ is symmetric, then $\TB_\sigma(i,j)(h\circ\pi)=\TB_\sigma(\pi(i),\pi(j))(h)$ for every
$\pi\in\Sym(\nset{2m+2})$.
\item If $K$ has characteristic $2$, $\sigma$ is symmetric and $a,b,c\in\nset{2m+2}$ are distinct, then
$\TB_\sigma(a,b)$ is a cocycle form for $(a,b,c)$.
\end{enumerate}
\end{lemma}
% Lean: twoBlockSum_comm_field (P0038/TwoBlock.lean), isCocycleForm_twoBlockSum (B0117/Cocycle.lean), map_compl_perm, twoBlockSum_comp_perm, twoBlockSum_self, card_compl_half, blockVal_eq_blockEval (B0117/TwoBlockSum.lean)

\begin{proof}
For $J\subseteq\nset{2m+2}$ write $f(J)=\blk\sigma J(h)\,\blk\sigma{\cmpl J}(h)$; then $f(\cmpl J)=f(J)$, and
$\TB_\sigma(i,j)(h)=\sum_Jf(J)$ over the $(m+1)$-sets $J$ with $i\in J$ and $j\notin J$ (\cref{def:twoblock}).

(a) $\card{\cmpl J}=2m+2-(m+1)$; and $x\in\pi(\cmpl J)$ exactly if $\pi^{-1}(x)\notin J$, that is, $x\notin\pi(J)$.

(b) No set contains $i$ and omits $i$, so the first sum is empty. For the second, $J\mapsto\cmpl J$ is a bijection
from the $(m+1)$-sets with $i\in J$, $j\notin J$ onto those with $j\in J$, $i\notin J$, by (a), and $f(\cmpl J)=f(J)$.

(c) The map $J\mapsto\pi(J)$ is a bijection from the $(m+1)$-sets $J$ with $i\in J$, $j\notin J$ onto the $(m+1)$-sets with
$\pi(i)\in J$, $\pi(j)\notin J$. By \cref{lem:rank-transport}\ref{lem:rank-transport:transport-facts-b}, applied to the symmetric function $\sigma$, and by (a),
$\blk\sigma{\pi(J)}(h)=\blk\sigma J(h\circ\pi)$ and $\blk\sigma{\cmpl{\pi(J)}}(h)=\blk\sigma{\pi(\cmpl J)}(h)=
\blk\sigma{\cmpl J}(h\circ\pi)$. Summing gives the identity.

(d) For an unordered bipartition $\beta=\{J,\cmpl J\}$ of $\nset{2m+2}$ into two sets of size $m+1$ put
$f(\beta)=f(J)$, which is well defined since $f(\cmpl J)=f(J)$. Exactly one of $J$ and $\cmpl J$ contains $i$, so
$\TB_\sigma(i,j)(h)$ is the sum of $f(\beta)$ over the bipartitions $\beta$ that separate $i$ and $j$. For (C1), if
$u(a)=a$ and $u(b)=b$, then (c) gives $\TB_\sigma(a,b)(h\circ u)=\TB_\sigma(a,b)(h)$. For (C2), (c) and (b) give
$\TB_\sigma(a,b)(h\circ\swap ab)=\TB_\sigma(b,a)(h)=\TB_\sigma(a,b)(h)$, and $x+x=0$ in characteristic $2$. As $a,b,c$
are distinct, $\rho(a)=b$, $\rho(b)=c$, $\swap bc(a)=a$ and $\swap bc(b)=c$, so by (c) condition (C3) reads
$\TB_\sigma(a,b)(h)+\TB_\sigma(b,c)(h)=\TB_\sigma(a,c)(h)$. In characteristic $2$ the difference of its two sides is
the sum over all $\beta$ of $f(\beta)$ times the number of the pairs $\{a,b\}$, $\{b,c\}$, $\{a,c\}$ that $\beta$
separates, and this number is $0$ if $a,b,c$ lie in one member of $\beta$ and $2$ otherwise; so the difference is $0$.
\end{proof}

\begin{lemma}\label{lem:labelled-cocycle}
Let $S\subseteq\nset d$ be an upper set, $a,b,c\in S$, $\Lambda$ a finite set, $g\colon\Lambda\to\Forms$ and
$\pi\colon\Lambda\to\N$ with $F_{g(x)}$ symmetric in its positions at least $\pi(x)$ (\cref{sec:tools-upper}) for every $x\in\Lambda$, and let $E$
assign an element of $K$ to every labelling of $\nset d$ with labels in $\Lambda$, such that
\begin{enumerate}[label=(\roman*)]
\item $E(\act uL)=E(L)$ for every $u\in\Fix(S,a,b)$ and every $L$;
\item $E(L)+E(\act{\swap ab}L)=0$ for every $L$;
\item $E(L)+E(\act{\rho^{-1}}L)=E(\act{\swap bc}L)$ for every $L$.
\end{enumerate}
Then $h\mapsto\sum_LE(L)\labS Sg\pi L(h)$, the sum over all labellings $L$ of $\nset d$ with labels in $\Lambda$, is a
partial cocycle form for $(S,a,b,c)$.
\end{lemma}
% Lean: isPartialCocycleForm_sum_labelEvalSdiff (B0117/TwoBlockPrimitive.lean)

\begin{proof}
Write $\Sigma(h)=\sum_LE(L)\labS Sg\pi L(h)$. By \cref{lem:labelled-sums}(d2), for every $v\in\Fix(S)$,
$\Sigma(h\circ v)=\sum_LE(\act{v^{-1}}L)\labS Sg\pi L(h)$. (C1) For $u\in\Fix(S,a,b)$ we have $u^{-1}\in\Fix(S,a,b)$, so
$E(\act{u^{-1}}L)=E(L)$ by (i) and $\Sigma(h\circ u)=\Sigma(h)$. (C2) With $v=\swap ab=\swap ab^{-1}$, which lies in
$\Fix(S)$ as $a,b\in S$, $\Sigma(h)+\Sigma(h\circ\swap ab)=\sum_L\bigl(E(L)+E(\act{\swap ab}L)\bigr)\labS Sg\pi L(h)=0$ by
(ii). (C3) With $v=\rho$ and $v=\swap bc$, both in $\Fix(S)$,
$\Sigma(h)+\Sigma(h\circ\rho)=\sum_L\bigl(E(L)+E(\act{\rho^{-1}}L)\bigr)\labS Sg\pi L(h)
=\sum_LE(\act{\swap bc}L)\labS Sg\pi L(h)=\Sigma(h\circ\swap bc)$ by (iii).
\end{proof}

%% file: sections/slices.tex
% Symmetric blocks from slice properties
This section shows how a slice property (\cref{def:slice-property}) on a set $I$ is turned into an
expansion whose factors on the block $I$ are symmetric, first for one set (\cref{prop:one-block}) and then
for a family of sets of the same size and for all levels at once (\cref{prop:all-levels}). The slice
properties are supplied by the orbit correction of \cref{sec:orbit}, and the two results are combined in
\cref{sec:inner}. Each proposition has a partial version for a set $S\subseteq\nset d$ of active variables and
a full version, its case $S=\nset d$; the partial version also records where the blocks of the new expansion
come from. The two propositions extend the arguments of \cite[Propositions~4.6 and~4.7]{Li2026Symmetric} to a
set $S$ of active variables.

For a term $t=(P,f,c)$ and $c'\in K$ we write $t\langle c'\rangle$ for the term $(P,f,c')$, and for
$I\subseteq\nset d$, a function $g\colon V^d\to K$ and $c'\in K$ we write $\langle I;g;c'\rangle$ for the term
with the single block $I$, factor $g$ on it and coefficient $c'$. A term valid on a set $J$ is multilinear on
$J$, since its value is a constant times a product, over a partition of $J$, of functions multilinear on the
parts (\cref{lem:rank-transport}\ref{lem:rank-transport:mult-products-a}).

\begin{proposition}\label{prop:one-block}
Let $S\subseteq\nset d$, $W\subseteq V$, $T\colon V^d\to K$, $N,w\in\N$, let $I\subseteq\nset d$ be
nonempty and let $(t_a)_{a\in\iota}$ be an expansion of $T$ on $W$ of weight at most $w$.
\begin{enumerate}[label=(\alph*)]
\item Suppose that $T$ has the slice property on $I$ over $W$ with constant $N$ and that $t$ is symmetric
at every $J$ with $I\subsetneq J$. Then there is an expansion $(t'_k)_{k\in\kappa}$ of $T$ on $W$ of weight at
most $w$ with $\card\kappa+1+N\le(\card\iota+1+N)^3$ such that $t'$ is symmetric at $I$, and $t'$ is
symmetric at every $J$ with $\card J\ge\card I$, $J\ne I$, at which $t$ is symmetric.
\item Suppose that $T$ has the $S$-slice property on $I$ over $W$ with constant $N$ and that $t$ is
$S$-symmetric at every $J$ with $I\subsetneq J$. Then there is an expansion $(t'_k)_{k\in\kappa}$ of $T$ on
$W$ of weight at most $w$ with $\card\kappa+1+N\le(\card\iota+1+N)^3$ such that $t'$ is $S$-symmetric at
$I$; $t'$ is $S$-symmetric at every $J$ with $\card J\ge\card I$, $J\ne I$, at which $t$ is $S$-symmetric;
and for every $k\in\kappa$ every block of $t'_k$ is contained in $I$ or is a block of $t_{k'}$ for some
$k'\in\iota$.
\end{enumerate}
\end{proposition}
% Lean: symmetrise_block_slice, card_bound_cube (B0117/SliceSymmetrisation.lean), symmetrise_block_partial, Term.subset_or_mem_of_mem_replace (B0117/PartialSliceSymmetrisation.lean)

\begin{proof}
We prove (b). Part (a) is the case $S=\nset d$ of (b): for $S=\nset d$ the $S$-slice property is the slice
property, $S$-symmetry at $J$ is symmetry at $J$ (\cref{def:slice-property}), and (a) omits the last clause of (b).

Write $t_a=(P_a,f^a,c_a)$ and $n=\card\iota$. Split $\iota$ into the sets
\[
G=\{a: I\in P_a\},\quad
\Sigma_1=\{a: I\notin P_a,\ I\subseteq J\text{ for some }J\in P_a\},\quad
\Sigma_2=\{a: I\not\subseteq J\text{ for every }J\in P_a\},
\]
and put $R=\iota\setminus G=\Sigma_1\cup\Sigma_2$ (a disjoint union). For $a\in G$ put $A_a=f^a_I$. Since
$t_a$ is valid on $\nset d$, \ref{F:surgery-d} gives
\begin{equation}\label{eq:slices-cofactor}
t_a(\pw Ixy)=\cof_I t_a(y)\,A_a(x)\qquad(a\in G,\ x,y\in V^d),
\end{equation}
in particular $t_a(x)=\cof_I t_a(x)A_a(x)$.

\emph{Span representatives.} For $y\in W^d$ let $u(y)=\sum_{a\in G}\cof_I t_a(y)\,A_a$, a vector of the
$K$-space of functions $V^d\to K$ lying in the span of the $A_a$, $a\in G$. By \cref{lem:span-reps} there are
$q\le\card G$, points $y_0,\dots,y_{q-1}\in W^d$ and linear functionals $\varphi_0,\dots,\varphi_{q-1}$ on that
space with $u(y')=\sum_{l<q}\varphi_l(u(y'))\,u(y_l)$ for every $y'\in W^d$.

\emph{The slice approximants.} For each $l<q$ the $S$-slice property at $y_l\in W^d$ gives $s_l$, multilinear on $I$
and symmetric on $I\cap S$, and terms $r_{l,b}$, $b\in\kappa_l$, with $\card{\kappa_l}\le N$, each valid on $I$ with
at least two blocks, such that $T(\pw Ix{y_l})-s_l(x)=\sum_{b\in\kappa_l}r_{l,b}(x)$ for $x\in W^d$. Put
\[
\sigma_l(x)=s_l(x)-\sum_{a\in\Sigma_1}t_a(\pw Ix{y_l}).
\]
By \ref{F:surgery-a}, $x\mapsto t_a(\pw Ix{y_l})$ is the value of the slice $\slc_{I,y_l}(t_a)$, a term valid on $I$,
so $\sigma_l$ is multilinear on $I$. Let $a\in\Sigma_1$ and choose $J\in P_a$ with $I\subseteq J$; then $J\ne I$, so
$I\subsetneq J$ and $f^a_J$ is symmetric on $J\cap S$ by hypothesis. By \ref{F:surgery-e},
$t_a(\pw Ixy)=\bigl(c_a\prod_{B\in P_a\setminus\{J\}}f^a_B(y)\bigr)f^a_J(\pw Ixy)$, and by
\cref{lem:rank-transport}\ref{lem:rank-transport:mult-products-d} the slice $x\mapsto f^a_J(\pw Ixy)$ is symmetric on
$(J\cap S)\cap I=I\cap S$. Hence $\sigma_l$ is symmetric on $I\cap S$.

\emph{The main identity.} Let $x\in W^d$. Then $\pw Ix{y_l}\in W^d$, so $T(\pw Ix{y_l})$ is the sum of the
$t_a(\pw Ix{y_l})$ over $G$, $\Sigma_1$ and $\Sigma_2$; by \eqref{eq:slices-cofactor} the sum over $G$ is
$u(y_l)(x)$, and therefore
\begin{equation}\label{eq:slices-slice}
u(y_l)(x)=\sigma_l(x)+\sum_{b\in\kappa_l}r_{l,b}(x)-\sum_{\rho\in\Sigma_2}t_\rho(\pw Ix{y_l}).
\end{equation}
Since $\sum_{a\in G}t_a(x)=u(x)(x)=\sum_l\varphi_l(u(x))\,u(y_l)(x)$ and
$\varphi_l(u(x))=\sum_{a\in G}\cof_I t_a(x)\varphi_l(A_a)$, \eqref{eq:slices-slice} gives
\begin{equation}\label{eq:slices-sum}
\sum_{a\in G}t_a(x)=\sum_{l<q}\sum_{a\in G}\cof_I t_a(x)\,\varphi_l(A_a)
\Bigl(\sigma_l(x)+\sum_{b\in\kappa_l}r_{l,b}(x)-\sum_{\rho\in\Sigma_2}t_\rho(\pw Ix{y_l})\Bigr).
\end{equation}

\emph{The new expansion.} Let $\kappa$ be the disjoint union of $R$, $\nset q\times G$,
$\nset q\times G\times\Sigma_2$ and $\{(l,a,b):l<q,\ a\in G,\ b\in\kappa_l\}$, and define
\begin{align*}
t'_a&=t_a&&(a\in R),\\
t'_{l,a}&=\repl{t_a}I{\langle I;\sigma_l;\varphi_l(A_a)\rangle}&&(l<q,\ a\in G),\\
t'_{l,a,\rho}&=\repl{t_a}I{\slc_{I,y_l}(t_\rho)\langle-\varphi_l(A_a)\,c_{\slc_{I,y_l}(t_\rho)}\rangle}
&&(l<q,\ a\in G,\ \rho\in\Sigma_2),\\
t'_{l,a,b}&=\repl{t_a}I{r_{l,b}\langle\varphi_l(A_a)\,c_{r_{l,b}}\rangle}&&(l<q,\ a\in G,\ b\in\kappa_l).
\end{align*}
The inserted terms are valid on $I$: the single-block term because $I\ne\emptyset$ and $\sigma_l$ is
multilinear on $I$, the slice by \ref{F:surgery-a}, and $r_{l,b}$ by construction; changing the coefficient
keeps validity. For a term $r$ valid on $I$ and $a\in G$, \ref{F:surgery-b} gives
$\repl{t_a}Ir(x)=\cof_I t_a(x)\,r(x)$; hence for $x\in W^d$
\begin{gather*}
t'_{l,a}(x)=\cof_I t_a(x)\varphi_l(A_a)\sigma_l(x),\qquad
t'_{l,a,\rho}(x)=-\cof_I t_a(x)\varphi_l(A_a)\,t_\rho(\pw Ix{y_l}),\\
t'_{l,a,b}(x)=\cof_I t_a(x)\varphi_l(A_a)\,r_{l,b}(x),
\end{gather*}
where the middle identity uses $\slc_{I,y_l}(t_\rho)(x)=t_\rho(\pw Ix{y_l})$. By \eqref{eq:slices-sum} the sum of
the last three kinds is $\sum_{a\in G}t_a(x)$, so $\sum_{k\in\kappa}t'_k(x)=\sum_{a\in\iota}t_a(x)=T(x)$ for
$x\in W^d$.

Every $t'_k$ is valid on $\nset d$ (\ref{F:surgery-b}). A term $t'_{l,a}$ has the blocks $P_a$, because
the inserted term has the single block $I\in P_a$; so it has at least two blocks and weight at most $w$.
The slice $\slc_{I,y_l}(t_\rho)$ has at least two blocks, because $I\ne\emptyset$ and no block of $t_\rho$
contains $I$ (\ref{F:surgery-a}), and so has $r_{l,b}$. Replacing the block $I$ of $t_a$ by a term with at
least two blocks gives a term with at least two blocks and strictly smaller weight (\ref{F:surgery-b},
\ref{F:weight}); so $t'_{l,a,\rho}$ and $t'_{l,a,b}$ have weight less than $\wt P_a\le w$. Hence $t'$ is an
expansion of $T$ on $W$ of weight at most $w$.

\emph{The count.} We have $\card R\le n$, $q\card G\le n^2$, $q\card G\card{\Sigma_2}\le n^3$ and
$\sum_{l,a}\card{\kappa_l}\le q\card GN\le n^2N$. Since $(n+1+N)^3-(n+n^2+n^3+n^2N+1+N)$ is a polynomial in
$n$ and $N$ with nonnegative coefficients, $\card\kappa+1+N\le(\card\iota+1+N)^3$.

\emph{Symmetry and blocks.} No $t'_a$ with $a\in R$ has the block $I$. The factor of $t'_{l,a}$ on $I$ is
$\sigma_l$, which is symmetric on $I\cap S$. In $t'_{l,a,\rho}$ and $t'_{l,a,b}$ the block $I$ does not occur: the
blocks are those of $P_a\setminus\{I\}$ and those of a term valid on $I$ with at least two blocks, which are
proper subsets of $I$. So $t'$ is $S$-symmetric at $I$. Let $\card J\ge\card I$, $J\ne I$, and let $t$ be
$S$-symmetric at $J$. If $J$ is a block of $t'_a$, $a\in R$, there is nothing to show. If $J$ is a block of
$t'_{l,a}$, then $J\in P_a\setminus\{I\}$ and its factor is $f^a_J$, symmetric on $J\cap S$. If $J$ is a block of
$t'_{l,a,\rho}$ or $t'_{l,a,b}$, it cannot be a proper subset of $I$ since $\card J\ge\card I$; so
$J\in P_a\setminus\{I\}$ with factor $f^a_J$. Finally, the blocks of $t'_a$, $a\in R$, are blocks of $t_a$, and every
block of the replacement $\repl{t_a}Ir$ with $r$ valid on $I$ either belongs to $P(t_a)\setminus\{I\}$, or belongs to
$P(r)$ and is consequently contained in $I$. This gives the last clause of (b).
\end{proof}

The next proposition applies \cref{prop:one-block} to the sets of a family one after the other; the sets
$\emptyset$ and $\nset d$ need no work, since no term of an expansion has a block $\emptyset$ or, having at
least two blocks, the block $\nset d$ (\ref{F:vacuous-symmetry}).

\begin{proposition}\label{prop:all-levels}
Let $S\subseteq\nset d$, $W\subseteq V$, $T\colon V^d\to K$ and $N,w,s\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Let $F$ be a finite family of subsets of $\nset d$ of size $s$ such that $T$ has the slice property on
every $I\in F$ over $W$ with constant $N$. For every expansion $(t_a)_{a\in\iota}$ of $T$ on $W$ of weight at
most $w$ that is symmetric at every $J$ with $\card J>s$ there is an expansion $(t'_k)_{k\in\kappa}$ of $T$
on $W$ of weight at most $w$ with $\card\kappa+1+N\le(\card\iota+1+N)^{3^{\card F}}$ that is symmetric at
every $J$ with $\card J>s$ and at every $J\in F$.
\item Let $F$ be a finite family of subsets of $\nset d$ of size $s$ such that $T$ has the $S$-slice property
on every $I\in F$ over $W$ with constant $N$. For every expansion $(t_a)_{a\in\iota}$ of $T$ on $W$ of weight
at most $w$ that is $S$-symmetric at every $J$ with $\card J>s$ there is an expansion $(t'_k)_{k\in\kappa}$
of $T$ on $W$ of weight at most $w$ with $\card\kappa+1+N\le(\card\iota+1+N)^{3^{\card F}}$ such that
$t'$ is $S$-symmetric at every $J$ with $\card J>s$ and at every $J\in F$; every block of every $t'_k$ is
contained in some $I\in F$ or is a block of some $t_{k'}$; and $t'$ is $S$-symmetric at every $J\notin F$
with $\card J=s$ at which $t$ is $S$-symmetric.
\item Suppose that $T$ has the slice property over $W$ with constant $N$ on every nonempty
$I\ne\nset d$. For every $n\in\N$ and every expansion $(t_a)_{a\in\iota}$ of $T$ on $W$ of weight at most $w$
there is an expansion $(t'_k)_{k\in\kappa}$ of $T$ on $W$ of weight at most $w$ with
$\card\kappa+1+N\le(\card\iota+1+N)^{(3^{2^d})^n}$ that is symmetric at every $J$ with
$\card J\ge(d+1)\tm n$.
\end{enumerate}
\end{proposition}
% Lean: symmetrise_sets (B0117/InnerSymmetrisation.lean), symmetrise_sets_partial (B0117/PartialSliceSymmetrisation.lean), symmetrise_blocks_slice, symmetrise_level_slice (B0117/SliceSymmetrisation.lean)

\begin{proof}
(b) Induction over $F$. For $F=\emptyset$ take $t'=t$. Let $F=F_0\cup\{I\}$ with $I\notin F_0$. By induction
there is an expansion $t^1=(t^1_k)_{k\in\kappa_1}$ of $T$ on $W$ of weight at most $w$ with
$\card{\kappa_1}+1+N\le(\card\iota+1+N)^{3^{\card{F_0}}}$, $S$-symmetric at every $J$ with $\card J>s$ and at every
$J\in F_0$, whose blocks are contained in sets of $F_0$ or are blocks of terms of $t$, and $S$-symmetric at every
$J\notin F_0$ with $\card J=s$ at which $t$ is $S$-symmetric. Every $m$ with $m+1+N\le(\card{\kappa_1}+1+N)^3$
satisfies $m+1+N\le\bigl((\card\iota+1+N)^{3^{\card{F_0}}}\bigr)^3=(\card\iota+1+N)^{3^{\card F}}$.
If $I\ne\emptyset$ and $I\ne\nset d$, apply \cref{prop:one-block}(b) to $t^1$ and $I$; its hypothesis holds, since
$I\subsetneq J$ implies $\card J>\card I=s$. The resulting $t'$ has the required size and is $S$-symmetric at $I$. It
is $S$-symmetric at every $J$ with $\card J>s$, at every $J\in F_0$, and at every $J\notin F$ with $\card J=s$ at
which $t$ is $S$-symmetric, because such $J$ satisfy $\card J\ge\card I$ and $J\ne I$ and $t^1$ is $S$-symmetric at
them. A block of a term of $t'$ is contained in $I$ or is a block of a term of $t^1$, hence is contained in a set
of $F$ or is a block of a term of $t$. If $I=\emptyset$ or $I=\nset d$, take $t'=t^1$, which is $S$-symmetric at $I$
by \ref{F:vacuous-symmetry}; its size satisfies the bound since $m+1+N\le(m+1+N)^3$.

(a) This is the case $S=\nset d$ of (b), without its last two clauses.

(c) If $T$ has the slice property on every nonempty $I\ne\nset d$, then the conclusion of (a) holds for every
finite family $F$ of sets of size $s$: the proof of (b) for $S=\nset d$ uses the hypothesis only for sets $I\in F$
with $I\ne\emptyset$ and $I\ne\nset d$. Now induct on $n$. For $n=0$ take $t'=t$; no $J\subseteq\nset d$ has
$\card J\ge d+1$. For the step from $n$ to $n+1$, let $t^1$ be the expansion given for $n$, symmetric at every
$J$ with $\card J\ge(d+1)\tm n$, with $\card{\kappa_1}+1+N\le(\card\iota+1+N)^{(3^{2^d})^n}$. Let $F$ be the
family of all $J$ with $\card J=d\tm n$; then $\card F\le2^d$, and $t^1$ is symmetric at every $J$ with
$\card J>d\tm n$, because such $J$ have $\card J\ge(d+1)\tm n$. The version of (a) just described gives
$t'$, symmetric at every $J$ with $\card J>d\tm n$ and at every $J$ with $\card J=d\tm n$, that is, at every $J$
with $\card J\ge(d+1)\tm(n+1)=d\tm n$, and
\[
\card\kappa+1+N\le(\card{\kappa_1}+1+N)^{3^{\card F}}
\le\bigl((\card\iota+1+N)^{(3^{2^d})^n}\bigr)^{3^{2^d}}=(\card\iota+1+N)^{(3^{2^d})^{n+1}}.\qedhere
\]
\end{proof}

%% file: sections/orbit.tex
% Slice coordinates and orbit correction
This section produces the slice properties that \cref{sec:slices} consumes. Let $T$ be a multilinear
cocycle form for $(a,b,c)$ with an expansion that is already symmetric at all blocks of size larger than
$s$, and let $I$ be a set of size $s$ with $a\in I$ and $b\notin I$. The slices $x\mapsto T(\pw Ixy)$ are
described, up to bounded rank, by finitely many slices $T(\pw Ix{y_l})$ with coefficients $\beta_l(y)$ that
are invariant under the moves of the variables outside $I$ (\cref{prop:slice-coordinates}). Subtracting a
coboundary $B-B\circ\swap ab$ built from these coordinates gives a cocycle form with the slice property on
every set of size $s$, or, in the partial version, on every set of the orbit of $I$ under $\Fix(S)$
(\cref{prop:orbit-correction}). Both results are used in \cref{sec:inner}. Each statement has a full part (a)
and a partial part (b) for a set $S$ of active variables; we prove (b) and obtain (a) from the case $S=\nset d$, since
$\Fix(\nset d)=\Sym(\nset d)$, $\Fix(\nset d,a,b)$ is the set of permutations fixing $a$ and $b$, and
$\nset d$-symmetry up to rank, at a block or in the slice property is symmetry up to rank, at a block or the
slice property (\cref{def:uptorank,def:slice-property}).

\begin{definition}\label{def:orbit}
For $S,I\subseteq\nset d$, the \emph{orbit} of $I$ under $\Fix(S)$ is the set
$\orb_S(I)=\{g(I):g\in\Fix(S)\}$ of subsets of $\nset d$.
\end{definition}
% Lean: orbitFixing, mem_orbitFixing (B0117/PartialOrbitCorrection.lean)

For an expansion $(t_\mu)_{\mu\in\iota}$ and $I\subseteq\nset d$ we write $G_I=\{\mu\in\iota:I\in P(t_\mu)\}$, and
$f^\mu_B$ and $c_\mu$ for the factors and the coefficient of $t_\mu$.

\begin{lemma}\label{lem:slice-expansion}
Let $S\subseteq\nset d$, $T\colon V^d\to K$, $w,s\in\N$, let $(t_\mu)_{\mu\in\iota}$ be an expansion of $T$ of
weight at most $w$, let $I\subseteq\nset d$ be nonempty with $\card I=s$, and let $y\in V^d$. Put
$u(x)=T(\pw Ixy)-\sum_{\mu\in G_I}\cof_I t_\mu(y)\,f^\mu_I(x)$.
\begin{enumerate}[label=(\alph*)]
\item If $t$ is symmetric at every $J$ with $\card J>s$, then $u$ is symmetric up to rank $\card\iota$ on $I$.
\item If $t$ is $S$-symmetric at every $J$ with $\card J>s$, then $u$ is $S$-symmetric up to rank
$\card\iota$ on $I$.
\end{enumerate}
\end{lemma}
% Lean: upToRank_slice (B0117/SliceBasis.lean), partiallySymmetricUpToRank_slice (B0117/PartialSliceBasis.lean)

\begin{proof}
(b) Split $\iota$ into $G_I$, $\Sigma_1=\{\mu\notin G_I: I\subseteq J\text{ for some }J\in P(t_\mu)\}$ and
$\Sigma_2=\{\mu: I\not\subseteq J\text{ for every }J\in P(t_\mu)\}$. For $\mu\in G_I$ we have
$t_\mu(\pw Ixy)=\cof_I t_\mu(y)f^\mu_I(x)$ by \ref{F:surgery-d}, so
\[
u(x)=\sum_{\mu\in\Sigma_1}t_\mu(\pw Ixy)+\sum_{\mu\in\Sigma_2}t_\mu(\pw Ixy).
\]
Let $\mu\in\Sigma_1$ and $J\in P(t_\mu)$ with $I\subseteq J$. Then $I\subsetneq J$, so $\card J>s$ and
$f^\mu_J$ is symmetric on $J\cap S$. By \ref{F:surgery-e}, $x\mapsto t_\mu(\pw Ixy)$ is a constant times the
slice $x\mapsto f^\mu_J(\pw Ixy)$, which is symmetric on $(J\cap S)\cap I=I\cap S$
(\cref{lem:rank-transport}\ref{lem:rank-transport:mult-products-d}); it is the value of the term
$\slc_{I,y}(t_\mu)$, valid on $I$ by \ref{F:surgery-a}, hence multilinear on $I$
(\cref{lem:rank-transport}\ref{lem:rank-transport:mult-products-a}). So the first sum is $S$-symmetric up to
rank $0$ on $I$ (\ref{F:uptorank-calculus-a}, \ref{F:uptorank-calculus-d}). For $\mu\in\Sigma_2$,
$\slc_{I,y}(t_\mu)$ is valid on $I$ with at least two blocks, since $I\ne\emptyset$ and no block of $t_\mu$
contains $I$ (\ref{F:surgery-a}); so $\rk_I\bigl(x\mapsto t_\mu(\pw Ixy)\bigr)\le1$
(\cref{lem:rank-transport}\ref{lem:rank-transport:products-b}) and the second sum is $S$-symmetric up to rank
$\card{\Sigma_2}\le\card\iota$ on $I$ (\ref{F:uptorank-calculus-b}, \ref{F:uptorank-calculus-c},
\ref{F:uptorank-calculus-d}). Adding the two gives (b), and (a) is the case $S=\nset d$.
\end{proof}

\begin{lemma}\label{lem:outer-moves}
Let $a,b,c\in\nset d$ be distinct, $T\colon V^d\to K$ multilinear on $\nset d$, $I\subseteq\nset d$ with $a\in I$
and $b\notin I$, and $g\in\Sym(\nset d)$ with $g(i)=i$ for every $i\in I$.
\begin{enumerate}[label=(\alph*)]
\item If $T$ is a cocycle form for $(a,b,c)$, then for every $y\in V^d$ the function
$x\mapsto T(\pw Ix{y\circ g})-T(\pw Ixy)$ is symmetric up to rank $0$ on $I$.
\item If $S\subseteq\nset d$ with $a,b,c\in S$, $T$ is a partial cocycle form for $(S,a,b,c)$ and
$g\in\Fix(S)$, then for every $y\in V^d$ the function $x\mapsto T(\pw Ix{y\circ g})-T(\pw Ixy)$ is
$S$-symmetric up to rank $0$ on $I$.
\end{enumerate}
\end{lemma}
% Lean: upToRank_comp_fix_sub (B0117/SliceBasis.lean), partiallySymmetricUpToRank_comp_fix_sub (B0117/PartialSliceBasis.lean)

\begin{proof}
(b) Since $g$ fixes $I$ pointwise, $\pw Ix{y\circ g}=(\pw Ixy)\circ g$ (\ref{F:surgery-f}). Also
$g(b)\notin I$: otherwise $g(g(b))=g(b)$, so $g(b)=b\in I$. If $g(b)=b$, then $g\in\Fix(S,a,b)$ and (C1)
gives $T(z\circ g)=T(z)$ for every $z$, so the function is $0$. Otherwise $g(b)\in S$ (\ref{F:perm-facts-b}),
and there is $g'\in\Fix(S)$ with $g'(a)=b$ and $g'(b)=g(b)$ (\ref{F:perm-extend}). The partial version of
\cref{lem:cocycle-calculus}(c), applied to $(g_1,g_2,g_3)=(1,g',g)$, whose hypotheses read $a=g(a)$,
$b=g'(a)$, $g'(b)=g(b)$ and $g(b)\ne a$ (as $g(b)\notin I\ni a$), gives $T(z)+T(z\circ g')=T(z\circ g)$ for
every $z$. Hence the function is $x\mapsto T((\pw Ixy)\circ g')$. It is multilinear on $I$, as a slice of the
function $T\circ g'$, which is multilinear on $g'(\nset d)=\nset d$ (\ref{F:perm-facts-f},
\cref{lem:rank-transport}\ref{lem:rank-transport:mult-products-b},
\ref{lem:rank-transport:mult-products-c}). It is symmetric on $I\cap S$: for $v\in\Fix(I\cap S)$ we have
$\pw I{x\circ v}y=(\pw Ixy)\circ v$ and $(z\circ v)\circ g'=(z\circ g')\circ(g'^{-1}vg')$ (\ref{F:surgery-f},
\ref{F:perm-facts-g}); $v$ fixes every point outside $S$, so $g'^{-1}vg'\in\Fix(S)$ (\ref{F:perm-facts-a}), and
it fixes $a$ (as $g'(a)=b\notin I$) and $b$ (as $g'(b)=g(b)\notin I$), so (C1) applies. By
\ref{F:uptorank-calculus-a} the function is $S$-symmetric up to rank $0$ on $I$. Part (a) is the case
$S=\nset d$.
\end{proof}

\begin{proposition}\label{prop:slice-coordinates}
Let $a,b,c\in\nset d$ be distinct, $T\colon V^d\to K$ multilinear on $\nset d$, $w,s\in\N$,
$(t_\mu)_{\mu\in\iota}$ an expansion of $T$ of weight at most $w$, $R=\card\iota$, and $I\subseteq\nset d$ with
$\card I=s$, $a\in I$ and $b\notin I$.
\begin{enumerate}[label=(\alph*)]
\item Let $T$ be a cocycle form for $(a,b,c)$ and let $t$ be symmetric at every $J$ with $\card J>s$. There
are $q\le R$, points $y_0,\dots,y_{q-1}\in V^d$ and functions $\beta_0,\dots,\beta_{q-1}\colon V^d\to K$ such
that
\begin{enumerate}[label=(\roman*)]
\item every $\beta_l$ is multilinear on $\cmpl I$, and $\beta_l(y\circ g)=\beta_l(y)$ for every $y\in V^d$ and
every $g\in\Sym(\nset d)$ with $g(i)=i$ for all $i\in I$;
\item for every $y\in V^d$ the function $x\mapsto T(\pw Ixy)-\sum_{l<q}\beta_l(y)\,T(\pw Ix{y_l})$ is
symmetric up to rank $3R^2+R$ on $I$;
\item there is a family $(r_k)_{k\in\kappa}$ of terms with $\card\kappa\le qR^2$, each valid on $\nset d$
with at least two blocks and of weight at most $w$, symmetric at every $J$ with $\card J>s$, such that
$\sum_{l<q}T(\pw Ix{y_l})\,\beta_l(x)=\sum_{k\in\kappa}r_k(x)$ for every $x\in V^d$.
\end{enumerate}
\item Let $S\subseteq\nset d$ with $a,b,c\in S$, let $T$ be a partial cocycle form for $(S,a,b,c)$ and let
$t$ be $S$-symmetric at every $J$ with $\card J>s$. There are $q\le R$, points $y_0,\dots,y_{q-1}\in V^d$ and
functions $\beta_0,\dots,\beta_{q-1}\colon V^d\to K$ such that
\begin{enumerate}[label=(\roman*)]
\item every $\beta_l$ is multilinear on $\cmpl I$, and $\beta_l(y\circ g)=\beta_l(y)$ for every $y\in V^d$ and
every $g\in\Fix(S)$ with $g(i)=i$ for all $i\in I$;
\item for every $y\in V^d$ the function $x\mapsto T(\pw Ixy)-\sum_{l<q}\beta_l(y)\,T(\pw Ix{y_l})$ is
$S$-symmetric up to rank $3R^2+R$ on $I$;
\item there is a family $(r_k)_{k\in\kappa}$ of terms with $\card\kappa\le qR^2$, each valid on $\nset d$
with at least two blocks and of weight at most $w$, such that $r$ is $S$-symmetric at every $J$ with
$\card J\ge s$ and $J\ne I$ at which $t$ is $S$-symmetric, every block of every $r_k$ is contained in $I$ or
is a block of some $t_\mu$, and $\sum_{l<q}T(\pw Ix{y_l})\,\beta_l(x)=\sum_{k\in\kappa}r_k(x)$ for every
$x\in V^d$.
\end{enumerate}
\end{enumerate}
\end{proposition}
% Lean: exists_slice_coordinates (B0117/SliceBasis.lean), exists_partial_slice_coordinates (B0117/PartialSliceBasis.lean)

The coefficients $\beta_l$ are coordinates on a quotient: the slice of $T$ at $y$ is represented, up to bounded
rank, by a vector $\Phi(y)$ in a subspace of dimension at most $R$ of the space $E$ of functions $V^d\to K$, and we divide by the span $\mathcal N$ of all
differences $\Phi(y\circ g)-\Phi(y)$ for the moves $g$ of the variables outside $I$. Every such move acts
trivially on $E/\mathcal N$, so linear coordinates on $E/\mathcal N$ are invariant without any average over the
group, and hence without dividing by its order; the cost is the rank of the elements of $\mathcal N$, which is
bounded because $\mathcal N$ is spanned by at most $R$ of the differences.

\begin{proof}
(b) Let $E$ be the $K$-space of functions $V^d\to K$, $G=G_I$ (so $\card G\le R$) and, for $y\in V^d$,
$\Phi(y)=\sum_{\mu\in G}\cof_I t_\mu(y)\,f^\mu_I\in E$, a vector in the span of the $f^\mu_I$, $\mu\in G$. By
\cref{lem:slice-expansion}(b),
\begin{equation}\label{eq:orbit-slice}
x\mapsto T(\pw Ixy)-\Phi(y)(x)\ \text{is $S$-symmetric up to rank $R$ on $I$, for every }y\in V^d.
\end{equation}

\emph{The generators.} Let $\Pi$ be the set of pairs $p=(y,g)$ of $y\in V^d$ and $g\in\Fix(S)$ fixing $I$
pointwise, and put $\gamma_p=\Phi(y\circ g)-\Phi(y)$. Then
\[
\gamma_p(x)=\bigl(T(\pw Ix{y\circ g})-T(\pw Ixy)\bigr)-\bigl(T(\pw Ix{y\circ g})-\Phi(y\circ g)(x)\bigr)
+\bigl(T(\pw Ixy)-\Phi(y)(x)\bigr),
\]
so by \cref{lem:outer-moves}(b), \eqref{eq:orbit-slice} and \ref{F:uptorank-calculus-d}, $\gamma_p$ is
$S$-symmetric up to rank $2R$ on $I$. Every $\gamma_p$ lies in the span of the $f^\mu_I$, $\mu\in G$. By
\cref{lem:span-reps} there are $q'\le\card G$ and $p_0,\dots,p_{q'-1}\in\Pi$ such that every $\gamma_p$ is a
linear combination of $\gamma_{p_0},\dots,\gamma_{p_{q'-1}}$. Let $\mathcal N\subseteq E$ be the span of all
$\gamma_p$. Then $\mathcal N$ is contained in the span of the $\gamma_{p_j}$, and every element of $\mathcal N$,
being a combination $\sum_j\alpha_j\gamma_{p_j}$, is $S$-symmetric up to rank $q'\cdot2R$ on $I$
(\ref{F:uptorank-calculus-d}).

\emph{Coordinates in the quotient.} Let $[\,\cdot\,]\colon E\to E/\mathcal N$ be the quotient map and
$\Psi(y)=[\Phi(y)]=\sum_{\mu\in G}\cof_I t_\mu(y)[f^\mu_I]$. By \cref{lem:span-reps} there are $q\le\card G\le R$,
points $y_0,\dots,y_{q-1}\in V^d$ and linear functionals $\varphi_l$ on $E/\mathcal N$ with
$\Psi(y)=\sum_l\varphi_l(\Psi(y))\Psi(y_l)$ for every $y$. Put
\[
\beta_l(y)=\varphi_l(\Psi(y))=\sum_{\mu\in G}\cof_I t_\mu(y)\,\varphi_l([f^\mu_I]).
\]
Each $\cof_I t_\mu$ with $\mu\in G$ is multilinear on $\cmpl I$ (\ref{F:surgery-d}), hence so is $\beta_l$.
If $g\in\Fix(S)$ fixes $I$ pointwise, then $\Phi(y\circ g)-\Phi(y)=\gamma_{(y,g)}\in\mathcal N$, so
$\Psi(y\circ g)=\Psi(y)$ and $\beta_l(y\circ g)=\beta_l(y)$. This is (i). Since the class of
$\Phi(y)-\sum_l\beta_l(y)\Phi(y_l)$ is $\Psi(y)-\sum_l\varphi_l(\Psi(y))\Psi(y_l)=0$, this vector lies in
$\mathcal N$. Now
\begin{multline*}
T(\pw Ixy)-\sum_l\beta_l(y)T(\pw Ix{y_l})
=\bigl(T(\pw Ixy)-\Phi(y)(x)\bigr)-\sum_l\beta_l(y)\bigl(T(\pw Ix{y_l})-\Phi(y_l)(x)\bigr)\\
+\Bigl(\Phi(y)-\sum_l\beta_l(y)\Phi(y_l)\Bigr)(x),
\end{multline*}
and the three parts are $S$-symmetric up to rank $R$, $qR$ and $2q'R$ on $I$. Since $q,q'\le R$, the sum is
$S$-symmetric up to rank $R+R^2+2R^2=3R^2+R$ (\ref{F:uptorank-calculus-c}, \ref{F:uptorank-calculus-d}). This
is (ii).

\emph{The expansion of the coordinates.} Index $\kappa=\nset q\times\iota\times G$ and put
\[
r_{l,\nu,\mu}=\repl{t_\mu}I{\slc_{I,y_l}(t_\nu)\bigl\langle\varphi_l([f^\mu_I])\,c_{\slc_{I,y_l}(t_\nu)}\bigr\rangle},
\]
with the notation of \cref{sec:slices}. By \ref{F:surgery-a}, \ref{F:surgery-b},
$r_{l,\nu,\mu}(x)=\cof_I t_\mu(x)\,\varphi_l([f^\mu_I])\,t_\nu(\pw Ix{y_l})$. Summing over $\nu$ gives
$\cof_I t_\mu(x)\varphi_l([f^\mu_I])T(\pw Ix{y_l})$, since $t$ is an expansion of $T$ on $V$, and summing over
$\mu$ then gives $\beta_l(x)T(\pw Ix{y_l})$; so $\sum_kr_k(x)=\sum_lT(\pw Ix{y_l})\beta_l(x)$. Each
$r_{l,\nu,\mu}$ is valid on $\nset d$; it has at least two blocks, since $t_\mu$ has at least two blocks and
the inserted term, valid on the nonempty set $I$, has at least one; and its weight is at most
$\wt P(t_\mu)\le w$ (\ref{F:surgery-b}, \ref{F:weight}). Its blocks are the blocks of $t_\mu$ other than $I$,
with their factors, and blocks contained in $I$, of size at most $s$; so every block of $r_{l,\nu,\mu}$ is
contained in $I$ or is a block of $t_\mu$. Let $\card J\ge s$, $J\ne I$, and let $t$
be $S$-symmetric at $J$. A block of $r_{l,\nu,\mu}$ contained in $I$ has size at most $s$, so if it equals $J$
then $J=I$; hence $J$ can only be a block of $t_\mu$ other than $I$, with the factor $f^\mu_J$, symmetric on
$J\cap S$. Finally $\card\kappa=qR\card G\le qR^2$. This is (iii).

(a) Part (b) with $S=\nset d$ gives (i), (ii) and the family $(r_k)$; if $\card J>s$, then $J\ne I$ and $t$ is
symmetric at $J$, so $r$ is symmetric at $J$.
\end{proof}

\begin{lemma}\label{lem:moved-slices}
Let $T\colon V^d\to K$ be multilinear on $\nset d$, $I\subseteq\nset d$, $F\colon V^d\to K$ multilinear on
$\cmpl I$, $y,y'\in V^d$, and $g\in\Sym(\nset d)$ such that $g(i)\notin I$ for some $i\in I$. Put
$u(x)=T\bigl(\pw I{(\pw Ixy)\circ g}{y'}\bigr)\,F\bigl((\pw Ixy)\circ g\bigr)$.
\begin{enumerate}[label=(\alph*)]
\item If $F(z\circ g')=F(z)$ for every $z\in V^d$ and every $g'\in\Sym(\nset d)$ fixing $I$ pointwise, then
$u$ is symmetric up to rank $1$ on $I$.
\item If $S\subseteq\nset d$, $g\in\Fix(S)$, and $F(z\circ g')=F(z)$ for every $z\in V^d$ and every
$g'\in\Fix(S)$ fixing $I$ pointwise, then $u$ is $S$-symmetric up to rank $1$ on $I$.
\end{enumerate}
\end{lemma}
% Lean: upToRank_mul_comp (B0117/OrbitCorrection.lean), partiallySymmetricUpToRank_mul_comp (B0117/PartialOrbitCorrection.lean)

\begin{proof}
(b) Put $A_1=I\cap g(I)$ and $A_2=I\setminus g(I)$, so that $A_1$ and $A_2$ are disjoint with union $I$. The
function $z\mapsto T(\pw Iz{y'})$ is multilinear on $I$, so $z\mapsto T(\pw I{z\circ g}{y'})$ is multilinear
on $g(I)$ and its slice $x\mapsto T(\pw I{(\pw Ixy)\circ g}{y'})$ is multilinear on $A_1$
(\cref{lem:rank-transport}\ref{lem:rank-transport:mult-products-b}, \ref{lem:rank-transport:mult-products-c}).
In the same way $x\mapsto F((\pw Ixy)\circ g)$ is multilinear on $g(\cmpl I)\cap I=I\setminus g(I)=A_2$. The set
$A_2$ is nonempty: otherwise $I\subseteq g(I)$, and as both have $\card I$ elements, $g(I)=I$, against
$g(i)\notin I$.

If $A_1\ne\emptyset$, then $\rk_I(u)\le1$ by \cref{lem:rank-transport}\ref{lem:rank-transport:products-a}, and
$u$ is $S$-symmetric up to rank $1$ on $I$ (\ref{F:uptorank-calculus-b}). If $A_1=\emptyset$, then $A_2=I$, the
first factor is multilinear on $\emptyset$, hence the constant $c_0=T(\pw I{(\pw I0y)\circ g}{y'})$, and
$g(j)\notin I$ for every $j\in I$. The function $u=c_0\,F((\pw I\cdot y)\circ g)$ is multilinear on $I$, and it is
symmetric on $I\cap S$: for $v\in\Fix(I\cap S)$, $(\pw I{x\circ v}y)\circ g=((\pw Ixy)\circ g)\circ(g^{-1}vg)$
(\ref{F:surgery-f}, \ref{F:perm-facts-g}); the permutation $g^{-1}vg$ lies in $\Fix(S)$ (\ref{F:perm-facts-a}),
since $v$ fixes every point outside $S$, and it fixes every $j\in I$ because $v$ fixes $g(j)\notin I$; so the
hypothesis on $F$ applies. Hence $u$ is $S$-symmetric up to rank $0\le1$ on $I$ (\ref{F:uptorank-calculus-a},
\ref{F:uptorank-calculus-c}). Part (a) is the case $S=\nset d$.
\end{proof}

\begin{proposition}\label{prop:orbit-correction}
Let $a,b,c\in\nset d$ be distinct, $T\colon V^d\to K$ multilinear on $\nset d$, $w,s\in\N$,
$(t_\mu)_{\mu\in\iota}$ an expansion of $T$ of weight at most $w$, and $R=\card\iota$. For a function $B\colon
V^d\to K$ write $T_B=T-(B-B\circ\swap ab)$, and put $M_0=3R^2+R+2\cdot2^dR$.
\begin{enumerate}[label=(\alph*)]
\item Let $T$ be a cocycle form for $(a,b,c)$, $1\le s<d$, and let $t$ be symmetric at every $J$ with
$\card J>s$. There are $B\colon V^d\to K$, multilinear on $\nset d$, with $B\circ u=B$ for every
$u\in\Sym(\nset d)$ with $u(a)=a$ and $\rk(B)\le2^dR$, and an expansion $(t'_k)_{k\in\kappa}$ of $T_B$ of weight
at most $w$ with $\card\kappa\le R+2\cdot2^dR^3$, symmetric at every $J$ with $\card J>s$, such that $T_B$
has the slice property with constant $2M_0$ on every $I'\subseteq\nset d$ with $\card{I'}=s$.
\item Let $S\subseteq\nset d$ with $a,b,c\in S$, let $T$ be a partial cocycle form for $(S,a,b,c)$, let $t$
be $S$-symmetric at every $J$ with $\card J>s$, suppose that no block of any $t_\mu$ contains $S$, and let
$I\subseteq\nset d$ with $\card I=s$, $a\in I$ and $b\notin I$. There are $B\colon V^d\to K$, multilinear on
$\nset d$, with $B\circ u=B$ for every $u\in\Fix(S,a)$ and $\rk(B)\le2^dR$, and an expansion
$(t'_k)_{k\in\kappa}$ of $T_B$ of weight at most $w$ with $\card\kappa\le R+2\cdot2^dR^3$, such that
\begin{enumerate}[label=(\roman*)]
\item $t'$ is $S$-symmetric at every $J$ with $\card J>s$, and no block of any $t'_k$ contains $S$;
\item $t'$ is $S$-symmetric at every $J$ with $\card J=s$ and $J\notin\orb_S(I)$ such that $t$ is
$S$-symmetric at $g(J)$ for every $g\in\Fix(S)$;
\item $T_B$ has the $S$-slice property with constant $2M_0$ on every $I'\in\orb_S(I)$.
\end{enumerate}
\end{enumerate}
\end{proposition}
% Lean: exists_orbit_correction, map_eq_of_forall_mem, mem_iff_apply_mem_of_map_eq, swap_apply_mem, hasSymmetricBlock_perm, mem_iff_apply_mem_map (B0117/OrbitCorrection.lean), exists_partial_orbit_correction, map_one_perm, self_mem_orbitFixing, map_map_perm, map_mem_orbitFixing, hasPartiallySymmetricFactor_perm, not_subset_of_mem_perm (B0117/PartialOrbitCorrection.lean)

\begin{proof}
(b) All permutations below lie in $\Fix(S)$; products and inverses of elements of $\Fix(S)$ and the
transpositions of points of $S$ do (\ref{F:perm-facts-a}). We use the following facts on sets and
permutations: if $\card I=\card{I'}$ and $g(i)\in I'$ for every $i\in I$, then $g(I)=I'$; if $g(I)=I'$, then
$z\in I$ exactly if $g(z)\in I'$; and if $z\in I$ and either both or neither of $x,y$ lie in $I$, then
$\swap xy(z)\in I$.

\emph{Step 1: coordinates.} \Cref{prop:slice-coordinates}(b) gives $q\le R$, points $y_l$, functions
$\beta_l$ and terms $(r_k)_{k\in\kappa_0}$ with $\card{\kappa_0}\le qR^2$. Put
\[
C(x)=\sum_{l<q}T(\pw Ix{y_l})\,\beta_l(x)=\sum_{k\in\kappa_0}r_k(x).
\]
Each $x\mapsto T(\pw Ix{y_l})$ is multilinear on $I$ and $\beta_l$ on $\cmpl I$, and $I$, $\cmpl I$ are
nonempty ($a\in I$, $b\notin I$); so $C$ is multilinear on $\nset d$ and $\rk(C)\le q$
(\cref{lem:rank-transport}\ref{lem:rank-transport:products-a}, \ref{F:decomp-closure-f}). Since $\beta_l$ is
multilinear on $\cmpl I$, $\beta_l(\pw Ixy)=\beta_l(y)$.

\emph{Step 2: invariance of $C$.} Let $u\in\Fix(S,a)$ with $u(I)=I$. Let $u_1$ agree with $u$ on $I$ and be the
identity off $I$ (\ref{F:perm-extend}); then $u_1\in\Fix(S,a,b)$, as $u_1$ moves only points that $u$ moves
and $b\notin I$, and $u_2=u_1^{-1}u\in\Fix(S)$ fixes $I$
pointwise, with $z\circ u=(z\circ u_1)\circ u_2$ (\ref{F:perm-facts-g}). For every $z$, $C(z\circ u_2)=C(z)$:
indeed $\pw I{z\circ u_2}{y_l}=\pw Iz{y_l}$ and $\beta_l(z\circ u_2)=\beta_l(z)$ by
\cref{prop:slice-coordinates}(b)(i). Moreover $T(\pw I{z\circ u_1}{y_l})=T((\pw Iz{y_l})\circ u_1)=T(\pw Iz{y_l})$
by \ref{F:surgery-f} and (C1), and $\beta_l(z\circ u_1)=\beta_l(z)$ because $z\circ u_1$ and $z$ agree off $I$.
Hence $C(z\circ u)=C(z)$.

\emph{Step 3: the correction $B$.} Let $\mathcal S=\{I'\in\orb_S(I):a\in I'\}$; then $I=1(I)\in\mathcal S$ and
$\card{\mathcal S}\le2^d$. For $I'\in\mathcal S$ choose $\pi_{I'}\in\Fix(S)$ with $\pi_{I'}(a)=a$ and
$\pi_{I'}(I)=I'$ (\ref{F:perm-extend}, as $a\in S$), and put $B(x)=\sum_{I'\in\mathcal S}C(x\circ\pi_{I'})$. Then
$B$ is multilinear on $\nset d$ and $\rk(B)\le\card{\mathcal S}q\le2^dR$
(\cref{lem:rank-transport}\ref{lem:rank-transport:mult-products-c}, \ref{F:perm-facts-f},
\ref{F:decomp-closure-g}, \ref{F:decomp-closure-f}, \ref{F:decomp-closure-a}). Let $u\in\Fix(S,a)$. For
$I'=g(I)\in\mathcal S$ with $g\in\Fix(S)$ we have $u(I')=(ug)(I)$ and $a=u(a)\in u(I')$, so $u(I')\in\mathcal S$,
and $I'\mapsto u(I')$ is a bijection of $\mathcal S$. The permutation $v=\pi_{u(I')}^{-1}u\pi_{I'}$ satisfies
$v(a)=a$ and $v(I)=I$, with $(x\circ u)\circ\pi_{I'}=(x\circ\pi_{u(I')})\circ v$. By Step 2,
$B(x\circ u)=\sum_{I'}C(x\circ\pi_{u(I')})=B(x)$.

Put $T'=T_B$. It is multilinear on $\nset d$, and it is a partial cocycle form for $(S,a,b,c)$ by
\cref{lem:coboundary-cocycle}(b) and \cref{lem:cocycle-calculus}(e).

\emph{Step 4: moved summands.} If $g\in\Fix(S)$ moves some $i\in I$ out of $I$, then for every $y$ the function
$x\mapsto C((\pw Ixy)\circ g)=\sum_lT(\pw I{(\pw Ixy)\circ g}{y_l})\beta_l((\pw Ixy)\circ g)$ is $S$-symmetric up
to rank $q$ on $I$, by \cref{lem:moved-slices}(b) with $F=\beta_l$ and \ref{F:uptorank-calculus-d}.

\emph{Step 5: the slices of $T'$ at $I$.} Let $y\in V^d$. Since $\pi_I\in\Fix(S,a)$ and $\pi_I(I)=I$, Step 2 and
$\pw I{\pw Ixy}{y_l}=\pw Ix{y_l}$ (\ref{F:surgery-f}) give
$C((\pw Ixy)\circ\pi_I)=C(\pw Ixy)=\sum_l\beta_l(y)T(\pw Ix{y_l})$. Therefore
\begin{multline*}
T'(\pw Ixy)=\Bigl(T(\pw Ixy)-\sum_l\beta_l(y)T(\pw Ix{y_l})\Bigr)
-\sum_{I'\in\mathcal S\setminus\{I\}}C((\pw Ixy)\circ\pi_{I'})\\
+\sum_{I'\in\mathcal S}C((\pw Ixy)\circ\swap ab\pi_{I'}).
\end{multline*}
For $I'\ne I$ in $\mathcal S$, $\pi_{I'}$ moves some point of $I$ out of $I$, for otherwise $\pi_{I'}(I)=I$;
and $\swap ab\pi_{I'}$ maps $a\in I$ to $b\notin I$. By \cref{prop:slice-coordinates}(b)(ii), Step 4 and
\ref{F:uptorank-calculus-c}, \ref{F:uptorank-calculus-d}, $x\mapsto T'(\pw Ixy)$ is $S$-symmetric up to rank
$3R^2+R+2^dR+2^dR=M_0$ on $I$.

\emph{Step 6: all relabellings.} We show that for every $e\in\Fix(S)$ and every $y$ the function
$x\mapsto T'((\pw Ixy)\circ e)$ is $S$-symmetric up to rank $2M_0$ on $I$. Note $e(a),e(b)\in S$
(\ref{F:perm-facts-b}).
\begin{enumerate}[label=(\roman*)]
\item $e(a)\in I$, $e(b)\notin I$. Put $u=\swap{e(b)}b\swap{e(a)}a\in\Fix(S)$. Then $u(a)=e(a)$, $u(b)=e(b)$,
and $u(I)=I$, since $\swap{e(a)}a$ exchanges two points of $I$ and $\swap{e(b)}b$ two points outside $I$. By
Step 5 at the point $y\circ u$ and \ref{F:uptorank-calculus-e}, $x\mapsto T'(\pw I{x\circ u}{y\circ u})$ is
$S$-symmetric up to rank $M_0$ on $I$; and $\pw I{x\circ u}{y\circ u}=(\pw Ixy)\circ u$ (\ref{F:surgery-f}),
while $T'(z\circ u)=T'(z\circ e)$ by \cref{lem:cocycle-calculus}(b).
\item $e(a)\notin I$, $e(b)\in I$. Then $e\swap ab$ is as in (i), and $T'(z\circ e)+T'(z\circ e\swap ab)=0$ by
\cref{lem:cocycle-calculus}(d); so the rank is $M_0$.
\item $e(a),e(b)\in I$. Then $e(a)\ne b$ and $e(b)\ne b$, as $b\notin I$; choose $g_1,g_2\in\Fix(S)$ with
$g_1(a)=e(a)$, $g_1(b)=b$, $g_2(a)=b$ and $g_2(b)=e(b)$ (\ref{F:perm-extend}). Then $g_1$ is as in (i), $g_2$ as
in (ii), and \cref{lem:cocycle-calculus}(c) gives $T'(z\circ g_1)+T'(z\circ g_2)=T'(z\circ e)$, as
$g_2(b)=e(b)\ne e(a)=g_1(a)$; so the rank is $2M_0$.
\item $e(a),e(b)\notin I$. The function is multilinear on $I$, and for $v\in\Fix(I\cap S)$,
$(\pw I{x\circ v}y)\circ e=((\pw Ixy)\circ e)\circ(e^{-1}ve)$ with $e^{-1}ve\in\Fix(S,a,b)$, since $v$ fixes
$e(a)$ and $e(b)$; by (C1) it is symmetric on $I\cap S$, so the rank is $0$.
\end{enumerate}
In (ii) to (iv) the ranks follow from \ref{F:uptorank-calculus-a}, \ref{F:uptorank-calculus-c} and
\ref{F:uptorank-calculus-d}.

\emph{Step 7: the slice property.} Let $I'\in\orb_S(I)$ and $g\in\Fix(S)$ with $g(I)=I'$. By Step 6 with
$e=g^{-1}$ at the point $y\circ g$, and relabelling by $g$ (\ref{F:uptorank-calculus-e}),
$x\mapsto T'((\pw I{x\circ g}{y\circ g})\circ g^{-1})$ is $S$-symmetric up to rank $2M_0$ on $g(I)=I'$. Since
$\pw I{x\circ g}{y\circ g}=(\pw{I'}xy)\circ g$ (\ref{F:surgery-f}), this function is $x\mapsto T'(\pw{I'}xy)$. As
$y$ is arbitrary, $T'$ has the $S$-slice property on $I'$ with constant $2M_0$
(\cref{def:uptorank,def:slice-property}). This is (iii).

\emph{Step 8: the expansion.} Let $\kappa=\iota\sqcup(\mathcal S\times\kappa_0)\sqcup(\mathcal S\times\kappa_0)$,
with the terms $t_\mu$ ($\mu\in\iota$), and, for $(I',k)\in\mathcal S\times\kappa_0$,
\[
t^-_{I',k}=\tperm{r_k}{\pi_{I'}}\langle-c_{r_k}\rangle,\qquad
t^+_{I',k}=\tperm{r_k}{\swap ab\pi_{I'}}\langle c_{r_k}\rangle .
\]
By \ref{F:surgery-c} and \ref{F:perm-facts-g}, $t^-_{I',k}(h)=-r_k(h\circ\pi_{I'})$ and
$t^+_{I',k}(h)=r_k((h\circ\swap ab)\circ\pi_{I'})$, and by Step 1, $B(z)=\sum_{(I',k)}r_k(z\circ\pi_{I'})$. Hence
\[
\sum_\mu t_\mu(h)+\sum_{(I',k)}t^-_{I',k}(h)+\sum_{(I',k)}t^+_{I',k}(h)=T(h)-B(h)+B(h\circ\swap ab)=T'(h).
\]
Relabelling preserves validity on $\nset d$, the number of blocks and the weight (\ref{F:surgery-c}), so $t'$
is an expansion of $T'$ of weight at most $w$, and $\card\kappa\le R+2\cdot2^d\cdot qR^2\le R+2\cdot2^dR^3$.

For $\sigma\in\Fix(S)$ a block of $\tperm{r_k}\sigma$ is $\sigma(J_0)$ for a block $J_0$ of $r_k$ of the same
size, with factor $h\mapsto f^{r_k}_{J_0}(h\circ\sigma)$, and this factor is symmetric on
$\sigma(J_0)\cap S=\sigma(J_0\cap S)$ as soon as $f^{r_k}_{J_0}$ is symmetric on $J_0\cap S$
(\ref{F:perm-facts-c}, \ref{F:forms-facts-d}). If $\card{\sigma(J_0)}>s$, then $\card{J_0}>s$, so $J_0\ne I$ and
$t$ is $S$-symmetric at $J_0$, and \cref{prop:slice-coordinates}(b)(iii) shows that $r$ is $S$-symmetric at
$J_0$. This proves the first half of (i). No block of $r_k$ contains $S$: such a block is contained in $I$, which
misses $b\in S$, or is a block of some $t_\mu$. Since $\sigma\in\Fix(S)$, $S\subseteq\sigma(J_0)$ would give
$S\subseteq J_0$; so no block of $t'$ contains $S$. For (ii) let $\card J=s$, $J\notin\orb_S(I)$, and let $t$ be
$S$-symmetric at $g(J)$ for every $g\in\Fix(S)$; with $g=1$, $t$ is $S$-symmetric at $J$. If $J=\sigma(J_0)$
is a block of $\tperm{r_k}\sigma$ with $\sigma\in\{\pi_{I'},\swap ab\pi_{I'}\}$, then $J_0=\sigma^{-1}(J)$ has
size $s$ and $J_0\ne I$, for otherwise $J=\sigma(I)\in\orb_S(I)$; as $t$ is $S$-symmetric at $\sigma^{-1}(J)$,
\cref{prop:slice-coordinates}(b)(iii) shows that $r$ is $S$-symmetric at $J_0$, and the relabelled factor is
symmetric on $J\cap S$.

(a) Since $1\le s<d$, there is $I$ with $\card I=s$, $a\in I$ and $b\notin I$ (\ref{F:perm-extend}). Apply (b)
with $S=\nset d$: no block of a term of $t$ contains $\nset d$, since such a block would be $\nset d$ itself and
the term, valid on $\nset d$, would have one block; and $\orb_{\nset d}(I)$ is the family of all sets of size
$s$ (\ref{F:perm-extend}). Part (b)(i) and (iii) then give (a).
\end{proof}

%% file: sections/removal.tex
This section prepares the input of the partial cocycle reductions. Let $a,b\in S\subseteq\nset d$ and let
$\alpha$ be multilinear on $\nset d$ and invariant under $\Fix(S,a)$. The partial and the pair cases of the
cocycle reduction, \cref{thm:cocycle-reduction}\ref{thm:cocycle-reduction:cocycle-reduction-partial}
and~\ref{thm:cocycle-reduction:cocycle-reduction-pair}, apply to $\alpha-\alpha\circ\swap ab$ only
through an expansion none of whose blocks contains $S$. \Cref{prop:block-removal} produces such an expansion
after $\alpha$ is replaced by $\alpha-\gamma$, where $\gamma$ is multilinear, invariant under $\Fix(S,a)$ and
of rank bounded in terms of the size of the given expansion. One block is removed at a time
(\cref{lem:block-removal-step}): a block $I\supseteq S$ that no other block strictly contains is replaced by
slices of the other terms, after the span of the factors at $I$ has been represented by finitely many
points (\cref{lem:span-reps}). Removing a maximal block by slicing the other terms at finitely many points is
the fragmentation argument of \cite[Proposition~2.5, pp.~13--14]{Karam2023Interplay}. The result is used in
the proper-set and pair cases of the proof of \cref{thm:transposition}.

For $u\colon V^d\to K$ we say that $u$ is \emph{invariant under $\Fix(S,a)$} if $u\circ\pi=u$ for every
$\pi\in\Fix(S,a)$.

\begin{lemma}\label{lem:block-removal-step}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $W\subseteq V$, $T\colon V^d\to K$, $w\in\N$ and $I\subseteq\nset d$ nonempty, and let
$(t_k)_{k\in\iota}$ be an expansion of $T$ on $W$ of weight at most $w$ such that no block of any $t_k$
strictly contains $I$. Then there are $q\in\N$ with $q\le\card\iota$, points $y_0,\dots,y_{q-1}\in W^d$,
functions $\beta_0,\dots,\beta_{q-1}\colon V^d\to K$, each multilinear on $\cmpl I$, and a family
$(t'_k)_{k\in\kappa}$ of terms with $\card\kappa\le\card\iota+\card\iota^3$ which is an expansion on $W$ of
weight at most $w$ of the function
\[
x\longmapsto T(x)-\sum_{l<q}T\bigl(\pw Ix{y_l}\bigr)\,\beta_l(x),
\]
such that every block $J$ of every $t'_k$ satisfies $J\ne I$, and $J$ is a block of some $t_{k'}$ or
$J\subsetneq I$.
\item Let $S\subseteq I\subseteq\nset d$ with $\cmpl I\ne\emptyset$, $a,b\in S$ and $w\in\N$. Let
$\alpha\colon V^d\to K$ be multilinear on $\nset d$ and invariant under $\Fix(S,a)$, and let
$(t_k)_{k\in\iota}$ be an expansion of $\alpha-\alpha\circ\swap ab$ of weight at most $w$ such that no block
of any $t_k$ strictly contains $I$. Then there are $\gamma\colon V^d\to K$, multilinear on $\nset d$ and
invariant under $\Fix(S,a)$, with $\rk(\gamma)\le\card\iota$, and an expansion $(t'_k)_{k\in\kappa}$ of
$(\alpha-\gamma)-(\alpha-\gamma)\circ\swap ab$ of weight at most $w$ with
$\card\kappa\le\card\iota+\card\iota^3$, such that every block $J$ of every $t'_k$ satisfies $J\ne I$, and
$J$ is a block of some $t_{k'}$ or $J\subsetneq I$.
\end{enumerate}
\end{lemma}
% Lean: exists_slice_basis_block, fix_of_fix_subset, exists_block_removal_step (B0117/BlockRemoval.lean), exists_span_reps (B0055/SpanReps.lean), Term.cofactor_isMultilinearOn, Term.eval_piecewise_eq_cofactor, IsMultilinearOn.mul_of_disjoint (B0117/SliceBasis.lean), Term.eval_slice, Term.IsValid.slice, Term.two_le_card_slice, Term.eval_replace_eq, Term.IsValid.replace, Term.card_replace_ge, Term.weight_replace_lt, Term.withCoeff, Term.eval_withCoeff (B0055/Terms.lean), IsPartition.ssubset_of_two_le (B0055/Partition.lean), IsMultilinearOn.sum, IsMultilinearOn.const_mul, IsMultilinearOn.slice, piecewise_comp_perm (B0055/Forms.lean), decompOn_mul (B0117/SymmetricUpToRank.lean), fix_swap (B0117/PartialCocycle.lean)

\begin{proof}
(a) Let $G$ be the set of $k\in\iota$ with $I\in P(t_k)$ and $R=\iota\setminus G$. For $k\in G$ put
$A_k=f^{t_k}_I$. If $k\in R$, no block of $t_k$ contains $I$: a block $J\supseteq I$ is not $I$ since
$k\notin G$, and it does not strictly contain $I$ by hypothesis. Let $E$ be the $K$-vector space of all
functions $V^d\to K$. For $y\in W^d$ put
\[
u_y=\sum_{k\in G}\cof_I t_k(y)\,A_k\in E,
\]
a vector of the span of the family $(A_k)_{k\in G}$. By \cref{lem:span-reps}, applied to the map
$y\mapsto u_y$ on $W^d$ and the family $(A_k)_{k\in G}$, there are $q\le\card G\le\card\iota$, points
$y_0,\dots,y_{q-1}\in W^d$ and linear functionals $\varphi_0,\dots,\varphi_{q-1}$ on $E$ with
\begin{equation}\label{eq:removal-reps}
u_{y'}=\sum_{l<q}\varphi_l(u_{y'})\,u_{y_l}\qquad\text{for every }y'\in W^d.
\end{equation}
Put $\beta_l(x)=\sum_{k\in G}\cof_I t_k(x)\,\varphi_l(A_k)$. Every $t_k$ is valid on $\nset d$, so for
$k\in G$ the cofactor $\cof_I t_k$ is multilinear on $\cmpl I$ and
\begin{equation}\label{eq:removal-cof}
t_k\bigl(\pw Ixy\bigr)=\cof_I t_k(y)\,A_k(x)\qquad(x,y\in V^d)
\end{equation}
(\ref{F:surgery-d}); scalar multiples and finite sums of functions multilinear on $\cmpl I$ are multilinear
on $\cmpl I$, so every $\beta_l$ is multilinear on $\cmpl I$.

Let $x\in W^d$. For every $l$ the point $\pw Ix{y_l}$ lies in $W^d$, so
$T(\pw Ix{y_l})=\sum_{k\in G}t_k(\pw Ix{y_l})+\sum_{\rho\in R}t_\rho(\pw Ix{y_l})$, and by
\eqref{eq:removal-cof} the first sum is $u_{y_l}(x)$:
\begin{equation}\label{eq:removal-slice}
u_{y_l}(x)=T\bigl(\pw Ix{y_l}\bigr)-\sum_{\rho\in R}t_\rho\bigl(\pw Ix{y_l}\bigr).
\end{equation}
Since $\pw Ixx=x$, \eqref{eq:removal-cof} gives $\sum_{k\in G}t_k(x)=u_x(x)$. By
\eqref{eq:removal-reps} with $y'=x$, by the linearity of $\varphi_l$, which gives $\varphi_l(u_x)=\beta_l(x)$,
and by \eqref{eq:removal-slice},
\begin{equation}\label{eq:removal-sum}
\sum_{k\in G}t_k(x)=\sum_{l<q}\beta_l(x)\,T\bigl(\pw Ix{y_l}\bigr)
-\sum_{l<q}\sum_{k\in G}\sum_{\rho\in R}\cof_I t_k(x)\,\varphi_l(A_k)\,t_\rho\bigl(\pw Ix{y_l}\bigr).
\end{equation}

For $l<q$, $k\in G$ and $\rho\in R$ let $s_{l,k,\rho}$ be the term with the blocks and the factors of
$\slc_{I,y_l}(t_\rho)$ and with coefficient $-\varphi_l(A_k)$ times the coefficient of
$\slc_{I,y_l}(t_\rho)$, and put $t_{l,k,\rho}=\repl{t_k}I{s_{l,k,\rho}}$. Since $t_\rho$ is valid on
$\nset d$, $I\ne\emptyset$ and no block of $t_\rho$ contains $I$, the slice $\slc_{I,y_l}(t_\rho)$ is valid
on $I$ and has at least two blocks (\ref{F:surgery-a}); validity and the blocks do not depend on the
coefficient, so the same holds for $s_{l,k,\rho}$. As $I$ is a block of $t_k$, the replacement
$t_{l,k,\rho}$ is valid on $\nset d$, has at least two blocks (\ref{F:surgery-b}) and has weight smaller than
that of $t_k$ (\ref{F:weight}), hence at most $w$. By the value of a replacement and of a slice
(\ref{F:surgery-b}, \ref{F:surgery-a}),
\[
t_{l,k,\rho}(x)=-\cof_I t_k(x)\,\varphi_l(A_k)\,t_\rho\bigl(\pw Ix{y_l}\bigr)\qquad(x\in V^d).
\]
Let $\kappa$ be the disjoint union of $R$ and $\nset q\times G\times R$, with the terms $t_\rho$ on $R$ and
$t_{l,k,\rho}$ on $\nset q\times G\times R$. Then
$\card\kappa=\card R+q\,\card G\,\card R\le\card\iota+\card\iota^3$, every term of the family is valid on
$\nset d$ with at least two blocks and weight at most $w$, and for $x\in W^d$, writing
$T(x)=\sum_{k\in G}t_k(x)+\sum_{\rho\in R}t_\rho(x)$ and inserting \eqref{eq:removal-sum},
\[
T(x)-\sum_{l<q}T\bigl(\pw Ix{y_l}\bigr)\beta_l(x)=\sum_{\rho\in R}t_\rho(x)
+\sum_{l<q}\sum_{k\in G}\sum_{\rho\in R}t_{l,k,\rho}(x).
\]
A block of $t_\rho$, $\rho\in R$, is a block of some $t_{k'}$ and differs from $I$ since $\rho\notin G$. A block
of $t_{l,k,\rho}$ is either in $P(t_k)\setminus\{I\}$, hence a block of $t_k$ different from $I$, or a block
of $s_{l,k,\rho}$; the blocks of $s_{l,k,\rho}$ form a partition of $I$ with at least two members, so each of
them is a proper subset of $I$.

(b) The set $I$ is nonempty since $a\in S\subseteq I$. Apply (a) with $W=V$ and $T=\alpha-\alpha\circ\swap ab$;
it gives $q\le\card\iota$, points $y_l$, functions $\beta_l$ multilinear on $\cmpl I$ and the family
$(t'_k)_{k\in\kappa}$ with the stated bound and the stated property of its blocks. Since $\beta_l$ is
multilinear on $\cmpl I$, $\beta_l(x)$ depends only on the entries of $x$ outside $I$; so
$\beta_l(x\circ u)=\beta_l(x)$ for every $u\in\Fix(I)$. For every $y\in V^d$ the function
$x\mapsto\alpha(\pw Ixy)$ is multilinear on $I$ (\cref{lem:rank-transport}\ref{lem:rank-transport:mult-products-b}). Put
\[
\gamma(x)=\sum_{l<q}\alpha\bigl(\pw Ix{y_l}\bigr)\,\beta_l(x).
\]
Each summand is the product of a function multilinear on $I$ and a function multilinear on $\cmpl I$, two
disjoint nonempty sets with union $\nset d$; so it is multilinear on $\nset d$
(\cref{lem:rank-transport}\ref{lem:rank-transport:products-c}), and so is $\gamma$. By
\cref{lem:rank-transport}\ref{lem:rank-transport:products-a} each summand has $\rk\le1$, so
$\rk(\gamma)\le q\le\card\iota$ (\ref{F:decomp-closure-f}, \ref{F:decomp-closure-a}).

For $u\in\Fix(I)$ we have $\pw I{x\circ u}{y}=(\pw Ixy)\circ u$ (\ref{F:surgery-f}), hence
\begin{equation}\label{eq:removal-perm}
\gamma(x\circ u)=\sum_{l<q}\alpha\bigl((\pw Ix{y_l})\circ u\bigr)\,\beta_l(x)\qquad(u\in\Fix(I)).
\end{equation}
Every permutation fixing each point outside $S$ fixes each point outside $I\supseteq S$, so
$\Fix(S)\subseteq\Fix(I)$. For $u\in\Fix(S,a)$, \eqref{eq:removal-perm} and the invariance of $\alpha$
give $\gamma(x\circ u)=\gamma(x)$; so $\gamma$ is invariant under $\Fix(S,a)$. Since $a,b\in S$, the
transposition $\swap ab$ lies in $\Fix(S)\subseteq\Fix(I)$ (\ref{F:perm-facts-a}), and
\eqref{eq:removal-perm} gives
\begin{align*}
(\alpha-\gamma)(x)-(\alpha-\gamma)\bigl(x\circ\swap ab\bigr)
&=T(x)-\sum_{l<q}\Bigl(\alpha\bigl(\pw Ix{y_l}\bigr)-\alpha\bigl((\pw Ix{y_l})\circ\swap ab\bigr)\Bigr)\beta_l(x)\\
&=T(x)-\sum_{l<q}T\bigl(\pw Ix{y_l}\bigr)\beta_l(x).
\end{align*}
So $(t'_k)_{k\in\kappa}$ is an expansion of $(\alpha-\gamma)-(\alpha-\gamma)\circ\swap ab$ of weight at most
$w$.
\end{proof}

Applied first to all sets of one size and then to the sizes from $d-1$ downwards, the lemma bounds the size
of the blocks that contain $S$.

\begin{proposition}\label{prop:block-removal}
Let $S\subseteq\nset d$, $a,b\in S$ and $w\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Let $m\in\N$ and let $F$ be a finite set of subsets $I\subseteq\nset d$ with $S\subseteq I$,
$\card I=m$ and $\cmpl I\ne\emptyset$. Let $\alpha\colon V^d\to K$ be multilinear on $\nset d$ and invariant
under $\Fix(S,a)$, and let $(t_k)_{k\in\iota}$ be an expansion of $\alpha-\alpha\circ\swap ab$ of weight at
most $w$ in which every block $J$ with $S\subseteq J$ has $\card J\le m$. Then there are
$\gamma\colon V^d\to K$, multilinear on $\nset d$ and invariant under $\Fix(S,a)$, with
\[
\rk(\gamma)\le\card F\,(\card\iota+1)^{3^{\card F}},
\]
and an expansion $(t'_k)_{k\in\kappa}$ of $(\alpha-\gamma)-(\alpha-\gamma)\circ\swap ab$ of weight at most
$w$ with $\card\kappa+1\le(\card\iota+1)^{3^{\card F}}$, in which every block $J$ with $S\subseteq J$ has
$\card J\le m$ and no block belongs to $F$.
\item Let $n\in\N$, let $\alpha\colon V^d\to K$ be multilinear on $\nset d$ and invariant under $\Fix(S,a)$,
and let $(t_k)_{k\in\iota}$ be an expansion of $\alpha-\alpha\circ\swap ab$ of weight at most $w$. Then there
are $\gamma\colon V^d\to K$, multilinear on $\nset d$ and invariant under $\Fix(S,a)$, with
\[
\rk(\gamma)\le2^d\,n\,(\card\iota+1)^{(3^{2^d})^n},
\]
and an expansion $(t'_k)_{k\in\kappa}$ of $(\alpha-\gamma)-(\alpha-\gamma)\circ\swap ab$ of weight at most
$w$ with $\card\kappa+1\le(\card\iota+1)^{(3^{2^d})^n}$, in which every block $J$ with $S\subseteq J$ has
$\card J\le(d\tm1)\tm n$.
\end{enumerate}
\end{proposition}
% Lean: exists_block_removal_sets, exists_block_removal_levels, exists_block_removal_step (B0117/BlockRemoval.lean), IsPartition.ssubset_of_two_le (B0055/Partition.lean)

\begin{proof}
(a) Induction on $F$, for all $\alpha$ and all expansions at once; for $F=\emptyset$ take $\gamma=0$ and $t'=t$.
Let $F=F_0\cup\{I\}$ with $I\notin F_0$. The case $F_0$ gives $\gamma_1$ and an expansion $(t^1_k)_{k\in\kappa_1}$ of
$\alpha_1-\alpha_1\circ\swap ab$, $\alpha_1=\alpha-\gamma_1$, with $\rk(\gamma_1)\le\card{F_0}\,X$ and
$\card{\kappa_1}+1\le X$, where $X=(\card\iota+1)^{3^{\card{F_0}}}$. A block $J\supsetneq I$ of some $t^1_k$ would
contain $S$ and have more than $m$ elements; so \cref{lem:block-removal-step}(b) applies to $I$, $\alpha_1$ and
$(t^1_k)$ and gives $\gamma_2$ with $\rk(\gamma_2)\le\card{\kappa_1}$ and an expansion $(t'_k)_{k\in\kappa}$ of
$(\alpha-\gamma)-(\alpha-\gamma)\circ\swap ab$, where $\gamma=\gamma_1+\gamma_2$ is multilinear on $\nset d$ and
invariant under $\Fix(S,a)$, with $\card\kappa\le\card{\kappa_1}+\card{\kappa_1}^3$. With $Y=X^3=(\card\iota+1)^{3^{\card F}}$ we get
$\card\kappa+1\le(\card{\kappa_1}+1)^3\le Y$ and $\rk(\gamma)\le\card{F_0}\,X+X\le\card F\,Y$
(\ref{F:decomp-closure-d}, \ref{F:decomp-closure-a}). A block $J$ of some $t'_k$ differs from $I$ and is a block
of some $t^1_{k'}$ or a proper subset of $I$; in the second case $\card J<m$. In both cases $J\notin F$, and
$\card J\le m$ if $S\subseteq J$.

(b) Induction on $n$, for all $\alpha$ and all expansions at once. For $n=0$ take $\gamma=0$ and $t'=t$: every
block belongs to a partition of $\nset d$ with at least two members, so it has at most $d\tm1$ elements. For the
step, the case $n$ gives $\gamma_1$ and an expansion $(t^1_k)_{k\in\kappa_1}$ with $\rk(\gamma_1)\le2^dnX$ and
$\card{\kappa_1}+1\le X$, where $E=3^{2^d}$ and $X=(\card\iota+1)^{E^n}$, in which blocks containing $S$ have at
most $c=(d\tm1)\tm n$ elements. Apply (a) with $m=c$ and $F$ the set of $I\supseteq S$ with $\card I=c$ and
$\cmpl I\ne\emptyset$, so that $\card F\le2^d$ and $3^{\card F}\le E$. With $Y=X^E=(\card\iota+1)^{E^{n+1}}$ it gives
$\gamma=\gamma_1+\gamma_2$ and an expansion indexed by $\kappa$ with $\card\kappa+1\le X^{3^{\card F}}\le Y$ and
$\rk(\gamma)\le2^dnX+2^dY\le2^d(n+1)Y$, as $1\le X\le Y$. A block $J\supseteq S$ of the resulting expansion has $\card J\le c$, and
$\card J=c$ would put $J$ in $F$, since $J\ne\nset d$; so $\card J\le c\tm1=(d\tm1)\tm(n+1)$.
\end{proof}

%% file: sections/inner.tex
% Inner symmetrisation
This section combines \cref{sec:slices,sec:orbit}: after subtracting a coboundary of bounded rank, a
multilinear cocycle form has an expansion whose factors are symmetric on all blocks above a given size. A level
is treated one $\Fix(S)$-orbit at a time with \cref{prop:orbit-correction}(b) and \cref{prop:all-levels}(b)
(\cref{thm:inner}\ref{thm:inner:level-symmetrisation}), the levels are treated one after the other
(\cref{thm:inner}\ref{thm:inner:inner-partial}), and the full version
(\cref{thm:inner}\ref{thm:inner:inner}) is the case $S=\nset d$. The results are used in the cocycle reductions
of \cref{sec:reduction}, where the expansions with symmetric factors are the input of \cref{sec:topweight}. For a
function $B\colon V^d\to K$ we keep the notation $T_B=T-(B-B\circ\swap ab)$ of \cref{prop:orbit-correction}.

\begin{theorem}\label{thm:inner}
Let $a,b,c\in\nset d$ be distinct.
\begin{enumerate}[label=(\alph*),ref=(\alph*)]
\item\label{thm:inner:inner} Let $n<d$. There is $C\in\N$ such that for every field $K$, every vector space $V$
over $K$, every $T\colon V^d\to K$ that is multilinear on $\nset d$ and a cocycle form for $(a,b,c)$, every
$w\in\N$ and every expansion $(t_\mu)_{\mu\in\iota}$ of $T$ of weight at most $w$ there are $B\colon V^d\to K$,
multilinear on $\nset d$, with $B\circ u=B$ for every $u\in\Sym(\nset d)$ with $u(a)=a$ and
$\rk(B)\le\pB C{\card\iota}$, and an expansion $(t'_k)_{k\in\kappa}$ of $T_B$ of weight at most $w$ with
$\card\kappa\le\pB C{\card\iota}$ that is symmetric at every $J$ with $\card J\ge d-n$.
\item\label{thm:inner:level-symmetrisation} Let $S\subseteq\nset d$ with $a,b,c\in S$ and let $s\in\N$. For
every $n\in\N$ there is $C\in\N$ with the following property. Let $K$ be a field, $V$ a vector space over $K$,
$T\colon V^d\to K$ multilinear on $\nset d$ and a partial cocycle form for $(S,a,b,c)$, $w\in\N$, and
$(t_\mu)_{\mu\in\iota}$ an expansion of $T$ of weight at most $w$ such that
\begin{enumerate}[label=(H\arabic*)]
\item $t$ is $S$-symmetric at every $J$ with $\card J>s$;
\item no block of any $t_\mu$ contains $S$.
\end{enumerate}
Let $F$ be a finite family of subsets of $\nset d$ with $\card F\le n$ such that
\begin{enumerate}[label=(H\arabic*),start=3]
\item for every $J$ with $\card J=s$ and $J\notin F$ and every $g\in\Fix(S)$, $t$ is $S$-symmetric at $g(J)$.
\end{enumerate}
Then there are $B\colon V^d\to K$, multilinear on $\nset d$, with $B\circ u=B$ for every $u\in\Fix(S,a)$ and
$\rk(B)\le\pB C{\card\iota}$, and an expansion $(t'_k)_{k\in\kappa}$ of $T_B$ of weight at most $w$ with
$\card\kappa\le\pB C{\card\iota}$ that is $S$-symmetric at every $J$ with $\card J>s$ and at every $J$ with
$\card J=s$, no block of which contains $S$.
\item\label{thm:inner:inner-partial} Let $S\subseteq\nset d$ with $a,b,c\in S$. For every $n\in\N$ there is
$C\in\N$ such that for every field $K$, every vector space $V$ over $K$, every $T\colon V^d\to K$ that is
multilinear on $\nset d$ and a partial cocycle form for $(S,a,b,c)$, every $w\in\N$ and every expansion
$(t_\mu)_{\mu\in\iota}$ of $T$ of weight at most $w$ no block of which contains $S$, there are
$B\colon V^d\to K$, multilinear on $\nset d$, with $B\circ u=B$ for every $u\in\Fix(S,a)$ and
$\rk(B)\le\pB C{\card\iota}$, and an expansion $(t'_k)_{k\in\kappa}$ of $T_B$ of weight at most $w$ with
$\card\kappa\le\pB C{\card\iota}$, no block of which contains $S$, that is $S$-symmetric at every $J$ with
$\card J\ge d\tm n$.
\end{enumerate}
\end{theorem}
% Lean: inner_symmetrisation, polyBounded_inner_step (B0117/InnerSymmetrisation.lean), exists_level_symmetrisation, subset_map_of_fix, not_subset_map_of_fix, partial_inner_symmetrisation (B0117/PartialInnerSymmetrisation.lean)

\begin{proof}
All constants below are obtained from earlier ones by fixed sums, products and composites, so that the bounds
they give are again polynomial bounds, and $\pB Cr$ is nondecreasing in $C$ (\cref{sec:defs-bounds}).

\ref{thm:inner:level-symmetrisation} For $g\in\Fix(S)$ and $J\subseteq\nset d$: if $S\subseteq J$ then
$S\subseteq g(J)$, since $g(S)=S$; and if $S\not\subseteq J$ then $S\not\subseteq g(J)$, by the first statement for
$g^{-1}$.

Induction on $n$, the bound on the number of untreated sets. For $n=0$ we have $F=\emptyset$; take $C=1$, $B=0$
and $t'=t$, which is $S$-symmetric at every $J$ with $\card J=s$ by (H3) with $g=1$.

Let $C_1$ be the constant for $n$. There is $C_f$, depending only on $d$, such that
$\bigl(x+2\cdot2^dx^3+1+2(3x^2+x+2\cdot2^dx)\bigr)^{3^{2^d}}+2^dx\le\pB{C_f}x$ for every $x\in\N$, and there is
$C\ge\max(C_1,C_f)$, depending only on $C_1$ and $C_f$, with $\pB{C_f}x+\pB{C_1}y\le\pB Cx$ for all $x,y\in\N$ with
$y\le\pB{C_f}x$. Let $T$, $t$ and $F$ with $\card F\le n+1$ be given, and $R=\card\iota$. If $F=\emptyset$, the
case $n$ applies directly. Otherwise choose $J\in F$.

\emph{Trivial sets.} Suppose that $\card J\ne s$, or $S\subseteq J$, or $\card{J\cap S}\le1$. Then (H3) holds
for $F\setminus\{J\}$. Indeed, only $J'=J$ with $\card J=s$ is new; if $S\subseteq J$, then $S\subseteq g(J)$
for every $g\in\Fix(S)$, so by (H2) $g(J)$ is a block of no $t_\mu$; if $\card{J\cap S}\le1$, then
$\card{g(J)\cap S}=\card{g(J\cap S)}\le1$ (\ref{F:perm-facts-c}) and $t$ is $S$-symmetric at $g(J)$ by
\ref{F:vacuous-symmetry}. The case $n$ applied to $F\setminus\{J\}$ gives the claim.

\emph{The main case.} Let $\card J=s$, $S\not\subseteq J$ and $\card{J\cap S}\ge2$. Choose $x\in J\cap S$ and
$y\in S\setminus J$, and $g_0\in\Fix(S)$ with $g_0(x)=a$ and $g_0(y)=b$ (\ref{F:perm-extend}). Put $I=g_0(J)$.
Then $\card I=s$, $a\in I$, $b\notin I$ (as $y\notin J$), $S\not\subseteq I$, and
$J=g_0^{-1}(I)\in\orb_S(I)$.

\Cref{prop:orbit-correction}(b), applied to $T$, $t$ and $I$, gives $B_2$, multilinear and invariant under
$\Fix(S,a)$, with $\rk(B_2)\le2^dR$, and an expansion $t^2=(t^2_k)_{k\in\kappa_2}$ of $T_1=T_{B_2}$ of weight at
most $w$ with $\card{\kappa_2}\le R+2\cdot2^dR^3$, satisfying (i), (ii) and (iii) there with the constant
$N_2=2(3R^2+R+2\cdot2^dR)$. The function $T_1$ is multilinear on $\nset d$ and a partial cocycle form for
$(S,a,b,c)$ (\cref{lem:coboundary-cocycle}(b), \cref{lem:cocycle-calculus}(e)). Let $F_0=\orb_S(I)$, a family of
sets of size $s$ with $\card{F_0}\le2^d$. \Cref{prop:all-levels}(b), applied to $T_1$, $t^2$ and $F_0$ with $W=V$,
gives an expansion $t^3=(t^3_k)_{k\in\kappa_3}$ of $T_1$ of weight at most $w$ with
$\card{\kappa_3}+1+N_2\le(\card{\kappa_2}+1+N_2)^{3^{\card{F_0}}}$, $S$-symmetric at every $J'$ with
$\card{J'}>s$ and at every $J'\in F_0$, every block of which is contained in some $g(I)\in F_0$ or is a block of
$t^2$, and $S$-symmetric at every $J'\notin F_0$ of size $s$ at which $t^2$ is. In particular
$\card{\kappa_3}+2^dR\le\pB{C_f}R$.

No block of $t^3$ contains $S$: a block contained in $g(I)$ with $g\in\Fix(S)$ does not, as
$S\not\subseteq g(I)$, and the blocks of $t^2$ do not by (i). We check (H3) for $t^3$ and $F\setminus F_0$.
Let $\card{J'}=s$, $J'\notin F\setminus F_0$ and $g\in\Fix(S)$. If $J'\in F_0$, then $g(J')\in F_0$ and $t^3$
is $S$-symmetric at $g(J')$. If $J'\notin F_0$, then $J'\notin F$, and $g(J')\notin F_0$, for otherwise
$J'=g^{-1}(g(J'))\in F_0$. For every $g'\in\Fix(S)$, $t$ is $S$-symmetric at $g'(g(J'))=(g'g)(J')$ by (H3) for
$t$ and $F$. By \cref{prop:orbit-correction}(b)(ii), $t^2$ is $S$-symmetric at $g(J')$, and then so is $t^3$.
Finally $J\in F\cap F_0$, so $\card{F\setminus F_0}<\card F$, that is, $\card{F\setminus F_0}\le n$.

The case $n$, applied to $T_1$, $t^3$ and $F\setminus F_0$, gives $B_4$, multilinear and invariant under
$\Fix(S,a)$, with $\rk(B_4)\le\pB{C_1}{\card{\kappa_3}}$, and an expansion $t^4=(t^4_k)_{k\in\kappa_4}$ of
$(T_1)_{B_4}$ of weight at most $w$ with $\card{\kappa_4}\le\pB{C_1}{\card{\kappa_3}}$, $S$-symmetric at every
$J'$ with $\card{J'}\ge s$, no block of which contains $S$. Put $B=B_2+B_4$. It is multilinear on $\nset d$ and
invariant under $\Fix(S,a)$, $T_B=(T_1)_{B_4}$, and $\rk(B)\le2^dR+\pB{C_1}{\card{\kappa_3}}\le\pB CR$
(\ref{F:decomp-closure-d}, \ref{F:decomp-closure-a}), since $\card{\kappa_3}\le\pB{C_f}R$; also
$\card{\kappa_4}\le\pB CR$. So $B$ and $t^4$ have the required properties.

\ref{thm:inner:inner-partial} Induction on $n$. For $n=0$ take $C=1$, $B=0$ and $t'=t$; the only $J$ with
$\card J\ge d$ is $\nset d$, at which every expansion is $S$-symmetric (\ref{F:vacuous-symmetry}).

Let $C_1$ be the constant for $n$ and $C_2$ the constant of \ref{thm:inner:level-symmetrisation} for the level
$s=(d\tm n)\tm1$ and the bound $2^d$ on the size of the family, and choose $C\ge C_1$, depending only on $C_1$ and
$C_2$, with $\pB{C_1}x+\pB{C_2}y\le\pB Cx$ for all $x,y\in\N$ with $y\le\pB{C_1}x$. The case $n$ gives $B_1$ and an
expansion $t^1=(t^1_k)_{k\in\kappa_1}$ of $T_1=T_{B_1}$ with $\card{\kappa_1}\le\pB{C_1}{\card\iota}$, no block
of which contains $S$, $S$-symmetric at every $J$ with $\card J\ge d\tm n$, hence at every $J$ with $\card J>s$.
The function $T_1$ is multilinear and a partial cocycle form for $(S,a,b,c)$ (\cref{lem:coboundary-cocycle}(b),
\cref{lem:cocycle-calculus}(e)). Apply \ref{thm:inner:level-symmetrisation} to $T_1$, $t^1$ and the family $F$ of
all subsets of $\nset d$, which has $\card F=2^d$ elements and satisfies (H3) vacuously. It gives $B_2$ with
$\rk(B_2)\le\pB{C_2}{\card{\kappa_1}}$ and an expansion $t^2$ of $(T_1)_{B_2}$ of weight at most $w$ with at most
$\pB{C_2}{\card{\kappa_1}}\le\pB C{\card\iota}$ terms, no block of which contains $S$, $S$-symmetric at every $J$
with $\card J\ge s=d\tm(n+1)$. With $B=B_1+B_2$ we have $T_B=(T_1)_{B_2}$, $B\circ u=B$ for $u\in\Fix(S,a)$ and
$\rk(B)\le\pB{C_1}{\card\iota}+\pB{C_2}{\card{\kappa_1}}\le\pB C{\card\iota}$ (\ref{F:decomp-closure-d},
\ref{F:decomp-closure-a}).

\ref{thm:inner:inner} This is \ref{thm:inner:inner-partial} with $S=\nset d$: no block of a term of an expansion
contains $\nset d$, since such a block would be $\nset d$ itself and the term, valid on $\nset d$, would have one
block; a cocycle form for $(a,b,c)$ is a partial cocycle form for $(\nset d,a,b,c)$; $\Fix(\nset d,a)$ is the set of
permutations fixing $a$; and $\nset d$-symmetry at a block is symmetry at that block; finally $d\tm n=d-n$.
\end{proof}

%% file: sections/topweight.tex
% Top-weight coefficients
Let $T$ have an expansion of weight at most $w+1$ whose factors are symmetric on their blocks, as produced
in \cref{sec:inner}. This section shows that, up to an expansion of weight at most $w$, $T$ is a combination
$\sum_LC(L)\,\lab gL$ of labelled products of finitely many symmetric forms. A prescribed finite family of
three-term relations among the relabellings of $T$ can be imposed simultaneously on the coefficient function
(\cref{prop:top-coefficients} and its graded version \cref{prop:top-coefficients-partial}). We also obtain a
version for permutation differences that have expansions of lower weight (\cref{prop:top-weight-relations}).
The argument extends \cite[Proposition~5.1]{Li2026Symmetric}. In \cref{sec:labels,sec:topstep} the cocycle
relations (C1) to (C3) turn $C$ into a label cocycle, which is then integrated.

For a form $g=(s,F)$ we say that $g$ is multilinear, or symmetric, if $F$ is multilinear on $\nset s$, or
symmetric on $\nset s$; symmetry in the positions at least $p$ is that of \cref{sec:tools-upper}. In the following
lemma and in the rest of the section $\Lambda$ is a finite set, $g\colon\Lambda\to\Forms$, $\pi\colon\Lambda\to\N$
and $S\subseteq\nset d$; sums $\sum_L$ run over all labellings $L$ of $\nset d$ with labels in $\Lambda$.
Coefficient functions $A,C,E$ assign an element of $K$ to every such labelling.

\begin{lemma}\label{lem:labelled-sums}
\begin{enumerate}[label=(\alph*)]
\item Let $F_{g(x)}$ be multilinear on $\nset{s_{g(x)}}$ for every $x\in\Lambda$. If $\supp L$ is a partition of $\nset d$,
then $\labS Sg\pi L$ is multilinear on $\nset d$. If $C(L)=0$ for every $L$ whose support is not a partition of
$\nset d$, then $\sum_LC(L)\lab gL$ and $\sum_LC(L)\labS Sg\pi L$ are multilinear on $\nset d$.
\item Let $F_{g(x)}$ be multilinear on $\nset{s_{g(x)}}$ for every $x$, and let $A(L)=0$ for every $L$ whose support is
not a partition of $\nset d$ or has fewer than two members. Then
$\rk\bigl(\sum_LA(L)\lab gL\bigr)\le(\card\Lambda+1)^{2^d}$ and
$\rk\bigl(\sum_LA(L)\labS Sg\pi L\bigr)\le(\card\Lambda+1)^{2^d}$.
\item For all $a,b\in\nset d$ and every labelling $L$, $\act{\swap ab}{(\act{\swap ab}L)}=L$. Let $F_{g(x)}$ be symmetric
for every $x$, and let $\sigma\in\Sym(\nset d)$ and $h\in V^d$.
\begin{enumerate}[label=(c\arabic*)]
\item If $C(\act\rho L)=C(L)$ for every $\rho\in\Sym(\nset d)$ and every $L$ whose support is a partition of $\nset d$, and
$C(L)=0$ for every other $L$, then $\sum_LC(L)\lab gL(h\circ\sigma)=\sum_LC(L)\lab gL(h)$.
\item If $A(\act\sigma L)=A(L)$ for every $L$, then $\sum_LA(L)\lab gL(h\circ\sigma)=\sum_LA(L)\lab gL(h)$.
\item For every $A$ and $a,b\in\nset d$,
$\sum_LA(L)\lab gL(h\circ\swap ab)=\sum_LA(\act{\swap ab}L)\lab gL(h)$.
\end{enumerate}
\item Let $S$ be an upper set, let $F_{g(x)}$ be symmetric in its positions at least $\pi(x)$ for every $x$, and let
$\sigma\in\Fix(S)$ and $h\in V^d$.
\begin{enumerate}[label=(d\arabic*)]
\item $\labS Sg\pi{\act\sigma L}(h)=\labS Sg\pi L(h\circ\sigma)$ for every $L$.
\item For every $E$, $\sum_LE(L)\labS Sg\pi L(h\circ\sigma)=\sum_LE(\act{\sigma^{-1}}L)\labS Sg\pi L(h)$.
\item If $C(\act\sigma L)=C(L)$ for every $L$ whose support is a partition of $\nset d$, and $C(L)=0$ for every other $L$,
then $\sum_LC(L)\labS Sg\pi L(h\circ\sigma)=\sum_LC(L)\labS Sg\pi L(h)$.
\item For every $A$ and $a,b\in S$,
$\sum_LA(L)\labS Sg\pi L(h\circ\swap ab)=\sum_LA(\act{\swap ab}L)\labS Sg\pi L(h)$.
\end{enumerate}
\end{enumerate}
\end{lemma}
% Lean: sum_labelEval_comp_perm, sum_labelEval_isMultilinearOn (B0117/Labelling.lean), sum_labelEval_comp_of, decompOn_sum_labelEval (B0117/CocycleReduction.lean), permLabel_swap_swap, sum_labelEval_comp_swap (B0117/CocycleStep.lean), labelEvalSdiff_isMultilinearOn, labelEvalSdiff_permLabel, sum_labelEvalSdiff_comp_perm, sum_labelEvalSdiff_isMultilinearOn (B0117/PartialLabelling.lean), decompOn_sum_labelEvalSdiff (B0117/PartialCocycleReduction.lean), sum_labelEvalSdiff_comp_swap (B0117/PartialCocycleStep.lean), sum_labelEvalSdiff_comp_perm_eq (B0117/TwoBlockPrimitive.lean)

\begin{proof}
(a) The factors $\blkS S{\pi(L(B))}{F_{g(L(B))}}B$, $B\in\supp L$, are multilinear on $B$ by \cref{lem:upper-sets}(g), so
their product over the partition $\supp L$ is multilinear on $\nset d$
(\cref{lem:rank-transport}\ref{lem:rank-transport:mult-products-a}). In the sums only labellings whose support is a
partition contribute, and finite sums and scalar multiples of functions multilinear on $\nset d$ are multilinear on
$\nset d$; for $\lab gL$ use \cref{lem:rank-transport}\ref{lem:rank-transport:label-facts-c}.

(b) Let $L$ be a labelling whose support is a partition of $\nset d$ with at least two members. The term with blocks
$\supp L$, factor $\blk{F_{g(L(B))}}B$ (resp.\ $\blkS S{\pi(L(B))}{F_{g(L(B))}}B$) at $B$ and coefficient $A(L)$ is valid on
$\nset d$ and has value $A(L)\lab gL$ (resp.\ $A(L)\labS Sg\pi L$), so this summand has $\rk\le1$ by
\cref{lem:rank-transport}\ref{lem:rank-transport:products-b}; every other summand is $0$. There are
$(\card\Lambda+1)^{2^d}$ labellings, and \ref{F:decomp-closure-f}, \ref{F:decomp-closure-b} apply.

(c) The first statement is \ref{F:label-action}: $\swap ab\swap ab=1$. In (c2) and (c3), reindex the sum by the
bijection $L\mapsto\act\sigma L$, resp.\ $L\mapsto\act{\swap ab}L$, of the set of labellings and use
\cref{lem:rank-transport}\ref{lem:rank-transport:label-facts-a}: $\lab g{\act\sigma L}(h)=\lab gL(h\circ\sigma)$; in
(c2) moreover $A(\act\sigma L)=A(L)$. For (c1) it suffices by (c2) to show $C(\act\sigma L)=C(L)$ for every $L$. This
is the hypothesis if $\supp L$ is a partition; otherwise $\supp(\act\sigma L)$ is not a partition either, since
$L=\act{\sigma^{-1}}{(\act\sigma L)}$ and \cref{lem:rank-transport}\ref{lem:rank-transport:label-facts-d} would make
$\supp L$ a partition, and both values are $0$.

(d) (d1) Reindex the product defining $\labS Sg\pi{\act\sigma L}$ by $B=\sigma(C)$ and apply \cref{lem:upper-sets}(c) to
each factor. (d2) Reindex by $L\mapsto\act{\sigma^{-1}}L$ and use (d1) with
$\act\sigma{(\act{\sigma^{-1}}L)}=L$ (\ref{F:label-action}). (d3) As in (c1), $C(\act\sigma L)=C(L)$ for every $L$,
and the reindexing by $L\mapsto\act\sigma L$ together with (d1) gives the identity. (d4) $\swap ab\in\Fix(S)$ by
\ref{F:perm-facts-a}; reindex by $L\mapsto\act{\swap ab}L$ and use (d1) and the first statement of (c).
\end{proof}

\begin{proposition}\label{prop:top-coefficients}
Let $T\colon V^d\to K$, $w\in\N$, $R$ a finite set, and $\varepsilon\colon R\times\nset3\to K$ and
$\sigma\colon R\times\nset3\to\Sym(\nset d)$ such that
\[
\sum_{k<3}\varepsilon_{r,k}\,T(h\circ\sigma_{r,k}^{-1})=0\qquad\text{for every }r\in R\text{ and }h\in V^d.
\]
Let $(t_a)_{a\in\iota}$ be an expansion of $T$ of weight at most $w+1$ such that every factor $f^{t_a}_B$,
$B\in P(t_a)$, is symmetric on $B$, and put $N=\card\iota$. There are a finite set $\Lambda$ with
$\card\Lambda\le(d+1)(N2^d)$, a map $g\colon\Lambda\to\Forms$ with $g(x)$ multilinear and symmetric for every
$x\in\Lambda$, a function $C$ from the labellings of $\nset d$ with labels in $\Lambda$ to $K$, and an expansion
$(t'_k)_{k\in\kappa}$ of $h\mapsto T(h)-\sum_LC(L)\lab gL(h)$ of weight at most $w$ with
\[
\card\kappa\le N+N2^d\bigl(\card R\,2^{2^d}(3N+1)^d(3N)\bigr),
\]
such that
\begin{enumerate}[label=(\roman*)]
\item $\sum_{k<3}\varepsilon_{r,k}\,C(\act{\sigma_{r,k}}L)=0$ for every $r\in R$ and every labelling $L$;
\item $C(L)=0$ if $\supp L$ is not a partition of $\nset d$ or $\wt\supp L\ne w+1$;
\item $C(L)=0$ if $\card{\supp L}<2$.
\end{enumerate}
\end{proposition}
% Lean: exists_top_coefficients (B0117/CocycleTop.lean), blockEval_isMultilinearOn, blockEval_transport (B0055/Forms.lean), transportLinear_of_card, transportLinear_of_card_ne, image_map_image_map_symm, prod_ite_mem (B0055/TopWeight.lean), weight_image_map (B0055/Partition.lean), Labelling.supp_permLabel (B0055/SymProd.lean)

In the graded version the blocks are graded by the pair $(\card B,\card{B\setminus S})$, and the forms are
symmetric only in their positions at least the second grade; the labelled products are the graded ones of
\cref{def:labelling}(d).

\begin{proposition}\label{prop:top-coefficients-partial}
Let $S\subseteq\nset d$ be an upper set, $T\colon V^d\to K$, $w\in\N$, $R$ a finite set, and
$\varepsilon\colon R\times\nset3\to K$ and $\sigma\colon R\times\nset3\to\Fix(S)$ such that
$\sum_{k<3}\varepsilon_{r,k}\,T(h\circ\sigma_{r,k}^{-1})=0$ for every $r\in R$ and $h\in V^d$. Let
$(t_a)_{a\in\iota}$ be an expansion of $T$ of weight at most $w+1$ such that every factor $f^{t_a}_B$,
$B\in P(t_a)$, is symmetric on $B\cap S$ and no block of any $t_a$ contains $S$, and put $N=\card\iota$. There
are a finite set $\Lambda$ with $\card\Lambda\le(d+1)(d+1)(N2^d)$, maps $g\colon\Lambda\to\Forms$ and
$\pi\colon\Lambda\to\N$ such that every $F_{g(x)}$ is multilinear on $\nset{s_{g(x)}}$ and symmetric in its
positions at least $\pi(x)$, a function $C$ from the labellings of $\nset d$ with labels in $\Lambda$ to $K$,
and an expansion $(t'_k)_{k\in\kappa}$ of $h\mapsto T(h)-\sum_LC(L)\labS Sg\pi L(h)$ of weight at most $w$, no
block of which contains $S$, with
\[
\card\kappa\le N+N2^d\bigl(\card R\,2^{2^d}(3N+1)^d(3N)\bigr),
\]
such that
\begin{enumerate}[label=(\roman*)]
\item $\sum_{k<3}\varepsilon_{r,k}\,C(\act{\sigma_{r,k}}L)=0$ for every $r\in R$ and every labelling $L$;
\item $C(L)=0$ if $\supp L$ is not a partition of $\nset d$ or $\wt\supp L\ne w+1$;
\item $C(L)=0$ if $\card{\supp L}<2$;
\item $C(L)=0$ if some $B\in\supp L$ contains $S$.
\end{enumerate}
\end{proposition}
% Lean: exists_partial_top_coefficients (B0117/PartialCocycleTop.lean), blockEval_transport (B0055/Forms.lean), transportLinear_of_card, transportLinear_of_card_ne, image_map_image_map_symm, prod_ite_mem (B0055/TopWeight.lean), weight_image_map (B0055/Partition.lean), Labelling.supp_permLabel (B0055/SymProd.lean)

The coefficient $C(L)$ is read off by applying, at each block, a linear form that kills a prescribed finite set of
functions. \Cref{lem:generators} turns each relation into the statement that every such choice of forms which
vanishes on finitely many generators also annihilates the top-weight part of the relation; it needs neither
high rank nor linear independence of the factors of the expansion. Taking all generators of all relations at
once, and representatives of the factors modulo their span, therefore gives one coefficient function that
satisfies every relation simultaneously.

\begin{proof}[Proof of \cref{prop:top-coefficients-partial}]
Write $t_a=(P_a,f^a,c_a)$ and $M=3N$. We use the following facts. For a function $F\colon V^s\to K$ multilinear on
$\nset s$ the graded block value $\blkS SpFB$ is multilinear on $B$ (\cref{lem:upper-sets}(g)); for $f$ multilinear
on $B$ with $\card B=s$, $\blk{\trl sB(f)}B=f$; $\trl sB=\trf{\enum B}{\cdot}$ if $\card B=s$ and $\trl sB=0$
otherwise (\cref{def:transport}); for $\rho\in\Sym(\nset d)$ and a finite set $P$ of subsets of $\nset d$, the
image $\rho(P)=\{\rho(B):B\in P\}$ satisfies $\rho^{-1}(\rho(P))=P$ and $\wt\rho(P)=\wt P$; and
$\supp(\act\rho L)=\rho(\supp L)$.

\emph{Step 1: relation families.} For $r\in R$ let $\mathrm{rel}_r$ be the family indexed by
$\nset3\times\iota$ with $\mathrm{rel}_{r,(k,a)}=\tperm{t_a}{\sigma_{r,k}^{-1}}\langle\varepsilon_{r,k}c_a\rangle$
(notation of \cref{sec:slices}). By \ref{F:surgery-c}, $\mathrm{rel}_{r,(k,a)}(h)=\varepsilon_{r,k}\,t_a(h\circ\sigma_{r,k}^{-1})$,
every term is valid on $\nset d$ with weight $\wt P_a\le w+1$, and
$\sum_{(k,a)}\mathrm{rel}_{r,(k,a)}(h)=\sum_k\varepsilon_{r,k}T(h\circ\sigma_{r,k}^{-1})=0$. The family has $M$ terms.

\emph{Step 2: generators.} Let $r\in R$ and let $P$ be a partition of $\nset d$ with $\wt P=w+1$.
\Cref{lem:generators} with $W=V$, $n=d$ and $J=\nset d$, applied to $\mathrm{rel}_r$ and $P$, gives pairs
$(B_j,\gamma_j)$, $j\in\kappa_{r,P}$, with $\card{\kappa_{r,P}}+1\le(M+1)^d$, $\gamma_j$ multilinear on $B_j$
and $\rk_{B_j}(\gamma_j)\le M$, such that for every family $(\psi_B)_B$ of linear forms on the functions
$V^d\to K$ with $\psi_{B_j}(\gamma_j)=0$ for every $j\in\kappa_{r,P}$,
\begin{equation}\label{eq:topweight-gen}
\sum_{(k,a):\,P(\mathrm{rel}_{r,(k,a)})=P}\varepsilon_{r,k}c_a\prod_{B\in P}\psi_B\bigl(f^{\mathrm{rel}_{r,(k,a)}}_B\bigr)=0 .
\end{equation}
For the other $P$ let $\kappa_{r,P}=\emptyset$. Let $\Gamma$ be the disjoint union of the $\kappa_{r,P}$ over
$r\in R$ and all sets $P$ of subsets of $\nset d$; then $\card\Gamma\le\card R\,2^{2^d}(M+1)^d$.

\emph{Step 3: representatives.} For $s,p\in\N$ let $E_s$ be the space of functions $V^s\to K$ and
$\mathcal N_{s,p}$ the span of the $\trlS Ssp{B_j}(\gamma_j)$, $j\in\Gamma$. Let $\tau_{s,p}$ be the set of pairs
$(a,B)$ with $\wt P_a=w+1$, $B\in P_a$, $\card B=s$ and $\card{B\setminus S}=p$, so $\card{\tau_{s,p}}\le N2^d$, and
put $\mathrm{fac}(a,B)=\trl sB(f^a_B)\in E_s$. By \cref{lem:span-reps}, applied in $E_s/\mathcal N_{s,p}$ to the
classes of the $\mathrm{fac}(\theta)$, there are $q_{s,p}\le\card{\tau_{s,p}}$, elements
$\theta_{s,p,0},\dots,\theta_{s,p,q_{s,p}-1}$ of $\tau_{s,p}$ and linear forms $\varphi_{s,p,l}$ on $E_s$ vanishing on
$\mathcal N_{s,p}$ such that
\begin{equation}\label{eq:topweight-reps}
\mathrm{fac}(\theta)-\sum_{l<q_{s,p}}\varphi_{s,p,l}(\mathrm{fac}(\theta))\,\mathrm{fac}(\theta_{s,p,l})\in\mathcal N_{s,p}
\qquad(\theta\in\tau_{s,p}).
\end{equation}

\emph{Step 4: labels and forms.} Let $\Lambda=\{(s,p,l):s,p\le d,\ l<q_{s,p}\}$, so
$\card\Lambda\le(d+1)(d+1)(N2^d)$, $g(s,p,l)=(s,\mathrm{fac}(\theta_{s,p,l}))$ and $\pi(s,p,l)=p$. If
$\theta_{s,p,l}=(a,B)$, then $F_{g(x)}=\trf{\enum B}{f^a_B}$ is multilinear
(\cref{lem:rank-transport}\ref{lem:rank-transport:transport-facts-a}) and, as $f^a_B$ is symmetric on $B\cap S$ and
$\card{B\setminus S}=p$, symmetric in its positions at least $p$ (\cref{lem:upper-sets}(d)). For $x=(s,p,l)\in\Lambda$
and $B\subseteq\nset d$ let $\psi_{x,B}=\varphi_{s,p,l}\circ\trlS SspB$, a linear form on the functions $V^d\to K$.

\emph{Step 5: the coefficients.} For a labelling $L$ put
\[
C(L)=\sum_{a:\ P_a=\supp L,\ \wt P_a=w+1}c_a\prod_{B\in\supp L}\psi_{L(B),B}(f^a_B).
\]
If $C(L)\ne0$, some $a$ has $P_a=\supp L$ and $\wt P_a=w+1$; since $P_a$ is a partition of $\nset d$ with at
least two blocks, none of which contains $S$, this proves (ii), (iii) and (iv).

\emph{Step 6: the relations.} Let $\rho\in\Fix(S)$ and let $L$ be a labelling such that $\supp L$ is a
partition of $\nset d$ of weight $w+1$. We claim
\begin{equation}\label{eq:topweight-reindex}
\sum_{a:\ P(\tperm{t_a}{\rho^{-1}})=\supp L}c_a\prod_{B\in\supp L}\psi_{L(B),B}\bigl(f^{\tperm{t_a}{\rho^{-1}}}_B\bigr)
=C(\act\rho L).
\end{equation}
The blocks of $\tperm{t_a}{\rho^{-1}}$ are $\rho^{-1}(P_a)$, so $P(\tperm{t_a}{\rho^{-1}})=\supp L$ holds exactly if
$P_a=\rho(\supp L)=\supp(\act\rho L)$, and then $\wt P_a=\wt\supp L=w+1$; so both sides run over the same $a$.
For such $a$ we reindex the product by $B=\rho^{-1}(B_0)$, $B_0\in P_a$. The factor of $\tperm{t_a}{\rho^{-1}}$ on
$\rho^{-1}(B_0)$ is $f^a_{B_0}\circ\rho^{-1}$, and $L(\rho^{-1}(B_0))=(\act\rho L)(B_0)$; since $f^a_{B_0}$ is
symmetric on $B_0\cap S$ and $\rho^{-1}\in\Fix(S)$, \cref{lem:upper-sets}(e) gives
$\trlS Ssp{\rho^{-1}(B_0)}(f^a_{B_0}\circ\rho^{-1})=\trlS Ssp{B_0}(f^a_{B_0})$ for all $s,p$, hence
$\psi_{x,\rho^{-1}(B_0)}(f^a_{B_0}\circ\rho^{-1})=\psi_{x,B_0}(f^a_{B_0})$. This proves \eqref{eq:topweight-reindex}.

Now let $r\in R$ and let $L$ be a labelling. Suppose first that $\supp L$ is a partition of weight $w+1$. Put
$\psi_B=\psi_{L(B),B}$ for $B\in\supp L$ and $\psi_B=0$ otherwise. Then $\psi_{B_j}(\gamma_j)=0$ for every
$j\in\kappa_{r,\supp L}$: either $\psi_{B_j}=0$, or $\psi_{B_j}(\gamma_j)=\varphi_{s,p,l}(\trlS Ssp{B_j}(\gamma_j))=0$ for
$L(B_j)=(s,p,l)$, as $\trlS Ssp{B_j}(\gamma_j)\in\mathcal N_{s,p}$. So \eqref{eq:topweight-gen} holds for
$(r,\supp L)$. Grouping its terms by $k$ and using \eqref{eq:topweight-reindex} with $\rho=\sigma_{r,k}$, it reads
$\sum_k\varepsilon_{r,k}C(\act{\sigma_{r,k}}L)=0$. Otherwise $\supp L$ is not a partition of weight $w+1$, and
neither is $\supp(\act{\sigma_{r,k}}L)$, by \cref{lem:rank-transport}\ref{lem:rank-transport:label-facts-d} applied
to $\act{\sigma_{r,k}}L$ and $\sigma_{r,k}^{-1}$; by (ii) all $C(\act{\sigma_{r,k}}L)$ vanish. This proves (i).

\emph{Step 7: pure parts and remainders.} For $a\in\iota$ and $B\subseteq\nset d$ put
\[
\mathrm{pr}_{a,B}(h)=\sum_{x\in\Lambda}\psi_{x,B}(f^a_B)\,\blkS S{\pi(x)}{F_{g(x)}}B(h),\qquad
\mathrm{nr}_{a,B}=f^a_B-\mathrm{pr}_{a,B}.
\]
Both are multilinear on $B$ when $B\in P_a$. We claim that $\rk_B(\mathrm{nr}_{a,B})\le\card\Gamma M$ when
$\wt P_a=w+1$ and $B\in P_a$. Let $s=\card B$, $p=\card{B\setminus S}$ and $\theta=(a,B)\in\tau_{s,p}$. Only the labels
$(s,p,l)$ contribute to $\mathrm{pr}_{a,B}$, by \cref{lem:upper-sets}(i) and $\trl{s'}B=0$ for $s'\ne s$; for them
$\psi_{x,B}=\varphi_{s,p,l}\circ\trl sB$ and $\blkS SpFB=\blk FB$. So
$\mathrm{pr}_{a,B}=\sum_l\varphi_{s,p,l}(\mathrm{fac}(\theta))\,\blk{\mathrm{fac}(\theta_{s,p,l})}B$, while
$\blk{\mathrm{fac}(\theta)}B=f^a_B$. By \eqref{eq:topweight-reps} there are $\alpha_j\in K$ with
$\mathrm{fac}(\theta)-\sum_l\varphi_{s,p,l}(\mathrm{fac}(\theta))\mathrm{fac}(\theta_{s,p,l})
=\sum_{j\in\Gamma}\alpha_j\trlS Ssp{B_j}(\gamma_j)$. Taking block values at $B$
(\cref{lem:rank-transport}\ref{lem:rank-transport:transport-facts-e}) gives
$\mathrm{nr}_{a,B}=\sum_j\alpha_j\blk{\trlS Ssp{B_j}(\gamma_j)}B$, and each summand has $\rk_B\le M$ by
\cref{lem:upper-sets}(j); so $\rk_B(\mathrm{nr}_{a,B})\le\card\Gamma M$ (\ref{F:decomp-closure-e},
\ref{F:decomp-closure-f}). Choose such decompositions, by terms $\rho_{a,B,j}$, $j\in\kappa_{a,B}$, with
$\card{\kappa_{a,B}}\le\card\Gamma M$, each valid on $B$ with at least two blocks.

\emph{Step 8: the expansion.} Let $\wt P_a=w+1$. Expanding the product of the sums
$f^a_B=\mathrm{pr}_{a,B}+\mathrm{nr}_{a,B}$,
\[
t_a(h)=c_a\prod_{B\in P_a}\mathrm{pr}_{a,B}(h)+\sum_{Q\subsetneq P_a}c_a\prod_{B\in Q}\mathrm{pr}_{a,B}(h)\prod_{B\in P_a\setminus Q}\mathrm{nr}_{a,B}(h).
\]
By \cref{lem:rank-transport}\ref{lem:rank-transport:label-facts-b} and the definition of the graded labelled
product as the product of the graded block values,
$c_a\prod_{B\in P_a}\mathrm{pr}_{a,B}(h)=\sum_{L:\,\supp L=P_a}c_a\prod_{B\in\supp L}\psi_{L(B),B}(f^a_B)\,\labS Sg\pi L(h)$,
and summing over the $a$ with $\wt P_a=w+1$ and exchanging the sums gives $\sum_LC(L)\labS Sg\pi L(h)$. For
$Q\subsetneq P_a$ choose $B_0=B_0(a,Q)\in P_a\setminus Q$, let $b_{a,Q}$ be the term with blocks $P_a$,
factors $\mathrm{pr}_{a,B}$ for $B\in Q$ and $\mathrm{nr}_{a,B}$ for $B\notin Q$, and coefficient $c_a$, which is
valid on $\nset d$, and put $u_{a,Q,j}=\repl{b_{a,Q}}{B_0}{\rho_{a,B_0,j}}$. Then
$\sum_ju_{a,Q,j}(h)=c_a\prod_{B\in Q}\mathrm{pr}_{a,B}(h)\prod_{B\in P_a\setminus Q}\mathrm{nr}_{a,B}(h)$
(\ref{F:surgery-b}), and each $u_{a,Q,j}$ is valid on $\nset d$ with at least two blocks and weight less than
$\wt P_a=w+1$ (\ref{F:surgery-b}, \ref{F:weight}). The family $t'$ consists of the $t_a$ with $\wt P_a\ne w+1$,
which have weight at most $w$, and the $u_{a,Q,j}$. It is an expansion of $T-\sum_LC(L)\labS Sg\pi L$ of weight
at most $w$. Its blocks are blocks of some $t_a$ or blocks of some $\rho_{a,B_0,j}$, which are contained in
$B_0\in P_a$; so none contains $S$. A partition of $\nset d$ has at most $d$ blocks, so there are at most $2^d$
sets $Q$ for each $a$, and
\[
\card\kappa\le N+N2^d\card\Gamma M\le N+N2^d\bigl(\card R\,2^{2^d}(3N+1)^d(3N)\bigr).\qedhere
\]
\end{proof}

\begin{proof}[Proof of \cref{prop:top-coefficients}]
Run the proof of \cref{prop:top-coefficients-partial} with $S=\nset d$, an upper set with $\Fix(\nset d)=\Sym(\nset d)$;
the factors are symmetric on $B\cap\nset d=B$, and no block of a term of an expansion contains $\nset d$, since
such a block would be $\nset d$ itself and the term would have one block. As $\card{B\setminus\nset d}=0$ for every
$B$, the sets $\tau_{s,p}$ with $p\ge1$ are empty, so every label has the form $(s,0,l)$ and we write it $(s,l)$;
then $\card\Lambda\le(d+1)(N2^d)$, every $F_{g(x)}$ is symmetric in its positions at least $0$, that is, symmetric,
and $\pi=0$. Since $\blkS{\nset d}0FB=\blk FB$ and $\trlS{\nset d}s0B=\trl sB$ for every $B$
(\cref{def:transport}), $\labS{\nset d}g\pi L=\lab gL$ for every $L$. Parts (i) to (iii) of
\cref{prop:top-coefficients-partial} are (i) to (iii).
\end{proof}

\begin{proposition}\label{prop:top-weight-relations}
Let $W\subseteq V$ with $0\in W$, $T\colon V^d\to K$ and $w,N_1\in\N$. Suppose that for every
$\sigma\in\Sym(\nset d)$ there is a family $(R^\sigma_b)_{b\in\rho_\sigma}$ of at most $N_1$ terms, each valid on
$\nset d$ and of weight at most $w$, with $T(h)-T(h\circ\sigma)=\sum_bR^\sigma_b(h)$ for every $h\in W^d$. Let
$(t_a)_{a\in\iota}$ be an expansion of $T$ on $W$ of weight at most $w+1$ such that every factor $f^{t_a}_B$,
$B\in P(t_a)$, is symmetric on $B$, and put $N=\card\iota$. There are a finite set $\Lambda$ with
$\card\Lambda\le(d+1)(N2^d)$, a map $g\colon\Lambda\to\Forms$ with $g(x)$ multilinear and symmetric for every
$x\in\Lambda$, a function $C$ from the labellings of $\nset d$ with labels in $\Lambda$ to $K$, and an expansion
$(t'_k)_{k\in\kappa}$ of $h\mapsto T(h)-\sum_LC(L)\lab gL(h)$ on $W$ of weight at most $w$ with
\[
\card\kappa\le N+N2^d\bigl(d!\,2^{2^d}(2N+N_1+1)^d(2N+N_1)\bigr),
\]
such that $C(\act\sigma L)=C(L)$ for every $\sigma\in\Sym(\nset d)$ and every labelling $L$ for which $\supp L$
is a partition of $\nset d$, and $C(L)=0$ for every $L$ for which $\supp L$ is not a partition of $\nset d$.
\end{proposition}
% Lean: exists_top_weight_reduction_of_relations (B0117/TopWeight.lean), blockEval_isMultilinearOn, blockEval_transport (B0055/Forms.lean), transportLinear_of_card, transportLinear_of_card_ne, image_map_image_map_symm, prod_ite_mem (B0055/TopWeight.lean), weight_image_map (B0055/Partition.lean), Labelling.supp_permLabel (B0055/SymProd.lean)

\begin{proof}
We follow the proof of \cref{prop:top-coefficients}, that is, of \cref{prop:top-coefficients-partial} with
$S=\nset d$, with $M=2N+N_1$ and with the relation families indexed by $\sigma\in\Sym(\nset d)$: $\mathrm{rel}_\sigma$
consists of the terms $t_a$, the terms $\tperm{t_a}\sigma\langle-c_a\rangle$ ($a\in\iota$) and the terms
$R^\sigma_b\langle-c_{R^\sigma_b}\rangle$ ($b\in\rho_\sigma$), with values $t_a(h)$, $-t_a(h\circ\sigma)$ and
$-R^\sigma_b(h)$. They are valid on $\nset d$, of weight at most $w+1$, there are at most $M$ of them, and for
$h\in W^d$ (so that $h\circ\sigma\in W^d$) their sum is $T(h)-T(h\circ\sigma)-(T(h)-T(h\circ\sigma))=0$.
\Cref{lem:generators} is applied with this $W$, which contains $0$; the generators satisfy
$\Dec_W(B_j,\gamma_j,M)$, and since $\sigma$ ranges over $d!$ permutations, $\card\Gamma\le d!\,2^{2^d}(M+1)^d$.
Steps 3 to 5 are unchanged; in particular $C(L)=0$ unless $\supp L$ is a partition of $\nset d$ of weight $w+1$.

Invariance replaces (i). Let $\supp L$ be a partition and $\sigma\in\Sym(\nset d)$. If $\wt\supp L\ne w+1$, then
also $\wt\supp(\act\sigma L)\ne w+1$ and $C(\act\sigma L)=0=C(L)$. Otherwise apply \eqref{eq:topweight-gen} to
$\mathrm{rel}_{\sigma^{-1}}$ and $\supp L$, with the same $\psi$ as in Step 6. Its sum splits into three parts. The
terms $t_a$ give $C(L)$, since $P_a=\supp L$ forces $\wt P_a=w+1$. The terms
$\tperm{t_a}{\sigma^{-1}}\langle-c_a\rangle$ give $-C(\act\sigma L)$ by \eqref{eq:topweight-reindex} with
$\rho=\sigma$. No term $R^{\sigma^{-1}}_b$ has the blocks $\supp L$, because its weight is at most $w<w+1=\wt\supp L$.
Hence $C(L)-C(\act\sigma L)=0$.

In Step 7 the decompositions are $\Dec_W(B,\mathrm{nr}_{a,B},\card\Gamma M)$, by \cref{lem:upper-sets}(j) with this
$W$, and Step 8 gives an expansion on $W$ with
$\card\kappa\le N+N2^d\card\Gamma M\le N+N2^d\bigl(d!\,2^{2^d}(2N+N_1+1)^d(2N+N_1)\bigr)$.
\end{proof}

%% file: sections/labels.tex
The top step of \cref{sec:topstep} produces coefficients $C(L)$ indexed by labellings, and it has to
write the part of these coefficients that can be removed as a difference $A(L)-A(\act{\swap ab}L)$. This
section isolates the combinatorics of that step. It concerns a function $\tab$ of two positions and a
labelling that is additive along chains of positions and equivariant under relabelling. For partition supports
with at least two blocks, stabiliser vanishing holds away from the balanced case. In the partial version we
also exclude blocks containing $S$. On the orbits satisfying the stabiliser-vanishing condition we construct a
primitive, extended by zero to the other orbits. The results are used in the proof of \cref{prop:top-step}.

In this section $\Lambda$ is an arbitrary set; labellings of $\nset d$ with labels in $\Lambda$, their
supports and the action $\act gL$ are as in \cref{def:labelling}, whose definitions of these three objects
do not use the finiteness of $\Lambda$. By \ref{F:label-action}, $\act1L=L$ and
$\act{(gu)}L=\act g{(\act uL)}$. A permutation $u$ with $\act uL=L$ is a \emph{stabiliser} of $L$. We say that
$\supp L$ is a partition of $\nset d$ if it is a partition of $\nset d$ in the sense of \cref{def:partition}.

Let $\tab\colon\nset d\times\nset d\times\{\text{labellings}\}\to K$ be a function, and let
$S\subseteq\nset d$. We use the following conditions.
\begin{description}[font=\normalfont,style=sameline,labelwidth=\widthof{(Coc$_S$)},leftmargin=!]
\item[(Coc)] $\tab(i,j,L)+\tab(j,l,L)=\tab(i,l,L)$ for all $i,j,l\in\nset d$ and all labellings $L$.
\item[(Eq)] $\tab(g(i),g(j),\act gL)=\tab(i,j,L)$ for all $g\in\Sym(\nset d)$, all $i,j\in\nset d$ and all
labellings $L$.
\item[(Coc$_S$)] $\tab(i,j,L)+\tab(j,l,L)=\tab(i,l,L)$ for all $i,j,l\in S$ and all labellings $L$.
\item[(Eq$_S$)] $\tab(g(i),g(j),\act gL)=\tab(i,j,L)$ for all $g\in\Fix(S)$, all $i,j\in S$ and all
labellings $L$.
\end{description}
For a labelling $L$, $P(L)$ is the statement that $\tab(u(j),j,L)=0$ for every stabiliser $u$ of $L$ and every
$j\in\nset d$, and $P_S(L)$ is the statement that $\tab(u(j),j,L)=0$ for every stabiliser $u\in\Fix(S)$ of $L$
and every $j\in S$. Since $\Fix(\nset d)=\Sym(\nset d)$, (Coc$_{\nset d}$), (Eq$_{\nset d}$) and $P_{\nset d}$ are
(Coc), (Eq) and $P$; we prove the statements for $S$, and each full statement is the case $S=\nset d$.

\begin{definition}\label{def:balanced}
Let $L$ be a labelling of $\nset d$ and $S\subseteq\nset d$.
\begin{enumerate}[label=(\alph*)]
\item $L$ is \emph{balanced} if there is $J\subseteq\nset d$ with $\supp L=\{J,\cmpl J\}$, $L(J)=L(\cmpl J)$ and
$\card J=\card{\cmpl J}$.
\item $L$ is \emph{balanced on $S$} if there is $J\subseteq S$ with $J\in\supp L$, $S\setminus J\in\supp L$,
$L(J)=L(S\setminus J)$ and $\card J=\card{S\setminus J}$.
\end{enumerate}
\end{definition}
% Lean: IsBalancedLabelling (B0117/LabelCocycles.lean), IsBalancedLabellingOn (B0117/PartialLabelCocycles.lean)

If $\supp L$ is a partition of $\nset d$, then $L$ is balanced on $\nset d$ exactly if it is balanced, since a
partition that contains $J$ and $\cmpl J$ is $\{J,\cmpl J\}$; and if $\card{\supp L}\ge2$, then no block of
$\supp L$ contains $\nset d$, since a block containing $\nset d$ is $\nset d$ and every other block is nonempty and
disjoint from it.

\begin{lemma}\label{lem:stabiliser-factors}
Let $L$ be a labelling of $\nset d$ such that $\supp L$ is a partition of $\nset d$, and let $u$ be a
stabiliser of $L$.
\begin{enumerate}[label=(\alph*)]
\item If $\card{\supp L}\ge2$ and $L$ is not balanced, then there are stabilisers $v,w$ of $L$ with $u=vw$,
$v(l)=l$ for some $l\in\nset d$ and $w(l')=l'$ for some $l'\in\nset d$.
\item Let $S\subseteq\nset d$ be nonempty, suppose that no $B\in\supp L$ satisfies $S\subseteq B$, that $L$ is
not balanced on $S$ and that $u\in\Fix(S)$. Then there are stabilisers $v,w\in\Fix(S)$ of $L$ with $u=vw$,
$v(l)=l$ for some $l\in S$ and $w(l')=l'$ for some $l'\in S$.
\item If $\card{\supp L}\ge2$ and $u(B)=B$ for some $B\in\supp L$, then the conclusion of (a) holds. If
$S\subseteq\nset d$, $u\in\Fix(S)$ and $u(B)=B$ for some $B\in\supp L$ with $B\cap S\ne\emptyset$ and
$S\not\subseteq B$, then the conclusion of (b) holds.
\item Let $S\subseteq\nset d$ and $J\subseteq\nset d$ with $J\in\supp L$ and $S\setminus J\in\supp L$, and let
$u\in\Fix(S)$. Then $u(B)=J$ or $u(B)=S\setminus J$ for every $B\in\supp L$ with $B\subseteq S$.
\end{enumerate}
\end{lemma}
% Lean: Labelling.permLabel_inv_of_eq, Labelling.permLabel_mul_of_eq, Labelling.apply_map_of_permLabel_eq, Labelling.mem_supp_map_of_permLabel_eq, Labelling.permLabel_eq_self_of_maps, exists_fixing_factors, exists_fixing_factors_of_map_eq (B0117/LabelCocycles.lean), fix_of_restrict, exists_fixing_factors_on, exists_fixing_factors_on_of_map_eq, map_eq_or_of_balanced (B0117/PartialLabelCocycles.lean), exists_perm_restrict (B0117/OrbitCorrection.lean)

\begin{proof}
We first record four facts on stabilisers. Let $v,w$ be stabilisers of $L$. Then $v^{-1}$ is a stabiliser,
since $\act{v^{-1}}L=\act{v^{-1}}{(\act vL)}=\act{(v^{-1}v)}L=L$, and $vw$ is a stabiliser, since
$\act{(vw)}L=\act v{(\act wL)}=L$. For every $B\subseteq\nset d$,
$L(v(B))=(\act vL)(v(B))=L(v^{-1}(v(B)))=L(B)$; in particular $v(B)\in\supp L$ whenever $B\in\supp L$.
Conversely, let $v\in\Sym(\nset d)$ satisfy $v(C)\in\supp L$ and $L(v(C))=L(C)$ for every $C\in\supp L$. The
map $C\mapsto v(C)$ is injective and sends the finite set $\supp L$ into itself, so it is a bijection of
$\supp L$. Let $C\subseteq\nset d$. If $v^{-1}(C)\in\supp L$, then
$(\act vL)(C)=L(v^{-1}(C))=L(v(v^{-1}(C)))=L(C)$. If $v^{-1}(C)\notin\supp L$, then $C\notin\supp L$, since
otherwise $C=v(C_1)$ with $C_1\in\supp L$ and $C_1=v^{-1}(C)$; so $(\act vL)(C)=\bot=L(C)$. Hence $v$ is a
stabiliser of $L$. Two blocks of $\supp L$ that have a common element are equal, since $\supp L$ is a partition.

(c) Let $u\in\Fix(S)$ and $u(B)=B$ with $B\in\supp L$, $B\cap S\ne\emptyset$ and $S\not\subseteq B$. Then $u$
restricts to a permutation of $B$, so there is $u_1\in\Sym(\nset d)$ with $u_1(i)=u(i)$ for $i\in B$ and $u_1(i)=i$
for $i\notin B$. Every $C\in\supp L$ satisfies $u_1(C)=C$: for $C=B$ because $u_1(B)=u(B)=B$, and for $C\ne B$
because $C$ is disjoint from $B$. By the converse criterion above, $u_1$ is a stabiliser of $L$. Moreover
$u_1\in\Fix(S)$, since for $x\notin S$ either $x\in B$ and $u_1(x)=u(x)=x$, or $x\notin B$ and $u_1(x)=x$. Put
$v=u_1$ and $w=u_1^{-1}u$; then $w\in\Fix(S)$ is a stabiliser and $u=vw$. For every $i\in B$,
$w(i)=u_1^{-1}(u(i))=i$ since $u_1(i)=u(i)$; so a point $i\in B\cap S$ is a fixed point of $w$ in $S$, and a point
$l\in S\setminus B$ is a fixed point of $v$ in $S$. The first statement is the case $S=\nset d$: $B\ne\emptyset$,
and $\nset d\not\subseteq B$ as $\card{\supp L}\ge2$.

(b) Every $B\in\supp L$ with $u(B)\ne B$ satisfies $B\subseteq S$: a point $x\in B\setminus S$ has $u(x)=x$,
so $x\in B\cap u(B)$, and the blocks $B$ and $u(B)$ of $\supp L$ would be equal. If some $B\in\supp L$ has
$u(B)=B$ and $B\cap S\ne\emptyset$, then (c) applies, since $S\not\subseteq B$ by hypothesis.

Suppose next that no such block exists and that some $B\in\supp L$ has $u(B)\ne B$ and
$S\not\subseteq B\cup u(B)$. Put $B'=u(B)$. Then $B\subseteq S$, and $B'\subseteq S$: for $x\in B'$ we have
$u^{-1}(x)\in B\subseteq S$, and $x\notin S$ would give $u^{-1}(x)=x\notin S$. The blocks $B$ and $B'$ are distinct,
hence disjoint, $u$ maps $B$ onto $B'$ and $u^{-1}$ maps $B'$ onto $B$. Let $f(x)=u(x)$ for $x\in B$,
$f(x)=u^{-1}(x)$ for $x\in B'$ and $f(x)=x$ otherwise. Then $f(f(x))=x$ for every $x$, so $f$ is a permutation
$\rho$ with $\rho^2=1$. It satisfies $\rho(B)=B'$, $\rho(B')=B$ and $\rho(C)=C$ for every other $C\in\supp L$
(such a $C$ is disjoint from $B$ and $B'$), and $L(B')=L(u(B))=L(B)$; by the criterion, $\rho$ is a stabiliser.
Since $\rho$ moves only points of $B\cup B'\subseteq S$, $\rho\in\Fix(S)$. Put $v=\rho$ and $w=\rho u\in\Fix(S)$;
then $w$ is a stabiliser and $vw=\rho^2u=u$. A point $l\in S\setminus(B\cup B')$ is a fixed point of $v$ in $S$,
and every $i\in B\subseteq S$ is a fixed point of $w$ in $S$, since $u(i)\in B'$ and $w(i)=u^{-1}(u(i))=i$.

It remains to exclude the case that no block meeting $S$ is fixed by $u$ and that $S\subseteq B\cup u(B)$ for
every $B\in\supp L$ with $u(B)\ne B$. Take $a\in S$ and the block $B\in\supp L$ containing $a$. Since $B$ meets
$S$, $u(B)\ne B$, so $B\subseteq S$ and $S\subseteq B\cup u(B)$. We claim $u(B)=S\setminus B$. A point $x\in u(B)$
lies outside $B$, as $u(B)$ and $B$ are distinct blocks, and lies in $S$, since otherwise $u^{-1}(x)=x$ and
$x\in B\subseteq S$. A point of $S\setminus B$ lies in $B\cup u(B)$ and not in $B$. Hence $B\subseteq S$,
$B\in\supp L$, $S\setminus B=u(B)\in\supp L$, $L(S\setminus B)=L(u(B))=L(B)$ and
$\card{S\setminus B}=\card{u(B)}=\card B$, so $L$ is balanced on $S$, against the hypothesis.

(a) This is (b) with $S=\nset d$, which is nonempty as $\supp L$ has a block; by the remark after
\cref{def:balanced} no block contains $\nset d$ and $L$ is not balanced on $\nset d$.

(d) The block $u(B)$ lies in $\supp L$ and contains a point $x$. Then $x\in S$: otherwise $u^{-1}(x)=x$, so
$x\in B\subseteq S$. If $x\in J$, the blocks $u(B)$ and $J$ share $x$ and $u(B)=J$; otherwise
$x\in S\setminus J$ and $u(B)=S\setminus J$.
\end{proof}

\begin{lemma}\label{lem:stabiliser-vanishing}
Let $\tab$ be as above, $S\subseteq\nset d$ and $L$ a labelling of $\nset d$.
\begin{enumerate}[label=(\alph*)]
\item If $\tab$ satisfies (Coc), then $\tab(i,i,L)=0$ for every $i\in\nset d$. If $\tab$ satisfies (Coc$_S$), then
$\tab(i,i,L)=0$ for every $i\in S$.
\item Suppose that $\tab$ satisfies (Coc) and (Eq), and let $v$ be a stabiliser of $L$ with $v(l)=l$ for some
$l\in\nset d$. Then $\tab(v(j),j,L)=0$ for every $j\in\nset d$. Suppose that $\tab$ satisfies (Coc$_S$) and
(Eq$_S$), and let $v\in\Fix(S)$ be a stabiliser of $L$ with $v(l)=l$ for some $l\in S$. Then $\tab(v(j),j,L)=0$
for every $j\in S$.
\item Suppose that $\tab$ satisfies (Coc) and (Eq), that $\supp L$ is a partition of $\nset d$ with
$\card{\supp L}\ge2$, and let $u$ be a stabiliser of $L$. If $L$ is not balanced, or if $u(B)=B$ for some
$B\in\supp L$, then $\tab(u(j),j,L)=0$ for every $j\in\nset d$. Suppose instead, with no hypothesis on
$\supp L$, that $\tab$ satisfies (Coc$_S$)
and (Eq$_S$) and that $u=vw$ with stabilisers $v,w\in\Fix(S)$ of $L$, $v(l)=l$ for some $l\in S$ and $w(l')=l'$
for some $l'\in S$. Then $\tab(u(j),j,L)=0$ for every $j\in S$.
\item Suppose that $2\ne0$ in $K$ and that $\supp L$ is a partition of $\nset d$. If $\tab$ satisfies (Coc) and
(Eq) and $\card{\supp L}\ge2$, then $\tab(u(j),j,L)=0$ for every stabiliser $u$ of $L$ and every $j\in\nset d$;
that is, $P(L)$ holds. If $\tab$ satisfies (Coc$_S$) and (Eq$_S$), $S\ne\emptyset$ and no $B\in\supp L$
satisfies $S\subseteq B$, then $\tab(u(j),j,L)=0$ for every stabiliser $u\in\Fix(S)$ of $L$ and every $j\in S$;
that is, $P_S(L)$ holds.
\item If $\tab$ satisfies (Eq) and $P(L)$ holds, then $P(\act gL)$ holds for every $g\in\Sym(\nset d)$. If
$\tab$ satisfies (Eq$_S$) and $P_S(L)$ holds, then $P_S(\act gL)$ holds for every $g\in\Fix(S)$.
\end{enumerate}
\end{lemma}
% Lean: labelCocycle_self, labelCocycle_apply_eq_zero_of_fix, labelCocycle_apply_eq_zero, labelCocycle_apply_eq_zero_of_map_eq, labelCocycle_apply_eq_zero_of_two_ne_zero, labelCocycle_stabilizer_permLabel (B0117/LabelCocycles.lean), labelCocycle_self_on, labelCocycle_apply_eq_zero_of_fix_on, labelCocycle_apply_eq_zero_of_factors_on, labelCocycle_stabilizer_permLabel_on, labelCocycle_apply_eq_zero_of_two_ne_zero_on (B0117/PartialLabelCocycles.lean), perm_mem_of_fix, fix_mul, fix_inv (B0117/PartialCocycle.lean)

\begin{proof}
We prove the statements for $S$; the positions stay in $S$ and the permutations in $\Fix(S)$, since $\Fix(S)$ is a
group that maps $S$ to itself (\ref{F:perm-facts-a}, \ref{F:perm-facts-b}). Each full statement is the case
$S=\nset d$; in (c) and (d) the full hypotheses give those of the partial ones with $S=\nset d$ by
\cref{lem:stabiliser-factors}(a), (c) and the remark after \cref{def:balanced}, and $\nset d\ne\emptyset$ as
$\supp L$ has a block.

(a) (Coc$_S$) with $i=j=l$ gives $2\,\tab(i,i,L)=\tab(i,i,L)$.

(b) Let $j\in S$. By (Coc$_S$), $\tab(v(j),l,L)+\tab(l,j,L)=\tab(v(j),j,L)$. By (Eq$_S$) with $g=v$, and since
$\act vL=L$ and $v(l)=l$, $\tab(v(j),l,L)=\tab(j,l,L)$. By (Coc$_S$) and (a), $\tab(j,l,L)+\tab(l,j,L)=\tab(j,j,L)=0$.
Hence $\tab(v(j),j,L)=\tab(j,l,L)+\tab(l,j,L)=0$.

(c) Let $j\in S$. By (Coc$_S$), $\tab(v(w(j)),w(j),L)+\tab(w(j),j,L)=\tab(u(j),j,L)$, and both terms on the left
vanish by (b), applied to $v$ at the position $w(j)\in S$ and to $w$ at $j$. In the full statement,
\cref{lem:stabiliser-factors}(a) (if $L$ is not balanced) or (c) (if $u$ fixes a block) gives $u=vw$ as in the
partial hypothesis with $S=\nset d$.

(d) Let $u\in\Fix(S)$ be a stabiliser and $j\in S$. If $L$ is not balanced on $S$,
\cref{lem:stabiliser-factors}(b) and (c) above give the claim. Let $L$ be balanced on $S$, with $J\subseteq S$,
$J\in\supp L$ and $S\setminus J\in\supp L$. Then $J\cap S=J\ne\emptyset$ and $S\not\subseteq J$. By
\cref{lem:stabiliser-factors}(d), $u(J)\in\{J,S\setminus J\}$. If $u(J)=J$, \cref{lem:stabiliser-factors}(c) and
(c) above give the claim. Otherwise $u(J)=S\setminus J$, and by \cref{lem:stabiliser-factors}(d) again
$u(S\setminus J)\in\{J,S\setminus J\}$; the value $S\setminus J$ would give $J=S\setminus J$, which is impossible
as $J\ne\emptyset$. So $u^2(J)=J$, and $u^2\in\Fix(S)$ is a stabiliser of $L$; by \cref{lem:stabiliser-factors}(c)
and (c) above, $\tab(u(u(j)),j,L)=0$. By (Eq$_S$) with $g=u$, $\tab(u(u(j)),u(j),L)=\tab(u(j),j,L)$, and by
(Coc$_S$) at the positions $u(u(j)),u(j),j\in S$,
\[
0=\tab(u(u(j)),j,L)=\tab(u(u(j)),u(j),L)+\tab(u(j),j,L)=2\,\tab(u(j),j,L).
\]
Since $2\ne0$, $\tab(u(j),j,L)=0$.

(e) Let $g\in\Fix(S)$, let $u\in\Fix(S)$ be a stabiliser of $\act gL$ and $j\in S$. Then $g^{-1}ug\in\Fix(S)$ is a
stabiliser of $L$, since $\act{(g^{-1}ug)}L=\act{g^{-1}}{(\act u{(\act gL)})}=\act{g^{-1}}{(\act gL)}=L$. By $P_S(L)$ at
the position $g^{-1}(j)\in S$, $\tab(g^{-1}(u(j)),g^{-1}(j),L)=0$, and by (Eq$_S$) with $g$ the left side equals
$\tab(u(j),j,\act gL)$.
\end{proof}

The next lemma is the source of the coboundary parts of the top steps: under $P(L)$ the value
$\tab(a,b,L)$ is a difference of a function of labellings that is invariant under the permutations fixing $a$.

\begin{lemma}\label{lem:primitive}
\begin{enumerate}[label=(\alph*)]
\item Let $\tab$ satisfy (Coc) and (Eq), and let $a,b\in\nset d$. There is a function $A$ from the labellings of
$\nset d$ to $K$ such that
\begin{enumerate}[label=(\roman*)]
\item $A(\act gL)=A(L)$ for every $g\in\Sym(\nset d)$ with $g(a)=a$ and every labelling $L$;
\item $A(L)=0$ for every $L$ such that $\tab(i,j,\act gL)=0$ for all $g\in\Sym(\nset d)$ and all
$i,j\in\nset d$;
\item $A(L)=0$ for every $L$ for which $P(L)$ fails;
\item $A(L)-A(\act{\swap ab}L)=\tab(a,b,L)$ for every $L$ for which $P(L)$ holds.
\end{enumerate}
\item Let $S\subseteq\nset d$, let $\tab$ satisfy (Coc$_S$) and (Eq$_S$), and let $a,b\in S$. There is a function
$A$ from the labellings of $\nset d$ to $K$ such that (i) to (iv) of (a) hold with $\Fix(S)$ in place of
$\Sym(\nset d)$, $i,j\in S$ in place of $i,j\in\nset d$ in (ii), and $P_S$ in place of $P$.
\end{enumerate}
\end{lemma}
% Lean: exists_cocycle_primitive (B0117/LabelCocycles.lean), exists_cocycle_primitive_on (B0117/PartialLabelCocycles.lean)

\begin{proof}
We prove (b); (a) is the case $S=\nset d$. Call $L'$ an element of the orbit of $L$ if $L'=\act gL$ for some
$g\in\Fix(S)$. Since $\act1L=L$ and the action is a left action of the group $\Fix(S)$, the orbits partition the
labellings, and the orbit of $\act gL$ is that of $L$. Choose for every orbit an element of it, and let
$\operatorname{rep}(L)$ be the element chosen for the orbit of $L$; so $\operatorname{rep}(\act gL)=\operatorname{rep}(L)$.
Choose for every $L$ a permutation $e_L\in\Fix(S)$ with $\act{e_L}{\operatorname{rep}(L)}=L$. Put
\[
A(L)=\tab\bigl(e_L^{-1}(a),a,\operatorname{rep}(L)\bigr)\ \text{if }P_S(L)\text{ holds},\qquad A(L)=0\ \text{otherwise}.
\]
Here $e_L^{-1}(a)\in S$ and $e_L^{-1}(b)\in S$ (\ref{F:perm-facts-b}). By \cref{lem:stabiliser-vanishing}(e),
applied to $g$ and to $g^{-1}$, $P_S(\act gL)$ holds exactly if $P_S(L)$ holds, for $g\in\Fix(S)$; and $P_S(L)$
implies $P_S(\operatorname{rep}(L))$.

We use two facts, the change of representative and the shift. For the first, let $g\in\Fix(S)$ and $L'=\act gL$.
Then $u=(ge_L)^{-1}e_{L'}\in\Fix(S)$ is a stabiliser of $\operatorname{rep}(L)$ and $e_{L'}=ge_Lu$. Indeed, since
$\operatorname{rep}(L')=\operatorname{rep}(L)$,
\[
\act u{\operatorname{rep}(L)}=\act{(ge_L)^{-1}}{\bigl(\act{e_{L'}}{\operatorname{rep}(L')}\bigr)}
=\act{(ge_L)^{-1}}{L'}=\act{(e_L^{-1}g^{-1}g)}L=\act{e_L^{-1}}L=\operatorname{rep}(L).
\]
For the shift, let $P_S(L)$ hold and let $u\in\Fix(S)$ be a stabiliser of $R=\operatorname{rep}(L)$. Then
$\tab(u^{-1}(i),a,R)=\tab(i,a,R)$ for every $i\in S$: by (Coc$_S$),
$\tab(u^{-1}(i),i,R)+\tab(i,a,R)=\tab(u^{-1}(i),a,R)$, and the first term vanishes by $P_S(R)$, applied to the
stabiliser $u^{-1}$.

(i) Let $g\in\Fix(S)$ with $g(a)=a$. If $P_S(L)$ fails, so does $P_S(\act gL)$, and both values are $0$. If $P_S(L)$
holds, take $u$ as in the change of representative for $L'=\act gL$. Then
$e_{L'}^{-1}(a)=u^{-1}(e_L^{-1}(g^{-1}(a)))=u^{-1}(e_L^{-1}(a))$, and by the shift
$A(\act gL)=\tab(u^{-1}(e_L^{-1}(a)),a,R)=\tab(e_L^{-1}(a),a,R)=A(L)$.

(ii) The labelling $\operatorname{rep}(L)$ is $\act gL$ for some $g\in\Fix(S)$, and $e_L^{-1}(a),a\in S$, so under the
hypothesis of (ii) both branches of the definition give $0$.

(iii) This is the definition.

(iv) Let $P_S(L)$ hold, so that $P_S(\act{\swap ab}L)$ holds, as $\swap ab\in\Fix(S)$. Take $u$ as in the change of
representative for $g=\swap ab$. Then $e_{L'}^{-1}(a)=u^{-1}(e_L^{-1}(\swap ab(a)))=u^{-1}(e_L^{-1}(b))$, and by
the shift $A(\act{\swap ab}L)=\tab(y,a,R)$ with $x=e_L^{-1}(a)$, $y=e_L^{-1}(b)$ and $R=\operatorname{rep}(L)$, while
$A(L)=\tab(x,a,R)$. By (Coc$_S$), $\tab(x,y,R)+\tab(y,a,R)=\tab(x,a,R)$, and by (Eq$_S$) with $g=e_L$,
$\tab(x,y,R)=\tab(e_L(x),e_L(y),\act{e_L}R)=\tab(a,b,L)$. Hence $A(L)-A(\act{\swap ab}L)=\tab(a,b,L)$.
\end{proof}

%% file: sections/topstep.tex
This section lowers by one the top weight of an expansion of a cocycle form. The top-weight part of the
expansion is first written, by \cref{prop:top-coefficients,prop:top-coefficients-partial}, as a combination of
labelled products whose coefficients $C(L)$ inherit the relations (C1) to (C3). The results of
\cref{sec:labels} then split $C$ into a part $A(L)-A(\act{\swap ab}L)$, which contributes a coboundary, and a
part $E$ supported on balanced labellings, which vanishes when $2\ne0$. The two-element case, in which no
third position is available, is treated separately in \cref{prop:top-step-pair}.
\Cref{prop:top-step,prop:top-step-pair} are the inductive steps of \cref{thm:cocycle-reduction}.

Throughout, $\Lambda$ is a finite set, so that the labellings of $\nset d$ with labels in $\Lambda$ form a finite
set, and sums $\sum_L$ run over all of them. For $g\colon\Lambda\to\Forms$ and $A$ a function from labellings to
$K$ we write $B_A$ for the function $h\mapsto\sum_LA(L)\,\lab gL(h)$, and similarly with $\labS Sg\pi L$ in place
of $\lab gL$ in the partial versions; which of the two is meant is stated each time.

\begin{proposition}\label{prop:top-step}
Let $a,b,c\in\nset d$ be distinct, $T\colon V^d\to K$ and $w\in\N$.
\begin{enumerate}[label=(\roman*),ref=(\roman*)]
\item Let $T$ be a cocycle form for $(a,b,c)$, and let $(t_k)_{k\in\iota}$ be an expansion of $T$ of weight at
most $w+1$ such that $f^{t_k}_B$ is symmetric on $B$ for every $k\in\iota$ and every $B\in P(t_k)$. Then there are
a finite set $\Lambda$, a map $g\colon\Lambda\to\Forms$, functions $A,E$ from the labellings of $\nset d$ with
labels in $\Lambda$ to $K$, and an expansion $(t'_k)_{k\in\kappa}$ of weight at most $w$ of the function
\[
h\mapsto T(h)-\bigl(B_A(h)-B_A(h\circ\swap ab)\bigr)-\sum_LE(L)\,\lab gL(h),\qquad
B_A(h)=\sum_LA(L)\,\lab gL(h),
\]
such that
\begin{enumerate}[label=(\alph*),ref=(\roman{enumi})(\alph*)]
\item\label{prop:top-step:top-step-a} $\card\Lambda\le(d+1)\,\card\iota\,2^d$ and
$\card\kappa\le\card\iota+\card\iota\,2^d\bigl((d!+2)\,2^{2^d}(3\card\iota+1)^d(3\card\iota)\bigr)$;
\item\label{prop:top-step:top-step-b} for every $x\in\Lambda$, $F_{g(x)}$ is multilinear on $\nset{s_{g(x)}}$
and symmetric;
\item\label{prop:top-step:top-step-c} $A(L)=0$ and $E(L)=0$ for every $L$ such that $\supp L$ is not a
partition of $\nset d$ or $\card{\supp L}<2$;
\item\label{prop:top-step:top-step-d} $A(\act uL)=A(L)$ for every $u\in\Sym(\nset d)$ with $u(a)=a$ and every $L$;
\item\label{prop:top-step:top-step-e} if $E(L)\ne0$, then $L$ is balanced, $\supp L$ is a partition of
$\nset d$ and $\wt\supp L=w+1$;
\item\label{prop:top-step:top-step-f} $E(\act uL)=E(L)$ for every $u\in\Sym(\nset d)$ with $u(a)=a$ and
$u(b)=b$ and every $L$;
\item\label{prop:top-step:top-step-g} $E(L)=0$ whenever $\supp L=\{J,\cmpl J\}$ for a set $J$ with
$a\in J\Leftrightarrow b\in J$;
\item\label{prop:top-step:top-step-h} if $2\ne0$ in $K$, then $E(L)=0$ for every $L$.
\end{enumerate}
\item Let $S\subseteq\nset d$ be an upper set with $a,b,c\in S$, let $T$ be a partial cocycle form for
$(S,a,b,c)$, and let $(t_k)_{k\in\iota}$ be an expansion of $T$ of weight at most $w+1$ such that, for every
$k\in\iota$ and every $B\in P(t_k)$, $f^{t_k}_B$ is symmetric on $B\cap S$ and $S\not\subseteq B$. Put
$\rho=\swap ac\swap ab$. Then there are a finite set $\Lambda$, maps $g\colon\Lambda\to\Forms$ and
$\pi\colon\Lambda\to\N$, functions $A,E$ from the labellings of $\nset d$ with labels in $\Lambda$ to $K$, and an
expansion $(t'_k)_{k\in\kappa}$ of weight at most $w$ of the function
\[
h\mapsto T(h)-\bigl(B_A(h)-B_A(h\circ\swap ab)\bigr)-\sum_LE(L)\,\labS Sg\pi L(h),\qquad
B_A(h)=\sum_LA(L)\,\labS Sg\pi L(h),
\]
such that
\begin{enumerate}[label=(\alph*),ref=(\roman{enumi})(\alph*)]
\item\label{prop:top-step:top-step-partial-a} $\card\Lambda\le(d+1)(d+1)\,\card\iota\,2^d$ and
$\card\kappa\le\card\iota+\card\iota\,2^d\bigl((d!+2)\,2^{2^d}(3\card\iota+1)^d(3\card\iota)\bigr)$;
\item\label{prop:top-step:top-step-partial-b} for every $x\in\Lambda$, $F_{g(x)}$ is multilinear on
$\nset{s_{g(x)}}$ and symmetric on $\{j\in\nset{s_{g(x)}}:j\ge\pi(x)\}$;
\item\label{prop:top-step:top-step-partial-c} $A(L)=0$ and $E(L)=0$ for every $L$ such that $\supp L$ is not a
partition of $\nset d$ or $\card{\supp L}<2$;
\item\label{prop:top-step:top-step-partial-d} $A(\act uL)=A(L)$ for every $u\in\Fix(S,a)$ and every $L$;
\item\label{prop:top-step:top-step-partial-e} if $E(L)\ne0$, then $L$ is balanced on $S$, $\supp L$ is a
partition of $\nset d$ and $\wt\supp L=w+1$;
\item\label{prop:top-step:top-step-partial-f} $E(\act uL)=E(L)$ for every $u\in\Fix(S,a,b)$ and every $L$;
\item\label{prop:top-step:top-step-partial-g} $E(L)=0$ whenever there is $J\subseteq S$ with $J\in\supp L$,
$S\setminus J\in\supp L$ and $a\in J\Leftrightarrow b\in J$;
\item\label{prop:top-step:top-step-partial-h} $E(L)+E(\act{\swap ab}L)=0$ and
$E(L)+E(\act{\rho^{-1}}L)=E(\act{\swap bc}L)$ for every $L$;
\item\label{prop:top-step:top-step-partial-i} if $2\ne0$ in $K$, then $E(L)=0$ for every $L$;
\item\label{prop:top-step:top-step-partial-j} $S\not\subseteq J$ for every $k\in\kappa$ and every
$J\in P(t'_k)$.
\end{enumerate}
\end{enumerate}
\end{proposition}
% Lean: exists_cocycle_top_step, permLabel_swap_swap, sum_labelEval_comp_swap (B0117/CocycleStep.lean), exists_perm_pair, exists_perm_triple (B0117/Cocycle.lean), Labelling.isPartition_permLabel, Labelling.supp_permLabel (B0055/SymProd.lean), exists_partial_cocycle_top_step, sum_labelEvalSdiff_comp_swap (B0117/PartialCocycleStep.lean), exists_perm_fix_triple (B0117/PartialCocycle.lean), exists_perm_fix_pair (B0117/PartialSliceBasis.lean), subset_map_of_fix (B0117/PartialInnerSymmetrisation.lean)

\begin{proof}
(i) Put $\rho=\swap ac\swap ab$; then $\rho(a)=b$ and $\rho(b)=c$. Let $R$ be the disjoint union of the set of
$u\in\Sym(\nset d)$ with $u(a)=a$ and $u(b)=b$ and of two further points $r_2,r_3$; so $\card R\le d!+2$. To
$r\in R$ attach coefficients $\varepsilon_r\in K^3$ and permutations $\sigma_r(0),\sigma_r(1),\sigma_r(2)$:
for $r=u$, $\varepsilon_u=(1,-1,0)$ and $\sigma_u=(u^{-1},1,1)$; $\varepsilon_{r_2}=(1,1,0)$ and
$\sigma_{r_2}=(1,\swap ab,1)$; $\varepsilon_{r_3}=(1,1,-1)$ and $\sigma_{r_3}=(1,\rho^{-1},\swap bc)$. The relation
$\sum_k\varepsilon_r(k)\,T(h\circ\sigma_r(k)^{-1})=0$ is $T(h\circ u)-T(h)=0$ for $r=u$, which is (C1),
$T(h)+T(h\circ\swap ab)=0$ for $r_2$, which is (C2), and $T(h)+T(h\circ\rho)-T(h\circ\swap bc)=0$ for $r_3$, which
is (C3). \Cref{prop:top-coefficients} applied to these relations gives $\Lambda$, $g$ with (b), a function $C$ on
labellings and an expansion $(t'_k)_{k\in\kappa}$ of weight at most $w$ of $T-\sum_LC(L)\lab gL$, with the bounds
(a) (the bound on $\card\kappa$ is increasing in $\card R$), $C(L)=0$ unless $\supp L$ is a partition of
$\nset d$ of weight $w+1$, $C(L)=0$ if $\card{\supp L}<2$, and the relations
$\sum_k\varepsilon_r(k)\,C(\act{\sigma_r(k)}L)=0$, that is,
\begin{enumerate}[label=(R\arabic*)]
\item $C(\act{u^{-1}}L)=C(L)$ for every $u$ with $u(a)=a$ and $u(b)=b$;
\item $C(L)+C(\act{\swap ab}L)=0$;
\item $C(L)+C(\act{\rho^{-1}}L)=C(\act{\swap bc}L)$.
\end{enumerate}

Put $D(g',L)=C(\act{g'^{-1}}L)$ for $g'\in\Sym(\nset d)$. Since $\act{(g'g'')}L=\act{g'}{(\act{g''}L)}$
(\ref{F:label-action}), (R1) to (R3) give:
\begin{enumerate}[label=(D\arabic*)]
\item $D(g',L)=D(g'',L)$ whenever $g'(a)=g''(a)$ and $g'(b)=g''(b)$: with $u=g'^{-1}g''$, which fixes $a$ and
$b$, $g''^{-1}=u^{-1}g'^{-1}$ and $D(g'',L)=C(\act{u^{-1}}{(\act{g'^{-1}}L)})=D(g',L)$ by (R1);
\item $D(g',L)+D(g'\swap ab,L)=0$, since $\act{(g'\swap ab)^{-1}}L=\act{\swap ab}{(\act{g'^{-1}}L)}$, by (R2);
\item $D(g',L)+D(g'\rho,L)=D(g'\swap bc,L)$, since $\act{(g'\rho)^{-1}}L=\act{\rho^{-1}}{(\act{g'^{-1}}L)}$ and
$\act{(g'\swap bc)^{-1}}L=\act{\swap bc}{(\act{g'^{-1}}L)}$, by (R3);
\item $D(g''g',\act{g''}L)=D(g',L)$, since $(g''g')^{-1}g''=g'^{-1}$.
\end{enumerate}
For $i\ne j$ choose $p_{ij}\in\Sym(\nset d)$ with $p_{ij}(a)=i$ and $p_{ij}(b)=j$ (\ref{F:perm-extend}), and put
$\tab(i,j,L)=D(p_{ij},L)$ for $i\ne j$ and $\tab(i,i,L)=0$.

The function $\tab$ satisfies (Coc). If $i=j$ or $j=l$ this is trivial. If $i=l\ne j$, then $p_{ij}\swap ab$ maps
$a\mapsto j$ and $b\mapsto i$, so by (D1) and (D2) $\tab(i,j,L)+\tab(j,i,L)=D(p_{ij},L)+D(p_{ij}\swap ab,L)=0$. If
$i,j,l$ are distinct, take $g'$ with $g'(a)=i$, $g'(b)=j$, $g'(c)=l$ (\ref{F:perm-extend}). Then $g'\rho$ maps
$a\mapsto j$, $b\mapsto l$, and $g'\swap bc$ maps $a\mapsto i$, $b\mapsto l$; by (D1) and (D3),
$\tab(i,j,L)+\tab(j,l,L)=D(g',L)+D(g'\rho,L)=D(g'\swap bc,L)=\tab(i,l,L)$. The function $\tab$ satisfies (Eq): for
$i\ne j$ and $g''\in\Sym(\nset d)$, $g''p_{ij}$ maps $a\mapsto g''(i)$, $b\mapsto g''(j)$, so by (D1) and (D4)
$\tab(g''(i),g''(j),\act{g''}L)=D(g''p_{ij},\act{g''}L)=D(p_{ij},L)=\tab(i,j,L)$. Moreover $C(L)=\tab(a,b,L)$, since
$\tab(a,b,L)=D(p_{ab},L)=D(1,L)=C(L)$ by (D1).

Call $L$ bad if $\supp L$ is not a partition of $\nset d$ or $\card{\supp L}<2$. Since
$\supp(\act{g'}L)=\{g'(B):B\in\supp L\}$ and $g'$ maps partitions of $\nset d$ to partitions of $\nset d$, $L$ is bad
exactly if $\act{g'}L$ is bad. As $C$ vanishes at bad labellings, $\tab(i,j,\act{g'}L)=0$ for all $g',i,j$ when $L$ is
bad; in particular $P(L)$ holds for bad $L$ (take $g'=1$). If $P(L)$ fails, $L$ is therefore not bad, and $L$ is
balanced by \cref{lem:stabiliser-vanishing}(c). By \cref{lem:stabiliser-vanishing}(e) and
$\act{\swap ab}{(\act{\swap ab}L)}=L$, $P(\act{\swap ab}L)$ implies $P(L)$, and $P(\act uL)$ holds exactly if $P(L)$
holds.

Let $A$ be the function of \cref{lem:primitive}(a) for $\tab$ and $a,b$, and put $E(L)=0$ if $P(L)$ holds and
$E(L)=C(L)$ otherwise. We verify (c) to (h). (c) For bad $L$, $A(L)=0$ by \cref{lem:primitive}(a)(ii) and
$E(L)=0$ since $P(L)$ holds. (d) is \cref{lem:primitive}(a)(i). (e) If $E(L)\ne0$, then $P(L)$ fails, so $L$ is
balanced and $\supp L$ is a partition, and $\wt\supp L=w+1$ since $C(L)\ne0$. (f) For $u$ fixing $a$ and $b$,
$C(\act uL)=C(L)$ by (R1) applied to $u^{-1}$, and $P(\act uL)$ holds exactly if $P(L)$ holds. (g) Let
$\supp L=\{J,\cmpl J\}$ with $a\in J\Leftrightarrow b\in J$ and suppose $P(L)$ fails, so that $\supp L$ is a
partition. Each block contains both $a$ and $b$ or neither, so $\swap ab$ maps each block onto itself and is a
stabiliser of $L$ (by the criterion in the proof of \cref{lem:stabiliser-factors}). It fixes a point: a point of
$\cmpl J$ if $a\in J$, a point of $J$ otherwise. By \cref{lem:stabiliser-vanishing}(b) at the position $b$,
$C(L)=\tab(a,b,L)=\tab(\swap ab(b),b,L)=0$, so $E(L)=0$. (h) If $2\ne0$, then $P(L)$ holds for every $L$: by
\cref{lem:stabiliser-vanishing}(d) if $L$ is not bad, and by the above if it is.

Finally $C(L)=A(L)-A(\act{\swap ab}L)+E(L)$ for every $L$. If $P(L)$ holds, $E(L)=0$ and
$A(L)-A(\act{\swap ab}L)=\tab(a,b,L)=C(L)$ by \cref{lem:primitive}(a)(iv). If $P(L)$ fails, $E(L)=C(L)$, $A(L)=0$ by
\cref{lem:primitive}(a)(iii), and $A(\act{\swap ab}L)=0$ since $P(\act{\swap ab}L)$ fails as well. Since every
$F_{g(x)}$ is symmetric, \cref{lem:labelled-sums}(c3) gives
$\sum_LA(L)\lab gL(h\circ\swap ab)=\sum_LA(\act{\swap ab}L)\lab gL(h)$. Hence
$\sum_LC(L)\lab gL(h)=B_A(h)-B_A(h\circ\swap ab)+\sum_LE(L)\lab gL(h)$, and $(t'_k)$ is an expansion of the function
of the statement.

(ii) The proof is that of (i) with the following changes. The first summand of $R$ is the set of
$u\in\Fix(S,a,b)$; all permutations $\sigma_r(k)$ lie in $\Fix(S)$, since $a,b,c\in S$. The relations are (C1)
for $u\in\Fix(S,a,b)$, (C2) and (C3), and \cref{prop:top-coefficients-partial} applied to them gives $\Lambda$,
$g$, $\pi$ with (ii)(a) and (ii)(b), the function $C$ with (R1) for $u\in\Fix(S,a,b)$, (R2), (R3), the vanishing
of $C$ off partitions of weight $w+1$ and at labellings with fewer than two blocks, $C(L)=0$ whenever some
$B\in\supp L$ satisfies $S\subseteq B$, and an expansion $(t'_k)$ of weight at most $w$ of
$T-\sum_LC(L)\labS Sg\pi L$ with (ii)(j). The function $D(g',L)=C(\act{g'^{-1}}L)$ satisfies (D1) for
$g',g''\in\Fix(S)$ and (D2) to (D4) for all permutations. For $i\ne j$ in $S$ the permutation $p_{ij}$ is chosen in
$\Fix(S)$ (\ref{F:perm-extend}), and $p_{ij}=1$ for the other pairs; in the proof of (Coc$_S$) the
permutation $g'$ with $g'(a)=i$, $g'(b)=j$, $g'(c)=l$ is chosen in $\Fix(S)$. The same computations then give
(Coc$_S$), (Eq$_S$) and $C(L)=\tab(a,b,L)$, and the function $\tab$ vanishes on the orbits of bad labellings.

$P_S(L)$ holds also when some $B\in\supp L$ satisfies $S\subseteq B$: for a stabiliser $u\in\Fix(S)$ and
$j\in S$ with $u(j)\ne j$, $\tab(u(j),j,L)=C(\act{p^{-1}}L)$ with $p=p_{u(j)j}\in\Fix(S)$, and
$\act{p^{-1}}L$ has the block $p^{-1}(B)\supseteq p^{-1}(S)=S$, so $C(\act{p^{-1}}L)=0$. Hence, if $P_S(L)$ fails, $L$
is not bad and no block of $\supp L$ contains $S$, and then $L$ is balanced on $S$ by
\cref{lem:stabiliser-factors}(b) and \cref{lem:stabiliser-vanishing}(c), since $a\in S$ gives $S\ne\emptyset$. By
\cref{lem:stabiliser-vanishing}(e), $P_S(\act uL)$ holds exactly if $P_S(L)$ holds, for every $u\in\Fix(S)$.

With $A$ from \cref{lem:primitive}(b) and $E(L)=0$ if $P_S(L)$ holds, $E(L)=C(L)$ otherwise, (ii)(c) to (ii)(f)
and the identity $C(L)=A(L)-A(\act{\swap ab}L)+E(L)$ follow as in (i). For (ii)(g) suppose that $P_S(L)$ fails.
Every block of $L$ other than $J$ and $S\setminus J$ is disjoint from $S$, so every block contains both $a$ and $b$
or neither, and $\swap ab$ is a stabiliser of $L$ in $\Fix(S)$. It fixes a point of $S$: a point of $S\setminus J$
if $a\in J$, a point of $J\subseteq S$ otherwise. \Cref{lem:stabiliser-vanishing}(b) at $b$ gives
$C(L)=\tab(a,b,L)=0$. For (ii)(h), $\swap ab$, $\rho^{-1}$ and $\swap bc$ lie in $\Fix(S)$, so $P_S$ holds at all
three labellings of each relation or at none: in the first case all values of $E$ vanish, in the second $E=C$ at
all of them and the relations are (R2) and (R3). For (ii)(i), if $2\ne0$ then $P_S(L)$ holds for every $L$: if some
block contains $S$, as shown above; if $L$ is bad, as in (i); otherwise by \cref{lem:stabiliser-vanishing}(d). The
reindexing $\sum_LA(L)\labS Sg\pi L(h\circ\swap ab)=\sum_LA(\act{\swap ab}L)\labS Sg\pi L(h)$ is
\cref{lem:labelled-sums}(d4), which uses (ii)(b), that $S$ is an upper set and that $a,b\in S$.
\end{proof}

When every element of $S$ is $a$ or $b$, there is no third position in $S$, and the relation (C3) is not
available. The relation (C2) alone suffices, at the price of a remainder supported on labellings with the block
$\{a\}$.

\begin{proposition}\label{prop:top-step-pair}
Let $S\subseteq\nset d$ be an upper set and $a,b\in S$ such that every element of $S$ equals $a$ or $b$. Let
$T\colon V^d\to K$ satisfy $T(h)+T(h\circ\swap ab)=0$ for every $h\in V^d$, let $w\in\N$, and let
$(t_k)_{k\in\iota}$ be an expansion of $T$ of weight at most $w+1$ such that $S\not\subseteq B$ for every
$k\in\iota$ and every $B\in P(t_k)$. Then there are a finite set $\Lambda$, maps $g\colon\Lambda\to\Forms$ and
$\pi\colon\Lambda\to\N$, functions $A,E$ from the labellings of $\nset d$ with labels in $\Lambda$ to $K$, and an
expansion $(t'_k)_{k\in\kappa}$ of weight at most $w$ of the function
\[
h\mapsto T(h)-\bigl(B_A(h)-B_A(h\circ\swap ab)\bigr)-\sum_LE(L)\,\labS Sg\pi L(h),\qquad
B_A(h)=\sum_LA(L)\,\labS Sg\pi L(h),
\]
such that
\begin{enumerate}[label=(\alph*)]
\item $\card\Lambda\le(d+1)(d+1)\,\card\iota\,2^d$ and
$\card\kappa\le\card\iota+\card\iota\,2^d\bigl(1\cdot2^{2^d}(3\card\iota+1)^d(3\card\iota)\bigr)$;
\item for every $x\in\Lambda$, $F_{g(x)}$ is multilinear on $\nset{s_{g(x)}}$ and symmetric on
$\{j\in\nset{s_{g(x)}}:j\ge\pi(x)\}$;
\item $A(L)=0$ for every $L$ such that $\supp L$ is not a partition of $\nset d$ or $\card{\supp L}<2$;
\item if $E(L)\ne0$, then $\{a\}\in\supp L$;
\item $S\not\subseteq J$ for every $k\in\kappa$ and every $J\in P(t'_k)$.
\end{enumerate}
\end{proposition}
% Lean: exists_pair_top_step, card_inter_le_one_of_pair (B0117/PairStep.lean), perm_eq_one_of_card_le_one (B0117/PartialInnerSymmetrisation.lean), sum_labelEvalSdiff_comp_swap (B0117/PartialCocycleStep.lean), permLabel_swap_swap (B0117/CocycleStep.lean)

\begin{proof}
Every $B\in P(t_k)$ satisfies $\card{B\cap S}\le1$: two distinct elements of $B\cap S$ would be $a$ and $b$, and
then $S\subseteq\{a,b\}\subseteq B$. A permutation in $\Fix(B\cap S)$ is therefore the identity
(\ref{F:perm-facts-d}), so $f^{t_k}_B$ is symmetric on $B\cap S$. \Cref{prop:top-coefficients-partial}, applied
to the single relation with $\varepsilon=(1,1,0)$ and $\sigma=(1,\swap ab,1)$, which is the hypothesis on $T$, gives
$\Lambda$, $g$, $\pi$ with (a) and (b) (the factor $1$ is the number of relations), a function $C$ with
$C(L)+C(\act{\swap ab}L)=0$, $C(L)=0$ if $\supp L$ is not a partition or $\card{\supp L}<2$, $C(L)=0$ if some block
of $\supp L$ contains $S$, and an expansion $(t'_k)$ of weight at most $w$ of $T-\sum_LC(L)\labS Sg\pi L$ with (e).

Choose an injective map $n$ from the finite set of labellings to $\N$. Put $A(L)=C(L)$ if
$n(L)<n(\act{\swap ab}L)$ and $A(L)=0$ otherwise, and $E(L)=C(L)$ if $\act{\swap ab}L=L$ and $E(L)=0$ otherwise.
Then $C(L)=A(L)-A(\act{\swap ab}L)+E(L)$ for every $L$; recall $\act{\swap ab}{(\act{\swap ab}L)}=L$. If
$\act{\swap ab}L=L$, both values of $A$ are $0$ and $E(L)=C(L)$. Otherwise $E(L)=0$ and $n(L)\ne n(\act{\swap ab}L)$;
if $n(L)<n(\act{\swap ab}L)$, then $A(L)=C(L)$ and $A(\act{\swap ab}L)=0$; if $n(L)>n(\act{\swap ab}L)$, then $A(L)=0$
and $A(\act{\swap ab}L)=C(\act{\swap ab}L)=-C(L)$. Property (c) holds because $C$ vanishes at these labellings. By
\cref{lem:labelled-sums}(d4), with $a,b\in S$, $(t'_k)$ is an expansion of the function of the statement.

For (d), let $E(L)\ne0$. Then $\act{\swap ab}L=L$ and $C(L)\ne0$, so $\supp L$ is a partition of $\nset d$, and no
block contains $S$. Let $B\in\supp L$ be the block containing $a$. Then $b\notin B$, since otherwise $S\subseteq B$.
Let $x\in B$. If $x\in S$, then $x=a$. If $x\notin S$, then $x\ne a,b$, so $x=\swap ab(x)$ lies in the block
$\swap ab(B)\in\supp L$, which therefore equals $B$; but $b=\swap ab(a)\in\swap ab(B)=B$, a contradiction. Hence
$B=\{a\}$.
\end{proof}

%% file: sections/remainder.tex
The top steps leave a remainder $\sum_LE(L)\,\lab gL$ or $\sum_LE(L)\,\labS Sg\pi L$ supported on balanced
labellings. This section identifies it. In the full case it is a combination of two-block sums
(\cref{lem:balanced-twoblock}); this is the source of the obstruction in \cref{thm:twoblock}. In the partial case
with $\cmpl S\ne\emptyset$ it splits into products of a function of the variables in $S$ and a function of the
variables outside $S$, and such a partial cocycle form is a coboundary (\cref{prop:split-coboundary,prop:remainder-partial}).

For $k\in\N$ and a form $F=(s,F_0)$ let $\fos kF\colon V^k\to K$ be $F_0$ if $s=k$ and $0$ if $s\ne k$. For
$J\subseteq\nset d$ and $x\in\Lambda$ we write $L_{J,x}$ for the labelling with $L_{J,x}(J)=L_{J,x}(\cmpl J)=x$
and $L_{J,x}(B)=\bot$ for every other $B$; if $J\ne\cmpl J$, then $\supp L_{J,x}=\{J,\cmpl J\}$.

\begin{lemma}\label{lem:balanced-twoblock}
Let $m\in\N$, $d=2m+2$, $\Lambda$ a finite set, $g\colon\Lambda\to\Forms$ and $a,b\in\nset d$. Let $E$ be a function
from the labellings of $\nset d$ with labels in $\Lambda$ to $K$ such that
\begin{enumerate}[label=(E\arabic*)]
\item if $E(L)\ne0$, then $L$ is balanced;
\item $E(\act uL)=E(L)$ for every $u\in\Sym(\nset d)$ with $u(a)=a$ and $u(b)=b$ and every $L$;
\item $E(L)=0$ whenever $\supp L=\{J,\cmpl J\}$ for a set $J$ with $a\in J\Leftrightarrow b\in J$.
\end{enumerate}
\begin{enumerate}[label=(\alph*)]
\item For every $d'\in\N$, every form $F=(s,F_0)$, every $k\in\N$ and every $J\subseteq\nset{d'}$ with $\card J=k$,
$\blk{\fos kF}J=\blk{F_0}J$ as functions on $V^{d'}$. If $F_0$ is multilinear on $\nset s$, then $\fos kF$ is multilinear on
$\nset k$; if $F_0$ is symmetric, then $\fos kF$ is symmetric.
\item Let $J_0\subseteq\nset d$ with $\card{J_0}=m+1$, $a\in J_0$ and $b\notin J_0$, and let $\mathcal J$ be the set of
$J\subseteq\nset d$ with $\card J=m+1$, $a\in J$ and $b\notin J$. Then for every $h\in V^d$
\[
\sum_LE(L)\,\lab gL(h)=\sum_{x\in\Lambda}E(L_{J_0,x})\sum_{J\in\mathcal J}\blk{F_{g(x)}}J(h)\,
\blk{F_{g(x)}}{\cmpl J}(h).
\]
\item Suppose $a\ne b$ and that $F_{g(x)}$ is multilinear on $\nset{s_{g(x)}}$ and symmetric for every $x\in\Lambda$.
Then there are $(m+1)$-linear forms $w_x$ on $V$ and scalars $c_x\in K$ ($x\in\Lambda$) such that
$w_x(z\circ\pi)=w_x(z)$ for all $x$, all $\pi\in\Sym(\nset{m+1})$ and all $z\in V^{m+1}$, such that $c_x=0$ for every
$x$ if $E(L)=0$ for every $L$, and such that $\sum_LE(L)\,\lab gL(h)=\sum_{x\in\Lambda}c_x\,\TB_{w_x}(a,b)(h)$ for
every $h\in V^d$.
\end{enumerate}
\end{lemma}
% Lean: formOfSize, blockEval_formOfSize, formOfSize_isMultilinearOn, formOfSize_isSymmetricOn, exists_balanced_block, labelEval_ofFun_pair, exists_perm_fix_two_map, sum_balanced_labelling, exists_twoBlockSum, IsMultilinearOn.toMultilinearMapUniv, IsMultilinearOn.toMultilinearMapUniv_apply (B0117/TwoBlockLabelling.lean), exists_set_mem_notMem (B0117/OrbitCorrection.lean), map_compl_perm, card_compl_half, blockVal_eq_blockEval (B0117/TwoBlockSum.lean)

\begin{proof}
(a) If $s=k$, then $\fos kF=F_0$ and there is nothing to prove. If $s\ne k$, then $\fos kF=0$, which is multilinear
and symmetric, and both block values at a set $J$ of size $k$ vanish: $\blk{\fos kF}J=0$ because $\fos kF=0$, and
$\blk{F_0}J=0$ because $\card J\ne s$.

(b) If $L$ is balanced, with $\supp L=\{J,\cmpl J\}$, then $\{\cmpl J,J\}$ is the same pair, so we may take
$a\in J$. Let $E(L)\ne0$. Then $L$ is balanced, so $\supp L=\{J,\cmpl J\}$ with $a\in J$, $L(J)=L(\cmpl J)$ and
$\card J=\card{\cmpl J}$; hence $\card J=m+1$, $b\notin J$ by (E3), and $L=L_{J,x}$ with $x=L(J)$. The map
$(x,J)\mapsto L_{J,x}$ on $\Lambda\times\mathcal J$ is injective: the support $\{J,\cmpl J\}$ of $L_{J,x}$ determines
$J$ as its member containing $a$, and then $x=L_{J,x}(J)$. Hence
$\sum_LE(L)\lab gL(h)=\sum_{x\in\Lambda}\sum_{J\in\mathcal J}E(L_{J,x})\lab g{L_{J,x}}(h)$. Let $J\in\mathcal J$. Since
$\card{J_0}=\card J$, $a\in J_0\cap J$ and $b\notin J_0\cup J$, there is $u\in\Sym(\nset d)$ with $u(a)=a$, $u(b)=b$
and $u(J_0)=J$ (\ref{F:perm-extend}); then $u(\cmpl{J_0})=\cmpl J$, so $\act u{L_{J_0,x}}=L_{J,x}$, and
$E(L_{J,x})=E(L_{J_0,x})$ by (E2). Finally $J\ne\cmpl J$ because $a\in J$, and
$\lab g{L_{J,x}}(h)=\blk{F_{g(x)}}J(h)\,\blk{F_{g(x)}}{\cmpl J}(h)$ by \cref{def:labelling}.

(c) Since $a\ne b$ and $1\le m+1\le 2m+1$, there is $J_0$ as in (b) (\ref{F:perm-extend}). Let $w_x$ be
$\fos{m+1}{g(x)}$, which by (a) is multilinear on $\nset{m+1}$, hence an $(m+1)$-linear form, and symmetric. Put
$c_x=E(L_{J_0,x})$; then $c\equiv0$ if $E\equiv0$. For $J\in\mathcal J$ also $\card{\cmpl J}=m+1$, so by (a)
$\blk{w_x}J=\blk{F_{g(x)}}J$ and $\blk{w_x}{\cmpl J}=\blk{F_{g(x)}}{\cmpl J}$, and the inner sum in (b) is
$\TB_{w_x}(a,b)(h)$ by \cref{def:twoblock}(b).
\end{proof}

\begin{proposition}\label{prop:split-coboundary}
Let $S\subseteq\nset d$ with $\cmpl S\ne\emptyset$, let $a,b,c\in S$ be distinct, and let $F\colon V^d\to K$ be a
partial cocycle form for $(S,a,b,c)$. Let $\iota$ be a finite set and, for $t\in\iota$, let $A_t\colon V^d\to K$ be
multilinear on $S$ and $B_t\colon V^d\to K$ multilinear on $\cmpl S$, with $F(h)=\sum_{t\in\iota}A_t(h)B_t(h)$ for every
$h\in V^d$. Then there is $Y\colon V^d\to K$, multilinear on $\nset d$, with $Y\circ u=Y$ for every $u\in\Fix(S,a)$,
$\rk(Y)\le\card\iota$ and $F(h)=Y(h)-Y(h\circ\swap ab)$ for every $h\in V^d$.
\end{proposition}
% Lean: transportedForm, exists_ne_ne_of_three, transportedForm_add, transportedForm_comp_perm, transportedForm_eq, transportedForm_eq_zero, image_comp_perm_of_fix, exists_invariant_coboundary (B0117/Coboundary.lean), IsPartialCocycleForm.comp_eq, IsPartialCocycleForm.comp_add_comp, IsPartialCocycleForm.comp_add_comp_swap (B0117/PartialCocycle.lean), exists_perm_fix_pair (B0117/PartialSliceBasis.lean), multilinearExtension, multilinearExtension_basis, multilinearExtension_isMultilinearOn, eq_of_basis, isMultilinearOn_mul_compl (B0117/MultilinearExtension.lean), decompOn_mul (B0117/SymmetricUpToRank.lean)

The proof transports $F$ to every ordered pair $(i,j)$ of positions of $S$. The transported functions $F_{ij}$
form a cocycle in $i,j$ that vanishes when the arguments at $i$ and $j$ coincide, so at a tuple of basis vectors
the value of $F_{aj}$ depends on $j$ only through the basis vector at the position $j$. The coboundary $Y$ integrates this cocycle from $a$
separately on each multiset of basis vectors: at a tuple of basis vectors it takes the value of $F_{aj}$ at a
position $j\in S$ that carries a chosen basis value of the tuple.

\begin{proof}
For $i\ne j$ in $S$ choose $p(i,j)\in\Fix(S)$ with $p(i,j)(a)=i$ and $p(i,j)(b)=j$ (\ref{F:perm-extend}), and put
$p(i,j)=1$ for all other pairs; so $p(i,j)\in\Fix(S)$ always. Write $F_{ij}=0$ if $i=j$ and
$F_{ij}(h)=F(h\circ p(i,j))$ if $i\ne j$. We first prove four properties of these functions.

(T1) $F_{ij}+F_{jl}=F_{il}$ for $i,j,l\in S$. If $i=j$ or $j=l$, this holds because $F_{ii}=0$. If $i=l\ne j$, it
reads $F(h\circ p(i,j))+F(h\circ p(j,i))=0$, which is \cref{lem:cocycle-calculus}(d), since $p(i,j)(a)=i=p(j,i)(b)$ and
$p(i,j)(b)=j=p(j,i)(a)$. If $i,j,l$ are distinct, it is \cref{lem:cocycle-calculus}(c) for $g_1=p(i,j)$, $g_2=p(j,l)$,
$g_3=p(i,l)$: $g_1(a)=i=g_3(a)$, $g_1(b)=j=g_2(a)$, $g_2(b)=l=g_3(b)$ and $g_2(b)=l\ne i=g_1(a)$.

(T2) $F_{g(i)g(j)}(h)=F_{ij}(h\circ g)$ for $g\in\Fix(S)$ and $i,j\in S$. For $i=j$ both sides vanish. For $i\ne j$,
$F_{ij}(h\circ g)=F(h\circ(g\,p(i,j)))$ by \ref{F:perm-facts-g}, and $g\,p(i,j)$ and $p(g(i),g(j))$ are elements of
$\Fix(S)$ that agree at $a$ and at $b$; \cref{lem:cocycle-calculus}(b) gives the claim.

(T3) $F_{ab}=F$, by \cref{lem:cocycle-calculus}(b) applied to $p(a,b)$ and $1$.

(T4) $F_{ij}(h)=0$ for $i,j\in S$ and $h$ with $h_i=h_j$. One of $a,b,c$, call it $l$, differs from $i$ and from $j$;
it lies in $S$. By (T1), $F_{ij}(h)=F_{il}(h)+F_{lj}(h)$. The transposition $\swap ij$ lies in $\Fix(S)$ and
$h\circ\swap ij=h$, so (T2) at $(l,i)$ gives $F_{lj}(h)=F_{li}(h)$. By (T1), $F_{il}(h)+F_{li}(h)=F_{ii}(h)=0$. Hence
$F_{ij}(h)=0$.

The function $F$ is multilinear on $\nset d$ by \cref{lem:rank-transport}\ref{lem:rank-transport:products-c}, since $S\ne\emptyset\ne\cmpl S$. Fix a basis
$(e_x)_{x\in X}$ of $V$, and for $u\colon\nset d\to X$ write $e_u=(e_{u(i)})_{i\in\nset d}\in V^d$. If $j,j'\in S$
and $u(j)=u(j')$, then

(T5) $F_{aj}(e_u)=F_{aj'}(e_u)$,

since $F_{aj'}(e_u)+F_{j'j}(e_u)=F_{aj}(e_u)$ by (T1) and $F_{j'j}(e_u)=0$ by (T4).

Choose for every nonempty finite set $Z\subseteq X$ an element $\operatorname{val}(Z)\in Z$. For $u\colon\nset d\to X$
the set $u(S)$ is nonempty, as $a\in S$; choose $J(u)\in S$ with $u(J(u))=\operatorname{val}(u(S))$. For
$v\colon S\to X$ let $\bar v\colon\nset d\to X$ equal $v$ on $S$ and $v(a)$ outside $S$. For $t\in\iota$ and
$v\colon S\to X$ put $\gamma_t(v)=0$ if $J(\bar v)=a$ and $\gamma_t(v)=A_t\bigl(e_{\bar v}\circ p(a,J(\bar v))\bigr)$
otherwise. By \ref{F:multilinear-extension} there is $\tilde Y_t\colon V^d\to K$, multilinear on $S$, with
$\tilde Y_t(e_u)=\gamma_t(\res uS)$ for every $u\colon\nset d\to X$. Put $Y(h)=\sum_{t\in\iota}\tilde Y_t(h)B_t(h)$.
By \cref{lem:rank-transport}\ref{lem:rank-transport:products-c}, $Y$ is multilinear on $\nset d$, and
$\rk(Y)\le\card\iota$, since each summand is a single term valid on $\nset d$ with the two blocks $S$ and $\cmpl S$
(\cref{lem:rank-transport}\ref{lem:rank-transport:products-b}, \ref{F:decomp-closure-f}). The same multilinearity
and rank bound hold for $Y\circ g$, by \cref{lem:rank-transport}\ref{lem:rank-transport:mult-products-c} and
\ref{F:decomp-closure-g}.

We claim $Y(e_u)=F_{aJ(u)}(e_u)$ for every $u\colon\nset d\to X$. Let $v=\res uS$ and $j_0=J(\bar v)\in S$. Since
$\bar v=u$ on $S$, $\bar v(S)=u(S)$ and $u(j_0)=\bar v(j_0)=\operatorname{val}(u(S))=u(J(u))$, so by (T5) it suffices to
show $Y(e_u)=F_{aj_0}(e_u)$. If $j_0=a$, both sides are $0$. Otherwise
$Y(e_u)=\sum_tA_t(e_{\bar v}\circ p)B_t(e_u)$ with $p=p(a,j_0)$, while
$F_{aj_0}(e_u)=F(e_u\circ p)=\sum_tA_t(e_u\circ p)B_t(e_u\circ p)$. The points $e_{\bar v}\circ p$ and $e_u\circ p$ agree
at every $i\in S$, since $p(i)\in S$ and $\bar v=u$ on $S$, so the values of $A_t$ agree (\cref{def:multilinear-on}(a)(i));
the points $e_u\circ p$ and $e_u$ agree at every $i\notin S$, since $p(i)=i$, so the values of $B_t$ agree.

Invariance. Let $g\in\Fix(S,a)$. By \ref{F:multilinear-extension} it suffices to show $Y(e_{u\circ g})=Y(e_u)$ for
every $u$; note $e_{u\circ g}=e_u\circ g$. By the claim and (T2), with $g(a)=a$,
$Y(e_{u\circ g})=F_{aJ(u\circ g)}(e_u\circ g)=F_{a,g(J(u\circ g))}(e_u)$. Since $g$ maps $S$ onto $S$,
$(u\circ g)(S)=u(S)$, so $u(g(J(u\circ g)))=\operatorname{val}(u(S))=u(J(u))$, and (T5) and the claim give
$F_{a,g(J(u\circ g))}(e_u)=F_{aJ(u)}(e_u)=Y(e_u)$.

Coboundary. Put $\tau=\swap ab\in\Fix(S)$. Both $F$ and $h\mapsto Y(h)-Y(h\circ\tau)$ are multilinear on $\nset d$, so
by \ref{F:multilinear-extension} it suffices to compare them at $e_u$. Let $j=J(u)$. Since
$(u\circ\tau)(S)=u(S)$ and $(u\circ\tau)(\tau(j))=u(j)$, (T5) and the claim give
$Y(e_{u\circ\tau})=F_{a\tau(j)}(e_u\circ\tau)$, and (T2) with $g=\tau$ at $(a,\tau(j))$ gives
$F_{a\tau(j)}(e_u\circ\tau)=F_{bj}(e_u)$. By (T1) and (T3), $F(e_u)=F_{ab}(e_u)=F_{aj}(e_u)-F_{bj}(e_u)
=Y(e_u)-Y(e_{u\circ\tau})$.
\end{proof}

\begin{proposition}\label{prop:remainder-partial}
Let $S\subseteq\nset d$ be an upper set, let $a,b,c\in S$ be distinct and $\rho=\swap ac\swap ab$. Let $\Lambda$ be a
finite set, $g\colon\Lambda\to\Forms$ and $\pi\colon\Lambda\to\N$ such that, for every $x\in\Lambda$, $F_{g(x)}$ is
multilinear on $\nset{s_{g(x)}}$ and symmetric on $\{j\in\nset{s_{g(x)}}:j\ge\pi(x)\}$. Let $E$ be a function from the
labellings of $\nset d$ with labels in $\Lambda$ to $K$, and suppose that
\begin{enumerate}[label=(\roman*)]
\item $2\ne0$ in $K$ or $\cmpl S\ne\emptyset$;
\item if $2\ne0$ in $K$, then $E(L)=0$ for every $L$;
\item if $E(L)\ne0$, then $L$ is balanced on $S$ and $\supp L$ is a partition of $\nset d$;
\item $E(\act uL)=E(L)$ for every $u\in\Fix(S,a,b)$ and every $L$;
\item $E(L)+E(\act{\swap ab}L)=0$ and $E(L)+E(\act{\rho^{-1}}L)=E(\act{\swap bc}L)$ for every $L$.
\end{enumerate}
Then there is $Y\colon V^d\to K$, multilinear on $\nset d$, with $Y\circ u=Y$ for every $u\in\Fix(S,a)$,
$\rk(Y)\le(\card\Lambda+1)^{2^d}$ and $\sum_LE(L)\,\labS Sg\pi L(h)=Y(h)-Y(h\circ\swap ab)$ for every $h\in V^d$.
\end{proposition}
% Lean: isPartition_filter_subset, exists_split_labelEvalSdiff, exists_primitive_of_twoBlock, isPartialCocycleForm_sum_labelEvalSdiff (B0117/TwoBlockPrimitive.lean), blockEvalSdiff_isMultilinearOn (B0117/PartialLabelling.lean)

\begin{proof}
If $2\ne0$ in $K$, then $E\equiv0$ by (ii), and $Y=0$ has all the properties; otherwise $\cmpl S\ne\emptyset$ by (i).
Let $E(L)\ne0$, and let $J\subseteq S$ with $J,S\setminus J\in\supp L$ be as in the definition of balanced on $S$. A
block of $\supp L$ that meets $S$ shares a point with $J$ or with $S\setminus J$ and equals it, as $\supp L$ is a
partition; so the blocks contained in $S$ form a partition of $S$ and the other blocks a partition of $\cmpl S$. With
$f_{L,B}=\blkS S{\pi(L(B))}{F_{g(L(B))}}B$, multilinear on $B$ (\cref{lem:upper-sets}(g)), put
$A_L=E(L)\prod_{B\in\supp L,\,B\subseteq S}f_{L,B}$ and $B_L=\prod_{B\in\supp L,\,B\not\subseteq S}f_{L,B}$, and
$A_L=B_L=0$ if $E(L)=0$. Then $A_L$ is multilinear on $S$, $B_L$ on $\cmpl S$
(\cref{lem:rank-transport}\ref{lem:rank-transport:mult-products-a}), and $E(L)\labS Sg\pi L=A_LB_L$ by
\cref{def:labelling}(d). By (iv), (v) and \cref{lem:labelled-cocycle}, $h\mapsto\sum_LE(L)\labS Sg\pi L(h)$ is a
partial cocycle form for $(S,a,b,c)$, and \cref{prop:split-coboundary}, with the set of all labellings as index set,
gives $Y$ with the stated properties and $\rk(Y)$ at most the number $(\card\Lambda+1)^{2^d}$ of labellings.
\end{proof}

%% file: sections/reduction.tex
The first three cases of the theorem of this section give coboundary decompositions $B-B\circ\swap ab$ of a
multilinear cocycle form with a given expansion, where $B$ is invariant under the permutations fixing $a$ (in the
partial case, those of $\Fix(S,a)$), with a two-block remainder in
\cref{thm:cocycle-reduction}\ref{thm:cocycle-reduction:cocycle-reduction}. The pair case
\cref{thm:cocycle-reduction}\ref{thm:cocycle-reduction:cocycle-reduction-pair} gives a coboundary decomposition
after composing all arguments with a linear map differing from the identity by a map of bounded rank. All cases
are proved by one induction on the weight of the expansion: the inner symmetrisation of \cref{sec:inner} makes all
factors symmetric, the top step of \cref{sec:topstep} lowers the weight, and the remainder of
\cref{sec:remainder} is either a combination of two-block sums or a coboundary.
\Cref{thm:cocycle-reduction}\ref{thm:cocycle-reduction:cocycle-reduction} is used in the proof of
\cref{thm:twoblock}, and the other cases in the transposition step of \cref{sec:transposition}.

Composition with the pair projection. Let $P_1,P_2\colon V\to V$ be linear, $c^1_l\in V^*$, $y^1_l\in V$
($l<q_1$) and $c^2_l\in V^*$, $y^2_l\in V$ ($l<q_2$) with $x=P_1(x)+\sum_lc^1_l(x)y^1_l$ and
$x=P_2(x)+\sum_lc^2_l(x)y^2_l$ for every $x\in V$. Put $P=P_1\circ P_2$ and $q=q_1+q_2$, let $(c_l)_{l<q}$ be the
family $c^1_l\circ P_2$ ($l<q_1$) followed by $c^2_l$ ($l<q_2$), and $(y_l)_{l<q}$ the family $y^1_l$ followed by
$y^2_l$. Then
\[
x=P_2(x)+\sum_lc^2_l(x)y^2_l=P_1(P_2(x))+\sum_lc^1_l(P_2(x))y^1_l+\sum_lc^2_l(x)y^2_l=P(x)+\sum_{l<q}c_l(x)y_l .
\]
Let moreover $T,B_A,B_3\colon V^d\to K$, $a,b\in\nset d$, and let
$T_2(h)=T(P_1h)-\bigl(B_A(P_1h)-B_A((P_1h)\circ\swap ab)\bigr)$ satisfy $T_2(P_2h)=B_3(h)-B_3(h\circ\swap ab)$ for every
$h\in V^d$. Put $B(h)=B_A(Ph)+B_3(h)$. Since $(Ph)\circ\swap ab=P(h\circ\swap ab)$,
\[
T(Ph)=T_2(P_2h)+B_A(Ph)-B_A(P(h\circ\swap ab))=B(h)-B(h\circ\swap ab).
\]

\begin{theorem}\label{thm:cocycle-reduction}
\begin{enumerate}[label=(\alph*),ref=(\alph*)]
\item\label{thm:cocycle-reduction:cocycle-reduction} Let $m\in\N$, $d=2m+2$, and let $a,b,c\in\nset d$ be distinct.
For every $j\in\N$ there is $C\in\N$ such that for every field $K$ of characteristic $2$, every vector space $V$
over $K$, every $T\colon V^d\to K$ that is multilinear on $\nset d$ and a cocycle form for $(a,b,c)$, and every
expansion $(t_k)_{k\in\iota}$ of $T$ of weight at most $j$, there are
\begin{enumerate}[label=(\roman*),ref=(\alph{enumi})(\roman*)]
\item\label{thm:cocycle-reduction:cocycle-reduction-i} a function $B\colon V^d\to K$, multilinear on $\nset d$,
with $B\circ u=B$ for every $u\in\Sym(\nset d)$ with $u(a)=a$, and $\rk(B)\le\pB C{\card\iota}$;
\item\label{thm:cocycle-reduction:cocycle-reduction-ii} a finite set $\nu$ with $\card\nu\le\pB C{\card\iota}$,
symmetric $(m+1)$-linear forms $w_i$ on $V$ and scalars $e_i\in K$ ($i\in\nu$), with $e_i=0$ for every $i$ if
$j<2(2m+3)^{m+1}$,
\end{enumerate}
such that $T(h)=B(h)-B(h\circ\swap ab)+\sum_{i\in\nu}e_i\,\TB_{w_i}(a,b)(h)$ for every $h\in V^d$.
\item\label{thm:cocycle-reduction:cocycle-reduction-odd} Let $a,b,c\in\nset d$ be distinct. For every $j\in\N$
there is $C\in\N$ such that for every field $K$ and every vector space $V$ over $K$ with $d$ odd or $2\ne0$ in $K$,
every $T\colon V^d\to K$ that is multilinear on $\nset d$ and a cocycle form for $(a,b,c)$, and every expansion
$(t_k)_{k\in\iota}$ of $T$ of weight at most $j$, there is $B\colon V^d\to K$, multilinear on $\nset d$, with
$B\circ u=B$ for every $u\in\Sym(\nset d)$ with $u(a)=a$, $\rk(B)\le\pB C{\card\iota}$ and
$T(h)=B(h)-B(h\circ\swap ab)$ for every $h\in V^d$.
\item\label{thm:cocycle-reduction:cocycle-reduction-partial} Let $S\subseteq\nset d$ be an upper set and let
$a,b,c\in S$ be distinct. For every $j\in\N$ there is $C\in\N$ such that for every field $K$ and every vector space
$V$ over $K$ with $2\ne0$ in $K$ or $\cmpl S\ne\emptyset$, every $T\colon V^d\to K$ that is multilinear on $\nset d$
and a partial cocycle form for $(S,a,b,c)$, and every expansion $(t_k)_{k\in\iota}$ of $T$ of weight at most $j$
with $S\not\subseteq J$ for every $k\in\iota$ and every $J\in P(t_k)$, there is $B\colon V^d\to K$, multilinear on
$\nset d$, with $B\circ u=B$ for every $u\in\Fix(S,a)$, $\rk(B)\le\pB C{\card\iota}$ and
$T(h)=B(h)-B(h\circ\swap ab)$ for every $h\in V^d$.
\item\label{thm:cocycle-reduction:cocycle-reduction-pair} Let $S\subseteq\nset d$ be an upper set and $a,b\in S$
such that every element of $S$ equals $a$ or $b$. For every $j\in\N$ there is $C\in\N$ such that for every field
$K$, every vector space $V$ over $K$, every $T\colon V^d\to K$ that is multilinear on $\nset d$ with
$T(h)+T(h\circ\swap ab)=0$ for every $h$, and every expansion $(t_k)_{k\in\iota}$ of $T$ of weight at most $j$ with
$S\not\subseteq J$ for every $k\in\iota$ and every $J\in P(t_k)$, there are $B\colon V^d\to K$, $q\in\N$, a linear
map $P\colon V\to V$, linear forms $c_0,\dots,c_{q-1}\in V^*$ and vectors $y_0,\dots,y_{q-1}\in V$ such that $B$
is multilinear on $\nset d$, $\rk(B)\le\pB C{\card\iota}$, $q\le\pB C{\card\iota}$, $x=P(x)+\sum_{l<q}c_l(x)\,y_l$
for every $x\in V$, and $T(Ph)=B(h)-B(h\circ\swap ab)$ for every $h\in V^d$.
\end{enumerate}
\end{theorem}
% Lean: cocycle_reduction, isMultilinearOn_twoBlockSum, weight_of_isBalancedLabelling, polyBounded_reduction_steps, sum_labelEval_comp_of, decompOn_sum_labelEval (B0117/CocycleReduction.lean), sum_labelEval_isMultilinearOn (B0117/Labelling.lean), polyBound_add, polyBound_comp, polyBound_mono (B0055/Bounds.lean), cocycle_reduction_of_two_ne_zero (B0117/SymmetricUniv.lean), partial_cocycle_reduction, polyBounded_partial_reduction_step, decompOn_sum_labelEvalSdiff (B0117/PartialCocycleReduction.lean), sum_labelEvalSdiff_isMultilinearOn, sum_labelEvalSdiff_comp_perm, blockEvalSdiff_isMultilinearOn (B0117/PartialLabelling.lean), pair_cocycle_reduction, polyBounded_pair_step, IsMultilinearOn.comp_linearMap, Term.IsValid.compLinear, DecompOn.comp_linearMap (B0117/PairStep.lean), IsMultilinearOn.exists_dual_of_singleton (B0055/Forms.lean)

\begin{proof}
All constants below are obtained from $d$ and from earlier constants by fixed sums, products and composites, so
that the bounds they give are polynomial bounds, and $\pB Cr$ is nondecreasing in $C$ and in $r$
(\cref{sec:defs-bounds}). We fix a case and its data and argue by induction on $j$.

The case $j=0$. An expansion of weight at most $0$ is empty: every term of an expansion has a block $B$, and
$\wt P\ge(d+1)^{\card B}\ge1$. So $T=0$, and $C=1$, $B=0$, in \ref{thm:cocycle-reduction:cocycle-reduction} with
$\nu=\emptyset$ and in \ref{thm:cocycle-reduction:cocycle-reduction-pair} with $q=0$ and $P$ the identity, satisfy
the conclusions.

The induction step. Let the statement of the case hold for $j$ with the constant $C_2$, let $K$, $V$, $T$
and an expansion $(t_k)_{k\in\iota}$ of $T$ of weight at most $j+1$ be given, and write $N=\card\iota$.

Step 1: inner symmetrisation. In \ref{thm:cocycle-reduction:cocycle-reduction} and
\ref{thm:cocycle-reduction:cocycle-reduction-odd} let $C_1$ be the constant of
\cref{thm:inner}\ref{thm:inner:inner} for $n=d-1$; here $d\ge2$, so $n<d$ and $d-n=1$. It gives $B_1$, multilinear
on $\nset d$ and invariant under the permutations fixing $a$, with $\rk(B_1)\le\pB{C_1}N$, and an expansion
$(t^1_k)_{k\in\kappa_1}$ of $T_1=T-(B_1-B_1\circ\swap ab)$ of weight at most $j+1$ with $\card{\kappa_1}\le\pB{C_1}N$
that is symmetric at every $J$ with $\card J\ge1$; since blocks are nonempty, every factor of every $t^1_k$ is
symmetric on its block. In \ref{thm:cocycle-reduction:cocycle-reduction-partial} let $C_1$ be the constant of
\cref{thm:inner}\ref{thm:inner:inner-partial} for $n=d$; it gives $B_1$, multilinear and $\Fix(S,a)$-invariant,
with $\rk(B_1)\le\pB{C_1}N$, and an expansion $(t^1_k)_{k\in\kappa_1}$ of $T_1$ of weight at most $j+1$ with
$\card{\kappa_1}\le\pB{C_1}N$, no block containing $S$, and $S$-symmetric at every $J$ (as $d\tm d=0$); so every
factor $f^{t^1_k}_B$ is symmetric on $B\cap S$. In these three cases $T_1$ is multilinear on $\nset d$ and a cocycle
form for $(a,b,c)$, respectively a partial cocycle form for $(S,a,b,c)$ (\cref{lem:coboundary-cocycle},
\cref{lem:cocycle-calculus}(e)). In \ref{thm:cocycle-reduction:cocycle-reduction-pair} put $C_1=1$, $B_1=0$, $T_1=T$
and $t^1=t$, so that again $\card{\kappa_1}\le\pB{C_1}N$.

Step 2: the top step. In \ref{thm:cocycle-reduction:cocycle-reduction} and
\ref{thm:cocycle-reduction:cocycle-reduction-odd}, part (i) of \cref{prop:top-step}, applied to $T_1$ and $t^1$
with $w=j$, gives $\Lambda$, $g$, $A$, $E$ and an
expansion $(t^2_k)_{k\in\kappa_2}$ of weight at most $j$ of $T_1-(B_A-B_A\circ\swap ab)-\sum_LE(L)\lab gL$, where
$B_A=\sum_LA(L)\lab gL$. In \ref{thm:cocycle-reduction:cocycle-reduction-partial}, part (ii) of \cref{prop:top-step}
gives $\Lambda$, $g$, $\pi$, $A$, $E$ and an expansion $(t^2_k)_{k\in\kappa_2}$ of weight at most $j$, no block of
which contains $S$, of the same function with $\labS Sg\pi L$ in place of $\lab gL$; in
\ref{thm:cocycle-reduction:cocycle-reduction-pair}, \cref{prop:top-step-pair} gives the same data for $T$ and $t$.
In each case the bounds on $\card\Lambda$ and $\card{\kappa_2}$ in part (a) of the proposition used are polynomial
bounds in $\card{\kappa_1}$ with constants depending only on $d$; so there is $D$, depending only on $d$ and $C_1$,
with $\card{\kappa_2}+(\card\Lambda+1)^{2^d}+\card\Lambda\le\pB DN$.

Step 3: the remainder. In \ref{thm:cocycle-reduction:cocycle-reduction}, by
\cref{prop:top-step}\ref{prop:top-step:top-step-e}, \ref{prop:top-step:top-step-f},
\ref{prop:top-step:top-step-g}, $E$ satisfies (E1) to (E3) of \cref{lem:balanced-twoblock}, and
\cref{lem:balanced-twoblock}(c) gives symmetric $(m+1)$-linear forms $w_x$ and scalars $c_x$ ($x\in\Lambda$), with
$c\equiv0$ if $E\equiv0$, such that $\sum_LE(L)\lab gL=\sum_xc_x\TB_{w_x}(a,b)$. In
\ref{thm:cocycle-reduction:cocycle-reduction-odd}, $E\equiv0$: if $2\ne0$, by
\cref{prop:top-step}\ref{prop:top-step:top-step-h}; if $d$ is odd, a labelling $L$ with $E(L)\ne0$ would be balanced
by \cref{prop:top-step}\ref{prop:top-step:top-step-e}, with $\supp L=\{J,\cmpl J\}$ and $\card J=\card{\cmpl J}$, so
$d=2\card J$ would be even. In \ref{thm:cocycle-reduction:cocycle-reduction-partial}, by
\cref{prop:top-step}\ref{prop:top-step:top-step-partial-b}, \ref{prop:top-step:top-step-partial-e},
\ref{prop:top-step:top-step-partial-f}, \ref{prop:top-step:top-step-partial-h},
\ref{prop:top-step:top-step-partial-i} and the hypothesis on $K$ and $S$, \cref{prop:remainder-partial} applies to
$E$ and gives $Y$, multilinear and $\Fix(S,a)$-invariant, with $\rk(Y)\le(\card\Lambda+1)^{2^d}$ and
$\sum_LE(L)\labS Sg\pi L=Y-Y\circ\swap ab$.

In \ref{thm:cocycle-reduction:cocycle-reduction-pair}, for $x\in\Lambda$ the function
$\blkS S{\pi(x)}{F_{g(x)}}{\{a\}}$ is multilinear on $\{a\}$ (\cref{lem:upper-sets}(g)), so there is $\ell_x\in V^*$ with
$\blkS S{\pi(x)}{F_{g(x)}}{\{a\}}(h)=\ell_x(h_a)$ for every $h$
(\cref{lem:rank-transport}\ref{lem:rank-transport:dual-singleton}). By \cref{lem:projection}(a) there are
$q_1\le\card\Lambda$, a linear map $P_1$, $c^1_l\in V^*$ and $y^1_l\in V$ ($l<q_1$) with
$x=P_1(x)+\sum_lc^1_l(x)y^1_l$ for every $x$ and $\ell_x\circ P_1=0$ for every $x\in\Lambda$. Let $E(L)\ne0$. Then
$\{a\}\in\supp L$ by \cref{prop:top-step-pair}(d), and the factor of $\labS Sg\pi L(P_1h)$ at the block $\{a\}$ is
$\ell_{L(\{a\})}(P_1(h_a))=0$. Hence $\sum_LE(L)\labS Sg\pi L(P_1h)=0$ for every $h$.

Step 4: the function $T_2$. Since $A$ vanishes at labellings whose support is not a partition of $\nset d$
or has fewer than two blocks (part (c) of the proposition used), $B_A$ is multilinear on $\nset d$ and
$\rk(B_A)\le(\card\Lambda+1)^{2^d}$ (\cref{lem:labelled-sums}(a), (b)).

In \ref{thm:cocycle-reduction:cocycle-reduction} and \ref{thm:cocycle-reduction:cocycle-reduction-odd},
$B_A\circ u=B_A$ for every $u$ with $u(a)=a$, by \cref{prop:top-step}\ref{prop:top-step:top-step-d} and
\cref{lem:labelled-sums}(c2), as every $F_{g(x)}$ is symmetric. In \ref{thm:cocycle-reduction:cocycle-reduction},
for every symmetric $w$ obtained in Step 3, $\TB_w(a,b)$ is multilinear on $\nset d$, as a sum of the values of the terms with the blocks $J$ and $\cmpl J$,
$\card J=\card{\cmpl J}=m+1$ (\cref{lem:twoblock-cocycle}(a)), and the factors $\blk wJ$ and $\blk w{\cmpl J}$, which
are multilinear on their blocks since $w$ is multilinear; such values are multilinear on $\nset d$
(\cref{lem:rank-transport}\ref{lem:rank-transport:mult-products-a}). It is a
cocycle form for $(a,b,c)$ by \cref{lem:twoblock-cocycle}(d), since $\chr K=2$. Put
\[
T_2=T_1-(B_A-B_A\circ\swap ab)-\sum_{x\in\Lambda}c_x\TB_{w_x}(a,b),
\]
where the last sum is absent in \ref{thm:cocycle-reduction:cocycle-reduction-odd}. In
\ref{thm:cocycle-reduction:cocycle-reduction-partial}, $B_A\circ u=B_A$ for $u\in\Fix(S,a)$, by
\cref{prop:top-step}\ref{prop:top-step:top-step-partial-d}, \ref{prop:top-step:top-step-partial-c} and
\cref{lem:labelled-sums}(d3); put $T_2=T_1-(B_A-B_A\circ\swap ab)-(Y-Y\circ\swap ab)$. In these three cases $T_2$ is
multilinear on $\nset d$ and a cocycle form for $(a,b,c)$, respectively a partial cocycle form for $(S,a,b,c)$
(\cref{lem:coboundary-cocycle}, \cref{lem:cocycle-calculus}(e)), and by Step 3 $(t^2_k)_{k\in\kappa_2}$ is an
expansion of $T_2$ of weight at most $j$, in \ref{thm:cocycle-reduction:cocycle-reduction-partial} with no block
containing $S$.

In \ref{thm:cocycle-reduction:cocycle-reduction-pair} put $T_2(h)=T(P_1h)-\bigl(B_A(P_1h)-B_A((P_1h)\circ\swap ab)\bigr)$.
It is multilinear on $\nset d$: $B_A\circ\swap ab$ is multilinear on $\nset d$
(\cref{lem:rank-transport}\ref{lem:rank-transport:mult-products-c}, \ref{F:perm-facts-f}), and for every linear map
$P\colon V\to V$ and every $f$ multilinear on a set $B$, $h\mapsto f(Ph)$ is multilinear on $B$, since a change of
$h_i$ is a linear change of $Ph_i$. It satisfies $T_2(h)+T_2(h\circ\swap ab)=0$: since
$(P_1h)\circ\swap ab=P_1(h\circ\swap ab)$ and $\swap ab^2=1$, the terms of $B_A$ cancel and
$T(P_1h)+T((P_1h)\circ\swap ab)=0$. The terms $\tlin{(t^2_k)}{P_1}$ of \cref{def:projection-terms} have the blocks
of $t^2_k$ and are valid on $\nset d$, since the factors stay multilinear on their blocks; by Step 3 they form an expansion of $T_2$ of weight at most $j$, no block of which
contains $S$.

Step 5: the induction hypothesis. In \ref{thm:cocycle-reduction:cocycle-reduction} to
\ref{thm:cocycle-reduction:cocycle-reduction-partial} it gives $B_3$ for $T_2$ and $(t^2_k)$, multilinear and
invariant under the permutations fixing $a$, respectively under $\Fix(S,a)$, with
$\rk(B_3)\le\pB{C_2}{\card{\kappa_2}}$, and in \ref{thm:cocycle-reduction:cocycle-reduction} also $\nu_3$, $w^3_i$,
$e^3_i$ with $\card{\nu_3}\le\pB{C_2}{\card{\kappa_2}}$ and $e^3\equiv0$ if $j<2(2m+3)^{m+1}$. Put $B=B_1+B_A+B_3$ in
\ref{thm:cocycle-reduction:cocycle-reduction} and \ref{thm:cocycle-reduction:cocycle-reduction-odd} and
$B=B_1+B_A+Y+B_3$ in \ref{thm:cocycle-reduction:cocycle-reduction-partial}, and in
\ref{thm:cocycle-reduction:cocycle-reduction} let $\nu$ be the disjoint union of $\Lambda$ and $\nu_3$, with the
forms $w_x$, $w^3_i$ and the scalars $c_x$, $e^3_i$. Then $B$ has the required invariance, and by the definitions of
$T_1$ and $T_2$, $T=B-B\circ\swap ab$, with the additional sum
$\sum_xc_x\TB_{w_x}(a,b)+\sum_ie^3_i\TB_{w^3_i}(a,b)$ in \ref{thm:cocycle-reduction:cocycle-reduction}.

In \ref{thm:cocycle-reduction:cocycle-reduction-pair} the induction hypothesis, applied to $T_2$ and
$(\tlin{(t^2_k)}{P_1})_{k\in\kappa_2}$, gives $B_3$, $q_2$, $P_2$, $c^2_l$, $y^2_l$ with $\rk(B_3)\le\pB{C_2}{\card{\kappa_2}}$,
$q_2\le\pB{C_2}{\card{\kappa_2}}$, $x=P_2(x)+\sum_lc^2_l(x)y^2_l$ and $T_2(P_2h)=B_3(h)-B_3(h\circ\swap ab)$. The
composition with the pair projection, in the paragraph before \cref{thm:cocycle-reduction}, gives $P=P_1\circ P_2$,
$q=q_1+q_2$, $c_l$ and $y_l$ with $x=P(x)+\sum_{l<q}c_l(x)y_l$, and $B(h)=B_A(Ph)+B_3(h)$ with
$T(Ph)=B(h)-B(h\circ\swap ab)$. The function $B$ is multilinear on $\nset d$, as in Step 4, and
$\rk(h\mapsto B_A(Ph))\le(\card\Lambda+1)^{2^d}$, since composing every term of a decomposition with $P$ in every
argument gives a decomposition of $h\mapsto B_A(Ph)$ by the same number of terms, valid on the same sets.

Bounds. By Steps 1 to 5 and \ref{F:decomp-closure-d}, $\rk(B)\le\pB{C_1}N+2\pB DN+\pB{C_2}{\pB DN}$, and
$\card\nu$ and $q$ are at most $\pB DN+\pB{C_2}{\pB DN}$. All three are at most $\pB CN$ for a constant $C$ that
depends only on $C_1$, $C_2$ and $D$.

Vanishing. In \ref{thm:cocycle-reduction:cocycle-reduction} a balanced labelling $L$, with
$\supp L=\{J,\cmpl J\}$ and $\card J=\card{\cmpl J}=m+1$, has $\wt\supp L=2(d+1)^{m+1}=2(2m+3)^{m+1}$. Let
$j+1<2(2m+3)^{m+1}$. If $E(L)\ne0$, then $L$ is balanced and $\wt\supp L=j+1$ by
\cref{prop:top-step}\ref{prop:top-step:top-step-e}, which is impossible; so $E\equiv0$ and $c\equiv0$. Also
$j<2(2m+3)^{m+1}$, so $e^3\equiv0$.
\end{proof}

\begin{corollary}\label{cor:cocycle-reduction-prk}
Let $m\in\N$ and $a,b,c\in\nset{2m+2}$ distinct. There is $C\in\N$ such that for every field $K$ of characteristic $2$,
every vector space $V$ over $K$ and every $(2m+2)$-linear form $\alpha$ on $V$ that is a cocycle form for $(a,b,c)$:
\begin{enumerate}[label=(\alph*)]
\item for every $r\in\N$ with $\prk\alpha\le r$ there are a $(2m+2)$-linear form $B$ with $B\circ u=B$ for every
$u\in\Sym(\nset{2m+2})$ with $u(a)=a$ and $\prk B\le C(1+r)^C$, a finite set $\nu$ with $\card\nu\le C(1+r)^C$,
symmetric $(m+1)$-linear forms $w_i$ and scalars $e_i$ ($i\in\nu$) with
$\alpha=B-B\circ\swap ab+\sum_{i\in\nu}e_i\TB_{w_i}(a,b)$;
\item for every expansion $(t_x)_{x\in\iota}$ of $\alpha$ of weight at most $2(2m+3)^{m+1}-1$ there is a
$(2m+2)$-linear form $B$ with $B\circ u=B$ for every $u$ with $u(a)=a$, $\prk B\le C(1+\card\iota)^C$ and
$\alpha=B-B\circ\swap ab$.
\end{enumerate}
\end{corollary}
% Lean: cor_cocycle_reduction (P0038/TwoBlock.lean)

\begin{proof}
Let $C_1$ and $C_2$ be the constants of \cref{thm:cocycle-reduction}\ref{thm:cocycle-reduction:cocycle-reduction}
for $(a,b,c)$ and $j_1=(2m+2)(2m+3)^{2m+2}$, respectively $j_2=2(2m+3)^{m+1}-1$, and $C=C_1+C_2$. The form $\alpha$
is multilinear on $\nset{2m+2}$ (\ref{F:forms-facts-a}), and $2m+2\ge2$.

(a) \Cref{lem:rank-transport}\ref{lem:rank-transport:prk-decomp} and \ref{F:weight} give an expansion of $\alpha$ of
weight at most $j_1$ indexed by a set $\iota$ with $\card\iota\le r$.
\Cref{thm:cocycle-reduction}\ref{thm:cocycle-reduction:cocycle-reduction} at $j_1$ gives $B$, $\nu$, $w_i$, $e_i$
with the stated identity, $\rk(B)\le\pB{C_1}{\card\iota}\le\pB Cr$ and $\card\nu\le\pB Cr$. Read $B$ as a
$(2m+2)$-linear form (\ref{F:forms-facts-c}); then $\prk B\le\pB Cr$ by
\cref{lem:rank-transport}\ref{lem:rank-transport:rank-conv-d}.

(b) \Cref{thm:cocycle-reduction}\ref{thm:cocycle-reduction:cocycle-reduction} at $j_2$ gives $B$ with
$\rk(B)\le\pB{C_2}{\card\iota}\le\pB C{\card\iota}$ and the identity with coefficients $e_i$ that all vanish, since
$j_2<2(2m+3)^{m+1}$. So $\alpha=B-B\circ\swap ab$, and $\prk B\le C(1+\card\iota)^C$ by
\cref{lem:rank-transport}\ref{lem:rank-transport:rank-conv-d}.
\end{proof}

%% file: sections/transposition.tex
This section proves the step of the induction of \cref{sec:induction}. Under the alternatives of
\cref{thm:transposition}, symmetry on $A\setminus\{a\}$ together with a small defect for $\swap ab$, where $a,b$ are
distinct elements of $A$, suffices for approximate correction on $A$. The proof has four cases. If
$\card A\cdot1_K\ne0$, an average over $A$ suffices. If $A=\nset d$ and $d$ is odd, $d=2$ or $\chr K\ne2$, the
cocycle reduction without obstruction applies, or for $d=2$ a direct argument for bilinear forms. If $A$ is a
proper subset with at least three elements, the blocks containing $A$ are removed (\cref{prop:block-removal}) and
the partial cocycle reduction applies. If $\card A=2$, the pair reduction applies together with a projection.
Throughout, $\card A\cdot1_K$ is the image of the natural number $\card A$ in $K$, and $\chr K$ is the
characteristic of $K$.

\begin{theorem}\label{thm:transposition}
Let $d\in\N$. For $C\in\N$ let $\TS(d,C)$ be the statement: for every field $K$, every vector space $V$ over $K$,
every $A\subseteq\nset d$, all $a,b\in\nset d$, every $d$-linear form $\alpha$ on $V$ and every $r\in\N$ such that
$a\in A$, $b\in A$, $a\ne b$, $\card A<d$ or $\card A$ is odd or $\card A=2$ or $\chr K\ne2$, $\alpha$ is
symmetric on $A\setminus\{a\}$, and $\prk(\alpha-\alpha\circ\swap ab)\le r$, there is a $d$-linear form $\alpha'$
on $V$, symmetric on $A$, with $\prk(\alpha-\alpha')\le\pB Cr$. Let $\PMT(d,C)$ be the same statement with the four
alternatives replaced by the two conditions $\card A<d$ and $\card A\cdot1_K=0$, and $\PCT(d,C)$ the same
statement with the four alternatives replaced by the three conditions $\card A<d$, $2=0$ in $K$ and
$\card A\cdot1_K=0$.
\begin{enumerate}[label=(\alph*),ref=(\alph*)]
\item\label{thm:transposition:full-set-b} There is $C\in\N$ such that for every field $K$, every vector space $V$
over $K$, all $a,b\in\nset d$, every $d$-linear form $\alpha$ on $V$ and every $r\in\N$: if $a\ne b$, $d$ is odd
or $d=2$ or $\chr K\ne2$, $\alpha$ is symmetric on $\nset d\setminus\{a\}$ and
$\prk(\alpha-\alpha\circ\swap ab)\le r$, then there is a symmetric $d$-linear form $\alpha'$ on $V$ with
$\prk(\alpha-\alpha')\le\pB Cr$.
\item\label{thm:transposition:proper-modular-b} There is $C\in\N$ such that for every field $K$, every vector
space $V$ over $K$, every $A\subseteq\nset d$, all $a,b\in\nset d$, every $d$-linear form $\alpha$ on $V$ and
every $r\in\N$: if $a\in A$, $b\in A$, $a\ne b$, $\bigl(2\ne0\text{ in }K\bigr)\lor\bigl(3\le\card A<d\bigr)$,
$\card A\cdot1_K=0$, $\alpha$ is symmetric on $A\setminus\{a\}$ and $\prk(\alpha-\alpha\circ\swap ab)\le r$,
then there is a $d$-linear form $\alpha'$ on $V$, symmetric on $A$, with $\prk(\alpha-\alpha')\le\pB Cr$.
\item\label{thm:transposition:step-a} There is $C\in\N$ with $\PCT(d,C)$.
\item\label{thm:transposition:step-b} If $\PCT(d,C)$ holds for some $C\in\N$, then there is $C'\in\N$ with
$\PMT(d,C')$.
\item\label{thm:transposition:step-c} If $\PMT(d,C)$ holds for some $C\in\N$, then there is $C'\in\N$ with
$\TS(d,C')$.
\end{enumerate}
\end{theorem}
% Lean: TranspositionStep (B0117/SymmetrisationInduction.lean), ProperCharTwoTranspositionStep (B0117/ProperStep.lean), ProperModularTranspositionStep (B0117/ModularCase.lean), transpositionStep_univ (B0117/TranspositionStepUniv.lean), exists_symmetric_of_card_cast_eq_zero (B0117/ProperStep.lean), properCharTwoTranspositionStep (B0117/PairStep.lean), properModularTranspositionStep_of_charTwo (B0117/ProperStep.lean), transpositionStep_of_modular (B0117/ModularCase.lean)

\begin{proof}
The proof treats the averaging, bilinear, full-set, proper-set and pair cases in turn and then assembles (c), (d)
and (e). In every case $a\ne b$ in $\nset d$,
so $d\ge2$, and the partition rank bounds below may be raised, passed to equal functions and transported by
permutations (\cref{lem:rank-transport}\ref{lem:rank-transport:rank-conv-e}). Bounds on the rank of a function
$V^d\to K$ become bounds on its partition rank by
\cref{lem:rank-transport}\ref{lem:rank-transport:rank-conv-d}, and conversely by
\cref{lem:rank-transport}\ref{lem:rank-transport:prk-decomp}.

The averaging case. Let $a,b\in A$ with $a\ne b$ and $\card A\cdot1_K\ne0$, let $\alpha$ be a $d$-linear form on
$V$ symmetric on $A\setminus\{a\}$ and $r\in\N$ with $\prk(\alpha-\alpha\circ\swap ab)\le r$. Then there is a
$d$-linear form $\alpha'$ on $V$, symmetric on $A$, with $\prk(\alpha-\alpha')\le(\card A-1)r$.
% Lean: exists_symmetric_of_card_ne_zero_sharp (P0038/Symmetry.lean), swap_mul_mul_swap_fix, sum_swap_comp_perm, decompOn_sub_swap, perm_apply_mem_of_fix (B0117/Averaging.lean), comp_perm_mul (B0117/Cocycle.lean), map_univ_perm (B0117/Basic.lean), decompOn_of_partitionRankLE (B0055/Terms.lean), partitionRankLE_of_decompOn (B0117/PartitionRank.lean), IsMultilinearOn.toMultilinearMapUniv (B0117/TwoBlockLabelling.lean)
Put $\alpha'(h)=(\card A\cdot1_K)^{-1}\sum_{i\in A}\alpha(h\circ\swap ai)$, a $d$-linear form
(\cref{lem:rank-transport}\ref{lem:rank-transport:rank-conv-f}). Let $\sigma\in\Fix(A)$ and $i\in A$. The
permutation $u_i=\swap a{\sigma(i)}\,\sigma\,\swap ai$ lies in $\Fix(A\setminus\{a\})$: it fixes $a$, and a point
$k\notin A$ differs from $a$, $i$ and $\sigma(i)\in A$ (\ref{F:perm-facts-b}) and is fixed by $\sigma$. Since
$\sigma\swap ai=\swap a{\sigma(i)}\,u_i$, the symmetry of $\alpha$ on $A\setminus\{a\}$ and \ref{F:perm-facts-g}
give $\alpha((h\circ\sigma)\circ\swap ai)=\alpha(h\circ\swap a{\sigma(i)})$; as $i\mapsto\sigma(i)$ is a bijection of
$A$ (\ref{F:perm-facts-c}), $\alpha'(h\circ\sigma)=\alpha'(h)$, so $\alpha'$ is symmetric on $A$. Next,
$\rk(\alpha-\alpha\circ\swap ai)\le r$ for every $i\in A$. For $i=a$ the function is $0$. For $i\ne a$ put
$g=\swap bi\in\Fix(A\setminus\{a\})$; then $\swap ai=g\swap abg$, and the symmetry on $A\setminus\{a\}$ gives
$\alpha(h)-\alpha(h\circ\swap ai)=\alpha(h\circ g)-\alpha((h\circ g)\circ\swap ab)$, the composite of
$\alpha-\alpha\circ\swap ab$ with $g$, whose rank is at most $r$ by
\cref{lem:rank-transport}\ref{lem:rank-transport:prk-decomp}, \ref{F:decomp-closure-g} and
\ref{F:perm-facts-f}. Finally $\alpha-\alpha'=(\card A\cdot1_K)^{-1}\sum_{i\in A\setminus\{a\}}(\alpha-\alpha\circ\swap ai)$ has
rank at most $(\card A-1)r$ (\ref{F:decomp-closure-f}, \ref{F:decomp-closure-e}, \ref{F:decomp-closure-a}).

Over $\Ftwo$ Mili\'cevi\'c uses this averaging over an odd number of transpositions to extend the symmetry of a
$k$-linear form in $2\ell$ variables to $2\ell+1$ variables, within partition rank $kr$
\cite[paragraph after Theorem~7, p.~5]{Milicevic2024U5U6}.

The bilinear case. Let $\alpha$ be a $2$-linear form on $V$ and $r\in\N$ with
$\prk(\alpha-\alpha\circ\swap01)\le r$. Then there is a symmetric $2$-linear form $\alpha'$ on $V$ with
$\prk(\alpha-\alpha')\le\lfloor r/2\rfloor$.
% Lean: exists_symmetric_bilinear_half, exists_duals_of_partitionRankLE_two, exists_alternating_half, exists_bilinear_of_duals, perm_fin_two_eq_one (P0038/Symmetry.lean), eq_singleton_of_fin_two, isMultilinearOn_of_eq (B0117/BilinearForms.lean), IsMultilinearOn.exists_dual_of_singleton (B0055/Forms.lean), invariant_of_swap, partitionRankLE_mono (B0117/Obstruction.lean)
A set $B\subseteq\nset2$ with $B\ne\emptyset\ne\cmpl B$ is a singleton. So \cref{def:prk} and
\cref{lem:rank-transport}\ref{lem:rank-transport:dual-singleton} write
$T(x,y)=\alpha(x,y)-\alpha(y,x)=\sum_{j<r}\varphi_j(x)\psi_j(y)$ with linear functionals $\varphi_j,\psi_j$ on $V$.
For $x\in V$ the functional $T(x,\cdot)$ lies in the span $W$ of the $\psi_j$, of dimension at most $r$, and
$T(x,x)=0$, so $T(y,x)=-T(x,y)$. By induction on $n$, an alternating $T$ whose functionals $T(x,\cdot)$ lie in a
space of dimension at most $n$ is $\sum_{k<q}(u_k(x)v_k(y)-u_k(y)v_k(x))$ with $q\le\lfloor n/2\rfloor$ and
linear functionals $u_k,v_k$: if $T=0$, take $q=0$; otherwise there are $x_0,y_0$ with $T(x_0,y_0)=1$, the form
$T'(x,y)=T(x,y)-T(x,y_0)T(x_0,y)+T(x,x_0)T(y_0,y)$ is alternating, its functionals lie in the space of those
elements of the given space that vanish at $x_0$ and $y_0$, of dimension at most $n-2$, since $T(y_0,\cdot)$ does not
vanish at $x_0$ and $T(x_0,\cdot)$ vanishes at $x_0$ but not at $y_0$, and
$T-T'=u_0(x)v_0(y)-u_0(y)v_0(x)$ with $u_0=T(\cdot,y_0)$ and $v_0=T(x_0,\cdot)$. Put
$\beta(x,y)=\sum_{k<q}u_k(x)v_k(y)$ with $q\le\lfloor r/2\rfloor$; it is $2$-linear with $\prk\beta\le q$
(\cref{def:prk}). Then $\alpha'=\alpha-\beta$ satisfies $\alpha'-\alpha'\circ\swap01=T-T=0$, a permutation of
$\nset2$ that fixes $0$ is the identity, so $\alpha'$ is symmetric by \ref{F:one-swap-a}, and $\alpha-\alpha'=\beta$.

The bound $\lfloor r/2\rfloor$ cannot be lowered. For every $s\ge1$ there are a field $K$, a vector space $V$ over
$K$ and a $2$-linear form $\alpha$ on $V$ with $\prk(\alpha-\alpha\circ\swap01)\le2s$, not
$\prk(\alpha-\alpha\circ\swap01)\le2s-1$, and not $\prk(\alpha-\alpha')\le s-1$ for any symmetric $2$-linear form
$\alpha'$ on $V$.
% Lean: bilinear_half_sharp, exists_duals_of_partitionRankLE_two, exists_bilinear_of_duals (P0038/Symmetry.lean), decompOn_of_partitionRankLE (B0055/Terms.lean), partitionRankLE_of_decompOn (B0117/PartitionRank.lean)
Take $K=\mathbb Q$, $V=\mathbb Q^{2s}$ with coordinates $x_k,x'_k$ for $k<s$, and $\alpha(x,y)=\sum_{k<s}x_ky'_k$.
The defect $T(x,y)=\sum_{k<s}(x_ky'_k-y_kx'_k)$ is a sum of $2s$ products. If $T(x,y)=\sum_{j<n}\varphi_j(x)\psi_j(y)$,
then $y\mapsto(\psi_j(y))_{j<n}$ is injective, since $T(\cdot,y)=0$ forces $y=0$, so $n\ge2s$. If $\alpha'$ is
symmetric and $\prk(\alpha-\alpha')\le s-1$, then $T=(\alpha-\alpha')-(\alpha-\alpha')\circ\swap01$ has partition
rank at most $2s-2$, which is impossible.

The full set. Let $a,b,c\in\nset d$ be distinct. There is $C\in\N$ such that for every field $K$, every vector space
$V$ over $K$ with $d$ odd or $2\ne0$ in $K$, every $d$-linear form $\alpha$ on $V$ and every $r\in\N$: if $\alpha$
is symmetric on $\nset d\setminus\{a\}$ and $\prk(\alpha-\alpha\circ\swap ab)\le r$, then there is a symmetric
$d$-linear form $\alpha'$ with $\prk(\alpha-\alpha')\le\pB Cr$.
% Lean: exists_symmetric_of_swap, cocycle_reduction_of_two_ne_zero (B0117/SymmetricUniv.lean), isCocycleForm_of_invariant (B0117/Cocycle.lean), decompOn_of_partitionRankLE (B0055/Terms.lean), weight_le (B0055/Partition.lean), invariant_of_swap, partitionRankLE_mono (B0117/Obstruction.lean), partitionRankLE_of_decompOn (B0117/PartitionRank.lean)
Let $C$ be the constant of
\cref{thm:cocycle-reduction}\ref{thm:cocycle-reduction:cocycle-reduction-odd} for $(a,b,c)$ and $j=d(d+1)^d$. A
permutation $u$ with $u(a)=a$ lies in $\Fix(\nset d\setminus\{a\})$, so $\alpha\circ u=\alpha$, and
$T=\alpha-\alpha\circ\swap ab$ is multilinear on $\nset d$ and a cocycle form for $(a,b,c)$
(\cref{lem:coboundary-cocycle}). By \cref{lem:rank-transport}\ref{lem:rank-transport:prk-decomp} and
\ref{F:weight}, $T$ has an expansion $(t_k)_{k\in\iota}$ of weight at most $j$ with $\card\iota\le r$. The reduction
gives $B$, multilinear on $\nset d$, with $B\circ u=B$ whenever $u(a)=a$, $\rk(B)\le\pB C{\card\iota}\le\pB Cr$
and $T=B-B\circ\swap ab$. So $\alpha-B$ is invariant under $\swap ab$ and under every $u$ with $u(a)=a$; by
\ref{F:one-swap-a} it is symmetric, and $\alpha'=\alpha-B$, read as a $d$-linear form (\ref{F:forms-facts-c}),
satisfies $\alpha-\alpha'=B$.

If $d\ge3$, then for all $a\ne b$ in $\nset d$ there is a third element $c$, and since there are finitely many
pairs $(a,b)$ and $\pB Cr$ is monotone in $C$, one constant serves for all of them: there is $C\in\N$ such that the
statement above holds for all $a,b\in\nset d$ with $a\ne b$.
% Lean: exists_third, exists_symmetric_univ (B0117/SymmetricUniv.lean), partitionRankLE_mono (B0117/Obstruction.lean)

Proof of \ref{thm:transposition:full-set-b}. If $d\ge3$, take the constant just obtained: $d$ is odd, or $d=2$,
which is excluded, or $\chr K\ne2$, and then $2\ne0$ in $K$, since $2=0$ would make the characteristic a divisor
of $2$ different from $1$. If $d=2$, then $\swap ab=\swap01$, and the bilinear case gives $\prk(\alpha-\alpha')\le\lfloor r/2\rfloor\le\pB2r$. If $d\le1$, there
are no $a\ne b$ in $\nset d$, and $C=0$ serves.
% Lean: two_ne_zero_of_ringChar_ne, transpositionStep_univ (B0117/TranspositionStepUniv.lean), exists_symmetric_univ (B0117/SymmetricUniv.lean), exists_symmetric_bilinear (B0117/BilinearForms.lean), exists_symmetric_bilinear_half (P0038/Symmetry.lean), partitionRankLE_mono (B0117/Obstruction.lean)

The proper sets. Let $S\subseteq\nset d$ be an upper set and $a,b,c\in S$ distinct. There is $C\in\N$ such that
for every field $K$, every vector space $V$ over $K$ with $2\ne0$ in $K$ or $\cmpl S\ne\emptyset$, every
$d$-linear form $\alpha$ on $V$ and every $r\in\N$: if $\alpha$ is symmetric on $S\setminus\{a\}$ and
$\prk(\alpha-\alpha\circ\swap ab)\le r$, then there is a $d$-linear form $\alpha'$, symmetric on $S$, with
$\prk(\alpha-\alpha')\le\pB Cr$.
% Lean: exists_symmetric_of_swap_on (B0117/PartialStep.lean), partial_cocycle_reduction (B0117/PartialCocycleReduction.lean), exists_block_removal_levels (B0117/BlockRemoval.lean), isPartialCocycleForm_of_invariant (B0117/PartialCocycle.lean), invariant_of_swap_on (B0117/PartialStep.lean), decompOn_of_partitionRankLE (B0055/Terms.lean), weight_le (B0055/Partition.lean), pow_le_polyBound, polyBound_comp, polyBound_mul, polyBound_add, le_polyBound_const (B0055/Bounds.lean), partitionRankLE_of_decompOn (B0117/PartitionRank.lean)
Put $w=d(d+1)^d$ and $E=(3^{2^d})^{d-1}$, and let $C_{\mathrm{red}}$ be the constant of
\cref{thm:cocycle-reduction}\ref{thm:cocycle-reduction:cocycle-reduction-partial} for $(S,a,b,c)$ and $j=w$. Every
$u\in\Fix(S,a)$ lies in $\Fix(S\setminus\{a\})$, so $\alpha$ is invariant under $\Fix(S,a)$, and as in the full set
$\alpha-\alpha\circ\swap ab$ has an expansion $(t_k)_{k\in\iota}$ of weight at most $w$ with $\card\iota\le r$.
\Cref{prop:block-removal}(b) with $n=d-1$ gives $\gamma$, multilinear on $\nset d$ and invariant under
$\Fix(S,a)$, with $\rk(\gamma)\le2^d(d-1)(\card\iota+1)^E$, and an expansion $(t'_k)_{k\in\kappa}$ of
$T=\beta-\beta\circ\swap ab$, $\beta=\alpha-\gamma$, of weight at most $w$ with $\card\kappa+1\le(\card\iota+1)^E$,
in which every block $J\supseteq S$ has $\card J\le(d\tm1)\tm(d-1)=0$; as blocks are nonempty, no block contains
$S$. The function $T$ is multilinear on $\nset d$ and a partial cocycle form for $(S,a,b,c)$
(\cref{lem:coboundary-cocycle}). The partial reduction, whose hypothesis on $K$ is the present one, gives $B$,
multilinear on $\nset d$ and invariant under $\Fix(S,a)$, with $\rk(B)\le\pB{C_{\mathrm{red}}}{\card\kappa}$ and
$T=B-B\circ\swap ab$. Then $\alpha-\gamma-B$ is invariant under $\Fix(S,a)$ and under $\swap ab$, hence under
$\Fix(S)$ by \ref{F:one-swap-b}; let $\alpha'$ be the $d$-linear form it defines, symmetric on $S$, so that
$\alpha-\alpha'=\gamma+B$. Since $\card\iota\le r$, the bounds on $\rk(\gamma)$ and on $\card\kappa$ are fixed
polynomial expressions in $r$, and $\rk(B)$ is bounded by their composite with $\pB{C_{\mathrm{red}}}\cdot$; since
fixed sums, products and composites of polynomial bounds are polynomial bounds (\cref{sec:defs-bounds}), there is
$C$, depending only on $d$, $S$, $a$, $b$ and $c$, with $\rk(\alpha-\alpha')\le\pB Cr$
(\ref{F:decomp-closure-d}).

Proof of \ref{thm:transposition:proper-modular-b}. For each quadruple $q=(S,a,b,c)$ of a set $S\subseteq\nset d$ and
$a,b,c\in\nset d$ let $C_q$ be the constant of the proper sets if $S$ is an upper set and $a,b,c$ are distinct
elements of $S$, and $C_q=0$ otherwise; put $C=\sum_qC_q$. Let $K,V,A,a,b,\alpha,r$ satisfy the hypotheses. Then
$\card A\ge3$: in the second alternative this is assumed, and in the first $\card A=2$ would give
$2=\card A\cdot1_K=0$. So $A\setminus\{a,b\}$ contains some $c$. By \cref{lem:upper-sets}(f) there is
$e\in\Sym(\nset d)$ such that $S=e(A)$ is an upper set. The $d$-linear form $\beta=\alpha\circ e$
(\cref{lem:rank-transport}\ref{lem:rank-transport:rank-conv-f}) is symmetric on $e(A\setminus\{a\})=S\setminus\{e(a)\}$
(\ref{F:forms-facts-d}), and $(\alpha-\alpha\circ\swap ab)\circ e=\beta-\beta\circ\swap{e(a)}{e(b)}$, since
$e\swap ab=\swap{e(a)}{e(b)}e$; so $\prk(\beta-\beta\circ\swap{e(a)}{e(b)})\le r$. If $2=0$ in $K$, the second
alternative gives $\card S<d$, that is, $\cmpl S\ne\emptyset$. The proper sets for $q=(S,e(a),e(b),e(c))$ give
$\beta'$, symmetric on $S$, with $\prk(\beta-\beta')\le\pB{C_q}r$, and $\alpha'=\beta'\circ e^{-1}$ is symmetric on
$A$ (\ref{F:forms-facts-d}) with $\alpha-\alpha'=(\beta-\beta')\circ e^{-1}$, so $\prk(\alpha-\alpha')\le\pB Cr$.
% Lean: exists_third_mem, exists_symmetric_of_card_cast_eq_zero, exists_upper_set_perm, compPerm, compPerm_apply, isSymmetricOn_comp_perm, partitionRankLE_comp_perm (B0117/ProperStep.lean), exists_symmetric_of_swap_on (B0117/PartialStep.lean), Term.map_map_symm (B0055/Terms.lean), partitionRankLE_congr, partitionRankLE_mono (B0117/Obstruction.lean)

The pairs. Let $S\subseteq\nset d$ be an upper set and $a,b\in S$ with $a\ne b$ such that every element of $S$ is
$a$ or $b$. There is $C\in\N$ such that for every field $K$, every vector space $V$ over $K$, every $d$-linear form
$\alpha$ on $V$ and every $r\in\N$ with $\prk(\alpha-\alpha\circ\swap ab)\le r$ there is a $d$-linear form
$\alpha'$, symmetric on $S$, with $\prk(\alpha-\alpha')\le\pB Cr$. Moreover, for every $d\in\N$ there is
$C\in\N$ such that for every field $K$, every vector space $V$ over $K$, every $A\subseteq\nset d$, all
$a,b\in\nset d$, every $d$-linear form $\alpha$ on $V$ and every $r\in\N$: if $a\in A$, $b\in A$, $a\ne b$,
$\card A=2$ and $\prk(\alpha-\alpha\circ\swap ab)\le r$, then there is a $d$-linear form $\alpha'$, symmetric on
$A$, with $\prk(\alpha-\alpha')\le\pB Cr$.
% Lean: exists_symmetric_of_swap_pair, exists_symmetric_of_card_two, pair_cocycle_reduction, perm_eq_one_of_pair, IsMultilinearOn.comp_linearMap, DecompOn.comp_linearMap (B0117/PairStep.lean), exists_block_removal_levels (B0117/BlockRemoval.lean), invariant_of_swap_on (B0117/PartialStep.lean), decompOn_sub_comp (B0117/Restriction.lean), exists_upper_set_perm, compPerm, isSymmetricOn_comp_perm, partitionRankLE_comp_perm (B0117/ProperStep.lean), pow_le_polyBound, polyBound_comp, polyBound_mul, polyBound_add, le_polyBound_const (B0055/Bounds.lean)
For the first statement let $w$ and $E$ be as in the proper sets and $C_{\mathrm{pr}}$ the constant of
\cref{thm:cocycle-reduction}\ref{thm:cocycle-reduction:cocycle-reduction-pair} for $(S,a,b)$ and $j=w$. Every
$u\in\Fix(S,a)$ is the identity (\ref{F:perm-facts-e}), so $\alpha$ is invariant under $\Fix(S,a)$, and as in the
proper sets there are $\gamma$, multilinear on $\nset d$, with $\rk(\gamma)\le2^d(d-1)(\card\iota+1)^E$, where
$\card\iota\le r$, and an expansion $(t'_k)_{k\in\kappa}$ of $T=\beta-\beta\circ\swap ab$, $\beta=\alpha-\gamma$, of
weight at most $w$ with $\card\kappa+1\le(\card\iota+1)^E$ and no block containing $S$. The function $T$ is
multilinear on $\nset d$ and $T+T\circ\swap ab=0$. The pair case of the reduction,
\cref{thm:cocycle-reduction}\ref{thm:cocycle-reduction:cocycle-reduction-pair} applied to this expansion, gives $B$, multilinear on $\nset d$, with
$\rk(B)\le\pB{C_{\mathrm{pr}}}{\card\kappa}$, a number $q\le\pB{C_{\mathrm{pr}}}{\card\kappa}$, a linear map
$P\colon V\to V$, linear functionals $c_l$ on $V$ and vectors $y_l\in V$, $l<q$, with $x=P(x)+\sum_{l<q}c_l(x)y_l$
for every $x\in V$ and $T(Ph)=B(h)-B(h\circ\swap ab)$ for every $h$, where $Ph=(P(h_i))_{i\in\nset d}$. The function
$F(h)=\alpha(Ph)-\gamma(Ph)-B(h)$ is multilinear on $\nset d$, and since $P(h\circ\swap ab)=(Ph)\circ\swap ab$ the
identity $T(Ph)=\beta(Ph)-\beta((Ph)\circ\swap ab)=B(h)-B(h\circ\swap ab)$ gives $F\circ\swap ab=F$. As
$\Fix(S,a)=\{1\}$, $F$ is symmetric on $S$ by \ref{F:one-swap-b}; let $\alpha'$ be the $d$-linear form $F$. Then
\[
\alpha(h)-\alpha'(h)=\bigl(\alpha(h)-\alpha(Ph)\bigr)+\gamma(Ph)+B(h).
\]
\Cref{lem:projection}(b) gives $\rk(h\mapsto\alpha(h)-\alpha(Ph))\le dq$. Composition with
$P$ preserves a bound on the rank, so $\rk(h\mapsto\gamma(Ph))\le2^d(d-1)(\card\iota+1)^E$. With $\card\iota\le r$
all three bounds are polynomial bounds in $r$ by \cref{sec:defs-bounds}, which gives $C$.

For the second statement let $C_q$, for every triple $q=(S,a,b)$ of a set $S\subseteq\nset d$ and
$a,b\in\nset d$, be the constant of the first statement if $S$ is an upper set, $a\ne b$, $a,b\in S$ and every
element of $S$ is $a$ or $b$, and $C_q=0$ otherwise, and put $C=\sum_qC_q$. Every $x\in A$ is $a$ or $b$, since
$\card A=2$. With $e\in\Sym(\nset d)$ such that $S=e(A)$ is an upper set and $\beta=\alpha\circ e$ as in the proof
of \ref{thm:transposition:proper-modular-b}, every element of $S$ is $e(a)$ or $e(b)$, the first statement for
$q=(S,e(a),e(b))$ gives $\beta'$, and $\alpha'=\beta'\circ e^{-1}$ is symmetric on $A$ with
$\prk(\alpha-\alpha')\le\pB{C_q}r\le\pB Cr$.

Proof of \ref{thm:transposition:step-a}. Let $C_1$ be the constant of \ref{thm:transposition:proper-modular-b},
$C_2$ that of the second statement of the pairs, and $C=C_1+C_2$. Under the hypotheses of $\PCT(d,C)$, $\card A\ge2$.
If $\card A=2$, the pairs apply; otherwise $3\le\card A<d$, and \ref{thm:transposition:proper-modular-b} applies
with its second alternative.

Proof of \ref{thm:transposition:step-b}. Let $C_1$ be the constant of \ref{thm:transposition:proper-modular-b} and
$C'=C+C_1$. If $2=0$ in $K$, $\PCT(d,C)$ applies; otherwise \ref{thm:transposition:proper-modular-b} applies with
its first alternative.

Proof of \ref{thm:transposition:step-c}. Let $C_1$ be the constant of \ref{thm:transposition:full-set-b} and
$C'=C_1+C+d$. If $\card A\cdot1_K=0$ and $\card A<d$, $\PMT(d,C)$ applies. If $\card A\cdot1_K=0$ and $\card A\ge d$,
then $A=\nset d$, the alternative $\card A<d$ fails, so $d$ is odd, $d=2$ or $\chr K\ne2$, and
\ref{thm:transposition:full-set-b} applies. If $\card A\cdot1_K\ne0$, the averaging case gives $\alpha'$ with
$\prk(\alpha-\alpha')\le(\card A-1)r\le d(1+r)^d\le\pB{C'}r$. In each case the bound is at most $\pB{C'}r$, as $\pB Cr$ is
monotone in $C$.
% Lean: properCharTwoTranspositionStep (B0117/PairStep.lean), properModularTranspositionStep_of_charTwo, exists_symmetric_of_card_cast_eq_zero (B0117/ProperStep.lean), transpositionStep_of_modular (B0117/ModularCase.lean), transpositionStep_univ (B0117/TranspositionStepUniv.lean), exists_symmetric_of_card_ne_zero (B0117/Averaging.lean), exists_symmetric_of_card_ne_zero_sharp (P0038/Symmetry.lean), exists_symmetric_of_card_two (B0117/PairStep.lean), partitionRankLE_mono (B0117/Obstruction.lean), polyBound_mono (B0055/Bounds.lean)
\end{proof}

%% file: sections/induction.tex
This section proves \cref{thm:approx}. The form is symmetrised over the initial segments of $A$, one
element at a time, by the transposition step of \cref{thm:transposition}; each step costs a polynomial in
the bound reached so far, and the bounds compose through a recursive function $\sB Ck$.

\begin{proposition}\label{prop:induction}
Assume that for every $d\in\N$ there is $C\in\N$ with $\TS(d,C)$. Then for every $d\in\N$ there is $C\in\N$
such that for every field $K$, every vector space $V$ over $K$, every $A\subseteq\nset d$, every $d$-linear
form $\alpha$ on $V$ and every $r\in\N$: if $\card A\ge2$, $\card A<d$ or $\card A$ is odd or $\card A=2$ or
$\chr K\ne2$, and $\prk(\alpha-\alpha\circ\pi)\le r$ for every $\pi\in\Fix(A)$, then there is a $d$-linear
form $\alpha'$ with $\alpha'\circ\pi=\alpha'$ for every $\pi\in\Fix(A)$ and $\prk(\alpha-\alpha')\le\pB Cr$.
\end{proposition}
% Lean: approximateSymmetrisation_of_step, TranspositionStep, symmetrisationBound, isSymmetricOn_singleton, partitionRankLE_zero_sub (B0117/SymmetrisationInduction.lean), decompOn_of_partitionRankLE (B0055/Terms.lean), partitionRankLE_of_decompOn (B0117/PartitionRank.lean), polyBound_add, polyBound_comp, polyBound_mono (B0055/Bounds.lean), le_polyBound_one (B0117/Basic.lean), fix_swap (B0117/PartialCocycle.lean)

\begin{proof}
For $A\subseteq\nset d$ and $k\in\N$ let $\iseg Ak=\{\enum A(j):j<\min(k,\card A)\}$, the set of the first
$\min(k,\card A)$ elements of $A$ in increasing order. Then $\iseg Ak\subseteq A$, $\iseg A{\card A}=A$,
$\iseg A1=\{\enum A(0)\}$ if $A\ne\emptyset$, and for $k<\card A$ the set $\iseg A{k+1}$ is $\iseg Ak$ together with
the element $\enum A(k)\notin\iseg Ak$, since $\enum A$ is injective. For $C\in\N$ let $\sB C0=0$ and
\[
\sB C{k+1}=\sB Ck+\pB C{1+2\sB Ck}+\bigl(1+2\sB Ck\bigr)C;
\]
the function $k\mapsto\sB Ck$ is monotone.
% Lean: initialSegment, symmetrisationBound, symmetrisationBound_monotone, mem_initialSegment, initialSegment_subset, initialSegment_card, initialSegment_succ, notMem_initialSegment, initialSegment_one (B0117/SymmetrisationInduction.lean)

Let $C_{\mathrm{st}}$ be a constant with $\TS(d,C_{\mathrm{st}})$, write $E(k)=\sB{C_{\mathrm{st}}}k$, and put
$C=E(d)$. Let $K,V,A,\alpha,r$ satisfy the hypotheses. Then $2\le\card A\le d$; write $e=\enum A$. We show by
induction on $k$ that for $1\le k\le\card A$ there is a $d$-linear form $\alpha_k$, symmetric on $\iseg Ak$, with
$\prk(\alpha-\alpha_k)\le\pB{E(k)}r$. For $k=1$ take $\alpha_1=\alpha$: every function is symmetric on the
singleton $\iseg A1$ (\ref{F:perm-facts-d}), and $\prk(\alpha-\alpha)\le\pB{E(1)}r$
(\cref{lem:rank-transport}\ref{lem:rank-transport:rank-conv-e}).

Let $1\le k<\card A$ and $\alpha_k$ as claimed, and write $a=e(k)$ and $b=e(0)$. Then $a\ne b$, both lie
in $\iseg A{k+1}$, and $\iseg A{k+1}\setminus\{a\}=\iseg Ak$, so $\alpha_k$ is symmetric on
$\iseg A{k+1}\setminus\{a\}$. The set $\iseg A{k+1}$ satisfies the condition of $\TS$: for $k+1=\card A$ it is $A$,
and otherwise it is a proper subset of $A$, so it has fewer than $d$ elements. Since $\swap ab\in\Fix(A)$
(\ref{F:perm-facts-a}), $\prk(\alpha-\alpha\circ\swap ab)\le r$, and from
\[
\alpha_k(h)-\alpha_k(h\circ\swap ab)=-\bigl(\alpha(h)-\alpha_k(h)\bigr)+\bigl(\alpha(h)-\alpha(h\circ\swap ab)\bigr)
+\bigl(\alpha(h\circ\swap ab)-\alpha_k(h\circ\swap ab)\bigr)
\]
we get $\prk(\alpha_k-\alpha_k\circ\swap ab)\le r+2\pB{E(k)}r$ (\cref{lem:rank-transport}\ref{lem:rank-transport:prk-decomp},
\ref{F:decomp-closure-d}, \ref{F:decomp-closure-g}, \cref{lem:rank-transport}\ref{lem:rank-transport:rank-conv-d}).
So $\TS(d,C_{\mathrm{st}})$ gives $\alpha_{k+1}$, symmetric on $\iseg A{k+1}$, with
$\prk(\alpha_k-\alpha_{k+1})\le\pB{C_{\mathrm{st}}}{r+2\pB{E(k)}r}$, and in the same way
$\prk(\alpha-\alpha_{k+1})\le\pB{E(k)}r+\pB{C_{\mathrm{st}}}{r+2\pB{E(k)}r}$. Here $r+2\pB{E(k)}r\le\pB{1+2E(k)}r$, and the
composition bound $\pB{C_2}x\le\pB{C_2(1+C_1)^{C_2}+C_1C_2}r$ for $x\le\pB{C_1}r$, with $C_1=1+2E(k)$ and
$C_2=C_{\mathrm{st}}$, together with $\pB{C_1}r+\pB{C_2}r\le\pB{C_1+C_2}r$, bounds the sum by $\pB{E(k+1)}r$, by the
recursion for $E$.
% Lean: le_polyBound_one (B0117/Basic.lean), polyBound_add, polyBound_comp (B0055/Bounds.lean)

For $k=\card A$ the form $\alpha'=\alpha_{\card A}$ is symmetric on $A$, that is, $\alpha'\circ\pi=\alpha'$ for every
$\pi\in\Fix(A)$, and $\prk(\alpha-\alpha')\le\pB{E(\card A)}r\le\pB{E(d)}r$ by the monotonicity of $E$ and of
$\pB Cr$ in $C$.
\end{proof}

\begin{proof}[Proof of \cref{thm:approx}]
By \cref{thm:transposition}\ref{thm:transposition:step-a}, \ref{thm:transposition:step-b}
and~\ref{thm:transposition:step-c}, applied in this order, for every $d$ there is $C_d$ with $\TS(d,C_d)$; so
the hypothesis of \cref{prop:induction} holds. Let $d\in\N$, let $C$ be the constant of \cref{prop:induction} for
$d$, and take as the constant of \cref{thm:approx} the number $C$ if $d\ge2$ and $0$ if $d\le1$. Let
$K,V,A,\alpha,r$ satisfy the hypotheses of \cref{thm:approx}. If $\card A\ge2$, then $d\ge2$, and
\cref{prop:induction} gives $\alpha'$. If $\card A\le1$, take $\alpha'=\alpha$: every $\pi\in\Fix(A)$ is the
identity (\ref{F:perm-facts-d}), and $\prk(\alpha-\alpha)\le\pB Cr$, by
\cref{lem:rank-transport}\ref{lem:rank-transport:rank-conv-e} if $d\ge2$, and for $d\le1$ because the bound is
$\pB0r=0$ and the zero function has partition rank at most $0$ by the empty sum in \cref{def:prk}.
\end{proof}

%% file: sections/converse.tex
% Two-block cocycles and the converse bound
This section proves the converse half of \cref{thm:twoblock}: if a form $\beta$ symmetric in its first $2m+1$
variables has small partition rank and satisfies $\beta+\beta\circ\tau=\TB_\sigma$ for a symmetric
$(m+1)$-linear form $\sigma$, then $\sigma$ has small partition rank (\cref{thm:rank-transfer}). The argument
works with functions $F$ whose defect $F-F\circ\pi$ is the two-block sum $\TB_\sigma(\pi(\ell),\ell)$ for every
$\pi$, the two-block cocycles of \cref{def:twoblock}(d). \Cref{lem:twoblock-cocycles} collects their elementary
properties, \cref{prop:weight-reduction} lowers the weight of an expansion of a two-block cocycle down to the weight
of a two-block term, and \cref{prop:read-sigma} reads off a bound on the rank of $\sigma$ from an expansion of that
weight. \Cref{thm:rank-transfer} is used in the proof of \cref{thm:twoblock}(c2) in \cref{sec:obstruction}, in the
proof of \cref{thm:even} in \cref{sec:evenorder} and in the corollaries after the proof of \cref{thm:twoblock}.

Throughout the section $m\in\N$, $d=2m+2$, and $\ell=\lpos m$, $p=\ppos m$ and $\tau=\swap p\ell$ are as in
\cref{def:twoblock}.

\begin{definition}\label{def:twoblock-term}
Let $\sigma$ be an $(m+1)$-linear form on $V$ and $J\subseteq\nset d$. The \emph{two-block term} of $\sigma$ at $J$
is the term $t^\sigma_J$ on $V^d$ with blocks $\{J,\cmpl J\}$, factors $B\mapsto\blk\sigma B$ for every
$B\subseteq\nset d$, and coefficient $1$.
\end{definition}
% Lean: twoBlockTerm (B0117/TwoBlockSum.lean)

\begin{lemma}\label{lem:twoblock-cocycles}
Let $K$ be a field, $V$ a vector space over $K$ and $\sigma$ an $(m+1)$-linear form on $V$.
\begin{enumerate}[label=(\alph*)]
\item $p\ne\ell$, and $\TB_\sigma(h)=\TB_\sigma(p,\ell)(h)$ for every $h\in V^d$.
\item Suppose that $\chr K=2$, that $\sigma$ is symmetric, and that $F\colon V^d\to K$ satisfies
$F(h\circ\pi)=F(h)$ for every $\pi\in\Sym(\nset d)$ with $\pi(\ell)=\ell$ and every $h$, and
$F(h)+F(h\circ\tau)=\TB_\sigma(h)$ for every $h$. Then $F$ is a two-block cocycle for $\sigma$.
\item If $F$ is a two-block cocycle for $\sigma$ and $\Theta\colon V^d\to K$ is symmetric, then
$h\mapsto F(h)-\Theta(h)$ is a two-block cocycle for $\sigma$. If $F$ is a two-block cocycle for $\sigma$ and
$\pi\in\Sym(\nset d)$ satisfies $\pi(\ell)=\ell$, then $F(h\circ\pi)=F(h)$ for every $h$.
\item If $\card J=m+1$, then $\card{\cmpl J}=m+1$, the term $t^\sigma_J$ is valid on $\nset d$, has at least two
blocks, has weight $\wt\{J,\cmpl J\}=2(2m+3)^{m+1}$, and $t^\sigma_J(h)=\blk\sigma J(h)\,\blk\sigma{\cmpl J}(h)$
for every $h$.
\item For all $i,j\in\nset d$ there are a finite set $\kappa$ with $\card\kappa\le2^{2m+2}$ and terms $R_b$, $b\in\kappa$,
each valid on $\nset d$, with at least two blocks and of weight exactly $2(2m+3)^{m+1}$, such that
$\TB_\sigma(i,j)(h)=\sum_{b\in\kappa}R_b(h)$ for every $h$.
\item Let $d'\in\N$, $J\subseteq\nset{d'}$ and $\tau'\in\Sym(\nset{d'})$. If $\tau'(i)\in J$ for every $i\in J$, then
$\tau'(J)=J$. If $\sigma$ is symmetric, $J\subseteq\nset d$, $\tau'\in\Sym(\nset d)$ and $\tau'(J)=J$, then
$\blk\sigma J(z\circ\tau')\,\blk\sigma{\cmpl J}(z\circ\tau')=\blk\sigma J(z)\,\blk\sigma{\cmpl J}(z)$ for every
$z\in V^d$.
\item Suppose that $\sigma$ is symmetric and that $F\colon V^d\to K$ is multilinear on $\nset d$ and a two-block
cocycle for $\sigma$. Then for every nonempty $I\subseteq\nset d$ with $I\ne\nset d$ the function $F$ has the slice
property on $I$ with constant $2^{2m+2}$.
\end{enumerate}
\end{lemma}
% Lean: penultPos_ne_lastPos, twoBlock_eq_twoBlockSum, isTwoBlockCocycle_of_twoBlock, IsTwoBlockCocycle.sub, IsTwoBlockCocycle.comp_perm, card_compl_half, twoBlockTerm_isValid, twoBlockTerm_weight, twoBlockTerm_eval, twoBlockSum_relation, map_perm_eq_self, twoBlockProduct_comp_perm, IsTwoBlockCocycle.sliceProperty (B0117/TwoBlockSum.lean), blockEval_isMultilinearOn (B0055/Forms.lean), isPartition_pair, Term.IsValid.isMultilinearOn (B0055/Terms.lean)

\begin{proof}
(a) $p=2m$ and $\ell=2m+1$. The second assertion is \cref{def:twoblock}(b): the sum defining $\TB_\sigma$ in
\cref{thm:twoblock} is the sum defining $\TB_\sigma(p,\ell)$.

(b) Let $\pi\in\Sym(\nset d)$ and $h\in V^d$; we show $F(h)-F(h\circ\pi)=\TB_\sigma(\pi(\ell),\ell)(h)$. If
$\pi(\ell)=\ell$, then $F(h\circ\pi)=F(h)$ by hypothesis and $\TB_\sigma(\ell,\ell)=0$ by \cref{lem:twoblock-cocycle},
since no $J$ contains $\ell$ and avoids it. Otherwise put $\rho=\swap p{\pi(\ell)}$. Since $p\ne\ell$ by (a) and
$\pi(\ell)\ne\ell$, we have $\rho(\ell)=\ell$, and $\rho(p)=\pi(\ell)$. The hypothesis at the point $h\circ\rho$
gives $F(h\circ\rho)+F((h\circ\rho)\circ\tau)=\TB_\sigma(p,\ell)(h\circ\rho)$. Here $F(h\circ\rho)=F(h)$ because
$\rho(\ell)=\ell$, and $\TB_\sigma(p,\ell)(h\circ\rho)=\TB_\sigma(\rho(p),\rho(\ell))(h)=\TB_\sigma(\pi(\ell),\ell)(h)$
by \cref{lem:twoblock-cocycle}, since $\sigma$ is symmetric. Put $\nu=\rho\tau$. Then $(h\circ\rho)\circ\tau=h\circ\nu$
(\ref{F:perm-facts-g}), and $\nu(\ell)=\rho(p)=\pi(\ell)$, so $\nu^{-1}\pi$ fixes $\ell$. Since
$h\circ\pi=(h\circ\nu)\circ(\nu^{-1}\pi)$, the hypothesis gives $F(h\circ\pi)=F(h\circ\nu)$. Together,
$F(h)+F(h\circ\pi)=\TB_\sigma(\pi(\ell),\ell)(h)$, and $F(h)+F(h\circ\pi)=F(h)-F(h\circ\pi)$ because $\chr K=2$.

(c) For the first assertion,
$(F(h)-\Theta(h))-(F(h\circ\pi)-\Theta(h\circ\pi))=F(h)-F(h\circ\pi)$ since $\Theta(h\circ\pi)=\Theta(h)$. For the
second, the cocycle identity at $\pi$ reads $F(h)-F(h\circ\pi)=\TB_\sigma(\ell,\ell)(h)=0$
(\cref{lem:twoblock-cocycle}).

(d) $\card{\cmpl J}=(2m+2)-(m+1)=m+1$. Both $J$ and $\cmpl J$ are nonempty, so $J\ne\cmpl J$ and $\{J,\cmpl J\}$ is
a partition of $\nset d$ with two blocks. The factor at $B$ is $\blk\sigma B$, which is multilinear on $B$ because
$\sigma$ is multilinear on $\nset{m+1}$ (\ref{F:forms-facts-a}) and the block value at $B$ of a function
multilinear on $\nset{m+1}$ is multilinear on $B$. The weight is
$(d+1)^{m+1}+(d+1)^{m+1}=2(2m+3)^{m+1}$, and the value is $1\cdot\blk\sigma J(h)\,\blk\sigma{\cmpl J}(h)$ since the
product runs over the two distinct blocks $J$ and $\cmpl J$.

(e) Let $\kappa$ be the set of $J\subseteq\nset d$ with $\card J=m+1$, $i\in J$ and $j\notin J$, and $R_J=t^\sigma_J$.
Then $\card\kappa$ is at most the number $2^{2m+2}$ of subsets of $\nset d$, every $R_J$ has the properties stated by
(d), and $\TB_\sigma(i,j)(h)=\sum_{J\in\kappa}\blk\sigma J(h)\,\blk\sigma{\cmpl J}(h)=\sum_{J\in\kappa}R_J(h)$ by (d).

(f) $\tau'(J)\subseteq J$ and $\card{\tau'(J)}=\card J$, so $\tau'(J)=J$. For the second assertion,
$\tau'(\cmpl J)=\cmpl{\tau'(J)}=\cmpl J$, and for a symmetric $\sigma$ and any $B$ one has
$\blk\sigma{\tau'(B)}(z)=\blk\sigma B(z\circ\tau')$ (\cref{lem:rank-transport}\ref{lem:rank-transport:transport-facts-b}). Applying this to $B=J$ and
$B=\cmpl J$ gives
$\blk\sigma J(z\circ\tau')\,\blk\sigma{\cmpl J}(z\circ\tau')=\blk\sigma{\tau'(J)}(z)\,\blk\sigma{\tau'(\cmpl J)}(z)
=\blk\sigma J(z)\,\blk\sigma{\cmpl J}(z)$.

(g) Let $y\in V^d$. Since $I\ne\nset d$ there is $j\notin I$; put $\pi=\swap j\ell$, so that $\pi(\ell)=j$. Let
$\mathcal S$ be the set of $J$ with $\card J=m+1$, $j\in J$ and $\ell\notin J$; let $\mathcal G$ be the set of
$J\in\mathcal S$ with $I\subseteq J$ or $I\subseteq\cmpl J$, and $\mathcal B=\mathcal S\setminus\mathcal G$. Write
$\bar x=\pw Ixy$ for $x\in V^d$, and put
\[
s(x)=F(\bar x\circ\pi)+\sum_{J\in\mathcal G}\blk\sigma J(\bar x)\,\blk\sigma{\cmpl J}(\bar x).
\]
We show that $s$ is multilinear and symmetric on $I$ and that $x\mapsto F(\bar x)-s(x)$ is the sum of the
$\card{\mathcal B}\le2^{2m+2}$ terms $\slc_{I,y}(t^\sigma_J)$, $J\in\mathcal B$, each valid on $I$ with at least two
blocks.

Multilinearity on $I$: $F\circ\pi$ is multilinear on $\pi(\nset d)=\nset d$, so $x\mapsto F(\bar x\circ\pi)$, its
slice at $(I,y)$, is multilinear on $I\cap\nset d=I$ (\cref{lem:rank-transport}\ref{lem:rank-transport:mult-products-c},
\ref{lem:rank-transport:mult-products-b}). For $J\in\mathcal G$ the term
$t^\sigma_J$ is valid on $\nset d$ by (d), so its value is multilinear on $\nset d$ and its slice
$x\mapsto t^\sigma_J(\bar x)=\blk\sigma J(\bar x)\,\blk\sigma{\cmpl J}(\bar x)$ is multilinear on $I$. Sums of
functions multilinear on $I$ are multilinear on $I$.

Symmetry on $I$: let $\tau'\in\Fix(I)$ and $x\in V^d$. Then $\overline{x\circ\tau'}=\bar x\circ\tau'$
(\ref{F:surgery-f}), and $\tau'(j)=j$ since $j\notin I$. Put $\mu=\pi^{-1}\tau'\pi$. Then
$\mu(\ell)=\pi^{-1}(\tau'(j))=\pi^{-1}(j)=\ell$ and $(\bar x\circ\tau')\circ\pi=(\bar x\circ\pi)\circ\mu$, so
$F((\bar x\circ\tau')\circ\pi)=F(\bar x\circ\pi)$ by (c). For $J\in\mathcal G$ we have $\tau'(i)\in J$ for every
$i\in J$: if $I\subseteq J$ and $i\in I$, then $\tau'(i)\in I\subseteq J$; if $i\notin I$, then $\tau'(i)=i$; and if
$I\subseteq\cmpl J$, every $i\in J$ lies outside $I$. Hence $\tau'(J)=J$ by (f), and (f) gives
$\blk\sigma J(\bar x\circ\tau')\,\blk\sigma{\cmpl J}(\bar x\circ\tau')=\blk\sigma J(\bar x)\,\blk\sigma{\cmpl J}(\bar x)$.
So $s(x\circ\tau')=s(x)$.

The terms: for $J\in\mathcal B$ neither block $J$ nor $\cmpl J$ of $t^\sigma_J$ contains $I$, and $I\ne\emptyset$, so
$\slc_{I,y}(t^\sigma_J)$ is valid on $I$ and has at least two blocks, and its value at $x$ is
$t^\sigma_J(\bar x)=\blk\sigma J(\bar x)\,\blk\sigma{\cmpl J}(\bar x)$ (\ref{F:surgery-a} and (d)). The cocycle
identity at $\pi$ and the point $\bar x$ gives
$F(\bar x)=F(\bar x\circ\pi)+\TB_\sigma(j,\ell)(\bar x)$, and $\TB_\sigma(j,\ell)(\bar x)$ is the sum over
$\mathcal S=\mathcal G\cup\mathcal B$. Therefore
$F(\bar x)-s(x)=\sum_{J\in\mathcal B}\slc_{I,y}(t^\sigma_J)(x)$ for every $x\in V^d$, which is
$\Dec_V\bigl(I,\ x\mapsto F(\pw Ixy)-s(x),\ 2^{2m+2}\bigr)$.
\end{proof}

The next proposition is the weight induction of the converse. It runs in every characteristic: the characteristic
enters the converse only through \cref{lem:twoblock-cocycles}(b).

\begin{proposition}\label{prop:weight-reduction}
Put $w_0=2(2m+3)^{m+1}$.
\begin{enumerate}[label=(\alph*)]
\item There is $C\in\N$ such that the following holds for every field $K$, every vector space $V$ over $K$, every
symmetric $(m+1)$-linear form $\sigma$ on $V$, every $F\colon V^d\to K$ that is multilinear on $\nset d$ and a
two-block cocycle for $\sigma$, every $w\in\N$ with $w_0\le w$ and every expansion $(t_a)_{a\in\iota}$ of $F$ of
weight at most $w+1$: there are $F'\colon V^d\to K$, multilinear on $\nset d$ and a two-block cocycle for $\sigma$,
and an expansion $(t'_a)_{a\in\kappa}$ of $F'$ of weight at most $w$ with $\card\kappa\le\pB C{\card\iota}$.
\item For every $j\in\N$ there is $C\in\N$ such that the following holds for every field $K$, every vector space $V$
over $K$, every symmetric $(m+1)$-linear form $\sigma$ on $V$, every $F\colon V^d\to K$ that is multilinear on
$\nset d$ and a two-block cocycle for $\sigma$ and every expansion $(t_a)_{a\in\iota}$ of $F$ of weight at most
$w_0+j$: there are $F'\colon V^d\to K$, multilinear on $\nset d$ and a two-block cocycle for $\sigma$, and an
expansion $(t'_a)_{a\in\kappa}$ of $F'$ of weight at most $w_0$ with $\card\kappa\le\pB C{\card\iota}$.
\end{enumerate}
\end{proposition}
% Lean: polyBounded_twoBlock_step, twoBlock_step, twoBlock_reduce (B0117/TwoBlock.lean)

\begin{proof}
(a) Put $N_0=2^{2m+2}$ and, for $n\in\N$, $X(n)=(n+1+N_0)^{(3^{2^{2m+2}})^{2m+3}}$. The bound on $\card\kappa$
obtained below is a fixed polynomial expression in $X(\card\iota)$ whose shape depends only on $m$; since fixed
sums, products and composites of polynomial bounds are polynomial bounds (\cref{sec:defs-bounds}), there is $C$,
depending only on $m$, such that this expression is at most $\pB C{\card\iota}$. Let $K,V,\sigma,F,w$ and
$(t_a)_{a\in\iota}$ be as in (a).

By \cref{lem:twoblock-cocycles}(g), $F$ has the slice property on every nonempty $I\ne\nset d$ with constant $N_0$.
\Cref{prop:all-levels}(c) with $n=2m+3$ gives an expansion $(t_{1,a})_{a\in\kappa_1}$ of $F$ of weight at most $w+1$
with $\card{\kappa_1}+1+N_0\le X(\card\iota)$ that is symmetric at every $J$ with $\card J\ge(d+1)\tm(2m+3)=0$; so
for every $a$ and every block $B$ of $t_{1,a}$ the factor $f^{t_{1,a}}_B$ is symmetric on $B$.

For every $\pi\in\Sym(\nset d)$, \cref{lem:twoblock-cocycles}(e) at $(\pi(\ell),\ell)$ gives at most $N_0$ terms,
valid on $\nset d$, of weight $w_0\le w$, whose sum is $\TB_\sigma(\pi(\ell),\ell)=F-F\circ\pi$, the last equality
being the cocycle property. These are the relations required by \cref{prop:top-weight-relations}, applied with
$W=V$, $N_1=N_0$ and the expansion $t_1$. It gives a finite set $\Lambda$, forms $g\colon\Lambda\to\Forms$ with every
$F_{g(x)}$ multilinear and symmetric on $\nset{s_{g(x)}}$, a function $c$ on labellings with $c(\act\pi L)=c(L)$ for every $\pi\in\Sym(\nset d)$
whenever $\supp L$ is a partition of $\nset d$ and $c(L)=0$ whenever it is not, and an expansion
$(t'_a)_{a\in\kappa}$ of weight at most $w$ of
\[
F'(h)=F(h)-\sum_Lc(L)\,\lab gL(h),
\]
with $\card\kappa\le\card{\kappa_1}+\card{\kappa_1}2^d\bigl(d!\cdot2^{2^d}(2\card{\kappa_1}+N_0+1)^d(2\card{\kappa_1}+N_0)\bigr)$.
The function $\Theta=\sum_Lc(L)\lab gL$ is multilinear on $\nset d$ and symmetric (\cref{lem:labelled-sums}), so
$F'$ is multilinear on $\nset d$, and it is a two-block cocycle for $\sigma$ by \cref{lem:twoblock-cocycles}(c).
Finally $2^d=N_0$ and $\card{\kappa_1}\le X(\card\iota)$, so by monotonicity the bound on $\card\kappa$ is at
most the expression obtained by putting $X(\card\iota)$ in place of $\card{\kappa_1}$, which is at most
$\pB C{\card\iota}$.

(b) Induction on $j$. For $j=0$ take $C=1$, $F'=F$ and $t'=t$; then $\card\iota\le\pB1{\card\iota}$. For the
step from $j$ to $j+1$ let $C_1$ be the constant of (a), $C_2$ that of the induction hypothesis, and $C$ a
constant with $\pB{C_2}x\le\pB Cn$ whenever $x\le\pB{C_1}n$ (\cref{sec:defs-bounds}). Given an expansion of $F$ of weight at most
$w_0+(j+1)=(w_0+j)+1$, part (a) with $w=w_0+j$ gives $F_1$ and an expansion $t_1$ of $F_1$ of weight at most $w_0+j$
indexed by $\kappa_1$ with $\card{\kappa_1}\le\pB{C_1}{\card\iota}$. The induction hypothesis applied to $F_1$ and $t_1$
gives $F'$ and an expansion of $F'$ of weight at most $w_0$ indexed by $\kappa$ with
$\card\kappa\le\pB{C_2}{\card{\kappa_1}}\le\pB C{\card\iota}$.
\end{proof}

Once the weight is down to $w_0$, the only partitions that can carry a top coefficient are those of two blocks of
size $m+1$. The map that exchanges the two halves of $\nset d$ pairs the expansion of $F$ with that of $F\circ\gamma$,
and the cancellation lemma then isolates the product $\sigma\cdot\sigma$ at the balanced partition.

\begin{definition}\label{def:block-swap}
The \emph{block swap} is the map $\gamma_m\colon\nset d\to\nset d$ with $\gamma_m(i)=i+(m+1)$ if $i<m+1$ and
$\gamma_m(i)=i-(m+1)$ otherwise. Where $m$ is fixed we write $\gamma=\gamma_m$.
\end{definition}
% Lean: blockSwap, blockSwap_val, blockSwap_involutive (B0117/TwoBlock.lean)

The map $\gamma$ is an involution: if $i<m+1$ then $\gamma(i)\ge m+1$ and $\gamma(\gamma(i))=i$, and if $i\ge m+1$
then $\gamma(i)<m+1$ and again $\gamma(\gamma(i))=i$. So $\gamma\in\Sym(\nset d)$ and $\gamma^{-1}=\gamma$; moreover
$\gamma(\ell)=2m+1-(m+1)=m$.

\begin{proposition}\label{prop:read-sigma}
\begin{enumerate}[label=(\alph*)]
\item Let $s\in\N$, $F\colon V^s\to K$ and $B\subseteq\nset{d'}$ with $\card B=s$ (any $d'\in\N$). Then
$\trf{\enum B}{\blk FB}=F$.
\item There is $C\in\N$ such that for every field $K$, every vector space $V$ over $K$, every symmetric
$(m+1)$-linear form $\sigma$ on $V$, every $F\colon V^d\to K$ that is multilinear on $\nset d$ and a two-block
cocycle for $\sigma$ and every expansion $(t_a)_{a\in\iota}$ of $F$ of weight at most $2(2m+3)^{m+1}$, the form
$\sigma$, as a function on $V^{m+1}$, satisfies $\rk(\sigma)\le\pB C{\card\iota}$.
\end{enumerate}
\end{proposition}
% Lean: transport_blockEval, polyBounded_twoBlock_final, twoBlock_final (B0117/TwoBlock.lean), Term.withCoeff, Term.IsValid.withCoeff, Term.IsValid.perm_univ (B0055/Terms.lean), transportLinear_of_card, transportLinear_of_card_ne (B0055/TopWeight.lean)

\begin{proof}
(a) For $z\in V^s$ let $\bar z\in V^{d'}$ be the point with $\bar z_{\enum B(j)}=z_j$ and $\bar z_i=0$ off $B$. Then
$\trf{\enum B}{\blk FB}(z)=\blk FB(\bar z)=F(\bar z\circ\enum B)=F(z)$, since $\enum B$ is injective.

(b) Put $N_0=2^{2m+2}$, $w_0=2(2m+3)^{m+1}$, let $X(n)$ be as in the proof of \cref{prop:weight-reduction}, and let
$C$, depending only on $m$, be a constant with $\bigl(2X(n)+N_0+1\bigr)^{2m+2}\bigl(2X(n)+N_0\bigr)\le\pB Cn$ for all
$n$ (\cref{sec:defs-bounds}).

Step 1: symmetric factors. As in the proof of \cref{prop:weight-reduction}(a),
\cref{lem:twoblock-cocycles}(g) and \cref{prop:all-levels}(c) with $n=2m+3$ give an expansion
$(t_{1,a})_{a\in\kappa_1}$ of $F$ of weight at most $w_0$, with $\card{\kappa_1}\le X(\card\iota)$, in which every
factor $f^{t_{1,a}}_B$ is symmetric on its block $B$.

Step 2: the halves. Let $I_1=\{i\in\nset d:i<m+1\}$ and $I_2=\cmpl{I_1}$. Then $\gamma(I_1)=I_2$ by
\cref{def:block-swap}, and $\gamma(I_2)=\gamma(\cmpl{I_1})=\cmpl{\gamma(I_1)}=I_1$. Since $\gamma$ is a bijection,
$\card{I_2}=\card{I_1}$, and $\card{I_1}+\card{I_2}=2m+2$, so $\card{I_1}=\card{I_2}=m+1$; both are nonempty and
$I_1\ne I_2$. Further $\ell\in I_2$ and $\gamma(\ell)=m\in I_1$. Let $\mathcal S$ be the set of $J$ with
$\card J=m+1$, $\gamma(\ell)\in J$ and $\ell\notin J$; then $\card{\mathcal S}\le N_0$ and
$\TB_\sigma(\gamma(\ell),\ell)(h)=\sum_{J\in\mathcal S}t^\sigma_J(h)$ by \cref{lem:twoblock-cocycles}(d). The set
$\pi_0=\{I_1,I_2\}$ is a partition of $\nset d$ of weight $2(2m+3)^{m+1}=w_0$.

Step 3: a vanishing family. Index a family $(r_a)_{a\in\mathcal R}$ of terms by the disjoint union
$\mathcal R=\kappa_1\sqcup\kappa_1\sqcup\mathcal S$: on the first copy $r_a=t_{1,a}$; on the second copy $r_a$ is the relabelled
term $\tperm{(t_{1,a})}\gamma$ with its coefficient replaced by $-c_{t_{1,a}}$; on $\mathcal S$, $r_J$ is $t^\sigma_J$
with coefficient $-1$. All are valid on $\nset d$, and all have weight at most $\wt\pi_0$: relabelling preserves
validity on $\nset d$ and weight (\ref{F:surgery-c}), and $\wt P(t^\sigma_J)=w_0$. For every $h$,
\[
\sum_ar_a(h)=\sum_{a\in\kappa_1}t_{1,a}(h)-\sum_{a\in\kappa_1}t_{1,a}(h\circ\gamma)-\sum_{J\in\mathcal S}t^\sigma_J(h)
=F(h)-F(h\circ\gamma)-\TB_\sigma(\gamma(\ell),\ell)(h)=0,
\]
using $\tperm{(t_{1,a})}\gamma(h)=t_{1,a}(h\circ\gamma)$ (\ref{F:surgery-c}) and the cocycle property at $\gamma$.
\Cref{lem:generators} with $W=V$, $n=2m+2$, the set $\nset d$ and the partition $\pi_0$ gives a finite set $\kappa_g$
with $\card{\kappa_g}+1\le(\card{\mathcal R}+1)^{2m+2}$, where $\card{\mathcal R}=2\card{\kappa_1}+\card{\mathcal S}$,
and pairs $(B_j,u_j)$, $j\in\kappa_g$, with $u_j$ multilinear on $B_j$ and $\rk_{B_j}(u_j)\le\card{\mathcal R}$, such
that for every family $(\psi_B)_{B\subseteq\nset d}$ of linear functionals on the space of functions $V^d\to K$ with
$\psi_{B_j}(u_j)=0$ for all $j$,
\begin{equation}\label{eq:converse-generators}
\sum_{a\in\mathcal R:\,P(r_a)=\pi_0}c_{r_a}\prod_{B\in\pi_0}\psi_B\bigl(f^{r_a}_B\bigr)=0.
\end{equation}

Step 4: $\sigma$ lies in the span of the transported generators. Let $\mathcal N$ be the span, in the space of
functions $V^{m+1}\to K$, of the functions $\trl{m+1}{B_j}(u_j)$, $j\in\kappa_g$. Suppose that $\sigma\notin\mathcal N$.
Then there is a linear functional $\lambda$ on the functions $V^{m+1}\to K$ with $\lambda(\sigma)\ne0$ and
$\lambda(z)=0$ for every $z\in\mathcal N$. Put $\psi_B=\lambda\circ\trl{m+1}B$ for $B\subseteq\nset d$. Then
$\psi_{B_j}(u_j)=0$ for every $j$, so \eqref{eq:converse-generators} holds. If $\card B=m+1$, then
$\psi_B(\blk\sigma B)=\lambda(\trf{\enum B}{\blk\sigma B})=\lambda(\sigma)$ by (a).

We evaluate the left side of \eqref{eq:converse-generators}. Since $\gamma(\pi_0)=\{I_2,I_1\}=\pi_0$ and the blocks of
$\tperm{(t_{1,a})}\gamma$ are the images $\gamma(B)$ of the blocks $B$ of $t_{1,a}$, the second copy of $a$ has blocks
$\pi_0$ exactly when the first copy has. If both have, the two contributions are
\[
c\,\psi_{I_1}(f_{I_1})\,\psi_{I_2}(f_{I_2})
-c\,\psi_{I_1}\bigl(f_{\gamma^{-1}(I_1)}\circ\gamma\bigr)\,\psi_{I_2}\bigl(f_{\gamma^{-1}(I_2)}\circ\gamma\bigr),
\]
where $c=c_{t_{1,a}}$, $f_B=f^{t_{1,a}}_B$, and $f\circ\gamma$ denotes $h\mapsto f(h\circ\gamma)$. Here
$\gamma^{-1}(I_1)=I_2$ and $\gamma^{-1}(I_2)=I_1$. Since $f_{I_2}$ is symmetric on $I_2$ and $\gamma(I_2)=I_1$,
\cref{lem:rank-transport}\ref{lem:rank-transport:transport-facts-c} gives
$\trl{m+1}{I_1}(f_{I_2}\circ\gamma)=\trl{m+1}{I_2}(f_{I_2})$, so
$\psi_{I_1}(f_{I_2}\circ\gamma)=\psi_{I_2}(f_{I_2})$; likewise $\psi_{I_2}(f_{I_1}\circ\gamma)=\psi_{I_1}(f_{I_1})$.
The two contributions cancel. On the third part of $\mathcal R$, the term $r_J$ has blocks $\{J,\cmpl J\}$; if this is
$\pi_0$, then $J\in\{I_1,I_2\}$, and $J\ne I_2$ because $\ell\in I_2$ and $\ell\notin J$; so only $J=I_1$ can
contribute, and $I_1\in\mathcal S$ since $\card{I_1}=m+1$, $\gamma(\ell)\in I_1$ and $\ell\notin I_1$. Its
contribution is $-\psi_{I_1}(\blk\sigma{I_1})\,\psi_{I_2}(\blk\sigma{I_2})=-\lambda(\sigma)^2$. So \eqref{eq:converse-generators} reads
$-\lambda(\sigma)^2=0$, which contradicts $\lambda(\sigma)\ne0$. Hence $\sigma\in\mathcal N$.

Step 5: the rank. Write $\sigma=\sum_{j\in\kappa_g}a_j\,\trl{m+1}{B_j}(u_j)$ with $a_j\in K$. If
$\card{B_j}=m+1$, then $\trl{m+1}{B_j}(u_j)=\trf{\enum{B_j}}{u_j}$ has rank at most $\card{\mathcal R}$ on
$V^{m+1}$ by \cref{lem:rank-transport}\ref{lem:rank-transport:rank-conv-h}, since $\rk_{B_j}(u_j)\le\card{\mathcal R}$; otherwise it is $0$. By
\ref{F:decomp-closure-f}, \ref{F:decomp-closure-e} and \ref{F:decomp-closure-a},
$\rk(\sigma)\le\card{\kappa_g}\,\card{\mathcal R}\le(\card{\mathcal R}+1)^{2m+2}\card{\mathcal R}$. Since
$\card{\mathcal R}=2\card{\kappa_1}+\card{\mathcal S}\le2X(\card\iota)+N_0$, this is at most
$\bigl(2X(\card\iota)+N_0+1\bigr)^{2m+2}\bigl(2X(\card\iota)+N_0\bigr)\le\pB C{\card\iota}$.
\end{proof}

\begin{theorem}\label{thm:rank-transfer}
For every $m\in\N$ with $m\ge1$ there is $C\in\N$ such that the following holds for every field $K$ of
characteristic $2$, every vector space $V$ over $K$, every $(m+1)$-linear form $\sigma$ on $V$, every
$(2m+2)$-linear form $\beta$ on $V$ and every $r\in\N$. If $\sigma$ is symmetric, $\beta$ is symmetric in its first
$2m+1$ variables, $\beta(h)+\beta(h\circ\tau)=\TB_\sigma(h)$ for every $h\in V^{2m+2}$ and $\prk\beta\le r$, then
$\prk\sigma\le\pB Cr$.
\end{theorem}
% Lean: partitionRankLE_of_twoBlock (B0117/TwoBlockRank.lean)

\begin{proof}
Let $w_0=2(2m+3)^{m+1}$ and $j=(2m+2)(2m+3)^{2m+2}-w_0$. Let $C_1$ be the constant of
\cref{prop:weight-reduction}(b) for this $j$, $C_2$ the constant of \cref{prop:read-sigma}(b), and $C$ a constant
with $\pB{C_2}x\le\pB Cr$ whenever $x\le\pB{C_1}r$ (\cref{sec:defs-bounds}). Let $K,V,\sigma,\beta,r$ be as in the statement.

By \cref{lem:twoblock-cocycles}(b), $\beta$ is a two-block cocycle for $\sigma$; it is multilinear on $\nset d$
(\ref{F:forms-facts-a}). By \cref{lem:rank-transport}\ref{lem:rank-transport:prk-decomp}, $\prk\beta\le r$ gives a finite set $\iota$ with
$\card\iota\le r$ and terms $t_a$, valid on $\nset d$ with at least two blocks, with $\beta=\sum_at_a$. Every partition
of $\nset d$ has weight at most $d(d+1)^d=(2m+2)(2m+3)^{2m+2}$ (\ref{F:weight}). Since $m+1\le2m+2$ and
$2\le2m+2$, we have $w_0\le2(2m+3)^{2m+2}\le(2m+2)(2m+3)^{2m+2}$, so $w_0+j=(2m+2)(2m+3)^{2m+2}$ and $(t_a)$ is an
expansion of $\beta$ of weight at most $w_0+j$. \Cref{prop:weight-reduction}(b) gives $F'$, multilinear on
$\nset d$ and a two-block cocycle for $\sigma$, with an expansion of weight at most $w_0$ indexed by $\kappa$,
$\card\kappa\le\pB{C_1}{\card\iota}$. \Cref{prop:read-sigma}(b) gives $\rk(\sigma)\le\pB{C_2}{\card\kappa}\le\pB Cr$, as
$\card\kappa\le\pB{C_1}{\card\iota}\le\pB{C_1}r$. Since $m+1\ge2$,
\cref{lem:rank-transport}\ref{lem:rank-transport:rank-conv-d} turns $\rk(\sigma)\le\pB Cr$ into
$\prk\sigma\le\pB Cr$.
\end{proof}

%% file: sections/obstruction.tex
% The two-block obstruction
This section proves \cref{thm:twoblock} and draws three consequences. Part (a) is the cocycle reduction in
characteristic $2$ (\cref{thm:cocycle-reduction}\ref{thm:cocycle-reduction:cocycle-reduction}) applied to the cocycle form $\alpha-\alpha\circ\swap\ell p$; part
(b) merges the several two-block sums of (a) into one, using that $\TB$ is a quadratic function of the form; part
(c1) applies the cocycle reduction a second time, to the expansion of \cref{lem:twoblock-expansion}, whose weight is
below that of a two-block term, and part (c2) is \cref{thm:rank-transfer}. As in \cref{sec:converse}, $m\in\N$,
$d=2m+2$, $\ell=\lpos m$, $p=\ppos m$ and $\tau=\swap p\ell$.

\begin{lemma}\label{lem:twoblock-expansion}
Let $K$ be a field, $V$ a vector space over $K$, $s\in\N$, $\sigma$ an $(m+1)$-linear form on $V$ with
$\prk\sigma\le s$, and $i,j\in\nset d$. Then there is an expansion of $\TB_\sigma(i,j)$ of weight at most
$2(2m+3)^{m+1}-1$ indexed by a finite set $\iota$ with $\card\iota\le2^{2m+2}s$.
\end{lemma}
% Lean: expansion_twoBlockSum, isMultilinearOn_map_embedding, map_orderEmbOfFin_univ (B0117/Obstruction.lean), IsMultilinearOn.of_multilinearMap (B0055/Forms.lean)

\begin{proof}
Write $\sigma(z)=\sum_{k<s}a_k(\res z{A_k})\,b_k(\res z{\cmpl{A_k}})$ as in \cref{def:prk}. For $J$ with
$\card J=m+1$, $i\in J$ and $j\notin J$, and for $k<s$, let $t_{J,k}$ be the two-block term $t^\sigma_J$ of
\cref{def:twoblock-term} with its block $J$ replaced by the term on $J$ with the two distinct blocks
$\enum J(A_k)$, $\enum J(\cmpl{A_k})$ and the factors $h\mapsto a_k(\res{(h\circ\enum J)}{A_k})$ and
$h\mapsto b_k(\res{(h\circ\enum J)}{\cmpl{A_k}})$, which are multilinear on these blocks because $\enum J$ is
injective with image $J$. By \cref{lem:twoblock-cocycles}(d), \ref{F:surgery-b} and \ref{F:weight}, $t_{J,k}$ is valid
on $\nset d$ with at least two blocks and of weight less than $\wt\{J,\cmpl J\}=2(2m+3)^{m+1}$, and
$\sum_{k<s}t_{J,k}=\blk\sigma J\,\blk\sigma{\cmpl J}$. Summing over the at most $2^{2m+2}$ sets $J$ gives
$\TB_\sigma(i,j)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:twoblock}]
Let $m\ge1$, $d=2m+2$, and take the positions $a=\ell$, $b=p$ and $c=0$ of \cref{thm:cocycle-reduction}\ref{thm:cocycle-reduction:cocycle-reduction}; they are
distinct, since $\ell=2m+1$, $p=2m$ and $m\ge1$. Note $d\ge2$ and $\tau=\swap p\ell=\swap\ell p$. Let $C_1$ be the
constant of \cref{thm:cocycle-reduction}\ref{thm:cocycle-reduction:cocycle-reduction} for $(\ell,p,0)$ and $j_1=(2m+2)(2m+3)^{2m+2}$, $C_2$ the constant for
$(\ell,p,0)$ and $j_2=2(2m+3)^{m+1}-1$, and $C_3$ the constant of \cref{thm:rank-transfer}. Put $N=2^{2m+2}$. Since
fixed sums, products and composites of polynomial bounds are polynomial bounds (\cref{sec:defs-bounds}), there is
$C$, depending only on $m$, with
\[
\pB{C_1}x+N\,\pB{C_1}x^2\le\pB Cx,\qquad\pB{C_2}{Nx}+x\le\pB Cx,\qquad\pB{C_3}x\le\pB Cx\qquad(x\in\N).
\]
Let $K$ be a field of characteristic $2$ (so $2=0$ in $K$), $V$ a vector space over $K$, $\alpha$ a
$(2m+2)$-linear form symmetric in its first $2m+1$ variables, and $r\in\N$ with $\prk(\alpha+\alpha\circ\tau)\le r$.
Bounds on ranks pass to partition ranks by \cref{lem:rank-transport}\ref{lem:rank-transport:rank-conv-d}, as
$d\ge2$, and may be raised by \cref{lem:rank-transport}\ref{lem:rank-transport:rank-conv-e}.

Part (a). Let $T=\alpha-\alpha\circ\swap\ell p$. It is multilinear on $\nset d$
(\cref{lem:rank-transport}\ref{lem:rank-transport:mult-products-c}), and since $\alpha\circ u=\alpha$ for every $u$
with $u(\ell)=\ell$, $T$ is a cocycle form for $(\ell,p,0)$ (\cref{lem:coboundary-cocycle}). As $\chr K=2$,
$T=\alpha+\alpha\circ\tau$, so $\prk T\le r$, and \cref{lem:rank-transport}\ref{lem:rank-transport:prk-decomp} and
\ref{F:weight} give an expansion $(t_a)_{a\in\iota}$ of $T$ with $\card\iota\le r$ and weight at most $j_1$.
\Cref{thm:cocycle-reduction}\ref{thm:cocycle-reduction:cocycle-reduction} gives $B\colon V^d\to K$, multilinear on $\nset d$, with $B\circ u=B$ whenever
$u(\ell)=\ell$ and $\rk(B)\le\pB{C_1}{\card\iota}$, a finite set $\nu$, symmetric $(m+1)$-linear forms $w_i$ and
scalars $e_i$ ($i\in\nu$) with $\card\nu\le\pB{C_1}{\card\iota}$, and
\begin{equation}\label{eq:obstruction-a}
T(h)=B(h)-B(h\circ\swap\ell p)+\sum_{i\in\nu}e_i\,\TB_{w_i}(\ell,p)(h)\qquad(h\in V^d).
\end{equation}
Number $\nu$ as $\nset n$ with $n=\card\nu\le\pB Cr$, let $\beta$ be the $(2m+2)$-linear form $B$
(\ref{F:forms-facts-c}) and $c_i=e_i$. Then $\beta$ is symmetric in its first $2m+1$ variables, $\prk\beta\le\pB Cr$,
and $\TB_{w_i}(\ell,p)=\TB_{w_i}(p,\ell)=\TB_{w_i}$ by \cref{lem:twoblock-cocycle}. So
\[
\alpha(h)+\alpha(h\circ\tau)=T(h)=\sum_ic_i\,\TB_{w_i}(h)+\beta(h)-\beta(h\circ\tau)
=\sum_ic_i\,\TB_{w_i}(h)+\beta(h)+\beta(h\circ\tau),
\]
the last step because $2\beta(h\circ\tau)=0$.

Part (b). Suppose that $K$ is perfect, and take $B$, $\nu$, $w_i$, $e_i$ as in part (a). Three facts on the mixed
two-block sums of \cref{def:twoblock} are used. First, for all $(m+1)$-linear forms $w,w'$ and $i\in\nset d$,
$\MB(w,w',i)$ is multilinear on $\nset d$ and $\rk(\MB(w,w',i))\le N$: each of its at most $N$ summands is the
product of $\blk wJ$, multilinear on $J$, and $\blk{w'}{\cmpl J}$, multilinear on $\cmpl J$
(\cref{lem:rank-transport}\ref{lem:rank-transport:products-a}, \ref{F:decomp-closure-f}). Second, if $w,w'$ are
symmetric, then $\MB(w,w',i)(h\circ\pi)=\MB(w,w',\pi(i))(h)$ for every $\pi\in\Sym(\nset d)$: the map $J\mapsto\pi(J)$
is a bijection from the sets of size $m+1$ containing $i$ onto those containing $\pi(i)$, $\pi(\cmpl J)=\cmpl{\pi(J)}$,
and $\blk w{\pi(B)}(h)=\blk wB(h\circ\pi)$ (\cref{lem:rank-transport}\ref{lem:rank-transport:transport-facts-b}).
Third, for a finite linearly ordered set $\nu'$, $c\colon\nu'\to K$, $(m+1)$-linear forms $w_i$ ($i\in\nu'$) and
$a,b\in\nset d$, since $\chr K=2$,
\begin{equation}\label{eq:obstruction-polar}
\TB_{\sum_ic_iw_i}(a,b)=\sum_ic_i^2\,\TB_{w_i}(a,b)+\sum_{q<q'}c_qc_{q'}\bigl(\MB(w_q,w_{q'},a)-\MB(w_q,w_{q'},b)\bigr).
\end{equation}
Indeed, for each $J$ the block value is linear in the form, and splitting $\nu'\times\nu'$ into the diagonal and the
pairs with $q<q'$ and with $q'<q$ gives
\[
\blk{\Bigl(\sum_ic_iw_i\Bigr)}J\,\blk{\Bigl(\sum_ic_iw_i\Bigr)}{\cmpl J}=\sum_ic_i^2\,\blk{w_i}J\,\blk{w_i}{\cmpl J}
+\sum_{q<q'}c_qc_{q'}\bigl(\blk{w_q}J\,\blk{w_{q'}}{\cmpl J}+\blk{w_{q'}}J\,\blk{w_q}{\cmpl J}\bigr).
\]
Sum over the $J$ with $\card J=m+1$, $a\in J$ and $b\notin J$. The bijection $J\mapsto\cmpl J$ turns the sum of
$\blk{w_{q'}}J\,\blk{w_q}{\cmpl J}$ over these $J$ into the sum of $\blk{w_q}J\,\blk{w_{q'}}{\cmpl J}$ over the $J$
with $b\in J$ and $a\notin J$; and $\MB(w,w',a)-\MB(w,w',b)$ is the sum over all $J$ of size $m+1$ of
$([a\in J]-[b\in J])\,\blk wJ\,\blk{w'}{\cmpl J}$, whose coefficient is $1$ if $a\in J$ and $b\notin J$, $-1=1$ if
$b\in J$ and $a\notin J$, and $0$ otherwise.
% Lean: mixedTwoBlockSum_isMultilinearOn, mixedTwoBlockSum_comp_perm, twoBlockSum_sum_smul, sum_mul_sum_eq_lt, blockVal_sum_smul, mixedTwoBlockSum_sub (B0117/Obstruction.lean)

Arisan proves that over $\Ftwo$, for finite-dimensional $V$, every symmetric $k$-linear form $A$, $k\ge2$, has an
exchange representative, a $2k$-linear form $T_A$ symmetric in its last $2k-1$ variables with
$T_A(x,y,z)+T_A(y,x,z)=\sum_{I\subseteq\nset{2k-2},\,\card I=k-1}A(x,z_I)A(y,z_{\cmpl I})$ for $x,y\in V$ and
$z\in V^{2k-2}$, unique up to a
symmetric form, and that for symmetric $A_1,\dots,A_t$ of the same order the sum of their representatives differs
from a representative of $\sum_uA_u$ by partition rank at most $\binom{2k-1}{k-1}(t-1)$
\cite[Lemma~13.1, p.~66]{Arisan2026Gowers}.

Since $x\mapsto x^2$ is bijective on $K$, there are $\lambda_i\in K$ with $\lambda_i^2=e_i$. Order $\nu$ linearly and
put $\sigma=\sum_i\lambda_iw_i$, a symmetric $(m+1)$-linear form, $F=\{(q,q')\in\nu\times\nu:q<q'\}$ and
$Z=\sum_{(q,q')\in F}\lambda_q\lambda_{q'}\,\MB(w_q,w_{q'},\ell)$. By the first two facts, $Z$ is multilinear on
$\nset d$ with $\rk(Z)\le\card F\,N$ (\ref{F:decomp-closure-f}, \ref{F:decomp-closure-e}), $Z(h\circ u)=Z(h)$
whenever $u(\ell)=\ell$, and $Z(h\circ\tau)=\sum_F\lambda_q\lambda_{q'}\MB(w_q,w_{q'},p)(h)$, since $\tau(\ell)=p$. Let
$\beta$ be the $(2m+2)$-linear form $B-Z$. It is symmetric in its first $2m+1$ variables, and since
$\card F\le\card\nu^2\le\pB{C_1}r^2$, $\rk(\beta)\le\pB{C_1}r+N\,\pB{C_1}r^2\le\pB Cr$. By \eqref{eq:obstruction-polar}
with $(a,b)=(\ell,p)$ and $\lambda_i^2=e_i$,
\[
\TB_\sigma(\ell,p)(h)=\sum_ie_i\,\TB_{w_i}(\ell,p)(h)+Z(h)-Z(h\circ\tau).
\]
With $\TB_\sigma=\TB_\sigma(\ell,p)$ (\cref{lem:twoblock-cocycle}) and \eqref{eq:obstruction-a},
\[
\alpha(h)+\alpha(h\circ\tau)=B(h)-B(h\circ\tau)+\TB_\sigma(h)-Z(h)+Z(h\circ\tau)
=\TB_\sigma(h)+\beta(h)+\beta(h\circ\tau),
\]
the last step because $2(Z(h\circ\tau)-B(h\circ\tau))=0$.

Part (c). Let $\sigma$ be a symmetric $(m+1)$-linear form, $\beta$ a $(2m+2)$-linear form symmetric in its
first $2m+1$ variables and $b\in\N$ with $\prk\beta\le b$ and
$\alpha(h)+\alpha(h\circ\tau)=\TB_\sigma(h)+\beta(h)+\beta(h\circ\tau)$ for every $h$.

(c1) Let $s\in\N$ with $\prk\sigma\le s$. By \cref{lem:twoblock-expansion} with $(i,j)=(\ell,p)$ there is an
expansion $(t_a)_{a\in\iota}$ of $\TB_\sigma(\ell,p)$ of weight at most $j_2$ with $\card\iota\le Ns$. Put
$\alpha_0=\alpha+\beta$. It is multilinear on $\nset d$ and $\alpha_0\circ u=\alpha_0$ whenever $u(\ell)=\ell$, so
$T_0=\alpha_0-\alpha_0\circ\swap\ell p$ is multilinear on $\nset d$ and a cocycle form for $(\ell,p,0)$
(\cref{lem:coboundary-cocycle}). Since $\chr K=2$ and $\TB_\sigma=\TB_\sigma(\ell,p)$ (\cref{lem:twoblock-cocycle}),
\[
T_0(h)=\alpha(h)+\alpha(h\circ\tau)+\beta(h)+\beta(h\circ\tau)
=\TB_\sigma(\ell,p)(h)+2\bigl(\beta(h)+\beta(h\circ\tau)\bigr)=\TB_\sigma(\ell,p)(h),
\]
so $(t_a)$ is an expansion of $T_0$ of weight at most $j_2$. \Cref{thm:cocycle-reduction}\ref{thm:cocycle-reduction:cocycle-reduction} at $j_2$ gives $B_2$,
multilinear on $\nset d$, with $B_2\circ u=B_2$ whenever $u(\ell)=\ell$, $\rk(B_2)\le\pB{C_2}{\card\iota}$, and
coefficients $e_i$ that all vanish because $j_2<2(2m+3)^{m+1}$; so $T_0(h)=B_2(h)-B_2(h\circ\swap\ell p)$. Put
$S_0=\alpha_0-B_2$. Then $S_0\circ u=S_0$ whenever $u(\ell)=\ell$, and $S_0\circ\swap\ell p=S_0$; by
\ref{F:one-swap-a} with $a=\ell$ and $b=p$, $S_0$ is symmetric. Let $S$ be the $(2m+2)$-linear form $S_0$
(\ref{F:forms-facts-c}). Then $\alpha-S=B_2-\beta$, so
$\rk(\alpha-S)\le\pB{C_2}{N(b+s)}+(b+s)\le\pB C{b+s}$ (\cref{lem:rank-transport}\ref{lem:rank-transport:prk-decomp},
\ref{F:decomp-closure-d}), and $\prk(\alpha-S)\le C(1+b+s)^C$.

(c2) Let $S$ be a symmetric $(2m+2)$-linear form and $D\in\N$ with $\prk(\alpha-S)\le D$. Let $\eta$ be the
$(2m+2)$-linear form $\alpha-S+\beta$. It is symmetric in its first $2m+1$ variables, and
\[
\eta(h)+\eta(h\circ\tau)=\alpha(h)+\alpha(h\circ\tau)-S(h)-S(h\circ\tau)+\beta(h)+\beta(h\circ\tau)
=\TB_\sigma(h)+2\bigl(\beta(h)+\beta(h\circ\tau)-S(h)\bigr)=\TB_\sigma(h),
\]
using $S(h\circ\tau)=S(h)$ and $\chr K=2$. By \cref{lem:rank-transport}\ref{lem:rank-transport:prk-decomp},
\ref{F:decomp-closure-d} and \cref{lem:rank-transport}\ref{lem:rank-transport:rank-conv-d}, $\prk\eta\le D+b$.
\Cref{thm:rank-transfer} gives $\prk\sigma\le\pB{C_3}{D+b}\le C(1+b+D)^C$; since $m+1\ge2$, the bound may be raised
(\cref{lem:rank-transport}\ref{lem:rank-transport:rank-conv-e}).
\end{proof}

\begin{corollary}\label{cor:char-two}
For every $m\ge1$ there is $C\in\N$ such that the following holds for every field $K$ of characteristic $2$, every
vector space $V$ over $K$, every $(2m+2)$-linear form $\alpha$ on $V$ and every $r\in\N$ with
$\prk(\alpha-\alpha\circ\pi)\le r$ for every $\pi\in\Sym(\nset{2m+2})$. There is a $(2m+2)$-linear form $\alpha_1$
on $V$, symmetric in its first $2m+1$ variables, with $\prk(\alpha-\alpha_1)\le C(1+r)^C$ and
$\prk(\alpha_1+\alpha_1\circ\tau)\le C(1+r)^C$, such that:
\begin{enumerate}[label=(\alph*)]
\item there are $n\le C(1+r)^C$, scalars $c_0,\dots,c_{n-1}\in K$, symmetric $(m+1)$-linear forms
$w_0,\dots,w_{n-1}$ and a $(2m+2)$-linear form $\beta$ symmetric in its first $2m+1$ variables with
$\prk\beta\le C(1+r)^C$ and $\alpha_1+\alpha_1\circ\tau=\sum_{i<n}c_i\TB_{w_i}+\beta+\beta\circ\tau$;
\item if $K$ is perfect, there are a symmetric $(m+1)$-linear form $\sigma$ and a $(2m+2)$-linear form $\beta$
symmetric in its first $2m+1$ variables with $\prk\beta\le C(1+r)^C$ and
$\alpha_1+\alpha_1\circ\tau=\TB_\sigma+\beta+\beta\circ\tau$.
\end{enumerate}
\end{corollary}
% Lean: cor_char_two_even_order (P0038/Symmetry.lean)

\begin{proof}
Let $d=2m+2$, $C_1$ the constant of \cref{thm:approx} for $d$ and $C_3$ that of \cref{thm:twoblock} for $m$, and let
$C$ be a constant with $2\pB{C_1}r+r\le\pB Cr$ and $\pB{C_3}x\le\pB Cr$ whenever $x\le2\pB{C_1}r+r$
(\cref{sec:defs-bounds}). Let $A=\nset d\setminus\{\ell\}$; then $\card A=2m+1<d$, so \cref{thm:approx} applies to
$A$, whose hypothesis holds for every $\pi\in\Fix(A)$, and gives $\alpha_1$ with $\alpha_1\circ\pi=\alpha_1$ for every
$\pi\in\Fix(A)$, that is, for every $\pi$ with $\pi(\ell)=\ell$, and
$\prk(\alpha-\alpha_1)\le\pB{C_1}r$. Since $\chr K=2$,
\[
\alpha_1+\alpha_1\circ\tau=(\alpha-\alpha_1)+(\alpha-\alpha_1)\circ\tau+(\alpha-\alpha\circ\tau),
\]
the two sides differing by $2(\alpha_1+\alpha_1\circ\tau-\alpha)=0$. So
$\prk(\alpha_1+\alpha_1\circ\tau)\le r_1=2\pB{C_1}r+r\le\pB Cr$
(\cref{lem:rank-transport}\ref{lem:rank-transport:prk-decomp}, \ref{F:decomp-closure-g}, \ref{F:decomp-closure-d},
\cref{lem:rank-transport}\ref{lem:rank-transport:rank-conv-d}). \Cref{thm:twoblock}(a) and (b) for $\alpha_1$ and
$r_1$ give the forms of (a) and (b) with all bounds $\pB{C_3}{r_1}\le\pB Cr$, and the partition rank bounds may be
raised to $\pB Cr$ (\cref{lem:rank-transport}\ref{lem:rank-transport:rank-conv-e}).
\end{proof}

\begin{corollary}\label{cor:criterion-perfect}
For every $m\ge1$ there is $C\in\N$ such that the following holds for every perfect field $K$ of characteristic $2$,
every vector space $V$ over $K$, every $(2m+2)$-linear form $\alpha$ on $V$ symmetric in its first $2m+1$ variables
and every $r\in\N$ with $\prk(\alpha+\alpha\circ\tau)\le r$. There are a symmetric $(m+1)$-linear form $\sigma$ and a
$(2m+2)$-linear form $\beta$ symmetric in its first $2m+1$ variables with $\prk\beta\le C(1+r)^C$ and
$\alpha+\alpha\circ\tau=\TB_\sigma+\beta+\beta\circ\tau$, such that
\begin{enumerate}[label=(\alph*)]
\item for every $s\in\N$ with $\prk\sigma\le s$ there is a symmetric $(2m+2)$-linear form $S$ with
$\prk(\alpha-S)\le C\bigl(1+C(1+r)^C+s\bigr)^C$;
\item for every symmetric $(2m+2)$-linear form $S$ and every $D\in\N$ with $\prk(\alpha-S)\le D$,
$\prk\sigma\le C\bigl(1+C(1+r)^C+D\bigr)^C$.
\end{enumerate}
\end{corollary}
% Lean: cor_perfect_criterion (P0038/TwoBlock.lean)

\begin{proof}
Let $C$ be the constant of \cref{thm:twoblock}. Part (b) of that theorem gives $\sigma$ and $\beta$, and part (c)
applied to them with $b=C(1+r)^C$ gives (a) and (b).
\end{proof}

\begin{corollary}\label{cor:sigma-unique}
For every $m\ge1$ there is $C\in\N$ such that the following holds for every field $K$ of characteristic $2$, every
vector space $V$ over $K$, every $(2m+2)$-linear form $\alpha$, all $(m+1)$-linear forms $\sigma,\sigma'$, all
$(2m+2)$-linear forms $\beta,\beta'$ on $V$ and all $b,b'\in\N$. If $\sigma$ and $\sigma'$ are symmetric, $\beta$ and
$\beta'$ are symmetric in their first $2m+1$ variables, $\prk\beta\le b$, $\prk\beta'\le b'$ and
\[
\alpha+\alpha\circ\tau=\TB_\sigma+\beta+\beta\circ\tau=\TB_{\sigma'}+\beta'+\beta'\circ\tau,
\]
then $\prk(\sigma-\sigma')\le C\bigl(1+(b+b'+2^{2m+2})\bigr)^C$.
\end{corollary}
% Lean: cor_sigma_unique, blockVal_add, twoBlockSum_add (P0038/TwoBlock.lean)

\begin{proof}
Let $C$ be the constant of \cref{thm:rank-transfer}. By \eqref{eq:obstruction-polar} with $\nu'=\{0<1\}$, $c=1$,
$w_0=\sigma$ and $w_1=\sigma'$, as $\chr K=2$,
$\TB_{\sigma+\sigma'}(i,j)=\TB_\sigma(i,j)+\TB_{\sigma'}(i,j)+\bigl(\MB(\sigma,\sigma',i)-\MB(\sigma,\sigma',j)\bigr)$ for all
$i,j\in\nset{2m+2}$. Let $Z=\MB(\sigma,\sigma',\ell)$. By the first two facts in the proof of \cref{thm:twoblock}(b),
$Z$ is a $(2m+2)$-linear form (\ref{F:forms-facts-c}) with $\rk(Z)\le2^{2m+2}$, $Z\circ\pi=Z$ whenever
$\pi(\ell)=\ell$, and $Z\circ\tau=\MB(\sigma,\sigma',p)$; so $\eta=\beta+\beta'+Z$ is symmetric in its first $2m+1$
variables, and $\TB_{\sigma+\sigma'}=\TB_\sigma+\TB_{\sigma'}+Z\circ\tau-Z$. Adding the two expressions for
$\alpha+\alpha\circ\tau$ gives $\TB_\sigma+\TB_{\sigma'}=\beta+\beta\circ\tau+\beta'+\beta'\circ\tau$, and therefore,
again using $2Z=0$,
\[
\TB_{\sigma+\sigma'}=\beta+\beta'+\beta\circ\tau+\beta'\circ\tau+Z\circ\tau-Z=\eta+\eta\circ\tau.
\]
By \cref{lem:rank-transport}\ref{lem:rank-transport:prk-decomp}, \ref{F:decomp-closure-d} and
\cref{lem:rank-transport}\ref{lem:rank-transport:rank-conv-d}, $\prk\eta\le b+b'+2^{2m+2}$, and
\cref{thm:rank-transfer} gives $\prk(\sigma+\sigma')\le C(1+(b+b'+2^{2m+2}))^C$; finally $\sigma+\sigma'=\sigma-\sigma'$,
because $\chr K=2$.
\end{proof}

%% file: sections/evenorder.tex
% Counterexamples of even order
This section proves \cref{thm:even}. The counterexample of order $k=2m+2$ over $\Ftwo$ is a form $P_{m,n}$ on
$(\Ftwo^n)^{2m+2}$ whose permutation defects are two-block sums of the diagonal form $\Delta_{m+1,n}$
(\cref{lem:even-form}); each defect has small rank, and \cref{thm:rank-transfer} turns closeness of $P_{m,n}$ to a
symmetric form into a bound on the partition rank of $\Delta_{m+1,n}$. A bias computation in the proof of
\cref{thm:even} shows that this partition rank grows with $n$. Throughout, $V=\Ftwo^n$ is the space of functions
$\nset n\to\Ftwo$, so a point of $V^k$ is a family $x=(x_l)_{l<k}$ with $x_l(u)\in\Ftwo$ for $u\in\nset n$.

\begin{definition}\label{def:even-forms}
Let $n\in\N$ and $V=\Ftwo^n$.
\begin{enumerate}[label=(\alph*)]
\item For $k\in\N$ the \emph{diagonal form} $\Delta_{k,n}$ is the $k$-linear form on $V$ with
$\Delta_{k,n}(v)=\sum_{u<n}\prod_{j<k}v_j(u)$ for $v\in V^k$.
\item For $m\in\N$, $x\in V^{2m+2}$, $J\subseteq\nset{2m+2}$ and $a,b\in\nset n$, put
$\Pi_J(x;a,b)=\prod_{l<2m+2}x_l(c_l)$ with $c_l=a$ if $l\in J$ and $c_l=b$ if $l\notin J$.
\item $\mathcal L_n=\{(a,b)\in\nset n\times\nset n:a<b\}$. For $m\in\N$ and $i,j\in\nset{2m+2}$, $\mathcal A_{m,j}$ is
the set of $J\subseteq\nset{2m+2}$ with $\card J=m+1$ and $j\notin J$, and $\mathcal S_{m,i,j}$ the set of
$J\subseteq\nset{2m+2}$ with $\card J=m+1$, $i\in J$ and $j\notin J$. Where $m$ is fixed we write $\mathcal A_j$ and
$\mathcal S_{i,j}$.
\item For $m,n\in\N$, $P_{m,n}$ is the $(2m+2)$-linear form on $V$ with
$P_{m,n}(x)=\sum_{(a,b)\in\mathcal L_n}\sum_{J\in\mathcal A_{m,\lpos m}}\Pi_J(x;a,b)$.
\end{enumerate}
\end{definition}
% Lean: diagonalForm, diagonalForm_apply, pairProd, ltPairs, avoiding, separating, evenPrimitive, evenPrimitive_apply, weightedSum, monomialSum, monomialSum_apply (B0117/EvenOrder.lean)

Naslund proves that a diagonal tensor $\sum_{a\in A}c_a\delta_a(x_1)\cdots\delta_a(x_k)$ in $k\ge2$ variables with all
$c_a\ne0$ has partition rank exactly $\card A$ over every field \cite[Lemma~11, pp.~6--8]{Naslund2020}.

\begin{lemma}\label{lem:even-form}
Let $m,n\in\N$, $V=\Ftwo^n$, $d=2m+2$ and $\ell=\lpos m$.
\begin{enumerate}[label=(\alph*)]
\item For $k\in\N$, $\Delta_{k,n}(v\circ\pi)=\Delta_{k,n}(v)$ for every $v\in V^k$ and $\pi\in\Sym(\nset k)$.
\item For $x\in V^d$, $J\subseteq\nset d$, $a,b\in\nset n$ and $\pi\in\Sym(\nset d)$:
$\Pi_J(x\circ\pi;a,b)=\Pi_{\pi(J)}(x;a,b)$, $\Pi_J(x;b,a)=\Pi_{\cmpl J}(x;a,b)$,
$\Pi_J(x;a,a)=\prod_{l<d}x_l(a)$, and $\bigl(\prod_{l\in J}x_l(a)\bigr)\bigl(\prod_{l\in\cmpl J}x_l(b)\bigr)=\Pi_J(x;a,b)$.
\item If $\card J=m+1$, then $\blk{\Delta_{m+1,n}}J(x)=\sum_{a<n}\prod_{l\in J}x_l(a)$ and
$\blk{\Delta_{m+1,n}}J(x)\,\blk{\Delta_{m+1,n}}{\cmpl J}(x)=\sum_{a<n}\sum_{b<n}\Pi_J(x;a,b)$.
\item For $g\colon\nset n\times\nset n\to\Ftwo$,
$\sum_a\sum_bg(a,b)=\sum_{(a,b)\in\mathcal L_n}\bigl(g(a,b)+g(b,a)\bigr)+\sum_ag(a,a)$.
\item $\mathcal S_{i,i}=\emptyset$ for every $i$. If $i\ne\ell$, then $\card{\mathcal S_{i,\ell}}=\binom{2m}m$; for
every $i$, $\card{\mathcal S_{i,\ell}}\le\binom{2m}m$; and if $m\ge1$, then $\card{\mathcal S_{i,\ell}}=0$ in $\Ftwo$.
\item For every field $K$, vector space $V'$ over $K$, $(m+1)$-linear form $\sigma$ on $V'$ and $i,j\in\nset d$,
$\TB_\sigma(i,j)(h)=\sum_{J\in\mathcal S_{i,j}}\blk\sigma J(h)\,\blk\sigma{\cmpl J}(h)$ for every $h$, and
$\rk(\TB_\sigma(i,\ell))\le\binom{2m}m$.
\item If $m\ge1$, then for every $\pi\in\Sym(\nset d)$ and $x\in V^d$,
$P_{m,n}(x)+P_{m,n}(x\circ\pi)=\TB_{\Delta_{m+1,n}}(\pi(\ell),\ell)(x)$.
\end{enumerate}
\end{lemma}
% Lean: diagonalForm_comp_perm, pairProd_comp_perm, pairProd_swap, pairProd_self, prod_mul_prod_compl_eq_pairProd, blockVal_diagonalForm, twoBlockProduct_diagonalForm, sum_sum_eq_ltPairs, separating_self, card_separating_of_ne, card_separating_le, card_separating_cast, twoBlockSum_eq_separating, twoBlockSum_decompOn, evenPrimitive_add_comp (B0117/EvenOrder.lean)

\begin{proof}
(a) $\prod_{j<k}v_{\pi(j)}(u)=\prod_{j<k}v_j(u)$ for every $u$, by reindexing the product along $\pi$.

(b) Reindexing the product along $\pi$, $\Pi_J(x\circ\pi;a,b)=\prod_lx_{\pi(l)}(c_l)=\prod_{l'}x_{l'}(c_{\pi^{-1}(l')})$,
and $\pi^{-1}(l')\in J$ holds exactly if $l'\in\pi(J)$. Exchanging $a$ and $b$ exchanges the roles of $J$ and
$\cmpl J$. For $a=b$ every factor is $x_l(a)$. The last identity splits the product over $\nset d$ into the products
over $J$ and over $\cmpl J$.

(c) By \cref{def:twoblock},
$\blk{\Delta_{m+1,n}}J(x)=\Delta_{m+1,n}(\rst xJ)=\sum_a\prod_{k<m+1}x_{\enum J(k)}(a)=\sum_a\prod_{l\in J}x_l(a)$,
since $\enum J$ is a bijection from $\nset{m+1}$ onto $J$. The same holds for $\cmpl J$, which also has $m+1$
elements (\cref{lem:twoblock-cocycles}(d)); multiplying the two sums and using (b) gives the second identity.

(d) Split $\nset n\times\nset n$ into the diagonal, the pairs $(a,b)$ with $a<b$ and those with $b<a$; the map
$(a,b)\mapsto(b,a)$ maps the last part onto $\mathcal L_n$.

(e) No $J$ satisfies $i\in J$ and $i\notin J$. Let $i\ne\ell$ and $R=\nset d\setminus\{i,\ell\}$, a set of $2m$
elements. The maps $J\mapsto J\setminus\{i\}$ and $J'\mapsto J'\cup\{i\}$ are inverse bijections between
$\mathcal S_{i,\ell}$ and the set of $m$-element subsets of $R$, so $\card{\mathcal S_{i,\ell}}=\binom{2m}m$. The bound
follows from these two cases. Finally, for $m\ge1$, Pascal's rule and the symmetry of binomial coefficients give
$\binom{2m}m=\binom{2m-1}{m-1}+\binom{2m-1}m=2\binom{2m-1}{m-1}$; so $\card{\mathcal S_{i,\ell}}$ is $0$ or even, hence
$0$ in $\Ftwo$.

(f) The first identity is \cref{def:twoblock} with the index set written as $\mathcal S_{i,j}$. The terms
$t^\sigma_J$, $J\in\mathcal S_{i,\ell}$, are valid on $\nset d$ with two blocks and $t^\sigma_J(h)$ is the summand at $J$
(\cref{lem:twoblock-cocycles}(d)); there are at most $\binom{2m}m$ of them by (e).

(g) Write $j=\pi(\ell)$. First, by \cref{def:even-forms}(d) and (b),
\[
P_{m,n}(x\circ\pi)=\sum_{(a,b)\in\mathcal L_n}\sum_{J\in\mathcal A_\ell}\Pi_{\pi(J)}(x;a,b)
=\sum_{(a,b)\in\mathcal L_n}\sum_{J\in\mathcal A_j}\Pi_J(x;a,b),
\]
since $J\mapsto\pi(J)$ is a bijection from $\mathcal A_\ell$ onto $\mathcal A_j$ with inverse $J\mapsto\pi^{-1}(J)$.
Second, fix $(a,b)$ and write $\Pi_J$ for $\Pi_J(x;a,b)$. Splitting $\mathcal A_\ell$ according to whether $j\in J$
and $\mathcal A_j$ according to whether $\ell\in J$ gives
$\mathcal A_\ell=\mathcal S_{j,\ell}\sqcup(\mathcal A_\ell\cap\mathcal A_j)$ and
$\mathcal A_j=\mathcal S_{\ell,j}\sqcup(\mathcal A_\ell\cap\mathcal A_j)$. The sums over $\mathcal A_\ell\cap\mathcal A_j$
occur twice and cancel, as $\chr\Ftwo=2$, and $J\mapsto\cmpl J$ is a bijection from $\mathcal S_{\ell,j}$ onto
$\mathcal S_{j,\ell}$. Hence
\[
\sum_{J\in\mathcal A_\ell}\Pi_J+\sum_{J\in\mathcal A_j}\Pi_J=\sum_{J\in\mathcal S_{j,\ell}}\bigl(\Pi_J+\Pi_{\cmpl J}\bigr).
\]
Third, by (f), (c), (d) and (b), with $\Pi_J(x;b,a)=\Pi_{\cmpl J}(x;a,b)$ and $\Pi_J(x;a,a)=\prod_lx_l(a)$,
\[
\TB_{\Delta_{m+1,n}}(j,\ell)(x)=\sum_{J\in\mathcal S_{j,\ell}}\Bigl(\sum_{(a,b)\in\mathcal L_n}
\bigl(\Pi_J(x;a,b)+\Pi_{\cmpl J}(x;a,b)\bigr)+\sum_a\prod_lx_l(a)\Bigr),
\]
and after exchanging the sums over $J$ and $(a,b)$ the last part is $\card{\mathcal S_{j,\ell}}\sum_a\prod_lx_l(a)$,
which is $0$ by (e) since $m\ge1$. Adding the first identity to the definition of $P_{m,n}(x)$ and inserting the
second gives $P_{m,n}(x)+P_{m,n}(x\circ\pi)=\TB_{\Delta_{m+1,n}}(j,\ell)(x)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:even}]
Let $k\ge4$ be even and write $k=2m+2$; then $m\ge1$. Let $C_0$ be the constant of \cref{thm:rank-transfer} for $m$,
and $C$ a constant with $2^m(\pB{C_0}x+1)\le\pB Cx$ for every $x\in\N$ (\cref{sec:defs-bounds}). Let $n\in\N$ and
$T=P_{m,n}$, a $k$-linear form on $V=\Ftwo^n$. Write $\Delta=\Delta_{m+1,n}$, $\ell=\lpos m$, $p=\ppos m$ and
$\tau=\swap p\ell$. For $a\in\Ftwo$ let $(-1)^a\in\Z$ be $1$ if $a=0$ and $-1$ if $a=1$; then
$(-1)^{a+b}=(-1)^a(-1)^b$.

The defects. We have $k-2=2m$ and $k/2-1=m$. For $\pi\in\Sym(\nset k)$, since $\chr\Ftwo=2$,
$T(h)-T(h\circ\pi)=T(h)+T(h\circ\pi)=\TB_\Delta(\pi(\ell),\ell)(h)$ by \cref{lem:even-form}(g), and
$\rk(\TB_\Delta(\pi(\ell),\ell))\le\binom{2m}m$ by \cref{lem:even-form}(f). By
\cref{lem:rank-transport}\ref{lem:rank-transport:rank-conv-d}, $\prk(T-T\circ\pi)\le\binom{2m}m=\binom{k-2}{k/2-1}$.

The distance. Let $S$ be a symmetric $k$-linear form and $D\in\N$ with $\prk(T-S)\le D$. The form $\Delta$ is
symmetric by \cref{lem:even-form}(a). If $\pi(\ell)=\ell$, then $T(h)+T(h\circ\pi)=\TB_\Delta(\ell,\ell)(h)=0$
(\cref{lem:even-form}(g), (e)), so $T(h\circ\pi)=T(h)$. Hence $\beta=T-S$ is symmetric in its first $2m+1$
variables. As $\tau(\ell)=p$ and $\TB_\Delta=\TB_\Delta(p,\ell)$,
\[
\beta(h)+\beta(h\circ\tau)=T(h)+T(h\circ\tau)-S(h)-S(h\circ\tau)=\TB_\Delta(h)-2S(h)=\TB_\Delta(h).
\]
\Cref{thm:rank-transfer} gives $\prk\Delta\le s$ with $s=\pB{C_0}D$.

The bias. For $j\in\N$ and a $(j+1)$-linear form $T'$ on $V$ with $\prk T'\le s$,
\begin{equation}\label{eq:evenorder-bias}
2^{n(j+1)}\le2^s\sum_{x\in V^{j+1}}(-1)^{T'(x)}\quad\text{in }\Z.
\end{equation}
Write $T'(x)=\sum_{t<s}a_t(\res x{A_t})\,b_t(\res x{\cmpl{A_t}})$ as in \cref{def:prk}, and let $g_t$ be the one of
the two factors whose block $S_t$ does not contain $j$, read as a function on $V^{j+1}$; so $S_t\subseteq\nset j$ is
nonempty and $g_t$ is multilinear on $S_t$. First, for nonempty sets $S_t\subseteq\nset j$ and functions $f_t$ on
$V^j$ multilinear on $S_t$, $t\in\iota$, the set of common zeros of the $f_t$ in $V^j$ has at least
$2^{nj-\card\iota}$ elements. This holds for $j=0$, where $\iota=\emptyset$. For $j\ge1$ write a point of $V^j$ as
$(y,v)$ with $y\in V^{j-1}$ and $v\in V$; the $f_t$ with $j-1\notin S_t$ do not depend on $v$, and by induction they
have at least $2^{n(j-1)-\card N}$ common zeros $y$, where $N$ is the set of these $t$; for each such $y$ the
other $f_t$ are linear in $v$, and $\card\iota-\card N$ linear equations on $V$ have at least
$2^{n-\card\iota+\card N}$ common solutions, since each equation at most halves the number of solutions. Second,
for $x'\in V^j$ the map $v\mapsto T'(x',v)$ is linear, so $\sum_{v\in V}(-1)^{T'(x',v)}$ is $2^n$ if this map
vanishes and $0$ otherwise; it vanishes if $g_t(x',0)=0$ for all $t$, since $g_t(x',v)=g_t(x',0)$. With the first
point applied to the functions $x'\mapsto g_t(x',0)$ this gives
$\sum_x(-1)^{T'(x)}\ge2^n\cdot2^{nj-s}$, which is \eqref{eq:evenorder-bias}. This is the inequality between
analytic rank and partition rank of \cite[Theorem~1.7(i), p.~5]{Lovett2019}.
% Lean: pow_le_bias, pow_le_card_common_zeros, pow_le_card_kernel, card_le_two_mul_card_filter, sum_signTwo_linear, sum_snoc, card_filter_snoc, isMultilinearOn_snoc, snoc_eq_of_last_notMem, lastLinear, signTwo, zmod_two_cases, signTwo_add_one (B0117/Bias.lean)

The diagonal sum. For every $k'\in\N$, $\sum_{x\in V^{k'}}(-1)^{\Delta_{k',n}(x)}=(2^{k'}-2)^n$. Indeed
$(-1)^{\Delta_{k',n}(x)}=\prod_{u<n}(-1)^{\prod_jx_j(u)}$; reindexing by $y_u=(x_j(u))_{j<k'}\in\Ftwo^{k'}$, a bijection
between $V^{k'}$ and $(\Ftwo^{k'})^n$, the sum factorises as $\bigl(\sum_{z\in\Ftwo^{k'}}(-1)^{\prod_jz_j}\bigr)^n$, and
the inner sum is $2^{k'}-2$, since exactly one $z$ has $\prod_jz_j=1$.
% Lean: sum_signTwo_diagonalForm, sum_signTwo_prod, signTwo_prod_eq, signTwo_sum, signTwo_add (B0117/EvenOrder.lean)

By \eqref{eq:evenorder-bias} with $j=m$ and $T'=\Delta$, and the diagonal sum with $k'=m+1$,
$2^{n(m+1)}\le2^s(2^{m+1}-2)^n$. Dividing by $2^n$ gives $M^n\le2^s(M-1)^n$ with $M=2^m\ge2$. Write $M=a+1$. By the
binomial theorem $(a+1)^{a+1}\ge a^{a+1}+(a+1)a^a\ge2a^{a+1}$. If $n\ge M(s+1)$, raising this to the power $s+1$
and multiplying by $a^{n-M(s+1)}\le(a+1)^{n-M(s+1)}$ gives $2^{s+1}a^n\le(a+1)^n\le2^sa^n$, which is impossible
as $a\ge1$. Hence $n<2^m(s+1)\le\pB CD=C(1+D)^C$.
% Lean: two_mul_pow_self_le, lt_of_pow_le_two_pow_mul (B0117/EvenOrder.lean)
\end{proof}

The same two facts bound the partition rank of every diagonal form from below: if $e\ge2$, $n,s\in\N$ and
$\prk\Delta_{e,n}\le s$ over $\Ftwo$, then $n\bigl(-\log_2(1-2^{1-e})\bigr)\le s$ in $\mathbb R$. Indeed
\eqref{eq:evenorder-bias} with $j=e-1$ and the diagonal sum with $k'=e$ give $2^{ne}\le2^s(2^e-2)^n$; dividing by
$2^{ne}$ and taking logarithms to the base $2$ gives the claim.
% Lean: diagonal_rank_log (P0038/Diagonal.lean), pow_le_bias (B0117/Bias.lean), sum_signTwo_diagonalForm (B0117/EvenOrder.lean)

\begin{corollary}\label{cor:sharp}
Let $k\ge4$ be even.
\begin{enumerate}[label=(\alph*)]
\item There is no $C\in\N$ such that for every $n\in\N$ and every $k$-linear form $T$ on $\Ftwo^n$ with
$\prk(T-T\circ\pi)\le\binom{k-2}{k/2-1}$ for every $\pi\in\Sym(\nset k)$ there is a symmetric $k$-linear form $S$
on $\Ftwo^n$ with $\prk(T-S)\le C$.
\item There is $C\in\N$ with $C\ge1$ such that for every $n\in\N$ there is a $k$-linear form $T$ on $\Ftwo^n$ with
$\prk(T-T\circ\pi)\le\binom{k-2}{k/2-1}$ for every $\pi\in\Sym(\nset k)$ and with
$(n/C)^{1/C}-1\le D$, in $\mathbb R$, for every symmetric $k$-linear form $S$ on $\Ftwo^n$ and every $D\in\N$ with
$\prk(T-S)\le D$.
\end{enumerate}
\end{corollary}
% Lean: cor_no_uniform_constant, cor_distance_lower_bound (P0038/Symmetry.lean)

\begin{proof}
(a) Suppose $C'$ were such a constant, and let $C$ be the constant of \cref{thm:even} for $k$. Take
$n=C(1+C')^C+1$ and the form $T$ of \cref{thm:even} for this $n$. By hypothesis there is a symmetric $S$ with
$\prk(T-S)\le C'$, and \cref{thm:even} gives $n\le C(1+C')^C$, which is false.

(b) Let $C_0$ be the constant of \cref{thm:even} for $k$ and $C=C_0+1$. For $n\in\N$ take the form $T$ of
\cref{thm:even}. If $S$ is symmetric and $\prk(T-S)\le D$, then $n\le C_0(1+D)^{C_0}\le C(1+D)^C$, so
$n/C\le(1+D)^C$, and taking $C$-th roots of these nonnegative reals gives $(n/C)^{1/C}\le1+D$.
\end{proof}

%% file: leanmap.tex
\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:approx}] \path{R0278}, \path{Statements.ApproximateSymmetrisation}, \path{Statements.PartitionRankLE}, \path{approximateSymmetrisation}, \path{thm_approximate_symmetrisation}, in \path{B0117/Verify.lean}, \path{B0117/Statements/Main.lean}, \path{B0055/Statements/Main.lean}, \path{B0117/PairStep.lean}, \path{P0038/Theorems.lean}
\item[\cref{thm:even}] \path{R0279}, \path{Statements.EvenOrderCounterexamples}, \path{Statements.PartitionRankLE}, \path{evenOrderCounterexamples}, \path{thm_even_order_counterexamples}, in \path{B0117/Verify.lean}, \path{B0117/Statements/Main.lean}, \path{B0055/Statements/Main.lean}, \path{B0117/EvenOrder.lean}, \path{P0038/Theorems.lean}
\item[\cref{thm:twoblock}] \path{R0280}, \path{Statements.TwoBlockObstruction}, \path{Statements.twoBlock}, \path{Statements.lastPos}, \path{Statements.penultPos}, \path{Statements.PartitionRankLE}, \path{Statements.blockVal}, \path{twoBlockObstruction}, \path{thm_two_block_obstruction}, in \path{B0117/Verify.lean}, \path{B0117/Statements/Main.lean}, \path{B0055/Statements/Main.lean}, \path{B0117/Obstruction.lean}, \path{P0038/Theorems.lean}
\item[\cref{def:multilinear-on}] \path{IsMultilinearOn}, \path{IsSymmetricOn}, in \path{B0055/Forms.lean}
\item[\cref{def:prk}] \path{Statements.PartitionRankLE}, in \path{B0055/Statements/Main.lean}
\item[\cref{def:twoblock}] \path{Statements.blockVal}, \path{blockEval}, \path{Statements.lastPos}, \path{Statements.penultPos}, \path{Statements.twoBlock}, \path{twoBlockSum}, \path{IsTwoBlockCocycle}, \path{mixedTwoBlockSum}, in \path{B0055/Statements/Main.lean}, \path{B0055/Forms.lean}, \path{B0117/Statements/Main.lean}, \path{B0117/TwoBlockSum.lean}, \path{B0117/Obstruction.lean}
\item[\cref{def:partition}] \path{IsPartition}, \path{weight}, in \path{B0055/Partition.lean}
\item[\cref{def:term}] \path{Term}, \path{Term.eval}, \path{Term.IsValid}, in \path{B0055/Terms.lean}
\item[\cref{def:decomp}] \path{DecompOn}, \path{IsExpansion}, in \path{B0055/Terms.lean}, \path{B0055/Symmetrise.lean}
\item[\cref{def:term-surgery}] \path{Term.slice}, \path{Term.replace}, \path{Term.perm}, \path{Term.cofactor}, in \path{B0055/Terms.lean}, \path{B0117/SliceBasis.lean}
\item[\cref{def:uptorank}] \path{IsPartiallySymmetricUpToRank}, \path{IsSymmetricUpToRank}, in \path{B0117/PartialSliceBasis.lean}, \path{B0117/SymmetricUpToRank.lean}
\item[\cref{def:slice-property}] \path{HasPartialSliceProperty}, \path{HasPartiallySymmetricFactor}, \path{HasSliceProperty}, \path{HasSymmetricBlock}, in \path{B0117/PartialSliceSymmetrisation.lean}, \path{B0117/SliceSymmetrisation.lean}
\item[\cref{lem:span-reps}] \path{exists_span_reps}, in \path{B0055/SpanReps.lean}
\item[\cref{lem:generators}] \path{exists_generators}, in \path{B0055/Cancellation.lean}
\item[\cref{def:transport}] \path{transport}, \path{transportLinear}, \path{transportLinearSdiff}, \path{blockEvalSdiff}, in \path{B0055/Forms.lean}, \path{B0055/TopWeight.lean}, \path{B0117/PartialTransport.lean}, \path{B0117/PartialLabelling.lean}
\item[\cref{def:labelling}] \path{Form}, \path{Labelling}, \path{Labelling.supp}, \path{Labelling.permLabel}, \path{labelEval}, \path{labelEval_eq}, \path{labelEvalSdiff}, \path{labelEvalSdiff_eq}, in \path{B0055/SymProd.lean}, \path{B0117/PartialLabelling.lean}
\item[\cref{lem:rank-transport}] \path{transport_isMultilinearOn}, \path{transport_isSymmetricOn}, \path{blockEval_map_perm}, \path{IsMultilinearOn.exists_dual_of_singleton}, \path{IsMultilinearOn.prod}, \path{IsMultilinearOn.slice}, \path{IsMultilinearOn.comp_perm}, \path{IsSymmetricOn.slice}, \path{transportLinear_perm}, \path{decompOn_blockEval_transport}, \path{blockEval_linear}, \path{blockEval_sum_smul}, \path{labelEval_permLabel}, \path{prod_sum_eq_sum_labelling}, \path{labelEval_isMultilinearOn}, \path{Labelling.isPartition_permLabel}, \path{Labelling.permLabel_symm}, \path{Labelling.weight_supp_permLabel}, \path{decompOn_of_partitionRankLE}, \path{partitionRankLE_of_split}, \path{Term.exists_split}, \path{partitionRankLE_of_decompOn}, \path{isMultilinearOn_comp_extend}, \path{DecompOn.transport_univ}, \path{partitionRankLE_congr}, \path{partitionRankLE_mono}, \path{partitionRankLE_comp_perm}, \path{compPerm}, \path{compPerm_apply}, \path{partitionRankLE_zero_sub}, \path{isPartition_pair_of}, \path{decompOn_mul}, \path{IsMultilinearOn.mul_of_disjoint}, \path{decompOn_single}, \path{isMultilinearOn_mul_compl}, in \path{B0055/Forms.lean}, \path{B0055/TopWeight.lean}, \path{B0055/SymProd.lean}, \path{B0055/Labelled.lean}, \path{B0055/Terms.lean}, \path{B0117/PartitionRank.lean}, \path{B0117/Obstruction.lean}, \path{B0117/ProperStep.lean}, \path{B0117/SymmetrisationInduction.lean}, \path{B0117/SymmetricUpToRank.lean}, \path{B0117/SliceBasis.lean}, \path{B0117/MultilinearExtension.lean}
\item[\cref{def:projection-terms}] \path{Term.compLinear}, \path{partialComp}, in \path{B0117/PairStep.lean}, \path{B0117/Restriction.lean}
\item[\cref{lem:projection}] \path{exists_projection_of_duals}, \path{isMultilinearOn_dual_apply}, \path{isMultilinearOn_compLinearMap}, \path{sub_partialComp_succ}, \path{isMultilinearOn_update_partialComp}, \path{decompOn_sub_comp}, in \path{B0117/PairStep.lean}, \path{B0117/Restriction.lean}
\item[\cref{lem:upper-sets}] \path{orderEmbOfFin_notMem_iff}, \path{orderEmbOfFin_eq_of_lt}, \path{exists_perm_orderEmbOfFin_map}, \path{blockEval_map_perm_of_fix}, \path{blockEvalSdiff_isMultilinearOn}, \path{blockEvalSdiff_map_perm}, \path{transport_comp_perm_eq}, \path{transport_comp_perm_eq'}, \path{transport_orderEmbOfFin_isSymmetricOn}, \path{transportLinear_perm_of_fix}, \path{transportLinearSdiff_of_eq}, \path{transportLinearSdiff_of_ne}, \path{transportLinearSdiff_perm}, \path{decompOn_blockEval_transportSdiff}, \path{exists_upper_set_perm}, in \path{B0117/OrderEmbOfFin.lean}, \path{B0117/PartialLabelling.lean}, \path{B0117/PartialTransport.lean}, \path{B0117/ProperStep.lean}
\item[\cref{def:cocycle-form}] \path{IsCocycleForm}, \path{IsPartialCocycleForm}, in \path{B0117/Cocycle.lean}, \path{B0117/PartialCocycle.lean}
\item[\cref{lem:cocycle-calculus}] \path{comp_conj}, \path{perm_apply_inv}, \path{perm_inv_apply}, \path{IsCocycleForm.comp_eq}, \path{IsCocycleForm.comp_add_comp}, \path{IsCocycleForm.comp_add_comp_swap}, \path{IsCocycleForm.add}, \path{IsCocycleForm.const_mul}, \path{IsCocycleForm.sub}, \path{IsCocycleForm.zero}, \path{IsCocycleForm.sum}, \path{IsPartialCocycleForm.comp_eq}, \path{IsPartialCocycleForm.comp_add_comp}, \path{IsPartialCocycleForm.comp_add_comp_swap}, \path{IsPartialCocycleForm.add}, \path{IsPartialCocycleForm.const_mul}, \path{IsPartialCocycleForm.sub}, \path{IsPartialCocycleForm.zero}, in \path{B0117/Cocycle.lean}, \path{B0117/PartialCocycle.lean}
\item[\cref{lem:coboundary-cocycle}] \path{isCocycleForm_of_invariant}, \path{isPartialCocycleForm_of_invariant}, in \path{B0117/Cocycle.lean}, \path{B0117/PartialCocycle.lean}
\item[\cref{lem:twoblock-cocycle}] \path{twoBlockSum_comm_field}, \path{isCocycleForm_twoBlockSum}, \path{map_compl_perm}, \path{twoBlockSum_comp_perm}, \path{twoBlockSum_self}, \path{card_compl_half}, \path{blockVal_eq_blockEval}, in \path{P0038/TwoBlock.lean}, \path{B0117/Cocycle.lean}, \path{B0117/TwoBlockSum.lean}
\item[\cref{lem:labelled-cocycle}] \path{isPartialCocycleForm_sum_labelEvalSdiff}, in \path{B0117/TwoBlockPrimitive.lean}
\item[\cref{prop:one-block}] \path{symmetrise_block_slice}, \path{card_bound_cube}, \path{symmetrise_block_partial}, \path{Term.subset_or_mem_of_mem_replace}, in \path{B0117/SliceSymmetrisation.lean}, \path{B0117/PartialSliceSymmetrisation.lean}
\item[\cref{prop:all-levels}] \path{symmetrise_sets}, \path{symmetrise_sets_partial}, \path{symmetrise_blocks_slice}, \path{symmetrise_level_slice}, in \path{B0117/InnerSymmetrisation.lean}, \path{B0117/PartialSliceSymmetrisation.lean}, \path{B0117/SliceSymmetrisation.lean}
\item[\cref{def:orbit}] \path{orbitFixing}, \path{mem_orbitFixing}, in \path{B0117/PartialOrbitCorrection.lean}
\item[\cref{lem:slice-expansion}] \path{upToRank_slice}, \path{partiallySymmetricUpToRank_slice}, in \path{B0117/SliceBasis.lean}, \path{B0117/PartialSliceBasis.lean}
\item[\cref{lem:outer-moves}] \path{upToRank_comp_fix_sub}, \path{partiallySymmetricUpToRank_comp_fix_sub}, in \path{B0117/SliceBasis.lean}, \path{B0117/PartialSliceBasis.lean}
\item[\cref{prop:slice-coordinates}] \path{exists_slice_coordinates}, \path{exists_partial_slice_coordinates}, in \path{B0117/SliceBasis.lean}, \path{B0117/PartialSliceBasis.lean}
\item[\cref{lem:moved-slices}] \path{upToRank_mul_comp}, \path{partiallySymmetricUpToRank_mul_comp}, in \path{B0117/OrbitCorrection.lean}, \path{B0117/PartialOrbitCorrection.lean}
\item[\cref{prop:orbit-correction}] \path{exists_orbit_correction}, \path{map_eq_of_forall_mem}, \path{mem_iff_apply_mem_of_map_eq}, \path{swap_apply_mem}, \path{hasSymmetricBlock_perm}, \path{mem_iff_apply_mem_map}, \path{exists_partial_orbit_correction}, \path{map_one_perm}, \path{self_mem_orbitFixing}, \path{map_map_perm}, \path{map_mem_orbitFixing}, \path{hasPartiallySymmetricFactor_perm}, \path{not_subset_of_mem_perm}, in \path{B0117/OrbitCorrection.lean}, \path{B0117/PartialOrbitCorrection.lean}
\item[\cref{lem:block-removal-step}] \path{exists_slice_basis_block}, \path{fix_of_fix_subset}, \path{exists_block_removal_step}, \path{exists_span_reps}, \path{Term.cofactor_isMultilinearOn}, \path{Term.eval_piecewise_eq_cofactor}, \path{IsMultilinearOn.mul_of_disjoint}, \path{Term.eval_slice}, \path{Term.IsValid.slice}, \path{Term.two_le_card_slice}, \path{Term.eval_replace_eq}, \path{Term.IsValid.replace}, \path{Term.card_replace_ge}, \path{Term.weight_replace_lt}, \path{Term.withCoeff}, \path{Term.eval_withCoeff}, \path{IsPartition.ssubset_of_two_le}, \path{IsMultilinearOn.sum}, \path{IsMultilinearOn.const_mul}, \path{IsMultilinearOn.slice}, \path{piecewise_comp_perm}, \path{decompOn_mul}, \path{fix_swap}, in \path{B0117/BlockRemoval.lean}, \path{B0055/SpanReps.lean}, \path{B0117/SliceBasis.lean}, \path{B0055/Terms.lean}, \path{B0055/Partition.lean}, \path{B0055/Forms.lean}, \path{B0117/SymmetricUpToRank.lean}, \path{B0117/PartialCocycle.lean}
\item[\cref{prop:block-removal}] \path{exists_block_removal_sets}, \path{exists_block_removal_levels}, \path{exists_block_removal_step}, \path{IsPartition.ssubset_of_two_le}, in \path{B0117/BlockRemoval.lean}, \path{B0055/Partition.lean}
\item[\cref{thm:inner}] \path{inner_symmetrisation}, \path{polyBounded_inner_step}, \path{exists_level_symmetrisation}, \path{subset_map_of_fix}, \path{not_subset_map_of_fix}, \path{partial_inner_symmetrisation}, in \path{B0117/InnerSymmetrisation.lean}, \path{B0117/PartialInnerSymmetrisation.lean}
\item[\cref{lem:labelled-sums}] \path{sum_labelEval_comp_perm}, \path{sum_labelEval_isMultilinearOn}, \path{sum_labelEval_comp_of}, \path{decompOn_sum_labelEval}, \path{permLabel_swap_swap}, \path{sum_labelEval_comp_swap}, \path{labelEvalSdiff_isMultilinearOn}, \path{labelEvalSdiff_permLabel}, \path{sum_labelEvalSdiff_comp_perm}, \path{sum_labelEvalSdiff_isMultilinearOn}, \path{decompOn_sum_labelEvalSdiff}, \path{sum_labelEvalSdiff_comp_swap}, \path{sum_labelEvalSdiff_comp_perm_eq}, in \path{B0117/Labelling.lean}, \path{B0117/CocycleReduction.lean}, \path{B0117/CocycleStep.lean}, \path{B0117/PartialLabelling.lean}, \path{B0117/PartialCocycleReduction.lean}, \path{B0117/PartialCocycleStep.lean}, \path{B0117/TwoBlockPrimitive.lean}
\item[\cref{prop:top-coefficients}] \path{exists_top_coefficients}, \path{blockEval_isMultilinearOn}, \path{blockEval_transport}, \path{transportLinear_of_card}, \path{transportLinear_of_card_ne}, \path{image_map_image_map_symm}, \path{prod_ite_mem}, \path{weight_image_map}, \path{Labelling.supp_permLabel}, in \path{B0117/CocycleTop.lean}, \path{B0055/Forms.lean}, \path{B0055/TopWeight.lean}, \path{B0055/Partition.lean}, \path{B0055/SymProd.lean}
\item[\cref{prop:top-coefficients-partial}] \path{exists_partial_top_coefficients}, \path{blockEval_transport}, \path{transportLinear_of_card}, \path{transportLinear_of_card_ne}, \path{image_map_image_map_symm}, \path{prod_ite_mem}, \path{weight_image_map}, \path{Labelling.supp_permLabel}, in \path{B0117/PartialCocycleTop.lean}, \path{B0055/Forms.lean}, \path{B0055/TopWeight.lean}, \path{B0055/Partition.lean}, \path{B0055/SymProd.lean}
\item[\cref{prop:top-weight-relations}] \path{exists_top_weight_reduction_of_relations}, \path{blockEval_isMultilinearOn}, \path{blockEval_transport}, \path{transportLinear_of_card}, \path{transportLinear_of_card_ne}, \path{image_map_image_map_symm}, \path{prod_ite_mem}, \path{weight_image_map}, \path{Labelling.supp_permLabel}, in \path{B0117/TopWeight.lean}, \path{B0055/Forms.lean}, \path{B0055/TopWeight.lean}, \path{B0055/Partition.lean}, \path{B0055/SymProd.lean}
\item[\cref{def:balanced}] \path{IsBalancedLabelling}, \path{IsBalancedLabellingOn}, in \path{B0117/LabelCocycles.lean}, \path{B0117/PartialLabelCocycles.lean}
\item[\cref{lem:stabiliser-factors}] \path{Labelling.permLabel_inv_of_eq}, \path{Labelling.permLabel_mul_of_eq}, \path{Labelling.apply_map_of_permLabel_eq}, \path{Labelling.mem_supp_map_of_permLabel_eq}, \path{Labelling.permLabel_eq_self_of_maps}, \path{exists_fixing_factors}, \path{exists_fixing_factors_of_map_eq}, \path{fix_of_restrict}, \path{exists_fixing_factors_on}, \path{exists_fixing_factors_on_of_map_eq}, \path{map_eq_or_of_balanced}, \path{exists_perm_restrict}, in \path{B0117/LabelCocycles.lean}, \path{B0117/PartialLabelCocycles.lean}, \path{B0117/OrbitCorrection.lean}
\item[\cref{lem:stabiliser-vanishing}] \path{labelCocycle_self}, \path{labelCocycle_apply_eq_zero_of_fix}, \path{labelCocycle_apply_eq_zero}, \path{labelCocycle_apply_eq_zero_of_map_eq}, \path{labelCocycle_apply_eq_zero_of_two_ne_zero}, \path{labelCocycle_stabilizer_permLabel}, \path{labelCocycle_self_on}, \path{labelCocycle_apply_eq_zero_of_fix_on}, \path{labelCocycle_apply_eq_zero_of_factors_on}, \path{labelCocycle_stabilizer_permLabel_on}, \path{labelCocycle_apply_eq_zero_of_two_ne_zero_on}, \path{perm_mem_of_fix}, \path{fix_mul}, \path{fix_inv}, in \path{B0117/LabelCocycles.lean}, \path{B0117/PartialLabelCocycles.lean}, \path{B0117/PartialCocycle.lean}
\item[\cref{lem:primitive}] \path{exists_cocycle_primitive}, \path{exists_cocycle_primitive_on}, in \path{B0117/LabelCocycles.lean}, \path{B0117/PartialLabelCocycles.lean}
\item[\cref{prop:top-step}] \path{exists_cocycle_top_step}, \path{permLabel_swap_swap}, \path{sum_labelEval_comp_swap}, \path{exists_perm_pair}, \path{exists_perm_triple}, \path{Labelling.isPartition_permLabel}, \path{Labelling.supp_permLabel}, \path{exists_partial_cocycle_top_step}, \path{sum_labelEvalSdiff_comp_swap}, \path{exists_perm_fix_triple}, \path{exists_perm_fix_pair}, \path{subset_map_of_fix}, in \path{B0117/CocycleStep.lean}, \path{B0117/Cocycle.lean}, \path{B0055/SymProd.lean}, \path{B0117/PartialCocycleStep.lean}, \path{B0117/PartialCocycle.lean}, \path{B0117/PartialSliceBasis.lean}, \path{B0117/PartialInnerSymmetrisation.lean}
\item[\cref{prop:top-step-pair}] \path{exists_pair_top_step}, \path{card_inter_le_one_of_pair}, \path{perm_eq_one_of_card_le_one}, \path{sum_labelEvalSdiff_comp_swap}, \path{permLabel_swap_swap}, in \path{B0117/PairStep.lean}, \path{B0117/PartialInnerSymmetrisation.lean}, \path{B0117/PartialCocycleStep.lean}, \path{B0117/CocycleStep.lean}
\item[\cref{lem:balanced-twoblock}] \path{formOfSize}, \path{blockEval_formOfSize}, \path{formOfSize_isMultilinearOn}, \path{formOfSize_isSymmetricOn}, \path{exists_balanced_block}, \path{labelEval_ofFun_pair}, \path{exists_perm_fix_two_map}, \path{sum_balanced_labelling}, \path{exists_twoBlockSum}, \path{IsMultilinearOn.toMultilinearMapUniv}, \path{IsMultilinearOn.toMultilinearMapUniv_apply}, \path{exists_set_mem_notMem}, \path{map_compl_perm}, \path{card_compl_half}, \path{blockVal_eq_blockEval}, in \path{B0117/TwoBlockLabelling.lean}, \path{B0117/OrbitCorrection.lean}, \path{B0117/TwoBlockSum.lean}
\item[\cref{prop:split-coboundary}] \path{transportedForm}, \path{exists_ne_ne_of_three}, \path{transportedForm_add}, \path{transportedForm_comp_perm}, \path{transportedForm_eq}, \path{transportedForm_eq_zero}, \path{image_comp_perm_of_fix}, \path{exists_invariant_coboundary}, \path{IsPartialCocycleForm.comp_eq}, \path{IsPartialCocycleForm.comp_add_comp}, \path{IsPartialCocycleForm.comp_add_comp_swap}, \path{exists_perm_fix_pair}, \path{multilinearExtension}, \path{multilinearExtension_basis}, \path{multilinearExtension_isMultilinearOn}, \path{eq_of_basis}, \path{isMultilinearOn_mul_compl}, \path{decompOn_mul}, in \path{B0117/Coboundary.lean}, \path{B0117/PartialCocycle.lean}, \path{B0117/PartialSliceBasis.lean}, \path{B0117/MultilinearExtension.lean}, \path{B0117/SymmetricUpToRank.lean}
\item[\cref{prop:remainder-partial}] \path{isPartition_filter_subset}, \path{exists_split_labelEvalSdiff}, \path{exists_primitive_of_twoBlock}, \path{isPartialCocycleForm_sum_labelEvalSdiff}, \path{blockEvalSdiff_isMultilinearOn}, in \path{B0117/TwoBlockPrimitive.lean}, \path{B0117/PartialLabelling.lean}
\item[\cref{thm:cocycle-reduction}] \path{cocycle_reduction}, \path{isMultilinearOn_twoBlockSum}, \path{weight_of_isBalancedLabelling}, \path{polyBounded_reduction_steps}, \path{sum_labelEval_comp_of}, \path{decompOn_sum_labelEval}, \path{sum_labelEval_isMultilinearOn}, \path{polyBound_add}, \path{polyBound_comp}, \path{polyBound_mono}, \path{cocycle_reduction_of_two_ne_zero}, \path{partial_cocycle_reduction}, \path{polyBounded_partial_reduction_step}, \path{decompOn_sum_labelEvalSdiff}, \path{sum_labelEvalSdiff_isMultilinearOn}, \path{sum_labelEvalSdiff_comp_perm}, \path{blockEvalSdiff_isMultilinearOn}, \path{pair_cocycle_reduction}, \path{polyBounded_pair_step}, \path{IsMultilinearOn.comp_linearMap}, \path{Term.IsValid.compLinear}, \path{DecompOn.comp_linearMap}, \path{IsMultilinearOn.exists_dual_of_singleton}, in \path{B0117/CocycleReduction.lean}, \path{B0117/Labelling.lean}, \path{B0055/Bounds.lean}, \path{B0117/SymmetricUniv.lean}, \path{B0117/PartialCocycleReduction.lean}, \path{B0117/PartialLabelling.lean}, \path{B0117/PairStep.lean}, \path{B0055/Forms.lean}
\item[\cref{cor:cocycle-reduction-prk}] \path{cor_cocycle_reduction}, in \path{P0038/TwoBlock.lean}
\item[\cref{thm:transposition}] \path{TranspositionStep}, \path{ProperCharTwoTranspositionStep}, \path{ProperModularTranspositionStep}, \path{transpositionStep_univ}, \path{exists_symmetric_of_card_cast_eq_zero}, \path{properCharTwoTranspositionStep}, \path{properModularTranspositionStep_of_charTwo}, \path{transpositionStep_of_modular}, in \path{B0117/SymmetrisationInduction.lean}, \path{B0117/ProperStep.lean}, \path{B0117/ModularCase.lean}, \path{B0117/TranspositionStepUniv.lean}, \path{B0117/PairStep.lean}
\item[\cref{prop:induction}] \path{approximateSymmetrisation_of_step}, \path{TranspositionStep}, \path{symmetrisationBound}, \path{isSymmetricOn_singleton}, \path{partitionRankLE_zero_sub}, \path{decompOn_of_partitionRankLE}, \path{partitionRankLE_of_decompOn}, \path{polyBound_add}, \path{polyBound_comp}, \path{polyBound_mono}, \path{le_polyBound_one}, \path{fix_swap}, in \path{B0117/SymmetrisationInduction.lean}, \path{B0055/Terms.lean}, \path{B0117/PartitionRank.lean}, \path{B0055/Bounds.lean}, \path{B0117/Basic.lean}, \path{B0117/PartialCocycle.lean}
\item[\cref{def:twoblock-term}] \path{twoBlockTerm}, in \path{B0117/TwoBlockSum.lean}
\item[\cref{lem:twoblock-cocycles}] \path{penultPos_ne_lastPos}, \path{twoBlock_eq_twoBlockSum}, \path{isTwoBlockCocycle_of_twoBlock}, \path{IsTwoBlockCocycle.sub}, \path{IsTwoBlockCocycle.comp_perm}, \path{card_compl_half}, \path{twoBlockTerm_isValid}, \path{twoBlockTerm_weight}, \path{twoBlockTerm_eval}, \path{twoBlockSum_relation}, \path{map_perm_eq_self}, \path{twoBlockProduct_comp_perm}, \path{IsTwoBlockCocycle.sliceProperty}, \path{blockEval_isMultilinearOn}, \path{isPartition_pair}, \path{Term.IsValid.isMultilinearOn}, in \path{B0117/TwoBlockSum.lean}, \path{B0055/Forms.lean}, \path{B0055/Terms.lean}
\item[\cref{prop:weight-reduction}] \path{polyBounded_twoBlock_step}, \path{twoBlock_step}, \path{twoBlock_reduce}, in \path{B0117/TwoBlock.lean}
\item[\cref{def:block-swap}] \path{blockSwap}, \path{blockSwap_val}, \path{blockSwap_involutive}, in \path{B0117/TwoBlock.lean}
\item[\cref{prop:read-sigma}] \path{transport_blockEval}, \path{polyBounded_twoBlock_final}, \path{twoBlock_final}, \path{Term.withCoeff}, \path{Term.IsValid.withCoeff}, \path{Term.IsValid.perm_univ}, \path{transportLinear_of_card}, \path{transportLinear_of_card_ne}, in \path{B0117/TwoBlock.lean}, \path{B0055/Terms.lean}, \path{B0055/TopWeight.lean}
\item[\cref{thm:rank-transfer}] \path{partitionRankLE_of_twoBlock}, in \path{B0117/TwoBlockRank.lean}
\item[\cref{lem:twoblock-expansion}] \path{expansion_twoBlockSum}, \path{isMultilinearOn_map_embedding}, \path{map_orderEmbOfFin_univ}, \path{IsMultilinearOn.of_multilinearMap}, in \path{B0117/Obstruction.lean}, \path{B0055/Forms.lean}
\item[\cref{cor:char-two}] \path{cor_char_two_even_order}, in \path{P0038/Symmetry.lean}
\item[\cref{cor:criterion-perfect}] \path{cor_perfect_criterion}, in \path{P0038/TwoBlock.lean}
\item[\cref{cor:sigma-unique}] \path{cor_sigma_unique}, \path{blockVal_add}, \path{twoBlockSum_add}, in \path{P0038/TwoBlock.lean}
\item[\cref{def:even-forms}] \path{diagonalForm}, \path{diagonalForm_apply}, \path{pairProd}, \path{ltPairs}, \path{avoiding}, \path{separating}, \path{evenPrimitive}, \path{evenPrimitive_apply}, \path{weightedSum}, \path{monomialSum}, \path{monomialSum_apply}, in \path{B0117/EvenOrder.lean}
\item[\cref{lem:even-form}] \path{diagonalForm_comp_perm}, \path{pairProd_comp_perm}, \path{pairProd_swap}, \path{pairProd_self}, \path{prod_mul_prod_compl_eq_pairProd}, \path{blockVal_diagonalForm}, \path{twoBlockProduct_diagonalForm}, \path{sum_sum_eq_ltPairs}, \path{separating_self}, \path{card_separating_of_ne}, \path{card_separating_le}, \path{card_separating_cast}, \path{twoBlockSum_eq_separating}, \path{twoBlockSum_decompOn}, \path{evenPrimitive_add_comp}, in \path{B0117/EvenOrder.lean}
\item[\cref{cor:sharp}] \path{cor_no_uniform_constant}, \path{cor_distance_lower_bound}, in \path{P0038/Symmetry.lean}
\end{itemize}
\end{small}

%% file: refs.bib
@misc{clarelab2026math,
  author    = {{clareLab}},
  shortauthor = {{ClareLab}},
  title     = {\href{https://github.com/clareLab/math}{clareLab/math}},
  howpublished = {GitHub repository, batch B0117 at commit f32b4809},
  year      = {2026},
}

@misc{li2026math,
  author    = {Yifeng Li},
  title     = {\href{https://github.com/yifen9/math}{yifen9/math}},
  howpublished = {GitHub repository},
  year      = {2026},
}

@article{Tidor2022,
  author       = {Tidor, Jonathan},
  title        = {Quantitative bounds for the {$U^4$}-inverse theorem over low characteristic finite fields},
  journaltitle = {Discrete Analysis},
  date         = {2022},
  pages        = {Paper No.~14, 17~pp.},
  doi          = {10.19086/da.38591},
  eprint       = {2109.13108v2},
  eprinttype   = {arxiv},
  eprintclass  = {math.CO},
  addendum     = {Numbering and page numbers refer to arXiv version~2},
}

@article{Milicevic2023ApproxSym,
  author       = {Mili{\'c}evi{\'c}, Luka},
  title        = {Approximately symmetric forms far from being exactly symmetric},
  journaltitle = {Combinatorics, Probability and Computing},
  volume       = {32},
  number       = {2},
  date         = {2023},
  pages        = {299--315},
  doi          = {10.1017/S0963548322000244},
  eprint       = {2112.14755v1},
  eprinttype   = {arxiv},
  eprintclass  = {math.CO},
  addendum     = {Numbering and page numbers refer to arXiv version~1},
}

@article{Milicevic2024U5U6,
  author       = {Mili{\'c}evi{\'c}, Luka},
  title        = {Quantitative inverse theorem for {G}owers uniformity norms {$\mathsf{U}^5$} and {$\mathsf{U}^6$} in {$\mathbb{F}_2^n$}},
  journaltitle = {Canadian Journal of Mathematics},
  volume       = {76},
  number       = {4},
  date         = {2024},
  pages        = {1289--1338},
  doi          = {10.4153/S0008414X23000391},
  eprint       = {2207.01591v1},
  eprinttype   = {arxiv},
  eprintclass  = {math.CO},
  addendum     = {Numbering and page numbers refer to arXiv version~1},
}

@online{Arisan2026Gowers,
  author       = {Arisan, Dogukan},
  title        = {Polynomial inverse theorems for the {G}owers norms in every characteristic},
  date         = {2026-12-17},
  url          = {https://hexagonmath.org/abs/2612.03159v3},
  note         = {Hexagon preprint hexagon:2612.03159v3, version~3. Earlier deposit: Zenodo, 15 December 2026, \url{https://doi.org/10.5281/zenodo.25256338}},
}

@misc{Li2026Symmetric,
  author       = {Li, Yifeng},
  title        = {Symmetric multilinear forms of bounded partition rank and non-classical polynomials: polynomial bounds in every characteristic},
  howpublished = {Preprint},
  date         = {2026},
  doi          = {10.5281/zenodo.25554741},
  addendum     = {Numbering refers to version~5 of 24 December 2026, \url{https://doi.org/10.5281/zenodo.25607292}},
}

@online{Arisan2026U5U6,
  author       = {Arisan, Dogukan},
  title        = {Proposed polynomial inverse theorems for {$U^5$} and {$U^6$} in every characteristic},
  date         = {2026-12-14},
  url          = {https://github.com/didikana/NewMathDiscoveries/tree/4049649d17/gowers-u5-u6},
  note         = {Preprint v1, file \texttt{Arisan-U5-U6.pdf}, revision 4049649d17},
}

@online{Karam2023Interplay,
  author       = {Karam, Thomas},
  title        = {The interplay between bounded ranks of tensors arising from partitions},
  date         = {2023-10-17},
  eprint       = {2310.11356v1},
  eprinttype   = {arxiv},
  eprintclass  = {math.CO},
}

@article{Naslund2020,
  author       = {Naslund, Eric},
  title        = {The partition rank of a tensor and {$k$}-right corners in {$\mathbb{F}_q^n$}},
  journaltitle = {Journal of Combinatorial Theory, Series A},
  volume       = {174},
  pages        = {105190},
  date         = {2020},
  doi          = {10.1016/j.jcta.2019.105190},
  eprint       = {1701.04475v3},
  eprinttype   = {arxiv},
  eprintclass  = {math.CO},
}

@article{Lovett2019,
  author       = {Lovett, Shachar},
  title        = {The analytic rank of tensors and its applications},
  journaltitle = {Discrete Analysis},
  date         = {2019},
  pages        = {Paper No.~7, 10~pp.},
  doi          = {10.19086/da.8654},
  eprint       = {1806.09179v5},
  eprinttype   = {arxiv},
  eprintclass  = {math.CO},
}
